\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=155mm,height=235mm,hcentering,headheight=13.5pt,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,array,needspace}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{link}{RGB}{23,56,96}
\usepackage[unicode,colorlinks=true,allcolors=link,bookmarksnumbered=true,
  pdfauthor={Xi Chen},
  pdftitle={Escape of kinetic energy for the defocusing cubic Schrodinger equation on the square torus}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\bookmarksetup{depth=2}
\let\paragraph\subsubsection
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=5pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{4\baselineskip}}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\vv}{\mathfrak v}
\newcommand{\one}{\mathbf1}
\newcommand{\I}{\mathrm i}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\kin}{\mathcal K}
\newcommand{\en}{\mathcal E_{\rm NLS}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}

\title[Escape of kinetic energy on the square torus]{Escape of kinetic energy for the defocusing cubic
Schr\"odinger equation on the square torus}
\author{Xi Chen}
\thanks{Department of Mathematics and Computer Science,
  University of Basel. Email \texttt{xi01.chen@unibas.ch}}
\date{}
\begin{document}
\begin{abstract}
We construct a smooth solution of the defocusing cubic Schr\"odinger
equation on the square torus for which a positive amount of kinetic
energy escapes to infinity in frequency. The kinetic energy in a
moving annulus of bounded ratio and radius $t^{1+o(1)}$ tends to this
amount as $t\to+\infty$. The escaping fraction of the total energy
can be arbitrarily close to one, even for small initial data in $H^1$.
Below $H^1$ the solution approaches an almost periodic solution of the
circle equation of the same mass. The difference of their energies
is precisely the escaping amount. On this one orbit we have
$\log\|u(t)\|_{H^s}/\log t\to s-1$ and $\|u(t)\|_{H^s}=o(t^{s-1})$
for every $s>1$.

During each transfer the modes on a line receive the energy needed
to start the next one. A summable fraction stays behind. We choose
the frequencies of the motion on that line together with the terminal
amplitudes of the transfers by solving a boundary value problem on
the positive time axis.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $\T=\R/(2\pi\Z)$. We consider the equation
\begin{equation}\label{in:nls}
 \I\partial_t u+\Delta u=|u|^2u,\qquad (t,x,y)\in\R\times\T^2 .
\end{equation}
We use Haar probability measure and the Fourier basis
$e^{\I(k_1x+k_2y)}$ for $k=(k_1,k_2)\in\Z^2$.
The conserved mass and energy are
\[
 M(u)=\int_{\T^2}|u|^2,\qquad
 \en(u)=\int_{\T^2}|\nabla u|^2+\frac12\int_{\T^2}|u|^4 .
\]
For a set $S\subset\Z^2$ let
\[
 \kin_S(u)=\sum_{k\in S}|k|^2|\widehat u(k)|^2,\qquad
 \kin_{\ge L}(u)=\kin_{\{|k|\ge L\}}(u).
\]
The quantity
\begin{equation}\label{in:escape}
             \lim_{L\to\infty}\sup_{t\ge0}\kin_{\ge L}(u(t))
\end{equation}
is well defined by monotonicity. It vanishes precisely when the positive
orbit has compact closure in $H^1$. Indeed, the finite Fourier projections
of the orbit are bounded and the omitted part has squared $H^1$ norm at
most $(1+L^{-2})\kin_{\ge L}$. Conversely, these projections converge
to the identity uniformly on compact subsets of $H^1$.

An amount $a$ of kinetic energy in $R\le |k|\le 2R$, $R\gg1$,
contributes an amount comparable to $aR^{2(s-1)}$ to the square
of the $H^s$ norm. Thus $a$ may go to zero while this contribution
tends to infinity for every $s>1$. In the smooth example of
\cite{SC} all the higher norms tend to infinity and the quantity
\eqref{in:escape} is zero. Here we construct a solution for which
a fixed positive amount of kinetic energy moves to arbitrarily high
frequencies and stays there.

\subsection{Statement of the result}
We use the norms
\[
  \|v\|_{H^s}^2=\sum_k (1+|k|^2)^s|\widehat v(k)|^2,
  \qquad
  \|v\|_{\A^p}=\sum_k(1+|k|)^p|\widehat v(k)|,\qquad
  \A=\A^0,
\]
for $s\in\R$, $p\ge0$, in either one or two dimensions. We write
$\|v\|_{\dot H^1}^2=\sum_k |k|^2|\widehat v(k)|^2$.
An \emph{axial} solution is independent
of $y$, and hence solves the circle equation. Almost periodicity with
values in a Banach space means uniform approximation on $\R$ by finite
sums of exponentials in time with coefficients in that space.

\begin{theorem}\label{th:target}
Given $\eta>0$ and $0<\gamma<1$, there is a solution
$u\in C^\infty(\R\times\T^2)$ of \eqref{in:nls} with
$\|u(0)\|_{H^1}<\eta$ and the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a number $\kin>\gamma\en(u)>0$ such that
\begin{equation}\label{in:defect}
 \lim_{L\to\infty}\liminf_{t\to+\infty}\kin_{\ge L}(u(t))
   =\lim_{L\to\infty}\sup_{t\ge0}\kin_{\ge L}(u(t))
   =\kin .
\end{equation}
More precisely, put $R_n=2^{n/2}$. There are $0<c_1<C_1$ and
increasing times $T_n$ for all sufficiently large integers $n$, with
\[
   \frac{T_{n+1}}{T_n}\longrightarrow\sqrt2,\qquad
   \frac{T_n}{R_n}\longrightarrow\infty,\qquad
   \frac{\log T_n}{\log R_n}\longrightarrow1 ,
\]
such that, with $S_n=\{k:c_1R_n\le |k|\le C_1R_n\}$,
\begin{equation}\label{in:ann}
   \lim_{n\to\infty}\ \sup_{T_n\le t<T_{n+1}}
              \left|\kin_{S_n}(u(t))-\kin\right|=0 .
\end{equation}
\item There is an axial solution $u_{\rm ax}$ of \eqref{in:nls},
almost periodic in $\A^1$, with
\[
 M(u_{\rm ax})=M(u),\qquad
 \en(u_{\rm ax})=\en(u)-\kin .
\]
For every $0\le s<1$,
\[
 \lim_{t\to+\infty}\|u(t)-u_{\rm ax}(t)\|_{H^s}=0 .
\]
\item For every real $s>1$,
\[
 \|u(t)\|_{H^s}\asymp_s R_n^{s-1}
          \quad(T_n\le t<T_{n+1}).
\]
In particular, as $t$ tends to $+\infty$,
\[
 \lim_{t\to+\infty}\frac{\log\|u(t)\|_{H^s}}{\log t}=s-1,
 \qquad
 \|u(t)\|_{H^s}=o(t^{s-1}).
\]
The comparison constants may depend on the solution.
\end{enumerate}
\end{theorem}

The order of the limits in \eqref{in:defect} matters. For any fixed
time the high frequency tail tends to zero. By \eqref{in:ann}, given
any fixed threshold $L$, all sufficiently late times carry at least
$\gamma\en(u)$ above $L$. Since the low frequencies of $u(0)$
account for its kinetic energy up to an arbitrarily small error, the
same solution exhibits transfer across every sufficiently large
threshold. The moving part has vanishing mass. In fact we shall
identify a spatial trigonometric polynomial $C(t)$ supported in $S_n$ on the
$n$th time interval such that, up to a scalar phase,
$u(t)-u_{\rm ax}(t)=C(t)+o_{H^1}(1)$.

Bourgain asked how fast higher Sobolev norms can grow for the periodic
cubic equation \cite[pp.~43--44, after (5.8)]{B00}. He describes the
problem in terms of the rate of transfer from low to high Fourier modes.
On the square torus, the author \cite{Chen26} constructed, for each prescribed
finite $s>1$, initial data in $H^s$ whose $H^s$ norm tends to infinity.
For smooth data the construction of \cite{SC} gives simultaneous
divergence, with lower and upper logarithmic exponents $0$ and $s-1$.
The upper exponent there already contradicts the bound proposed in
\cite[(5.10)]{B00}. The upper estimate for all smooth solutions in \cite{SC} is
$O((1+|t|)^{s-1})$. Theorem~\ref{th:target} attains this power in the
logarithmic limit over the whole positive time axis. Its proof uses
the distribution of the kinetic energy to obtain the lower bound,
and gives the upper bound for the constructed orbit directly.

\subsection{Energy transfer and growth of Sobolev norms}
A nondegenerate cubic resonance on the square torus is a rectangle.
Indeed, with $k_4=k_1-k_2+k_3$, the kinetic difference is
\[
     |k_1|^2-|k_2|^2+|k_3|^2-|k_4|^2
               =-2(k_1-k_2)\cdot(k_3-k_2).
\]
The two opposite corners which receive energy in one rectangle can
be used in two different rectangles at the next stage. Colliander,
Keel, Staffilani, Takaoka and Tao \cite{CKSTT10} arranged resonances
in generations and obtained smooth solutions of \eqref{in:nls}
going from an arbitrarily small $H^s$ norm to an arbitrarily large
one, for each $s>1$. Guardia and Kaloshin \cite{GK15} obtained a
time bound $K^c$ for an amplification by a prescribed factor $K\gg1$.
When the requirements are $\|u(0)\|_{H^s}\le\mu\ll1$ and
$\|u(T)\|_{H^s}\ge A\gg1$, the corrected estimate is
$T\le\exp((A/\mu)^c)$ \cite{GK17}. In these statements the initial
datum can depend on the requested amplification.

The set of modes which can interact is sensitive both to the degree
of the nonlinearity and to the dispersion relation. Haus and Procesi
\cite{HP15} proved small-to-large growth for the quintic equation on
$\T^2$. Guardia, Haus and Procesi \cite{GHP16} treated analytic
gauge-invariant nonlinearities with a defocusing leading power. By
using a large number of rectangles they retained a hyperbolic transfer
even for powers for which an individual rectangle does not give the
required connection. For the cubic equation, Guardia \cite{G14}
proved large amplifications in the presence of a convolution potential
with real Fourier coefficients and positive Sobolev regularity.
On irrational rectangular tori one can exploit approximate rectangles.
Giuliani and Guardia \cite{GG22} obtained arbitrarily large factors
for almost every aspect ratio, and Giuliani \cite{Giuliani25} treated
convolution potentials in that setting.

To see the difference between exciting a mode and sending a substantial
amount of energy to it, one can start with just five low modes.
Carles and Faou \cite{CF12} computed successive nonzero terms at
dyadically increasing frequencies for small data of this type.
There are also examples in which the energy returns repeatedly to
the same modes. On the circle, Gr\'ebert and Villegas-Blas
\cite{GV11} proved an exchange between the modes $1$ and $-1$ for
a cubic term with coefficient $2\cos(2x)$. Gr\'ebert and Thomann
\cite{GT12} found oscillatory transfer between two pairs in resonant
quartets for the quintic equation. For the cubic wave and beam
equations on $\T^2$, Giuliani, Guardia, Mart\'in and Pasquali
\cite{GGMP21} used a horseshoe in the normal form to control the waiting times between transfers.
In a separate construction, heteroclinic connections let them prescribe the order in which resonant quartets exchange energy.
In our construction the time of each transition is chosen in advance.
The equations determining its duration and size must remain valid
when all subsequent transitions have been included.

\paragraph{A single orbit.}
One way of allowing arbitrarily many transfers is to retain only
interactions whose kinetic difference belongs to a fixed finite
interval. Hani \cite{H14} obtained unbounded $H^s$ orbits, $s>1$,
for every cutoff $|\Delta|\le R$ with $R$ a nonnegative integer.
Here $\Delta$ denotes the kinetic difference. The case $R=0$ is
the resonant system. On $\R\times\T^2$, Hani, Pausader, Tzvetkov and
Visciglia \cite{HPTV15} used modified wave operators to realize the
resonant dynamics at logarithmic times and obtained solutions of the
cubic equation with unbounded higher Sobolev norms. Hani and Thomann
\cite{HT16} proved a corresponding modified scattering result with one
free direction and harmonic confinement in the other directions.
In a linear problem on the square torus, Chabert \cite{Chabert25}
constructed a smooth real potential tending to zero with all its
time derivatives in every Sobolev norm and a solution with growth at
least $(\log t)^{s(1-\delta)}$ in $H^s$ for $s>0$ and small $\delta>0$.
For \eqref{in:nls} the coefficients driving the transfer have to be
produced by the solution itself.

A different passage to a resonant equation occurs for small data on
large tori. Faou, Germain and Hani \cite{FGH16} derived the continuous
resonant equation in two dimensions. Germain, Hani and Thomann
\cite{GHT16} identified it with the resonant equation for the
harmonic oscillator and studied its invariant eigenspaces.
With random phases it is natural to follow the expected squared
Fourier coefficients. In a weakly nonlinear large-box limit,
Buckmaster, Germain, Hani and Shatah \cite{BGHS21} justified the
first kinetic correction on times shorter than the kinetic time.
Deng and Hani \cite{DH23} derived the wave kinetic equation up to
a fixed small multiple of that time for random data in dimensions
$d\ge3$ on generic rectangular boxes, with interaction strength
inversely proportional to the size of the box. Our problem concerns
the sum of the squared Fourier coefficients with a kinetic weight,
for one deterministic solution on a fixed box.

\paragraph{Upper bounds.}
For the square torus, the periodic restriction estimates of
Bourgain \cite{B93} give, in particular, global well-posedness for
$H^1$ data of small mass. Herr and Kwak \cite{HK24} established the
sharp logarithmic loss in the periodic $L^4$ estimate and obtained
global well-posedness for small mass at every positive Sobolev order.
They subsequently proved global well-posedness in $H^s$, $s>0$, for
arbitrary data in the defocusing case \cite{HK26}. Quantitative
bounds on high norms depend on how one estimates the change of
energy at a given frequency. Catoire and Wang \cite{CW10} obtained
polynomial bounds on rectangular tori. The modified energies of
Planchon, Tzvetkov and Visciglia \cite{PTV17} give, on $\T^2$ and
at integer orders $m>1$, a bound with exponent $m-1+\epsilon$
for every $\epsilon>0$. Our use of the kinetic difference is to
separate the interactions that have to be followed throughout the
transfer from those whose cumulative effect can be estimated in
absolute value.

\paragraph{Motion on an invariant subspace.}
For an axial solution of \eqref{in:nls} the Birkhoff coordinates
of the defocusing circle equation make the motion a rotation at
constant actions \cite{GK14}. Quantitative information on the change
of variables includes the two-sided Sobolev estimates of Molnar
\cite{Mol15}, the one-derivative gain over the Fourier transform
at positive integer orders due to Kappeler, Schaad and Topalov
\cite{KST16}, and the majorant analyticity estimates in weighted
Fourier--Lebesgue spaces of Maspero \cite{Ma18}. We use the expansions
of individual coefficients in \cite{SC}, including their dependence
on the distances between the indices.

The transverse evolution near such motions can behave quite
differently according to the size and regularity of the perturbation.
Faou, Gauckler and Lubich \cite{FGL13} proved stability of plane
waves for a full measure set of masses over times equal to an arbitrary
inverse power of the perturbation size, at sufficiently high regularity
depending on that power. Maspero and Procesi \cite{MP18} proved
orbital stability of a positive measure family of small finite-gap
tori for perturbations of size $\delta$ on times of order
$\delta^{-2}$, with suitable support and
action conditions and with tangential actions initially accurate to
order $\delta^2$. For suitable small finite-gap tori, Guardia, Hani,
Haus, Maspero and Procesi \cite{GHHMP23} proved growth from arbitrarily
close to the torus in $H^s$, $0<s<1$, to arbitrarily large $H^s$
norm. For $s>1$ they obtained arbitrarily large $H^s$ amplification
with initial proximity in $L^2$. Here the axial motion will have
infinitely many actions. Some of them record the part of the energy
left at each step.

The distinction between growth above a conserved regularity and
loss of compactness at that regularity also occurs for the cubic
Szeg\H{o} equation. G\'erard and Grellier found its Hankel Lax pair
\cite{GG10} and an explicit formula for the flow \cite{GG15}.
They proved that every solution in $H^{1/2}_+$ is almost periodic
in that space, while a residual set of smooth data with nonnegative
Fourier support exhibits superpolynomial growth at every higher order
along a sequence and smooth return along another \cite{GG17}.
After a translation the Szeg\H{o} flow approximates the cubic
half-wave evolution on the circle over long finite times for
small sufficiently regular data of nonnegative Fourier support \cite{GG12}. For that half-wave
equation the author \cite{ChenHW} constructed solutions with exponential
growth in $H^s$ for $1/2<s<3/2$. Our proof of Theorem~\ref{th:target} will separate the solution
in $H^1$ into an almost periodic part, a part supported at high
frequencies, and a remainder tending to zero.

\subsection{How to keep a positive amount in motion}

The building block in \cite{Chen26,SC} is a transfer between modes
whose leading frequencies form a right triangle. An oscillation of
the axial solution supplies the small discrepancy in momentum and
in kinetic energy. Placing the result of a transfer on the axis
allows one to retain it for all later times. To obtain positive escape, we arrange that most of the
energy reaching the axis leaves it again. Moreover the next transfer must begin while the frequencies
carrying this energy are still comparable with the scale dictated
by the desired rate of growth.

Several parts of the argument come from the finite transfers of
\cite[Sections~3--7]{SC}. We use the axial coordinates and the
first spatial change of variables developed there. We also use the
ideas of assigning many copies to a position, realizing a
time-dependent coefficient by signed lists with prescribed moments,
and following exchanges of heights on whole sets of exterior modes.
In \cite{SC} each finite transfer ends at an axial motion. Further
transfers are made by extending this motion and recovering the
earlier part of the orbit. Here we solve for all the transfers on
one half-line. Their times have bounded successive ratios, and the
horizontal amplitudes at the end of a transfer must meet the
conditions for departure in the next one.

\paragraph{The output of one step as the input of the next.}
Suppose the input consists of horizontal modes whose frequencies
have size $R_n$. For a pair of perpendicular vectors with sum on the
axis we run the interaction backwards, away from the pure horizontal
mode. We then pair the resulting modes differently. After two
intermediate transfers and a second departure, the energy reaches
a new horizontal set at scale $\sqrt2 R_n$. These are the input
modes of the next step. A separate family of horizontal modes
retains a small fraction of the energy at each step.
For the leading frequencies the ratio of the final outgoing
energy to the initial incoming energy is
\[
                 1-5n^{-20}.
\]
The product of these fractions is positive. The small part set
aside has two uses. It gives nonzero coefficients for a linear
equation which controls the modes left behind, and it supplies
occupied axial frequencies at intermediate scales.

In more detail, the elementary system in suitable units is
\[
       \dot a=-\bar f c\bar b,\qquad
       \dot b=-\bar f c\bar a,\qquad \dot c=fab .
\]
Each triple in this system will be called a row. We choose a path
and coefficients $f$ in a finite collection of rows at each step.
We leave a short interval on which the path is constant and the
coefficients vanish. Variations of the coefficients on this interval
allow us to match the motion already made to prescribed terminal
conditions. To see how many independent variations are needed,
place the two inputs of a row at the endpoints of an edge, and
attach a separate horizontal output to the edge. On a cycle the
linear map from edge variations $z_j$ to vertex variations contains
the factor $\bar z_{j-1}+\bar z_j$. An odd cycle makes this map
invertible. After the transfer the linearized equation on the cycle
vertices is a scalar function of time times a constant real matrix.
Odd length again ensures that this matrix has no zero eigenvalue.
We obtain a right inverse whose norm grows only polynomially in the
step number, even though some of the departures involve exponential
growth.

\paragraph{Realizing the coefficients.}
In physical time a step takes place at times of order
\[
               T_n=R_n\exp(n/F(n)),
\]
where $F$ increases to infinity very slowly. The coefficients must
be prescribed to high accuracy on this scale. Each is first
approximated by a trigonometric polynomial in $t/T_n$. To realize
one Fourier component we use two signed lists of axial frequencies.
Their combined horizontal momentum and kinetic energy are the two
integers required by the row. The larger frequencies form a list
of fixed length. One of their amplitudes determines the strength and
phase of the interaction. The smaller frequencies form a list of
increasing length. We move them on an integer grid which preserves
both moments. Their contribution to the nonlinear frequency varies
even on this grid.

This separation of the two tasks introduces a cancellation. In
the expansion of the field in the larger frequencies the leading
coefficient is independent of all smaller ones. The first correction
contains an inverse derivative of the axial mass density. Its Fourier
coefficient at the momentum of the smaller list gives a nonzero
interaction. We compute it with a bound on the sum of the absolute
errors, uniformly for an infinite list of occupied modes with
frequencies below, between and above the two scales.

The velocities to be fitted depend on all the actions, including
the terminal actions of the transfers themselves. These are among
the unknowns of the boundary problem. To make the choice continuous
we allow several copies of each harmonic, on disjoint sets of
frequencies. We can then transfer its amplitude between two choices
of integers, changing a choice only when its contribution vanishes.
An approximation on the integer grids followed by a small change of
one action in each list gives the required velocities exactly.

\paragraph{Excluding additional interactions.}
The same first coordinate can be used with both signs of the second
coordinate. We call the latter coordinate the height. The modes
chosen for step $n$ have heights divisible by $2^{\lfloor n/2\rfloor}$. This
divisibility gives information about an interaction even if one or
two of its sites are unknown. With one unknown, the kinetic condition
becomes an identity test in small horizontal displacements. We make
the incidence graph of the rows acyclic on sufficiently small
subsets and describe all the linear constraints on the corresponding
displacements. This leaves a short list of possible identities.
For two unknowns of the same sign in a Hamiltonian monomial,
the square of the difference of their first coordinates must agree
with a specified integer modulo a large power of two.
A divided difference estimate bounds the number of small integer
roots as one displacement varies. This step also identifies the
interactions which cannot be removed by the choice of integers.

We apply these tests after a canonical transformation. In a
finite-order normal form, such as the one for nonlinearities with
tame modulus in \cite{BG06}, one makes the remainder small with
respect to amplitude. For the present time intervals we need a
remainder which becomes smaller with increasing height divisibility.
In a monomial of momentum zero with some nonzero heights, the
minimum of their dyadic valuations is attained at least twice.
Consequently each contraction in a Poisson bracket preserves
the smaller of the two minima. This allows us to iterate
to a different depth at each height in a
single change of variables on a fixed ball.

\paragraph{The equation outside the chosen modes.}
There are two exceptional terms coupling an unknown to a conjugate
unknown. Interchanging the heights of the two inputs of a row can
give a second resonant pair. For a site obtained by this exchange
we record the absolute difference between its squared height and
that of the original site at the same first coordinate. During the
transfer, all terms of the linear equation above our error threshold
link such a site only to others with the same difference. This
confines the possible growth to a finite set of sites over a
bounded number of steps. We use a common increasing weight on
those sites during the transfer.

The other term couples an axial mode at a large horizontal frequency
to modes with small horizontal frequency and large height. It leads
to an inhomogeneous equation on the circle, with potential
$2(|W|^2-M)$ and source $W$, where $W$ is the axial field.
Choose an intermediate occupied frequency $k$. An approximate
solution with carrier $e^{\I kx-\I k^2t}$ has a defect whose principal
term is a multiple of $\overline{\widehat W(k)}W$. Dividing by the
corresponding rotating Birkhoff coordinate gives an approximate
inverse on this particular source. Differentiating the conjugacy
of the transverse linearizations transfers this calculation to the
canonical variables.

\paragraph{The boundary problem.}
We solve simultaneously for the deviations on the chosen modes,
a correction on the axis, and all remaining Fourier coefficients.
Each mode selected at a positive time first belongs to the
exterior equation. It joins the selected system before its transfer. Its value there
serves as final data for its earlier exterior equation. This places
a strong spatial decay condition on the initial datum. During the
transfer at scale $R_n$ the amplitudes on the modes involved have
joint $\ell^2$ norm comparable to $R_n^{-1}$. The weighted inverses and the
continuous choice of the axial motion give a continuous self-map
of a compact convex set. At a fixed point the equations agree at
every change of coordinates. The part of the orbit left after
subtracting the current transfer then approaches one axial motion
in the energy space. This gives both equalities in \eqref{in:defect}.

\subsection{Conventions and organization}
We write $|k|$ for Euclidean length, $\langle k\rangle=1+|k|$
for the weight in absolute sums and $\log$ for the natural logarithm.
In Sobolev estimates we use the equivalence of $\langle k\rangle$
and $(1+|k|^2)^{1/2}$. We identify
a Fourier series with its coefficient list. Unless the
variables have already been complexified, an overbar denotes complex
conjugation. In differentiating a real analytic map we treat a
coordinate and its conjugate as independent variables and use both
components of the differential. The constants in $\lesssim$ and
$O(\cdot)$ are independent of the large indices and of the arguments
in the indicated sets. Subscripts indicate additional dependence.
The letter $C$ in inequalities may increase from one occurrence
to the next. Small fixed amplitudes are chosen before the initial
index. The meaning of uniform estimates involving the slowly
varying parameters is specified in Section~\ref{sec:scales}.

Sections~\ref{sec:geometry} and \ref{sec:motion} give the geometry
and the finite systems. Sections~\ref{sec:scales}--\ref{sec:tuning}
choose the axial frequencies and amplitudes. The change of variables
and the computation of the coefficients occupy
Sections~\ref{sec:canonical} and \ref{sec:coefficients}.
Sections~\ref{sec:weights}--\ref{sec:exterior} solve the linear
problems and estimate their sources. We prove
Theorem~\ref{th:target} in Section~\ref{sec:solution}.
Appendices~\ref{app:axial} and \ref{app:spatial} give proofs of the
facts from \cite{SC} about the circle equation and the first spatial
change of coordinates used in the argument.

\newpage
\subsection{Index of notation}\label{in:index}
The same class occurs in several descriptions of the transfer.
Its site has first coordinate $X_v+d_v$, its amplitude in step
units is $x_v$, and in the equation for the whole lattice it
contributes to $H$ or $w^s$. The following table gives the
principal changes of notation, with page references to the definitions.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.31}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{91mm}r@{}}
\toprule
Symbol & Meaning & Page\\
\midrule
\multicolumn{3}{@{}l}{\emph{The finite system and its positions}}\\[2pt]
$(X_v,\pm Y_v),\ \xi_v$ & Leading vectors and actual first coordinate of class $v$ & \pageref{ge:sites}\\
$p_e,g_e$ & Momentum and kinetic differences of a row & \pageref{ge:pg}\\
$\mathsf H_n,\ \mathsf P_n,\mathsf Q_n$ & Shared and private horizontal classes & \pageref{ge:families}\\
$\mathsf A_n,\mathsf M_n,\mathsf R_n,\mathsf B_n$ & Transverse classes, in order of use & \pageref{ge:families}\\
$\mathcal B_D$ & Sites with absolute difference $D$ of squared heights & \pageref{ge:block}\\
$T_n,A_n,\tau_n$ & Time and amplitude units, square root of the leading energy ratio & \pageref{mo:units}\\
$x_v,f_e$ & Amplitude and coefficient in step units & \pageref{mo:row}\\
$b(t),a(n)$ & Continuous time index and time of entry of the new classes & \pageref{mo:weights}\\
$E,W_l,w_v$ & Time exponent, weight at grade $l$ and weight on a class & \pageref{mo:derivativeE}\\
$\mathcal I_n,\mathcal O_n$ & Norms for the forcing and the response & \pageref{mo:norms}\\
\midrule
\multicolumn{3}{@{}l}{\emph{The axial motion and the Hamiltonian}}\\[2pt]
$N(j),P_N,Q_N$ & First index of the dyadic block of $j$, core and tuning scales & \pageref{sc:scales}\\
$z,I,\chi,W=\Psi(z)$ & Axial variables, actions, frequency shifts and axial field & \pageref{tu:axial}\\
$\mathcal T,\ \mathcal B=\mathcal P+\mathcal R$ & Canonical map and transformed interaction & \pageref{ca:nf}, \pageref{ca:interaction}\\
$m,\Delta,D_m$ & Minimum grade, kinetic difference and cutoff & \pageref{ca:delta}\\
$\Omega^\infty,\phi$ & Terminal velocities and corrections to the phases & \pageref{co:rotate}\\
\midrule
\multicolumn{3}{@{}l}{\emph{The boundary problem}}\\[2pt]
$D(t,k),\Lambda_b^*(x)$ & Spatial weight and additional axial exponent & \pageref{we:phi}, \pageref{we:lambda}\\
$\Pi(t),\Pi_a$ & Projections off selected classes and off all horizontal classes on the axis & \pageref{we:trial}\\
$H,w^s,\eta$ & Selected horizontal and transverse amplitudes, response in step units & \pageref{we:respond}\\
$b^\infty,c$ & Terminal amplitudes and correction on the range of $\Pi_a$ & \pageref{we:c}\\
$X=N+v$ & Nominal list $N=(b^\infty+H+c,w^s)$ and exterior correction $v$ & \pageref{we:c}\\
$M(t,k),\mu(t,k)$ & Exterior weight and rate & \pageref{we:mu}\\
$\mathscr U,\mathscr F$ & Rotation and vector field in the interaction frame & \pageref{we:map}\\
$A,B,Z$ & Exterior matrices and weight on the blocks $\mathcal B_D$ & \pageref{ex:matrix}, \pageref{ex:Zprop}\\
$G,K$ & Approximate solution on the circle and matrix for the glancing pairs & \pageref{ex:G}, \pageref{ex:Ksize}\\
$\mathcal V,Z(t),C(t)$ & Full change of variables, limiting axial list and moving part & \pageref{so:change}, \pageref{de:formula}\\
\bottomrule
\end{tabular}
\end{center}
\newpage

\section{Horizontal modes connecting successive transfers}
\label{sec:geometry}
Each step has two horizontal ends. The modes common to two
successive steps will carry the energy from one to the other.
Some further horizontal modes will occur in just one step.
To arrange that all these modes can coexist, we first construct
a list of triples of vectors in $\Z^2$, allowing repetitions.
We then separate the copies of a vector by displacements parallel
to the axis. The displacements will satisfy a linear equation for
each triple. Our main concern in this section is the effect, on
a small number of displacements, of imposing all the equations at
once.
\subsection{Positions and their copies}
Let $R_n=2^{n/2}$. We start at a large even integer $n_0$ and use every
$n\ge n_0$. Put
\[
 (a_n,b_n)=
 \begin{cases}
    2^{n/2}(3,2)&n\text{ even},\\
    2^{(n-1)/2}(5,1)&n\text{ odd}.
 \end{cases}
\]
The four signed numbers $\pm a_n,\pm b_n$ will be called colors.
Two colors $p,q$ are neighbors if one has absolute value $a_n$
and the other $b_n$. Up to reflection in the horizontal axis they
give a position $(p+q,p-q)$. As the unordered neighboring pair
varies, the four first coordinates run through the colors at $n+1$.
Indeed
\[
              (a_{n+1},b_{n+1})=(a_n+b_n,a_n-b_n).
\]
Notice also that $a_n^2+b_n^2=13 R_n^2$.

A class $v$ consists of the sites
\begin{equation}\label{ge:sites}
 (\xi_v,\pm Y_v),\qquad \xi_v=X_v+d_v,
\end{equation}
with just one site if $Y_v=0$. We call $(X_v,\pm Y_v)$ its leading
vectors. We take $Y_v\ge0$. The integer $d_v$ will be chosen later and is called its
offset. Different classes may have the same leading vectors.
A row with donors $v,w$ and head $u$, written $v+w\to u$, chooses
perpendicular leading vectors on the donors with sum one of the
leading vectors of the head. We use the triple and its reflection.
For instance $(p,p)$ and $(q,-q)$ give $(p+q,p-q)$.
All three first coordinates are nonzero in the rows we use.
To make the kinetic difference independent of the large first
coordinates we impose
\begin{equation}\label{ge:linear}
                  X_v d_v+X_w d_w=X_u d_u .
\end{equation}
Let $k_v,k_w,k_u$ be the sites in \eqref{ge:sites} with the
signs specified by a row $e$. Since $X_v+X_w=X_u$ and the leading
vectors of the donors are perpendicular, we have
\[
 k_v+k_w-k_u=(p_e,0),\qquad |k_v|^2+|k_w|^2-|k_u|^2=g_e ,
\]
where
\begin{equation}\label{ge:pg}
 p_e=d_v+d_w-d_u,\qquad
 g_e=d_v^2+d_w^2-d_u^2 .
\end{equation}
\subsection{The rows in one step}\label{ge:families}
Write $h_n=2^{\lfloor\log_2 n\rfloor}$ and
$\pi_n=h_{n+1}/h_n\in\{1,2\}$. Thus $n/2<h_n\le n$.
In the list below a diagonal position of color $p$ has vectors
$(p,\pm p)$. We refer to a family of classes by a letter in sans
serif type. A letter with subscript $n$ denotes the whole family
at that step, including all colors or positions.
\begin{enumerate}[label=(\roman*)]
\item For each color $p$ at $n$ there are $h_n$ classes
$\mathsf H_n$ of vector $(2p,0)$, and $2h_n$ classes
$\mathsf A_n$ of vectors $(p,\pm p)$. Each $\mathsf H_n$ is the
head of a row with a distinct pair of $\mathsf A_n$ donors of its
color, used with opposite heights.
\item There are $h_n$ classes $\mathsf M_n$ for each neighboring pair
$p,q$ at $n$, with leading vectors $(p+q,\pm(p-q))$. Each is the head
of one row with $\mathsf A_n$ donors, one of each color, using each
$\mathsf A_n$ once in these rows.
\item There are $h_{n+1}$ classes $\mathsf R_n$ at each of the four
positions of $\mathsf M_{n+1}$. They are heads of rows made from
neighboring $\mathsf M_n$ positions in the following sense. Choose one
representative at each of the four positions of $\mathsf M_n$ so
the representatives are closed under rotation by $\pi/2$. Every
consecutive pair in this cyclic order is perpendicular and has sum a
representative at a position of $\mathsf M_{n+1}$. Indeed the sum
of $(p+q,p-q)$ and $(q-p,p+q)$ is $(2q,2p)$.
At each such pair put $\pi_n$ perfect matchings of the two sets
of copies, one row per matched pair, in bijection with the copies at
the sum. Each $\mathsf M_n$ is a donor in $2\pi_n$ of these rows.
\item There are $2h_{n+1}$ classes $\mathsf B_n$ for each color at
$n+1$, at the corresponding diagonal position. They feed $\mathsf R_n$
and $\mathsf H_{n+1}$ with exactly the incidence requirements in
(ii) and (i) at $n+1$. In the evolution we use these rows first
from $\mathsf R_n$ to the diagonals and then from the diagonals to
$\mathsf H_{n+1}$.
\item At each $\mathsf A_n$ color take two cycles of respective lengths
$h_n-1,h_n+1$ on the copies. For each edge introduce a new horizontal
class $\mathsf P_n$ of vector $(2p,0)$ and a row from the two endpoints
at opposite heights into it. The same construction on the $\mathsf B_n$
copies, with lengths $h_{n+1}-1,h_{n+1}+1$, gives $\mathsf Q_n$.
These horizontal classes occur in no further rows.
\end{enumerate}
We call $\mathsf P_n,\mathsf Q_n$ the private horizontal
classes of step $n$. Only the classes $\mathsf H_{n+1}$ are shared
with step $n+1$. Thus the sequence of families involved in the
transfer is
\[
 \mathsf H_n\longleftarrow\mathsf A_n\longrightarrow
 \mathsf M_n\longrightarrow\mathsf R_n\longleftarrow
 \mathsf B_n\longrightarrow\mathsf H_{n+1},
\]
where the arrows point to the heads of the rows. The evolution
will follow this display from left to right, reversing the two
leftward arrows.

The \emph{incidence graph} has a vertex for each class and a
vertex for each row, with an edge between them for each incidence.
Reflection is understood throughout and gives no additional vertex.
The degrees are bounded by an absolute constant. Every row contains
at least two nonhorizontal classes. We shall also call these
classes transverse. The index of a class is the subscript of
its family. In particular the output $\mathsf H_{n+1}$ has
index $n+1$ although it is produced in step $n$. Rows are
indexed by their step. If $v_2(l)$ denotes the exponent of $2$
in a nonzero integer $l$, every nonzero leading component $l$
at index $n$ satisfies
\[
        |l|\asymp R_n,\qquad
        \lfloor n/2\rfloor\le v_2(l)\le\lfloor n/2\rfloor+3 .
\]

\subsection{The space of displacements}
Put $b_v=X_vd_v$ for a class $v$. The subscript here is a vertex,
to distinguish this variable from the color $b_n$. In the $b$
variables \eqref{ge:linear} says simply that the two donor values
add up to the head value.

We specify the pairings in (i) and (ii) by a single cycle on the
$4h_n$ vertices $\mathsf H_n$, with colors in repeated order
$a_n,b_n,-a_n,-b_n$. Put one copy of $\mathsf M_n$ on every
edge, of the position determined by its endpoint colors. The
$8h_n$ copies of $\mathsf A_n$ correspond to the incidences of
vertices and edges on this cycle. A vertex is the head for the
pair at that vertex, an edge the head for the pair at that edge.
At the interface $\mathsf H_n$ for $n>n_0$ use another cycle of
this kind for (iv), with the same horizontal vertices and with
$\mathsf R_{n-1},\mathsf B_{n-1}$ in place of
$\mathsf M_n,\mathsf A_n$. We can order the copies of a color
differently on the two cycles.
In addition to \eqref{ge:linear} impose
\begin{equation}\label{ge:sums}
            \sum_{\mathsf H_n}b_v=0,\qquad
            \sum_{\mathsf M_n}b_v=0 .
\end{equation}
Here and below an expression such as $\sum_{\mathsf H_n}$
sums over the classes of the indicated family. We first solve over
$\R$. Choose the two lists in \eqref{ge:sums} arbitrarily, with
one variable on each list determined by the sum. The rows in (iii)
now give the values on $\mathsf R_n$. They sum to zero since every
$\mathsf M_n$ copy is used $2\pi_n$ times.

On either interface cycle let $V_i$ be the prescribed vertex values
and $E_i$ the values on edges from $i$ to $i+1$, with cyclic indices.
If $r_i$ is the incidence value at $i$ on the outgoing edge, the
value at $i+1$ on this edge must be $E_i-r_i$. Hence
\[
                    r_{i+1}=r_i+V_{i+1}-E_i .
\]
The initial $r_i$ is arbitrary precisely because $\sum_i V_i=\sum_i E_i$.
This determines all the incidence values. The private horizontal
values are then sums at the two endpoints in (v).

Use $2^{\lfloor n/2\rfloor}$ as the unit for the independent
$b$-parameters at interface $n$, including the initial incidence
values. After division by $X_v$, every $d_v$ is a rational linear
form involving only parameters at its own index and the neighboring
indices. The denominators divide a fixed integer since the ratios
of the units at adjacent indices range in a finite set, and the
nonzero normalized first coordinates also range in a finite set.
The recurrence uses $O(n)$ additions of entries in the prescribed
lists, each with coefficients of polynomial size. Thus the resulting
forms have polynomially bounded coefficients and there are $O(n)$
parameters per index. By multiplying the independent variables by
a common fixed integer we obtain integral $d_v$ on the integer grid.

There are many linear relations among all the variables. To
identify the ones which can occur in a monomial of small degree
we shall use the following choice of incidences. In the lemma a
forest is always understood in the incidence graph. The offset
space is the real space defined by \eqref{ge:linear} and
\eqref{ge:sums}.
\begin{lemma}\label{ge:forest}
There is a nondecreasing sequence $k_0(n)\to\infty$, which can be taken
to increase arbitrarily slowly, with the following property. One may
choose the incidences so that for any list of at most $k_0(m)$
classes at indices at least $m$ the projection of the offset space
onto those classes is the projection obtained by using just a forest
of $O(k_0(m)^2)$ rows, with no conditions except \eqref{ge:linear}
on that forest. The statement includes isolated vertices.
Moreover every subset of at most $k_0(m)$ rows at indices at least $m$
has acyclic incidence graph.
\end{lemma}

\begin{proof}
Two requirements enter the choice of the graph. Short cycles
must be excluded. In addition, two cycles on the same horizontal
vertices must have few common cuts of small size. We start with
fixed positive integers $g,K$ and take the numbers of copies
sufficiently large in terms of them.

\smallskip
\noindent\emph{Adding a matching.}
In a graph of bounded degree let two disjoint lists of vertices be
partitioned into a bounded number of colors, with $s$ members of
each color on either side. A positive fraction of the bijections
respecting the colors add no simple cycle of length less than $g$
using a new edge. The fraction is uniform in the old graph and in
$s$ sufficiently large, with the degree and color bounds fixed.
Parallel edges count as a cycle of length two.
Indeed sample a uniform bijection in each
color, independently. The expected number of short simple cycles
using the matching is bounded by a constant. With $k$ matching edges
on such a cycle, prescribe the $k$ intervening paths in the old graph,
with lengths bounded by $g$. There are $O_g(s^k)$ choices if a color
has size $s$, by choosing an initial vertex from the lists
at each path and then using the degree bound, and each
prescription with distinct matching edges has probability $O_g(s^{-k})$.
Paths of length zero can be included when the matching vertices are
represented by distinct terminals at the same old vertex.
For the probability bound, if $k_\alpha$ of the distinct specified
pairs have color $\alpha$, the probability, when compatible, is
\[
                  \prod_\alpha\frac{(s-k_\alpha)!}{s!}.
\]
As $\sum_\alpha k_\alpha=k<g$, summing the expectations costs
only a constant.
At least half the bijections thus have at most $L=L(g)$ such cycles.
In any one with between one and $L$ cycles choose a matching edge on
a short cycle, then switch its partners with those of a second edge
of the same color. Choose that second edge outside distance $2g$
of the first and off all the short cycles using matching edges.
There are at least $s/2$ choices. There is no new short cycle using
just one of the two new edges, by distance. A new short cycle using
both would require, after their deletion, either a short path across
the two remote sets or a short path between the old endpoints of the
second edge. The latter would have given an old short cycle using it.
Thus the number of short cycles using matching edges strictly decreases.

Let $N_i$ count the bijections with $i$ short cycles using new
edges. For each output bijection there are $O_g(s)$ reverse
switches. Indeed the old edge chosen on the short cycle still
has its endpoints joined by the rest of that cycle, the second
old edge having been chosen off it. There are $O_g(s)$ choices
for two such endpoints, and the new partners are then known.
Consequently, for $1\le i\le L$,
\[
               \frac s2 N_i\le C_g s\sum_{l<i}N_l .
\]
This bounds $\sum_{i\le L}N_i$ by a constant times $N_0$, which
proves the assertion.

\smallskip
\noindent\emph{The cut condition.}
At an interface with two cycles first form them separately,
with two lists of $\mathsf H_n$ vertices to be identified by
a color-preserving matching. On the resulting $4h_n$ horizontal
vertices consider the union of the two cycles, counting repeated
edges with multiplicity. We require for every $1\le K'\le K$
that
\begin{equation}\label{ge:cut}
   |\partial S|\le K' \quad\Longrightarrow\quad
               \min(|S|,4h_n-|S|)\le C K',
\end{equation}
where $\partial S$ is the set of edges with exactly one endpoint
in $S$ and $C$ is absolute.

For fixed $K'$ the probability of failure tends to zero.
There are at most $2(K'+1)(4h_n)^{K'}$ subsets with at most $K'$
transitions along the first cycle, by specifying the transitions
and one membership value. By the order of the colors, such a set
of size $r$ contains $r_\alpha=r/4+O(K')$ vertices of each color
$\alpha$, as one sees by decomposing it into intervals. Under the
random matching it has uniform image among all sets with these
four counts. Thus the probability of at most $K'$ transitions
on the second cycle is bounded by
\[
          \frac{2(K'+1)(4h_n)^{K'}}
                       {\prod_\alpha \binom{h_n}{r_\alpha}} .
\]
For $CK'\le r\le 2h_n$ and $C$ large we have
$4K'\le r_\alpha\le h_n-4K'$ for large $h_n$. Each binomial
coefficient is at least $\binom{h_n}{4K'}$. Even after multiplication
by the number of sets on the first cycle the bound tends to zero.
Use complements for $r>2h_n$, then take the union over $K'\le K$.
The positive fraction just proved for matchings allows us to
impose \eqref{ge:cut} together with the cycle length bound.

\smallskip
\noindent\emph{The remaining choices.}
The rows of (iii) can now be inserted by successive matchings, one
set of row vertices per color pair and matching number, joined in
turn to their three lists of variables. For this purpose split the list
of heads at the sum into $\pi_n$ lists of length $h_n$. For (v)
form the private cycles on fresh copies of the diagonal variables,
including a row vertex and a private head at each edge. Match
the fresh copies to the original ones.

For both (iv) and (v) we can identify two lists by first
adding a matching and contracting its edges at the end of the
construction. Within one layer the contracted edges are disjoint.
A simple cycle in the quotient lifts to a simple cycle by inserting
at most one matching edge in each of its vertices, according as
the two incident edges end at different or equal representatives.
The length increases by at most a factor two. There are a bounded
number of layers, so an absolute multiple of the required lower
bound before contraction suffices. The lengths of the initial cycles, including
those in (v), tend to infinity.

Prepare each interface before inserting the matchings that use
it. Proceed in order of increasing steps, always with the two
interfaces needed for the next step prepared. A cycle that uses
a matching edge is tested when its last matching is added. The
matching assertion is uniform over all the previous choices.
Thus we can impose at a matching of index $j$ the largest length
bound required up to $j+2$, after allowing for contractions.
A cycle internal to an initial cycle already meets the bound.
For each fixed $g,K$ the construction works above a finite
threshold. Increasing these thresholds, first for the successive
constant values of $g,K$ and then for $k_0$, we may take $g$
and $K$ at $m-2$ larger than any prescribed absolute multiples
of $k_0(m)^2$ and $k_0(m)$, respectively, throughout the
construction. At the first two indices use the initial bounds.
In particular a cycle involving at most $k_0(m)$ rows in the
stated range would have length at most $2k_0(m)$ and is
thereby excluded. If $m<n_0$ the assertion follows from that
at $n_0$ by monotonicity.

\smallskip
\noindent\emph{Relations on a projection.}
It suffices to work in the $b$ variables since the change to $d$
is diagonal and invertible. Consider a linear relation on
$k\le k_0(m)$ of the specified coordinates. Use (v) to replace
each private horizontal value by its two endpoint values. This
uses at most $k$ rows, leaving support of size at most $2k$.

On each interface cycle the coefficients at the incidences
annihilate the free initial value in the recurrence for $r_i$.
Equivalently they have the form $\lambda_v-\lambda_e$ at an
incidence of vertex $v$ and edge $e$. Indeed one can choose one
$\lambda$ arbitrarily and then recover the others successively
from these differences. Returning to the initial value requires
that the alternating sum of the coefficients vanish, exactly the
condition just obtained. Multiply the row equation at each vertex
by $\lambda_v$ and that at each edge by $-\lambda_e$, writing
the equations as the donor sum minus the head. Subtraction of
this combination removes the incidences.

The residual coefficients on $\mathsf H_n$ must be constant since
those variables vary freely subject to their one sum condition,
independently of both prescribed edge lists. In particular the two
vertex multipliers, one from each cycle, add up to a constant off
the original support on $\mathsf H_n$.

Let $k'$ be the support size at this interface after the private
values were replaced, counting the two lists of incidences and
the vertex list. Along the first cycle the first vertex multiplier
changes on at most $k'$ edges. Along the second cycle it changes
on at most $3k'$ edges, allowing for the changes of the second
multiplier and for both neighbors of each exceptional vertex.
For $k'=0$ it is already constant. Otherwise each union of level
sets of the first multiplier has at most $4k'$ boundary edges.
We may use \eqref{ge:cut} with $K'=4k'\le K$. One level set
must have complement of size at most $4Ck'$. In fact, if each
level set had size at most $4Ck'$, we could take a union of
size strictly greater than $4Ck'$ and at most $8Ck'$. Its
complement would also have size greater than $4Ck'$, since we
can and do take $4h_n>12Ck'$. This would contradict the cut bound.
The second vertex multiplier is therefore also constant off
$O(k')$ exceptional vertices. On each cycle the edge multiplier
takes the same prevailing value as the vertex multiplier, outside
$O(k')$ exceptions, by the incidence differences. At the first
interface the single vertex multiplier is already constant off
the support, giving the same conclusion.

Subtract this common value on each cycle. The differences on
incidences are unchanged, so the new residual on each horizontal
list is still constant. It is now supported on $O(k')$ vertices
and hence vanishes. Since $\sum k'\le 2k$, only $O(k)$ row
multipliers have been used. The remaining terms are on
$\mathsf M$ and $\mathsf R$. Replace the latter by their pairs
of $\mathsf M$ donors at cost $O(k)$ more rows. On every
$\mathsf M$ list the coefficients must again be constant by
\eqref{ge:sums}. The list has more entries than the support, so
these coefficients vanish as well.

This proves that any one relation on the projection is a combination
of $O(k)$ rows. Use a basis of at most $k$ relations and take the
union of all the rows used. They lie at indices at least $m-2$,
and form a forest by the lower bound on cycle lengths. The projection of their
solution space is contained in the null space of every relation
on the original projection, and the reverse inclusion follows from
the definition of the original space.
\end{proof}

\subsection{Quadratic identities on a forest}
For a finitely supported real list $c$ on the class vertices, put
\[
      d=\sum c_i d_i,\qquad X=\sum c_i X_i .
\]
Only coefficients supported on few vertices will be used.
The following assertions concern formal identities on the projected
offset space of Lemma~\ref{ge:forest}, before any integer choice.
We assume that the support, enlarged by the vertices of any
specified row and any comparison vertex, satisfies the size bound
of that lemma. The statements also hold on adjoining an isolated
class with a free offset. This will be useful in the arithmetic
construction.
\begin{lemma}\label{ge:rigidity}
The squares of the offsets in the list are linearly independent.
If for some real constant $x_0$ the two identities
\[
      d^2=\sum c_i d_i^2,\qquad (X+x_0)d=\sum c_i X_i d_i
\]
hold, then either all counts vanish, or a single count equals one
and all others vanish, in which case $x_0=0$.
No two distinct offsets agree identically. For a given row,
the offset at any vertex outside that row can be prescribed
independently of the two free parameters in the row.
\end{lemma}
\begin{proof}
We can work on the full forest supplied by the lemma, giving all added
vertices count zero. Root each component at a class vertex. In the
last row of a branch write $a,b$ for the two leaves and $h$ for their
parent, with first coordinates $x,y,z$. Depending on which is the
head the offset equation reads
\[
 d_a=d_h+t,\qquad d_b=d_h+s t,\qquad
 s=\begin{cases}-x/y& z=x+y,\\ x/y& x=z+y\ \text{or}\ y=z+x .
 \end{cases}
\]
Here $t$ is free, $s\ne0,1$, and $d_h$ is a nonzero linear form in
the other variables since common translations are allowed. In a
vanishing linear combination of squares the coefficients at $t^2$
and $t$ imply respectively
\[
               c_a+s^2c_b=0,\qquad c_a+sc_b=0 .
\]
Thus both counts vanish. Removing the row and continuing leaves
only the squares of independent root parameters, proving the
first assertion.

For a specified row include it in the forest, either among the
basis relations in the preceding proof or by adding it at the end,
since the cycle length bound allows an extra row. Root its component
at a vertex of this row. Every successive row on a path from it
introduces a free parameter with nonzero coefficient at the new
vertices. This proves the independence asserted for any other
offset. Rooting at either one of two given vertices also shows
that their offsets cannot agree identically.

Write $S=\sum_i c_i$. Translate all offsets by the same number
$h$, which is allowed on the forest by \eqref{ge:linear}.
In the first identity the coefficients of $h^2$ and $h$ give
$S^2=S$ and $(S-1)d=0$. If $S=0$, then $d=0$ and independence of
the squares gives the conclusion. For $S=1$, the coefficient of
$h$ in the second identity gives $X+x_0=X$.

Return to the last row of a branch and set $A=c_a$, $B=c_b$.
The coefficient of $t^2$ in the first identity gives
\[
                   A+s^2B=(A+sB)^2 .
\]
If $A+sB=0$, both counts vanish and we remove this row. Otherwise
the linear term in $t$ gives $d|_{t=0}=d_h$. Setting $t=0$ in the
quadratic identity then shows by independence on the shortened
forest that all other counts vanish except for the parent with
count $1-A-B$. We thus have $X=z+(x-z)A+(y-z)B$. The coefficient
of $t$ in the second identity is $X(A+sB)=xA+ysB$, or
\[
 (x-z)A(1-A)+(y-z)sB(1-B)
                   -\big((x-z)s+y-z\big)AB=0 .
\]
Subtract $(x-z)$ times the identity
$A(1-A)+s^2 B(1-B)-2sAB=0$. What remains is
\[
              (y-z-(x-z)s) B\big(s(1-B)-A\big)=0.
\]
The first factor is nonzero. If $z=x+y$ it is $-2x$,
if $x=z+y$ it is $-2z$, and if $y=z+x$ it is $2xz/y$.
If $B=0$ then $A^2=A$ with $A\ne0$, so $A=1$.
For $B\ne0$, substitution of $A=s(1-B)$ in the quadratic
identity gives $s(1-s)(1-B)=0$, whence $A=0,B=1$. If the removals leave just isolated
vertices, comparison of the squares and the cross terms gives
$c_i^2=c_i$ and $c_ic_j=0$ for $i\ne j$, again with $\sum c_i=1$.
\end{proof}

\subsection{Counting transverse occurrences}\label{ge:leaves}
We record two consequences of the forest property for later use.
Denote the signed list of a row by $[e]=[v]+[w]-[u]$, with a
single symbol $[v]$ for both signs of the height. In a linear
combination $\sum_e l_e[e]$ supported on a forest of rows, every
step with a nonzero multiplier has at least two transverse
classes of that step with nonzero coefficient. Indeed, after
deleting horizontal vertices, rows with zero multiplier and
isolated vertices, the steps are disjoint. In each nontrivial
component every row vertex has degree at least two. There are
at least two leaves, necessarily transverse classes, and the
coefficient there is a single nonzero signed multiplier.

If the $l_e$ are integers, the total coefficient in each of
$\mathsf A_n$ and $\mathsf B_n$ is even. Each row involving
one of these families uses two of its members with the same
sign. In particular, if the signed counts of a monomial vanish
after adding such a combination, that monomial cannot contain
exactly one occurrence from either of these families.

\subsection{Interchange of heights}
Perturbations on the axis will give further triples using the original
first coordinates with the donor heights interchanged. When the
absolute heights are different, neither new site belongs to the original
pair. To describe these sites we use the particular
choice $(3,2)$ made above. Suppose that the first coordinates
$\xi_v$ are distinct. For $D>0$ use the set
\begin{equation}\label{ge:block}
             \mathcal B_D=\{(\xi_v,y): |y^2-Y_v^2|=D,\ y\in\Z\}.
\end{equation}
Take $D$ to be a nonzero absolute difference of squared donor heights
at a step $j$. The possible values are powers of four times $5$ or
$24$, with exponent $\lfloor j/2\rfloor+O(1)$.
This follows by squaring $3,2$ or $5,1$ for the diagonal pairs
at the two ends. For the middle rows the difference is
$(a_j+b_j)^2-(a_j-b_j)^2=4a_jb_j$, which gives the same list
up to powers of four. Neither $5$ nor $24$ is a rational square.
In particular $\mathcal B_D$ has no site with $y=0$ or $Y_v=0$.
We claim that its classes have index $j+O(1)$ and
$v_2(y)=\lfloor j/2\rfloor+O(1)$. In particular the block is
finite, of size $O(j)$.
For the proof write
\[
        y^2=c^2 4^i\pm b4^l,\qquad b\in\{5,24\},
\]
where $c$ is from a fixed finite list of nonzero integers and
$l=\lfloor j/2\rfloor+O(1)$. If $i>l$, divide by $4^l$.
For large $i-l$ the two squares on the left and on the right
cannot differ by the nonzero fixed integer $\pm b$. If $i<l$,
divide by $4^i$. Then $(y/2^i)^2=c^2\pm b4^{l-i}$ with $y/2^i$
an integer since $4^i$ divides $y^2$. Put $r=l-i$ and $z=y/2^i$.
For $r$ large we have $v_2(z)=v_2(c)$. Of the two factors
$z-c,z+c$ at least one has valuation at most $1+v_2(c)$,
since their difference is $2c$. Their product is divisible by
$2^{2r}$, hence
\[
             z\equiv c\ \text{or}\ -c\pmod {2^{2r-1-v_2(c)}} .
\]
As $|z|=O(2^r)$ this forces $z=\pm c$ for large $r$, a
contradiction. Thus $|i-l|=O(1)$. Dividing out
$2^{\min(i,l)}$ leaves only a fixed finite list of nonzero
integer roots, which also proves the assertion on $v_2(y)$.

\section{A transfer between two horizontal sets}\label{sec:motion}
We now put the amplitudes in motion, provisionally allowing an
arbitrary function of time as the coefficient of each row. We
shall later obtain all these functions, up to a small error,
from a single axial solution. We need to know how the motion
responds to such errors. In particular, we must control the
linearization along the departure from a horizontal state and
along the approach to the next one.

\subsection{Units of time and amplitude}
Let $F(n)$ be a smooth function tending to infinity so slowly that
$F(n)=o(\log n)$ and $0\le nF'(n)=o(1)$. We make a more restrictive
choice below. Set
\[
     g_n=e^{-n/F(n)},\qquad T_n=R_n/g_n,\qquad
     L_n=n F(n),\qquad \delta_n=n^{-10},\qquad
     \tau_n=(1-5\delta_n^2)^{1/2}.
\]
Here $g_n$ with index $n$ is a scale, while $g_e$ with row index $e$
is the integer in \eqref{ge:pg}. Extend $R_n,g_n,T_n,L_n$ to
real indices by their defining formulas. Since
\[
             (\log T_x)'=\tfrac12\log 2+
                          \frac{1}{F(x)}-\frac{x F'(x)}{F(x)^2}
                        \longrightarrow\tfrac12\log 2,
\]
we have $T_{n+1}/T_n\to\sqrt 2$. The derivative is bounded
above and away from zero throughout the range used.
For a fixed small $\epsilon>0$ use the amplitudes
\begin{equation}\label{mo:units}
 A_n=\frac{\epsilon}{R_n\sqrt{h_n}}\prod_{j=n_0}^{n-1}\tau_j,
 \qquad A_{n+1}/A_n=\tau_n/\sqrt{2\pi_n}.
\end{equation}
The product is greater than $1/2$ for large $n_0$, uniformly
in $n$, since $\sum_{j\ge n_0}\delta_j^2\to0$.
In the units of step $n$ a physical amplitude at a site of
class $v$ is $u_v=A_n x_v/\sqrt{\nu_v}$, where $\nu_v$ is the
number of sites in $v$, one on the axis and two off it. We use
equal amplitudes on reflected sites. Write $s=t/T_n$ for the local time, and use primes for
derivatives in this time. The shared horizontal output
$\mathsf H_{n+1}$ uses step $n$ units until the change to step
$n+1$ by \eqref{mo:units}.

In physical amplitudes let the triple with donors $a,b$,
head $c$ and complex coefficient $k_e$ contribute
\[
             (-\bar k_e u_c\bar u_b,-\bar k_e u_c\bar u_a,
                         k_e u_a u_b)
\]
to their derivatives in time $t$. Adding the reflected triple
and using the new units gives the contribution
\begin{equation}\label{mo:row}
 (x_a',x_b',x_c')
     =(-\bar f_e x_c\bar x_b,-\bar f_e x_c\bar x_a,f_e x_a x_b),
 \qquad f_e=\frac{2T_n A_n k_e}{\sqrt{\nu_a\nu_b\nu_c}} .
\end{equation}
Indeed at a single site of $v$ there are $2/\nu_v$ equal contributions.
For example, at $c$ the factor is
$T_n\sqrt{\nu_c}A_n^{-1}(2/\nu_c)A_n^2/\sqrt{\nu_a\nu_b}$.
The system is obtained by summing \eqref{mo:row} over the rows.

In one row the derivatives of $|x_a|^2,|x_b|^2$ are both the
negative of that of $|x_c|^2$. Hence the system preserves the sum
of $|x_v|^2$ weighted by the squared lengths of the leading vectors.
If $x_v=1$ on $\mathsf H_n$ and zero elsewhere in the step,
this sum in physical units is
\[
   A_n^2 h_n\,8(a_n^2+b_n^2)
                =104\epsilon^2\prod_{j=n_0}^{n-1}\tau_j^2 .
\]
The output at $\mathsf H_{n+1}$ will have the same expression
with $n$ replaced by $n+1$, so its ratio to the input is
$\tau_n^2$.

\subsection{The path in a single step}
We use the interval $1<s<6/5$. Assign the operations below fixed
disjoint open subintervals in this interval, with positive gaps.
A specified integral uses that integral times a smooth nonnegative
density of integral one supported in its subinterval. Use translates
and dilates of a fixed Gevrey two density, for instance the normalization
of $\exp(-1/(1-s^2))$ on $(-1,1)$ extended by zero. Unless specified
otherwise the coefficients are zero. Write $H,A,M,R,B,P,Q,H_+$ for
the common real amplitudes of the lists
$\mathsf H_n,\mathsf A_n,\mathsf M_n,\mathsf R_n,
\mathsf B_n,\mathsf P_n,\mathsf Q_n,\mathsf H_{n+1}$ in these units,
and put $\delta=\delta_n$. We start with $H=1$ and all other
amplitudes zero.
If a row type has common donors $D$ and common heads $J$, with
$a$ rows per donor and one per head, its equations with real
coefficient $f$ are
\[
      D'=-afJD,\qquad J'=fD^2,\qquad D^2+aJ^2=r^2.
\]
Indeed the first two equations give the last equality by
differentiation, and solving $J'=f(r^2-aJ^2)$ gives
\begin{equation}\label{mo:pulse}
       D=r\operatorname{sech}\sigma,\qquad
       J=(r/\sqrt a)\tanh\sigma,\qquad \sigma'=\sqrt a\,r f .
\end{equation}
To go from one specified value of $\sigma$ to another we thus
give $f$ the integral $(\sigma_{\rm end}-\sigma_{\rm start})/
(\sqrt a\,r)$. We use positive square roots for the amplitudes.

A pure head $J=r$, $D=0$ for $a=1$ is stationary. To leave it
we decrease $\sigma$ from $200L_n$ to zero, using a negative
coefficient. Let $\chi$ be smooth, zero on $[200,\infty)$,
one on $(-\infty,190]$, with $0\le\chi\le1$. Replace the pair
$(D,J)$ in \eqref{mo:pulse} by
\[
         (0,r)+\chi(\sigma/L_n)\big((D,J)-(0,r)\big).
\]
The difference from the exact pair in the region of the cutoff
is $O(e^{-190L_n})$. In the two departures below $r$ is bounded
above and away from zero, $|f|\lesssim L_n$ and
$|\sigma'|\lesssim L_n$. Differentiating the cutoff and comparing
the quadratic terms therefore gives an additive error of at most
$C(1+L_n)e^{-190L_n}$ in local time. This small error will be
included in the forcing on the linearized equation.

Here are all the operations, in time order. Successive operations
within an item also use separate intervals unless they are specified
to occur together.
\begin{enumerate}[label=\arabic*.]
\item Depart from $H=1$ into $A$, ending at $A=1,H=0$.
\item On the private cycles of $A$ send amplitude into $P$ with
$a=2$ until $P=\delta/\sqrt2$. This leaves $A^2=1-\delta^2$.
\item Send $A$ into $M$, with $a=1$, until $A=\delta$,
$M^2=1-2\delta^2$. Send $M$ into $R$ with $a=2\pi_n$ until
$M=\delta$, $R^2=(1-3\delta^2)/(2\pi_n)$. Reverse the operation
from $A$ into $M$ on the remaining pair, decreasing $\sigma$ to
zero. Now $M=0$ and $A=\sqrt2\delta$.
\item Depart from this value of $R$ into $B$, ending at $R=0$
and $B^2=(1-3\delta^2)/(2\pi_n)$.
\item Use the private cycles of $B$ to fill $Q$ to
$\delta/\sqrt{4\pi_n}$, with $a=2$. Then send $B$ into $H_+$ with $a=1$
until $B=\delta/\sqrt{2\pi_n}$. This gives $H_+=\tau_n/\sqrt{2\pi_n}$,
the required input for the next step.
\item Use the two types of private cycles, separately, to continue
\eqref{mo:pulse} with $a=2$ up to $\sigma=\Sigma_n=1000\log n$.
The values of $r$ in these two operations are $\sqrt3\delta$ for
$A,P$ and $\delta/\sqrt{\pi_n}$ for $B,Q$. In particular the final
values of $P,Q$ as $\sigma\to\infty$ are respectively
$\sqrt{3/2}\delta,\ \delta/\sqrt{2\pi_n}$.
\item Reserve a control interval, called the plateau, on which all
reference coefficients vanish. Then perform one last operation
on both private systems together. With $\psi$ its density set
\[
 J(s)=\int_{-\infty}^s\psi(r')\,dr',\qquad
                  \sigma=\Sigma_n+n^8 J(s).
\]
Here $J(s)$ denotes the cumulative integral in the last operation
only. Cut the deviation from the limiting pair to zero as $J(s)$
increases from $1/2$ to $3/4$, using a smooth cutoff as above.
The error is $O(e^{-n^8/3})$ since the factors $n^8$ and
$1/\delta$ are polynomial and $\sigma\ge n^8/2$ in the cutoff.
The only nonzero values at the end are the two private horizontal
values and $H_+$.
\end{enumerate}

For example, in item 3 the middle operation conserves
$M^2+2\pi_n R^2=1-2\delta^2$. The reversal that follows starts
with $A=M=\delta$, hence uses $r=\sqrt2\delta$. In item 5 the
amount subtracted from $B^2$ by the private rows is
$2Q^2=\delta^2/(2\pi_n)$. The next operation therefore gives
$B^2+H_+^2=(1-4\delta^2)/(2\pi_n)$. These calculations also
give the two radii in item 6 by forming $A^2+2P^2$ and $B^2+2Q^2$.

Denote the joined paths in physical time by $x^0$, expressed
locally in the units of the step in use. We identify adjoining
horizontal sets by \eqref{mo:units} and keep the path constant
between the operations. During the plateau we allow one complex
multiple of a fixed real smooth Gevrey two probability density
for each private row and for each row from $\mathsf A_n$ to
$\mathsf M_n$, from $\mathsf B_n$ to $\mathsf R_n$ and from
$\mathsf B_n$ to $\mathsf H_{n+1}$. These multiples are called the
controls. Their reference values are zero.

Extend the coefficients periodically in $s$ with period $8$,
including the control profiles. The first repetition starts after
the departure from $\mathsf H_{n+1}$ in step $n+1$, since
$6T_{n+1}/5<9T_n$. During repetitions the reference
path has zero transverse components in this step, and both its
horizontal input and its distinguished horizontal output have
returned to zero. In particular these repetitions introduce no
additional defect.

For controls of modulus at most one, all coefficient profiles
and their derivatives of any fixed order have polynomial size
in $n$. For the nonhorizontal heads we record
a sharper bound on the product controlling the donor pairs.
\begin{equation}\label{mo:gain}
 \int_0^\infty \max_{e\text{ in step }n,\ \nu_c=2}
          |f_e(s)x_c^0(T_n s)|\,ds\le C L_n
\end{equation}
at the reference coefficients. Indeed the integral of $|f|$
in the first two transfers of item 3 is $O(\log n)$, in the
reverse transfer it is $O(1/\delta)$ with the head at most $\delta$,
and in item 4 it is $O(L_n)$.
All subsequent integrals in \eqref{mo:gain} vanish.

\subsection{The weights and conditions for the response}\label{mo:weights}
Choose a large absolute constant $C_E$ and a still larger absolute
constant $C_*>100 C_E$. Later $C_E$ is taken large in comparison
with the constant in \eqref{mo:gain} times a fixed geometrical
constant. For $t\ge T_{n_0}$ use the continuous index $b(t)$
specified by $T_{b(t)}=t$, defining $T_x$ by the same formula for real
$x$. For $t<T_{n_0}$ put $b(t)=n_0$. Set
\[
     E(t)=C_E b(t)F(b(t)),\qquad
     W_l(t)=\exp\big((t/T_l-B_0)_+\big),\qquad W_\infty=1 .
\]
Here $r_+=\max(r,0)$. The grade of a site with height $y$ is
$l=2v_2(y)$ for $y\ne0$ and $l=\infty$ for $y=0$. We restrict
heights to $2^{n_0/2}\Z$ throughout the construction. This
sublattice is closed under the Fourier convolution in
\eqref{in:nls}, and every finite grade is at least $n_0$.
Since $l=n+O(1)$ for a transverse class of step $n$, we have
$T_l\asymp T_n$. Fix $B_0$ large enough that $W_l=1$ on all
the operations of that step. Differentiating $T_{b(t)}=t$
and using the bounds on $(\log T_x)'$ gives, for $t>T_{n_0}$,
\begin{equation}\label{mo:derivativeE}
              c C_E F(b(t))/t\le E'(t)\le C C_E F(b(t))/t .
\end{equation}
The entry times of all new classes of step $n$, including $\mathsf H_{n+1}$
and excluding its input $\mathsf H_n$, are
\[
 a(n)=\begin{cases}
 0 & n/C_* \le n_0,\\
 T_{n/C_*} & n/C_*>n_0 .
 \end{cases}
\]
The original $\mathsf H_{n_0}$ enters at zero. A class is called
selected from its entry time onward. The reference path is zero
in a new class until $s=1$.

After entry we solve a linear equation around $x^0$ on these
classes. A perturbation of a very high mode at a much earlier
time must be extremely small in order to give smooth data.
At the other end we want the transverse perturbations to
approach zero rapidly after their transfer. These two conditions
give different weights on the two sides of a step.

We give the response weights $w_v$ in the step units. The input
$\mathsf H_{n_0}$ and all horizontal components after the beginning
of their own production step have weight one. The waiting
weight of a new class on $a(n)\le t<T_n$ is
\begin{equation}\label{mo:wait}
                    w_v=\exp(\min(L_n,1.4 E(t))).
\end{equation}
It drops to one at $T_n$ except on the two diagonal lists.
For a diagonal list retain $e^{L_n}$ until its departure, including
all earlier operations, and reduce it to one during the departure
by taking its logarithm to be
$\min(L_n,(\sigma-100 L_n)_+/10)$. Thus it equals one during
the later part of the departure. Outside these waiting and
departure intervals the transverse weights are one through the
plateau. With $J$ from item 7, take the transverse weights from
the beginning of the last operation to be
\begin{equation}\label{mo:tail}
       \exp\{\min(1,4J(t/T_n))E(t)\}\,W_l(t),
\end{equation}
continued as $e^{E(t)} W_l(t)$ on the entire remaining half-line
without repetition. In particular the weight has already reached its
final formula before the last cutoff.

A forcing $b_v^f$ on a complex coordinate is an arbitrary pair
of real inputs in the equation for $\dot x_v$ in physical time,
with $x_v$ in the units of the step. Write $y_v$ for the
response, also in these units. For a transverse class of step
$n$ split the norms at $t_n^+=6T_n/5$, setting
\begin{align}
 {\mathcal I}_v(b^f)&=\int_{a(n)}^{t_n^+} w_v|b_v^f|\,dt+
   \left(T_n\int_{t_n^+}^\infty w_v^2|b_v^f|^2\,dt\right)^{1/2},\notag\\
 {\mathcal O}_v(y)&=\sup_{t\ge a(n)} w_v|y_v|+
    \int_{a(n)}^{t_n^+} w_v|\dot y_v|\,dt
       +\left(\int_{t_n^+}^\infty w_v^2
            (|y_v|^2/T_n+T_n|\dot y_v|^2)\,dt\right)^{1/2}.
 \label{mo:norms}
\end{align}
For a horizontal class with entry time $a$ take
\[
 {\mathcal I}_v=\int_a^\infty w_v|b_v^f|\,dt,\qquad
 {\mathcal O}_v=\sup_{t\ge a} w_v|y_v|
                            +\int_a^\infty w_v|\dot y_v|\,dt .
\]
For a shared class use the units of its first step throughout
these norms. Passing to the next units on a finite interval
changes the estimates only by a bounded factor by \eqref{mo:units}.
Write $\mathcal I_n,\mathcal O_n$ for the maxima over the classes
entering in step $n$, including $\mathsf H_{n_0}$ at $n=n_0$.
Include also in $\mathcal O_n$ the absolute values of all the
controls in step $n$. Derivatives in these norms are of the
variables themselves, with no differentiation of the weights.
\begin{proposition}\label{mo:inverse}
Linearize \eqref{mo:row} at the prescribed path and coefficients,
including the controls. For any additive forcing of finite norms
there is a real linear choice of response and controls with
\begin{equation}\label{mo:inversebound}
       \mathcal O_n\le C n^C\sum_{|j-n|\le 1,\ j\ge n_0}\mathcal I_j .
\end{equation}
The transverse responses vanish at infinity, the horizontal
responses have limits, and on every $\mathsf H_n$ the response is
zero at $T_n$. In any new coordinate (thus excluding the original
input $\mathsf H_{n_0}$), its value at entry is bounded
by the right hand side times $\exp(-\min(L_n,1.4E(a(n))))$.
\end{proposition}

\begin{proof}
We use the freedom in the data at entry, in the horizontal
limits and in the controls. We give the choices explicitly since
we shall also need uniqueness with these choices in the fixed
point argument. On changing from $t$ to $s$, the forcing becomes
$T_n b_v^f(T_n s)$. Thus in \eqref{mo:norms} the two input terms
are just a weighted $L^1(ds)$ and a weighted $L^2(ds)$ norm.
The two terms under the last output integral correspond to
$|y_v|^2$ and $|y'_v|^2$ in the same local time.
At the input $\mathsf H_n$ prescribe the stated zero, integrating
its forcing up to the beginning of the departure. For the initial
input use backward integration from $T_{n_0}$ to zero as well.
The occurrence of the input in its preceding step will be handled by
the end conditions of that step. Apart from this shared horizontal
coordinate, the linearization at different steps is decoupled.
Indeed the coefficients have disjoint first intervals, and on
repetition the only nonzero linearized terms belong to the private
cycles, with constant horizontal amplitudes. This follows by
differentiating \eqref{mo:row} with all other amplitudes of that
step zero.

For new coordinates other than the two diagonal lists prescribe
zero response at $T_n$ and integrate the forcing backward to entry.
The weights on this open interval are increasing so the integral
has the required bound. For diagonal lists we explain the condition
at the start of the departure next. Before that start their
linearization is zero, and the backward continuation to entry
uses the same increasing weights. In particular this continuation
for $\mathsf B_n$ is made even over earlier operations of the
current step, which have no $\mathsf B_n$ factors.
\paragraph{The two departures.}
The donors are disjoint pairs and each head has a single row.
On the part of the departure where $\sigma$ is large, the
linearization in the two donor variables at the exact profile is
\[
       (-\sigma')\tanh\sigma\,\mathcal J,\qquad
                  \mathcal J(v,w)=(\bar w,\bar v).
\]
Here $\mathcal J$ is a real orthogonal involution. The cutoff
changes this coefficient only through the head amplitude, hence
by at most $|\sigma'|(1-\tanh\sigma)\le2|\sigma'|e^{-2\sigma}$
where $\sigma\ge190L_n$. The derivative of the cutoff enters only
the additive error of the reference path.

Fix a large $\sigma_0$, independent of $n$. For $\sigma\ge\sigma_0$
first use $-\sigma'\mathcal J$ in the donor equation and just
the forcing in the head equation. Prescribe the negative
eigenspace of $\mathcal J$ to vanish at the initial time and
integrate it forward. Prescribe the positive eigenspace to vanish
at $\sigma_0$ and integrate it backward. Integrate the head forward
with its given initial data. The donor kernels in their respective
directions are $\exp(-|\sigma(s)-\sigma(s')|)$. Multiplication
by the ratio of the weights increases this at most to
\[
                      e^{-(9/10)|\sigma(s)-\sigma(s')|},
\]
since the logarithm of the weight is $1/10$-Lipschitz in
$\sigma$. This estimate holds across intervals where $\sigma$
is constant as well.

After conjugation by the weights, the terms between head and
donors have coefficients bounded by $C|\sigma'|e^{-0.9\sigma}$.
Indeed the reference donor is $O(e^{-\sigma})$ and the weight is
at most $e^{\sigma/10}$. The correction to the donor coefficient
itself is at most $C|\sigma'|e^{-\sigma}$, using
$1-\tanh\sigma\le 2e^{-2\sigma}$ and the cutoff bound.
Integration against the preceding kernels or the forward head
integral now costs at most $C\int_{\sigma_0}^\infty e^{-0.9r}\,dr$
in weighted suprema. Choose $\sigma_0$ so that this is less
than $1/2$. A geometric series gives the unique solution with
the indicated projections, including the data to be continued
backward to entry. Below $\sigma_0$ the weight is one and the
matrix has bounded integral, so all three variables can be
continued forward. The bound on weighted variation follows by
integrating the equation, at cost $C(1+L_n)$ since
$\int|\sigma'|\,ds=200L_n$. This argument applies to both
departures since in each case $r$ is bounded above and away
from zero.

Between departures and up to the plateau each active group has
linearization of maximum absolute row sum at most $C|f|r$.
The integral of this bound is $O(\log n)$ by \eqref{mo:pulse}.
In particular the large factor $1/\delta$ in the reversal in
item 3 is canceled by $r=\sqrt2\delta$, and the approach to the
private limiting values uses a change of $\sigma$ at most
$\Sigma_n=1000\log n$. Gronwall's inequality gives polynomial
bounds on the propagators, and the equations give such bounds
on variation as well.

\paragraph{Traces at the right end of the plateau.}
For $\mathsf M_n,\mathsf R_n$ the linear part after the plateau
is zero. The donor operations have ended, and at a repetition all
three reference amplitudes in each of their rows vanish. We solve
by backward integration of the forcing from zero at infinity.
For $u\ge t\ge t_n^+$ the ratio of weights satisfies
\[
                  \frac{w_v(t)}{w_v(u)}
                    \le e^{B_0}\exp(-(u-t)/T_l).
\]
Indeed $E$ is nondecreasing and the positive part in $\log W_l$
loses at most $B_0$. The kernel on the right, in local time,
has bounded $L^1$ and $L^2$ norms since $T_l\asymp T_n$. This
gives the $L^2$ output by the convolution inequality and the
supremum by Cauchy--Schwarz. Before $t_n^+$ we use monotonicity
of the weights after the plateau and the $L^1$ bound.
For $\mathsf H_{n+1}$ prescribe zero at
$T_{n+1}$ and integrate backward to the end of the plateau with
just its forcing. Its later forward integration belongs to the
next step. The old $\mathsf H_n$ after the departure just has
its forcing, with no condition at infinity.

\paragraph{The private cycles.}
Consider a cycle of length $m$ and first linearize at its
limiting state, with zero diagonal values and common horizontal
value $r/\sqrt2$. The horizontal equations have zero linear
part. The $m$ complex diagonal variables satisfy, in local time,
the equation with matrix
\[
          v\longmapsto -\rho(s)\mathcal C_m\bar v,\qquad
          (\mathcal C_m v)_j=(v_{j-1}+v_{j+1})/2,\qquad
          \rho=\sqrt2\,r f .
\]
The coefficient $f$ on these rows is nonnegative, including
on every repetition. On the last operation of the first period
$\rho=n^8\psi$. The eigenvalues of $\mathcal C_m$ are
$\cos(2\pi j/m)$, $0\le j<m$. Because $m$ is odd, $4j$ differs
from each odd multiple of $m$ by at least one. The absolute
values of the eigenvalues are therefore at least $c/m\ge c'/n$.
The real and imaginary equations have opposite signs. We use
the stable and unstable spaces of the constant real operator
$v\mapsto-\mathcal C_m\bar v$, also when $\rho=0$. We impose
zero on the stable projection at the right end of the plateau
and integrate it forward. We solve the unstable equation by
integration backward from zero at infinity. The private
horizontal traces at the plateau are arbitrary for now and
serve as data for forward integration.
For either direction of integration the diagonal kernel in the
weighted Euclidean norm on the cycle is at most
\begin{equation}\label{mo:ker}
                 n^{2}\exp(-|s-s'|)
\end{equation}
for all sufficiently large $n$. All vertices of the cycle on
the diagonal have the same grade. For forward integration the
unweighted norm is bounded by
\[
                    \exp\left(-\frac c n\int_{s'}^s\rho(u)\,du\right).
\]
During the initial rise of the weight the contribution from
differentiating $4J$ in \eqref{mo:tail} is at most
$C C_E L_n\psi$ in the logarithmic derivative. This uses less
than half the decay rate since $\rho=n^8\psi$ on this interval.
The rest of the positive logarithmic derivative in local time
is bounded on the entire half-line by
\[
             C\left(1+\frac{C_E F(b(T_n s))}{s}\right)
                \le C'(1+C_E F(n)).
\]
Here we used \eqref{mo:derivativeE}, $T_n/T_l=O(1)$ and
$b(T_n s)-n=O(1+\log(1+s))$ for $s\ge1$, together with the
bound on $F'$. Every interval of length $8$ has integral of
$\rho$ at least $n^8$ by periodicity. Thus on each full period
the norm after weighting is at most $e^{-8}$. The part of length less than $8$
costs $\exp(O(1+C_E F(n)))\le n$ for large $n$ because
$F(n)=o(\log n)$. Allowing $e^8\le n$ proves \eqref{mo:ker}.
For backward integration the weights can only decrease the
unweighted kernel, giving the same estimate.

Return to the actual reference path. During the last operation
the difference of its matrix from the limiting matrix is
$O(\rho e^{-\sigma})$ between donors and horizontal variables
and $O(\rho e^{-2\sigma})$ in the donor block. The cutoff
preserves both bounds. A horizontal input to a donor output
costs an extra factor at most $\exp(4J E(t))$ in the weights.
Since $4 E(t)\le n^8/2$ there, the integral in local time of
the conjugated difference is at most
\[
 C e^{-\Sigma_n}\int_0^1 n^8 e^{-n^8 J/2}\,dJ
                           \le 2C e^{-\Sigma_n}.
\]
The matrices agree thereafter. This bound also holds in
Euclidean operator norm by the uniform bound on incidence
degrees.

With \eqref{mo:ker} and the unweighted forward integral for the
horizontal variables, the perturbation just estimated has norm
$O(n^2 e^{-\Sigma_n})$ on the weighted Euclidean suprema. Summing
the series again gives existence and uniqueness. For zero
forcing the initial diagonal trace is zero in the limiting
system. Its dependence in the actual system on the initial
horizontal trace is thus bounded by $C n^2 e^{-\Sigma_n}$ in
Euclidean norm. Conversion to maximum norms costs at most $C n$.
In particular the diagonal traces at the plateau are an affine
real linear function of the private horizontal traces with
linear part of norm at most $n^{-900}$ in maximum norm. Its
constant part is bounded polynomially by the input norm.

To see the full bounds in \eqref{mo:norms}, integrate
\eqref{mo:ker} against the $L^1$ forcing on the first bounded
interval and the $L^2$ forcing thereafter. The exponential
kernel and its square are integrable, which gives both the
supremum and the late $L^2$ estimate. The perturbation above
has compact time support with an $L^1$ bound times the already
estimated supremum, hence satisfies the same estimates. The
equations, whose local coefficients are polynomially bounded,
give the derivative bounds. The private horizontal derivatives
after the last operation contain only the given forcing.

\paragraph{Matching.}
On the plateau the reference path is constant and the reference
coefficients vanish. Thus, after including the given forcing, integration of a variation in the
coefficients gives the exact control column in \eqref{mo:row}
times its prescribed integral. The columns into $\mathsf M_n$
and $\mathsf R_n$ set their discrepancies independently since
their two donors are positive and their heads zero. The columns
into $\mathsf H_{n+1}$ set its discrepancies, with simultaneous
changes to $\mathsf B_n$ which we keep in the diagonal data.
None of these changes affects a private horizontal coordinate.
All these divisions have polynomial cost. The diagonal amplitudes
at the plateau are comparable with $\delta e^{-\Sigma_n}$ and
the head variation for a coefficient of integral $z$ is $z$
times the product of the two donor values. This also bounds the
simultaneous changes of the $\mathsf B_n$ data, by substituting
the resulting $z$ into the first two components of \eqref{mo:row}.

Write $d_0,h_0$ for the diagonal and horizontal values on one
private cycle on the plateau. The remaining variations $z_j$ at
edges $(j,j+1)$ give changes
\[
           -h_0d_0(\bar z_{j-1}+\bar z_j),\qquad
                      d_0^2 z_j
\]
on the diagonal and private horizontal lists respectively.
The first map onto complex diagonal data is invertible over
the reals. For given $w_j=\bar z_{j-1}+\bar z_j$ one solves
$\bar z_j=w_j-\bar z_{j-1}$ successively, and the last equation
gives twice the first unknown since $m$ is odd. Thus the inverse
of the diagonal map costs at most $C m/(h_0d_0)$ and the
horizontal change per unit diagonal change is at most
$C m d_0/h_0$. This tends to zero because
$d_0/h_0=\sqrt2/\sinh\Sigma_n$. The discrepancy we must correct
is the difference between the forward diagonal trace and the
affine function of the horizontal trace just obtained. In
diagonal change variables the map to this discrepancy is the
identity up to an operator of norm at most
$C n^{-900}m d_0/h_0<1/2$. Its inverse is a geometric series.
This matches all data. The private horizontal limits are free.

Every choice was by a real linear operation on the forcing.
The horizontal variation estimates give limits, and
\eqref{mo:tail} forces the transverse responses to vanish.
The bounds before $T_n$ use increasing weights and give the
stated entry estimate by evaluating \eqref{mo:wait}. The input
$\mathsf H_n$ has its data fixed at $T_n$, so estimates on
step $n$ use only its forcing from step $n-1$ and that of
the new classes. For the shared output its continuation after
$T_{n+1}$ also uses the forcing in step $n+1$. Thus no estimate
passes through an unbounded number of steps. Taking the maxima
specified above proves \eqref{mo:inversebound}.
\end{proof}

\subsection{Finite Fourier approximation}
The periodic extension permits us to use a finite list of
frequencies on the whole time axis. Each reference coefficient
and each control profile admits a trigonometric polynomial of
period $8$ and degree at most $n^{10}$ with $C^1$ error at most
$e^{-n^3}$. Here a frequency of index $l$ is $2\pi l/8$ in local
time. Indeed the densities used above have derivatives bounded
by $C^{k+1}(k!)^2$ at order $k$. For the stated density take
a complex disk of radius a fixed small multiple of the distance
$d$ to the boundary of the interval. Its modulus there is at
most $C e^{-c/d}$. Cauchy's estimate gives
$k!(C/d)^k C e^{-c/d}$, bounded as asserted by maximization in
$d$. The same bounds hold after the fixed translations and
dilations. Integration by parts $k$ times in the Fourier
coefficient of index $l\ne0$ gives the bound
$C^{k+1}(k!)^2 |l|^{-k}$. Choosing
$k=\lfloor c_1\sqrt{|l|}\rfloor$ with $c_1$ small gives
$C e^{-c_2\sqrt{|l|}}$. After multiplication by the polynomial
factors in $n$ of the profiles, summation over $|l|>n^{10}$
with the additional factor $1+|l|$ proves the claim.

\section{The parameters and the axial labels}\label{sec:scales}
The construction of one Fourier component of a row uses axial
modes at two scales. A list of fixed length at the larger scale,
called the core, will supply a coefficient whose amplitude and
phase can be prescribed. A second list, called the tuning list, can be moved
while keeping both its moments fixed. It gives us the freedom to
choose a nonlinear frequency in the presence of the horizontal
amplitudes left by the earlier steps. We first specify the orders
of magnitude needed for the integer choices.
\subsection{Choice of slow functions}
Besides the function $F$ of Section~\ref{sec:motion}, use
\[
             U(x)= F(x)^{F(x)^{30}} .
\]
This auxiliary number is used only in bounds for finite tests.
We take $F$ so slow that $U(x)=x^{o(1)}$,
$U(y)/U(x)\to1$ uniformly for
$x/U(x)^{100}\le y\le x U(x)^{100}$, and the forest property
holds with size at least $U(n)^{100}$ at index $n$. We will also
use $F(y)/F(x)\to 1$ for $x^{1/2}\le y\le x^2$.
A dyadic block is a set of integers $N\le n<2N$ with $N$ a
power of two. Denote by $N(j)$ the left endpoint of the block
containing $j$. Use the scales
\begin{align}
 P_N&=2^{\lfloor N/F(N)^3\rfloor},&
 V_N&=\lfloor \exp(N/F(N)^5)\rfloor,\nonumber\\
 Q_N&=2^{\lfloor N/C_N\rfloor},&
 S_N&=Q_N^{-B_N}.
 \label{sc:scales}
\end{align}
Here $P_N$ is the size of a core frequency and $V_N$ is the
length of the grid on which we shall choose the independent
offset parameters. The frequencies of a tuning list have size
comparable to $Q_N$ and their amplitudes have scale $S_N$.
The integers $B_N$ increase to infinity and satisfy
$B_N\ge U(2N)^{10000}$. The length of the tuning list is $d(B_N)$,
a finite multiple of four to be specified in
Section~\ref{sec:tuning} for each fixed integer $B_N$. Require
\[
 C_N\ge(1+B_N+d(B_N))^{100},\qquad
 1\le C_{2N}/C_N\le 11/10,\qquad C_N=N^{o(1)}.
\]
Thus $\log Q_N,\log V_N,\log P_N$ all grow faster than
$N^{1-\eta}$ for every fixed $\eta>0$, and
$\log Q_{N/2}\le0.6\log Q_N$ for large $N$ by the ratio bound.

We give the order of these choices to clarify the uniformity
of estimates with a varying number of parameters. We fix the small amplitudes of the construction before choosing
the thresholds below. First choose the graphs of
Lemma~\ref{ge:forest}. For each fixed $B$ the
construction of the tuning lists involves only finitely many
constants, strict margins and orders of Taylor expansion. We
can require these constants and the reciprocals of the margins,
including those for the real open sets used below, to be $N^{o(1)}$.
Inequalities in which an exponent or a Taylor order depends on
$B$ are imposed directly for this fixed $B$ by taking its starting
threshold large enough.

More explicitly, let $B_N$ increase by one at a time at
arbitrarily remote dyadic indices. To prepare for its next value,
increase $C_N$ in advance over finitely many dyadic blocks with
successive ratios at most $11/10$. Start these increases late enough
that even the new value is $N^{o(1)}$, for instance at most
$N^{1/B_N}$ on this range. For the old $B_N$ the estimates during
these increases require lower bounds on $\log Q_N$, upper bounds
on its ratio to the other scales and the displayed separation of
consecutive blocks. The first requirement holds by choosing the
start sufficiently late and the other two persist throughout
the increases.

Finally take $F$ below the required unbounded nondecreasing upper
bounds, including $U(n)^{100}\le k_0(n)$. It suffices to increase
$F$ smoothly from each integer to the next on disjoint intervals
of $\log\log x$, with derivative at most one in this variable,
waiting as long as necessary between intervals. Then
$F(x)=O(\log\log x)$ and the variation of $F$ on
$[x^{1/2},x^2]$ is bounded. The variation of $\log U$ on
$[x/U(x)^{100},x U(x)^{100}]$ is bounded by
\[
            C\frac{F(x)^{29}\log F(x)\log U(x)}{\log x}=o(1)
\]
by differentiation. This gives the required comparisons.
Imposing the upper bound for $U(x)$ in terms of $B$ already
at the block containing $\lfloor\sqrt x/2\rfloor$, we can also
require
\begin{equation}\label{sc:localB}
       B_{N(j)}\ge U(n)^{1000}\qquad(n^{1/2}\le j\le n^2).
\end{equation}
The lower bounds on $F(n_0)$ are imposed last by choosing $n_0$.
Powers denoted by $o(1)$ in estimates below are uniform over the
indices and choices in the indicated ranges.

\subsection{Lists and costs}
For each Fourier coefficient of a row in step $n$ use a separate
collection of $N(n)^4$ copies. We call the copies colors of that
coefficient. These colors index alternative tuning choices and
are unrelated to the four geometrical colors. They will allow
us to interpolate between different choices of integers. The
label $i$ of a copy records the step $n$, row $e$, harmonic
$l$ with $|l|\le n^{10}$ and color. A copy can be left inactive
by setting its weak amplitude and tuning amplitudes to zero.
Its strong amplitudes will be kept fixed.

The signed moments of an integer list with signs $s_a=\pm1$
are $\sum s_a k_a$ and $\sum s_a k_a^2$. Its charge is
$\sum s_a$. A radius will mean the modulus of a complex axial
coordinate in the variables of Section~\ref{sec:tuning}. With
$N=N(n)$ we assign the following two lists to $i$.
\begin{enumerate}[label=(\alph*)]
\item A core $(k_{i,a})$ with fixed signs $s_a$, $1\le a\le d_0=13$,
seven positive signs and six negative signs. One of the positive
positions is called weak. The core has signed moments
\[
                 p_e-p_i',\qquad g_e-g_i' .
\]
It is at scale $P_N$. Its strong sites have radius
$\exp(-n/(1000 F(n)))$. A weak site will have radius at most
$\exp(-0.98 n/F(n))$.
\item A tuning list $(q_{i,a})$ at scale $Q_N$ with $d(B_N)$ entries
and equally many signs of either kind, denoted by $t_a$. Its signed
moments $p_i',g_i'$ will be fixed with
\[
              |p_i'|\asymp_{B_N} Q_N,\qquad |g_i'|\lesssim_{B_N} Q_N^2 .
\]
These numbers obey $g_i'\equiv p_i'\pmod2$. Its radii are at most
$2S_N$. The sum of the two signed lists is called a packet.
\end{enumerate}
We say that a count on a core is whole if it is an integral
multiple of the sign vector, including the zero multiple.
A packet has charge one and moments $p_e,g_e$. Note that
$g_e\equiv p_e\pmod2$ by \eqref{ge:pg}, so both pairs of
prescribed moments satisfy the necessary parity condition.

We also use a small fixed nonzero coordinate at zero, and a single
auxiliary coordinate at an integer $k_*\asymp R_{n_0}^{1/10}$ of radius
$\epsilon_*/k_*$, with $\epsilon_*>0$ fixed small. Take
$k_*=2^{\lfloor n_0/20\rfloor}+d_*$, treating this as one
isolated horizontal class of index $2\lfloor n_0/20\rfloor$ for
the offset tests. Use an independent integral offset $d_*$ on the
grid at that index. This coordinate belongs to no row. It provides an occupied
horizontal coefficient before the first permanent horizontal residues have
appeared. All these positions, the core and tuning positions and
the first coordinates $\xi_v$ of the classes are to be distinct.
When speaking of fixed labels we mean the positions other than the
members of the tuning lists, whose integer choices can vary.

For estimates on lists we add the following costs with
multiplicities, before making any cancellations.
\begin{equation}\label{sc:cost}
\begin{array}{c|c}
\text{label}&\text{cost}\\ \hline
 \text{class of index }j & 0.3 j\\
 \text{strong core of step }j & j/(5000 F(j))\\
 \text{weak core of step }j & 0.97 j/F(j)\\
 \text{tuning site in block }N & B_N(\log Q_N)/2\\
 k_*,\ 0 & 0.02 n_0,\ 1\quad\text{respectively}.
\end{array}
\end{equation}

A variable counts with sign $+1$ and its conjugate with sign
$-1$. In a reversed equation we may reverse all signs together.
For a large index $n$ we shall test count vectors of cost at most
$n F(n)^{20}$. The number of such signed vectors, counting the
identifiers of tuning sites independently of where they are
placed, is at most
\begin{equation}\label{sc:entropy}
                            \exp(n^{1-\eta_0})
\end{equation}
for some absolute $\eta_0>0$. Indeed there are $O(j)$ rows at
index $j$, $O(j^{10})$ harmonics per row, $O(j^4)$ colors and
$13+d(B_{N(j)})=j^{o(1)}$ positions per copy. Including the
class labels, the number of positions at $j$ is at most $Cj^{20}$.
Each has cost at least $j^{0.99}$ for large $j$ by our slow
choices. This also holds for $k_*$ at its assigned index. Thus
the support lies in $j\le n^2$. For $j\le n^{1/50}$ there are at
most $n^2$ choices of signed count per position, including at zero.
The logarithm of their number is $O(n^{21/50}\log n)$. For larger
$j$ there are at most $n^{1-0.99/50}F(n)^{20}$ occurrences, each
specified by $O(\log n)$ bits. This proves \eqref{sc:entropy}
with $\eta_0=1/200$, even with a fixed number of extra marked
positions of indices at most $n^2$. We allow a smaller $\eta_0$
when applying the bound.

All contributions of tuning sites to either moment in this
budget, even when summed in absolute value, are at most
\begin{equation}\label{sc:tunersmall}
                         \exp(n/U(n)^{500}).
\end{equation}
Indeed for $j<\sqrt n$ the logarithm of the size of each
entry and its square is $O(\sqrt n+\log n)$. For $j\ge\sqrt n$,
\eqref{sc:cost} and \eqref{sc:localB} give
\[
          \log Q_{N(j)}
                \le \frac{2n F(n)^{20}}{U(n)^{1000}} .
\]
The constants for the real sets cost $n^{o(1)}$, and there
are only polynomially many occurrences. To include all target
moments $p_i',g_i'$ belonging to cores in the same budget, note
that a core of step $j$ satisfies
\[
       j\le 5000 n F(n)^{20}F(j)\le n F(n)^{23}.
\]
For the last inequality we use $j\le n^2$ and the comparison of
the values of $F$. Thus $\log Q_{N(j)}\le C j/B_{N(j)}^{100}$
gives \eqref{sc:tunersmall} for these targets as well.

In a test of the large frequencies we may consequently allow the
corresponding small moments to be arbitrary integers in this
range. On shorter lists we will also enumerate individual
positions in this manner. Section~\ref{sec:arithmetic} constructs
the fixed labels for given targets. The rule for assigning the
targets of block $N$ may depend on fixed labels of indices
less than $N/4$. In Section~\ref{sec:tuning} we give such a
rule and construct the variable lists.

\section{Integer choices for the high classes and the cores}
\label{sec:arithmetic}
We need to exclude two kinds of couplings besides those acting
entirely on prescribed classes. A forcing on an unprescribed mode
has one unknown site. The linearized equation at such a mode
can also involve the conjugate of another unknown. In this case
we must allow an arbitrary splitting of the total height. We
give both tests in Proposition~\ref{ar:testsprop}. The proof
uses the freedom in the positions at fixed moments and a bound
on the number of solutions to a quadratic congruence over a
short interval.

\subsection{A real set for the core}
We use the following function from the axial coefficient formula
of \cite{SC}, derived in Appendix~\ref{app:axial}.
For a list $c$ of distinct entries of charge one, with $h+1$
positive signs and $h$ negative signs, put
\begin{equation}\label{ar:W}
 \mathcal W(c)=(-1/2)^h\sum
   \prod_{i=1}^{h}\frac1{(p_i-v_i)(p_{i+1}-v_i)} .
\end{equation}
The sum runs over all orders of the positive entries $p_1,\ldots,p_{h+1}$
and the negative entries $v_1,\ldots,v_h$, separately. The signs are
fixed by the list.
Each core will have two independent integer parameters. We
first choose an open set for its scaled coordinates, meeting
the cone $s\cdot c=s\cdot c^2=0$, where $c^2$ denotes
componentwise squares. On the closure of this set the entries
will be distinct and nonzero, with
\begin{equation}\label{ar:corepatch}
                \mathcal W(c)\ne0,\qquad
                   \sum_a s_a/c_a\ne0 .
\end{equation}
For five entries take $-1,3,4$ with positive signs and $1,5$
with negative signs. Both signed moments vanish and the signed
reciprocal sum is $-97/60$. In \eqref{ar:W} fix the middle
positive entry successively at $-1,3,4$ and sum over the two
orders on each side. The three contributions, including $1/4$,
are $-1/36,-1/18,-1/36$.

To increase the length by two insert $x+u,x$ of signs $+,-$,
adjusting two old coordinates of distinct values to preserve
both moments. The Jacobian in these two coordinates is twice
their difference up to sign, hence invertible. Take $x$ distinct
from the old entries. At $u=0$ the only singular terms have the
two new entries adjacent in the alternating order of
\eqref{ar:W}. Inserting them between $p,v$ replaces
$1/(p-v)$, in the coefficient of $1/u$, by
$-1/(2(p-x)(x-v))$. Its ratio to the old factor is
\[
                  \frac12\left(\frac1{x-p}-\frac1{x-v}\right).
\]
Inserting at a positive end gives the ratio $1/(2(x-p))$.
Each old vertex occurs twice in these half terms, so the
coefficient of $1/u$ in the new sum is
\[
                      \mathcal W(c)\sum_a\frac{s_a}{x-c_a}.
\]
The rational function in $x$ has nonzero residues. Choose $x$
off its poles and zeros and then $u$ sufficiently small and
nonzero. The reciprocal sum in \eqref{ar:corepatch} tends to
its old value. Four such insertions give length $13$.

We may dilate this point of the cone and take a small bounded
open neighborhood of it, henceforth called the patch, so that
all entries are at a fixed relative distance from the nonzero
leading first coordinates and from the leading value of $k_*$
after division of those coordinates by $P_N$. In fact the
numbers to avoid belong to finitely many orbits under dilation
by two, a locally finite set away from zero. The offsets of
classes with comparable coordinates are of smaller order.

\subsection{Two integer directions preserving the moments}
On the space $V=\{x\in\R^{13}:s\cdot x=0\}$ consider
\[
              q(x,y)=\sum_i s_i x_i y_i,\qquad q(x)=q(x,x).
\]
For an integer $J\ge1$ we claim that there exist two linearly
independent integral vectors $u,v$ in $V$ with
$q(u)=q(v)=q(u,v)=0$ and the following properties. The line
through $u$ meets the interior of the patch. For every
$l\in\Z^{13}$ with $|l|_1\le J$ which is not a multiple of $s$,
\begin{equation}\label{ar:plane}
 l\cdot u\ne0,\qquad
 2\sum l_i u_i^2-(l\cdot u)^2\ne0
       \quad\text{if }l\ne a s+2e_i\text{ for all }a,i .
\end{equation}
The first inequality holds also for $l=a s+2e_i$.
For the same $l$ with $|l|_1\le J$ and $l\notin\Z s$,
the restriction of $\sum l_i z_i^2$ to the plane spanned by $u,v$
is proportional to $(l\cdot z)^2$ only if $l=a s+r e_i$ for
integers $a,r$ with $r\ne0$. The ratio in that case is $1/r$.
All coordinates of $u,v$, as well as the denominator of a rational
point on the line inside a fixed smaller patch, can be bounded
by a fixed power of $2+J$.

To prove the claim, label one positive index by $0$, and pair the
others with negative indices. The lattice $V\cap\Z^{13}$ has
a basis
\[
                a_i=e_{i+}+e_{i-},\qquad b_i=e_{i+}-e_0
                        \qquad(1\le i\le6).
\]
Indeed, for a vector in $V$ the $a_i$-coefficients give its
negative-index entries, the $b_i$-coefficients are the differences
of the paired entries and the remaining coordinate is then forced.
The Gram matrices for $q$ are
\[
       q(a_i,a_j)=0,\quad q(a_i,b_j)=\delta_{ij},\quad
                  q(b_i,b_j)=\delta_{ij}+1 .
\]
Choose an integral upper triangular matrix $C$ with
$C+C^t=(\delta_{ij}+1)_{ij}$, taking diagonal entries $1$
and the indicated entries above it. Subtracting the corresponding
combinations of the $a_i$ from the $b_j$ makes the last Gram
matrix zero. We now have $q=2x\cdot y$ in integral coordinates
$(x,y)$ with six hyperbolic pairs.

Suppose first that $\sum l_i z_i^2=\lambda(l\cdot z)^2$ on
the whole cone of $q$ in $V$. Their difference must be a
multiple of $q$ on $V$. Indeed, setting first $x=0$ and then
$y=0$ leaves only a bilinear form $x^t D y$. Vanishing for
$x\cdot y=0$ eliminates all off-diagonal entries of $D$ and
testing $x=e_i+e_j$, $y=e_i-e_j$ makes the diagonal constant.
It follows that $\diag(l_i-a s_i)$ has rank at most one on
$s^\perp$ for some $a$. Restriction of a bilinear form to a
hyperplane lowers the rank by at most two, by deleting one
row and column in adapted coordinates. Hence at most three
diagonal entries are nonzero. As there is a zero entry and
every $s_i$ is nonzero, the other entries vary freely on
$s^\perp$. Thus at most one diagonal entry is nonzero.
This proves $l=a s+r e_i$, with integral $a,r$ since $l$ is
integral. Direct substitution gives the ratio $1/r$. Also a
linear form vanishing on the cone vanishes on $V$ since the
hyperbolic basis consists of null vectors. This proves the
nonidentities needed for \eqref{ar:plane} on the cone.

To pass to a plane, we describe a rational parametrization.
On the part of the cone where $x_1\ne0$, solve for
$y_1=-\sum_{i>1}x_i y_i/x_1$. This chart is dense, as can
be seen by using any of the other nonzero coordinates as a
pivot and varying the free coordinates. Given a first vector
$u$ in the chart, let $u^*$ be the first dual basis vector
scaled so that $q(u,u^*)=1$. For each coordinate vector $e$
in the other five pairs use $e-q(e,u)u^*$. These vectors are
orthogonal to $u,u^*$ and have the same mutual pairings as
before. Hence a null vector orthogonal to $u$ is a multiple
of $u$ plus a null vector in five pairs. Use the same chart
in these pairs to parametrize the latter. This gives a dense
open family of independent orthogonal null pairs, rational
of fixed degree in the free coordinates. In particular a
polynomial identity on any open parameter box extends after
clearing denominators to the entire chart, and then by
continuity to the other pivots.

For $l$ as above, if the ratio of the two forms agreed at
the two vectors of every generic orthogonal null pair, it
would be constant on the cone. To see this take two generic
null vectors with nonzero pairing. Their joint orthogonal
complement has five hyperbolic pairs, since their span is
one hyperbolic plane. Its null vectors span it. Some such
null vector has $l\cdot z\ne0$, for otherwise the fixed
nonzero $q$-dual of $l|_V$ would lie in the span of the
two generic vectors. This last condition is a proper algebraic
condition, as is seen by choosing among the disjoint hyperbolic
planes of the basis. Comparison with the intermediate vector
gives equality at the original two vectors. We use here the
extension by continuity just proved for the cross-multiplied
identity. The ratio is then constant on a dense set and the
corresponding polynomial identity holds on the cone. Thus
for every $l$ outside the exceptional form there is a nonzero
polynomial test excluding proportionality on the plane.

Choose a smaller open box in the rational parametrization
with first vector in the interior of the patch and denominators
bounded away from zero. After clearing denominators we have
$O((2J+1)^{13})$ nonzero polynomial tests of bounded degree.
Take their product. A nonzero polynomial of total degree $d$
cannot vanish on a product of grids of $d+1$ distinct points
in each variable, by induction using the one-variable root
bound. A rational grid in this fixed box therefore suffices,
with denominator polynomial in $2+J$. Clearing the vector
denominators separately proves all the size assertions and
preserves the plane and line.

We may also use two integral null vectors $u',v'$ orthogonal to
$u,v$ with $q(u',v')=1$, of polynomial size in $2+J$. In the split
coordinates make an integral unimodular change $(x,y)\mapsto
(Tx,T^{-t}y)$ placing the two $y$-parts of $u,v$ in the first two
coordinates. This can be done by taking successive gcd's on the
first vector, then on the remaining coordinates of the second.
Each two-coordinate operation on entries $a,b$ uses a row of
B\'ezout coefficients of size at most $1+|a|+|b|$ and a row
$(-b,a)/\gcd(a,b)$, with zero pairs skipped. The dimension is
fixed so the sizes of all matrices and their inverses are polynomial.
Choose a primitive integral vector $w$ in the last four coordinates
orthogonal to the two $x$-parts. This is possible with polynomial
size by solving the two homogeneous equations by minors and dividing
out the gcd. Then choose $w'$ in the same four coordinates pairing
to one with $w$ by B\'ezout. The vectors $(0,w),(w',0)$ in these
coordinates suffice.

For copy $i$ put $p=p_e-p_i'$, $g=g_e-g_i'$. The difference
$g-p^2$ is even. With $\one$ the vector of thirteen ones, set
\begin{equation}\label{ar:coregrid}
          k_i=p\one+u'+\tfrac12(g-p^2)v'+z_1u+z_2v
\end{equation}
for integers $z_1,z_2$. The vector $\one$ has $q(\one)=1$ and
is orthogonal to $V$. Hence $s\cdot k_i=p$ and
\[
              q(k_i)=p^2+(g-p^2)q(u',v')=g .
\]
This uses the orthogonality of the two planes and the nullity
of each of the four vectors.

Take $J=\lceil U(n)^{50}\rceil$. The vectors just constructed
have size $n^{o(1)}$. The first three terms in \eqref{ar:coregrid}
are $o(P_N)$ uniformly over the offsets and targets. In fact
the offset parametrization uses only neighboring indices $j$,
with $\log V_{N(j)}=O(N/F(N)^5)$, and the targets have size
$O_{B_N}(Q_N^2)$ by Section~\ref{sec:scales}. Even after
squaring and allowing the polynomial factors in $n$ these
bounds are $o(P_N)$ by \eqref{sc:scales}. Choose $z_1$ near
$P_N$ times the multiple of $u$ giving the point inside the
smaller patch, and $z_2$ near zero. We can use two independent
integer intervals of length at least $P_N/n^2$, with endpoints
of size $P_N n^{o(1)}$, and keep $k_i/P_N$ in the patch. The
distance to its boundary at the chosen point has a fixed
positive lower bound. These intervals can thus be fixed for
every copy before we know the targets or the offsets.

\subsection{A congruence test on an interval}\label{ar:padic}
If only the sum of two heights is prescribed, eliminating the two
heights from the kinetic identity gives a congruence for the
difference of the horizontal coordinates. In the application
the representative of this difference is small compared with
the modulus. We need a uniform estimate even when the polynomial
on the right is close to a square in the $2$-adic metric.

In the rest of this section $\vv$ denotes the $2$-adic valuation on
rationals and their $2$-adic completion, with $\vv(0)=+\infty$.
A congruence modulo $2^a$ between $2$-adic numbers will mean
that their difference has valuation at least $a$.
The $N$ in the lemma is local to this estimate.
\begin{lemma}\label{ar:det}
Let $R=2^N$ with $N\in\N$ tending to infinity, $\vv(X)=N+O(1)$, $0<|X|\asymp R$
and $X$ integral. Let $T$ be a power of two dividing $X$ with
$\log_2 T=(1-o(1))N$. Let $Q(z)=az^2+bz+c$ and $t(z)$ be
integral polynomials with $\deg t\le1$ and coefficients $2^{o(N)}$
in absolute value. On an interval in $[-2^{o(N)},2^{o(N)}]$ of integers of length
$\lfloor 2^{\alpha N}\rfloor$ let $\alpha\to0$ with $\alpha^{-1}=N^{o(1)}$.
For each integer $z$ in this interval consider the existence of an
integer $V$ satisfying
\begin{equation}\label{ar:cong}
              V^2\equiv Q(z)+2X t(z)\pmod {T^2},\qquad |V|\le C R .
\end{equation}
The fraction of $z$ for which the test is possible is at most
$2^{-\alpha^{9} N}$ for all sufficiently large $N$ in each
of the following cases.
\begin{enumerate}[label=(\roman*)]
\item $a\ne0$, $\vv(a)\le\alpha^{12}N$, and either the discriminant
of $Q$ is nonzero or $t$ does not vanish at the double root of $Q$.
\item $a=0$, $b\ne0$.
\item $a=b=0$, $\vv(c)\le\alpha^3 N$, and $t$ has nonzero slope
with valuation $o(N)$.
\item $Q=C_1 t^2$ where $C_1$ is a nonzero rational nonsquare of
numerator and denominator of absolute values $2^{o(N)}$, and $t$
has nonzero slope with valuation $o(N)$.
\end{enumerate}
The estimates are uniform when the little-oh bounds are uniform.
\end{lemma}
\begin{proof}
Put $f=Q+2Xt$. We use a simple consequence of interpolation.
Suppose an integral polynomial of degree $d\ge1$ has some
coefficient of valuation at most $v$. For any integer $r\ge0$,
the integers at which its value has valuation greater than
$v+d r$ lie in at most $d$ classes modulo $2^{r+1}$. Otherwise
choose $d+1$ such integers in distinct classes. All denominators
in Lagrange interpolation have valuation at most $dr$, so
every coefficient has valuation greater than $v$, a contradiction.
On an interval of length $L$ the fraction discarded this way
is at most $d(2^{-r-1}+L^{-1})$. For a constant polynomial
we use its valuation directly.

\smallskip
\noindent\emph{Case (i).}
Write $\Delta$ for the discriminant of $f$.
If the discriminant of $Q$ is nonzero, $\vv(\Delta)=o(N)$,
by the bound on the integer coefficients of $Q$. If it is zero
and $t$ does not vanish at the double root, expansion gives
$\vv(\Delta)=N+o(N)$. Indeed the term linear in $2X$ in the
discriminant is $-4a$ times the value of $t$ at that root, a
nonzero integer of size $2^{o(N)}$. Take
\[
 H=\lceil1.4/\alpha\rceil\quad\text{in the first case},\qquad
 H=\lceil0.45/\alpha\rceil\quad\text{in the second}.
\]
By interpolation with $r=\lfloor\alpha^7N\rfloor$ discard a
fraction $O(2^{-r})$ to ensure $\vv(f(z))\le\alpha^6N$. Indeed
the leading coefficient has valuation at most $\alpha^{12}N$.
For a remaining solution the congruence implies that $\vv(f(z))$
is even and the odd part of $f(z)$ is $1\bmod8$. There is
therefore a $2$-adic square root. To see the latter assertion
for an odd unit, start with precision $2^3$. Given a root modulo
$2^j$ with $j\ge3$, changing it by $2^{j-1}$ changes the square
by $2^j$ modulo $2^{j+1}$. The successive choices converge
$2$-adically.

Set $\beta=\alpha-\alpha^2/100$ and group the remaining points by
their class modulo $2^{\lfloor\beta N\rfloor}$. In a class with
one solution at $z$, the two branches of the square root on the
class are given by the binomial expansion around $z$, with opposite
choices of constant term. It converges since
$\vv((f(z+u)-f(z))/f(z))\ge\lfloor\beta N\rfloor-\alpha^6 N>2$.
The valuation of $f$ is constant on this class. The two roots
at a point have difference of valuation $1+\vv(f(z))/2$. By
factoring the difference of squares, each admissible $V$ thus
agrees with one of the branches to precision
\begin{equation}\label{ar:branch}
                    2\log_2 T-1-\vv(f(z))/2 .
\end{equation}
Separate the points according to that branch, choosing just one
admissible $V$ at each point. A branch can be expanded about
any other point of the class giving the same choice there.
Indeed the two binomial series based at different points agree
if their values agree at one point, since their values throughout
the class differ from their respective initial values by terms
of valuation strictly larger than $1+\vv(f(z))/2$.

We estimate the first coefficient that will survive an $H$th
divided difference. The identity
$(\sqrt f\,)''=(2ff''-(f')^2)/(4 f^{3/2})=-\Delta/(4 f^{3/2})$
gives, for $h\ge2$,
\begin{equation}\label{ar:sqrt}
 [u^h]\sqrt{f(z+u)}
      =-\frac{\Delta}{4h(h-1)}[u^{h-2}] f(z+u)^{-3/2}.
\end{equation}
For $k=h-2$, multiply the last coefficient by $f(z)^{3/2+k}$.
This gives a polynomial in $z$ of degree $k$, up to a denominator
which is a power of two of exponent $O(k+1)$. To see the denominator
bound use the binomial series and
$\binom{-3/2}{j}=(-1)^j(2j+1)\binom{2j}j/4^j$. The leading
coefficient is $\binom{-3}k a^k$. Indeed, after multiplying out,
the terms of highest degree in $z$ are obtained by using only
$a(z+u)^2$ in the expansion. Equivalently the polynomial is
\[
       \sum_{j=\lceil k/2\rceil}^{k}
          \binom{-3/2}j\binom j{k-j}
          f(z)^{k-j} f'(z)^{2j-k} a^{k-j},
\]
and every term has degree at most $k$.
At $h=H$ multiply by $2^{2k}$ to clear denominators. The
valuation of the leading coefficient is at most
$2k+O(\log(k+2))+k\alpha^{12}N$. Interpolation with the same
$r=\lfloor\alpha^7 N\rfloor$ allows a further deletion of
fraction $O(H)2^{-r}$, after which the polynomial with
denominators cleared has valuation at most this bound plus
$kr$. Since $k=O(1/\alpha)$ and $\vv(f(z))\le\alpha^6N$,
restoring the powers of $2$ and of $f(z)$ gives
\begin{equation}\label{ar:valH}
       \vv([u^H]\sqrt{f(z+u)})=\vv(\Delta)+O(\alpha^3 N).
\end{equation}
The same formula for all $h>H$ gives the lower bound
$\vv(\Delta)-C h(1+\alpha^6N)$ without any deletion.

Suppose $H+1$ distinct remaining points $z_i$ lie on the same
branch in this class, with representatives $V_i$. Choose one
of them as center $z$ and consider the divided difference
\[
       \mathfrak D=\sum_{i=0}^{H}
                   \frac{V_i}{\prod_{j\ne i}(z_i-z_j)}.
\]
For the exact branch values the terms of degree $<H$ contribute
zero and the term of degree $H$ contributes the coefficient
in \eqref{ar:valH}. For $h>H$ the divided difference of $u^h$
is the complete homogeneous symmetric polynomial of degree
$h-H$ in $z_i-z$. This follows by applying the formula to
$(1-\lambda u)^{-1}$, whose divided difference is
$\lambda^H/\prod_i(1-\lambda(z_i-z))$. The valuation of each
higher term is consequently at least
\[
           \vv(\Delta)-C h(1+\alpha^6 N)
                         +(h-H)\lfloor\beta N\rfloor .
\]
This exceeds \eqref{ar:valH} by at least $\alpha N/2$ for all
$h>H$ when $N$ is large. On replacing exact values by $V_i$,
we lose at most $H\alpha N$ in the precision \eqref{ar:branch}
since each nonzero difference has ordinary size at most
$2^{\alpha N}$. The remaining precision is
$(2-H\alpha-o(1))N$. It is larger than \eqref{ar:valH}, whether
$\vv(\Delta)=o(N)$ or $\vv(\Delta)=N+o(N)$, by our two choices
of $H$. Thus $\vv(\mathfrak D)$ equals the valuation in
\eqref{ar:valH}.

Multiply the divided difference by the Vandermonde determinant.
This gives a nonzero integer determinant with columns
$1,z,\ldots,z^{H-1},V$. Its valuation is at least
\[
      \lfloor\beta N\rfloor H(H+1)/2+\vv(\Delta)-O(\alpha^3N).
\]
After translating the first columns to the left endpoint of the
interval, the base two logarithm of its ordinary absolute value is
at most
\[
              N+\alpha N H(H-1)/2+O(H\log(2H)).
\]
But subtracting the upper bound from the lower one and dividing
by $N$ gives at least
\[
        \alpha H-\frac{\alpha^2 H(H+1)}{200}
                            +\frac{\vv(\Delta)}{N}-1-o(1)>0 .
\]
The limits in the two cases are $1.4-1.4^2/200-1$ and
$0.45-0.45^2/200$. This is impossible for a nonzero integer.
There are therefore at most $H$ remaining points on each branch
in a residue class. The total fraction is at most
\[
           C H\big(2^{-\alpha^2 N/100}+2^{-\lfloor\alpha^7N\rfloor}\big)
                                      \le 2^{-\alpha^9 N},
\]
using $\alpha^{-1}=N^{o(1)}$ and $\alpha\to0$.

\smallskip
\noindent\emph{Case (ii).}
Let $u_0=\vv(b)$ and $w=\min(\vv(c),u_0)$. The
slope of $f$ has valuation $u_0$, the minimum coefficient valuation
is $w$, and both are $o(N)$. We may take
$\vv(f(z))=w+O(\alpha^6N)$ after an exceptional set as before.
The binomial expansion on a class still converges even for
$w>\beta N$, since the valuation of the slope is at least $w$.
For $h\ge1$ the coefficient is
$\sqrt{f(z)}\binom{1/2}h(f'/f(z))^h$. Since the numerator
in the falling product for $\binom{1/2}h$ is odd after
extracting the denominators $2^h h!$, this gives
\[
 \vv([u^h]\sqrt{f(z+u)})
       =w/2+h(u_0-w)+O(h(1+\alpha^6N)).
\]
Take $H=\lceil1.4/(\alpha+(u_0-w)/N)\rceil$. The valuation at $H$
plus $H\alpha N$ is $(1.4+o(1))N$. Indeed $w=o(N)$,
$H(\alpha+(u_0-w)/N)=1.4+o(1)$ and $H\le 1.4/\alpha+1$.
In the divided difference the higher terms gain at least
\[
        (h-H)(\lfloor\beta N\rfloor+u_0-w)
                          -C(h+H)(1+\alpha^6N)\ge\alpha N/2
\]
over the term at $H$. The replacement precision after division
still exceeds the valuation of that term since $1.4<2$.
In the determinant comparison the difference divided by $N$
is at least $1.4-1.4^2/200-1-o(1)>0$. This gives the same
count of points as in (i).

\smallskip
\noindent\emph{Case (iii).}
Now $\vv(f(z))=\vv(c)$ for every $z$. Take $H=1$. The
valuation of the first coefficient is
\[
      \vv(X)+\vv(t')-\tfrac12\vv(c)
               \in [N-O(1+\alpha^3 N),N+o(N)] .
\]
For $h>1$ the binomial formula gains
$(h-1)(N-o(N))-O(h)$ in valuation over this first coefficient,
even before taking the divided difference. The replacement
precision is $(2-\alpha-o(1))N$. The lower bound for the
determinant valuation is now
$\lfloor\beta N\rfloor+N-O(1+\alpha^3 N)$, exceeding its
ordinary logarithmic bound $N+O(1)$. There is at most one
point per branch in a residue class.

\smallskip
\noindent\emph{Case (iv).}
The interpolation bound for the linear polynomial $t$ allows
us to restrict to $\vv(t(z))=o(N)$ at the cost of discarding
a fraction $O(2^{-\lfloor\alpha^7N\rfloor})$. If a solution
exists, $C_1$ is a square in the $2$-adic field. Indeed $f(z)$
is a square there by the unit test and
\[
            f(z)=C_1 t(z)^2\big(1+2X/(C_1t(z))\big),
\]
where the last factor is $1\bmod8$. Fix a square root of $C_1$
in that field. The binomial expansion and the precision in
\eqref{ar:branch} give
\[
             V=\pm(\sqrt{C_1}\,t+X/\sqrt{C_1})
                       \pmod{2^{(2-o(1))N}} .
\]
For two points of one sign the rational
$(V_1 t_2-V_2 t_1)/X$ agrees with
$\pm(t_2-t_1)/\sqrt{C_1}$ to precision $(1-o(1))N$.
The $t_i=t(z_i)$ have ordinary size $2^{o(N)}$ by the interval
and coefficient bounds. The rational on the left has reduced
denominator at most $2^{o(N)}$. In fact the odd part of $X$
is bounded, and the congruence shows that the rational has
valuation bounded below by $-o(N)$. Its ordinary absolute value
is also at most $2^{o(N)}$ since $|V_i|\le CR$ and $|X|\asymp R$.
Squaring the congruence produces two rationals whose difference
has valuation at least $(1-o(1))N$ and numerator and denominator
bounded by $2^{o(N)}$. The difference must be zero. Since
$t_1\ne t_2$ for distinct points, the equality contradicts
$C_1$ being a nonsquare in $\Q$. At most two points remain on the
whole interval, which with the deleted fraction proves the bound.
\end{proof}

\subsection{The integer tests}\label{ar:tests}
We formulate the tests for the projections of Hamiltonian
derivatives. Fix $n\ge n_0$ and abbreviate $F=F(n)$, $U=U(n)$.
The input is a signed list of class sites, with either sign of
each height, and axial labels. Unless a smaller budget is specified,
the cost is at most $nF^{20}$. The site $k_*$ counts as an isolated
horizontal class at its assigned index in cuts and comparisons of
class counts. The height of every axial label is zero. If $x_i,y_i$
are the first coordinate and height of each entry and $m_i$ its
signed count, set
\[
             x=\sum m_i x_i+p_0,\qquad
             G=\sum m_i(x_i^2+y_i^2)+g_0 .
\]
The integers $p_0,g_0$ allow for errors, including a kinetic
difference. They need not be moments of any list.

We shall separate the class and core indices by a cut $j_0$ with
no such indices in $[j_0-100\log n,j_0+100\log n]$. We use all
occurrences before cancellation. For
\begin{equation}\label{ar:r}
      U^{-2}\le r\le F^{-80},\qquad |p_0|+|g_0|\le e^{rn},
\end{equation}
we may choose it in
\begin{equation}\label{ar:gap}
                       F^{20}rn\le j_0\le 2 F^{20}rn .
\end{equation}
A second choice is a cut in $[n/4,n/3]$ with the same
\eqref{ar:r} on the errors. The assertions below apply to every
cut in the chosen range with this gap. To see that a cut exists,
the cost of a class or core occurrence in or above the band
of candidate indices is at least $c j_0/F$, by the comparisons
for $F$. Thus even for \eqref{ar:gap} there are at most
$C F U^2\le U^4$ such occurrences, allowing also the endpoints
enlarged by $100\log n$. Their excluded intervals have total
length $O(U^4\log n)$, smaller than the available length
since $U=n^{o(1)}$. This includes cuts below $n_0$ if the range
lies there. We may avoid a bounded number of extra indices by
the same argument. We can take integral cuts. For real cuts
only the induced division of the indices matters.
Call indices at least $j_0$ upper indices. At each whole upper
core replace a count $l s$ by $l[e]$ on classes, using the row
of that core and either of its reflections. This preserves the
height sum. To preserve the actual first and second moments we
must add $-lp_i',-lg_i'$, by \eqref{ge:pg}. These corrections
obey \eqref{sc:tunersmall} up to polynomial factors. In comparing
class counts we add the counts at opposite heights.

\begin{proposition}\label{ar:testsprop}
The offsets and the core positions can be chosen to satisfy the
following tests. They can be chosen for any rule for the targets
in Section~\ref{sec:scales} depending only on the indicated earlier
fixed labels, and independently of the subsequent choices of
positions in the tuning lists subject to the sizes and separations
of Section~\ref{sec:tuning}. The two moment tests (ii), (iii)
only require the bounds on their sizes.
\begin{enumerate}[label=(\roman*)]
\item The distinctness requirements hold. Within a core block
all normalized individual core positions are separated from one
another by at least $N^{-100}$.
\item Suppose that $y$ is any signed height sum of the input list,
with the optional change below, divisible by $2^{\lfloor n/2\rfloor-10}$.
Allow $D=0$ or a signed difference of squared donor heights as in
\eqref{ge:block} from a step at most $n^2$, divisible by
$4^{\lfloor n/2\rfloor-10}$. If $D\ne0$ one occurrence of a
height in the sum defining $y$ may be replaced by a height in
$\mathcal B_{|D|}$ at the same horizontal coordinate. We keep
$G$ unchanged, and require the divisibility of $y$ after this
change. If
\begin{equation}\label{ar:one}
                   x^2+y^2=G+D ,
\end{equation}
then after the substitutions at and above the cut exactly one
of the following conclusions holds.
\begin{itemize}
\item There is one class $v$ of index at least $j_0$ with count
one, and all the other class counts there vanish. All the
cores there have been substituted. In this case
$x=\xi_v,\ y^2=Y_v^2+D$.
\item All upper class counts vanish, and $D=y=0$. Either all
upper cores are whole and $|x|\le\exp(2j_0)$, or one upper
core has count $a s+e_i$, all others being whole. In the
latter case we include the substitution of $a s$ in testing
the class counts, and $x$ equals the extra core site at $i$.
\end{itemize}
\item Let $h$ be a class whose index differs from $n$ by at most
a fixed constant chosen before $n_0$. Use only axial inputs in
$(p,g)$, defined as
$(x,G)$ above with budget $1.06 n/F$ in place of $n F^{20}$.
Here allow $|p_0|+|g_0|\le \exp(n/F^{1000})$. Suppose two sites
$r_1,r_2\in\Z^2$ satisfy
\begin{equation}\label{ar:pair}
        r_1+r_2=(\xi_h+p,Y_h),\qquad
        |r_1|^2+|r_2|^2=\xi_h^2+Y_h^2+g ,
\end{equation}
with either sign of the height of $h$ used consistently.
Assume their heights are divisible by
$2^{\lfloor n/2-100n/F\rfloor}$. Then one of the following
holds.
\begin{itemize}
\item $g=p^2$, $\xi_h-X_h\ne p$, and the two first coordinates
are $\xi_h,p$, with heights $Y_h,0$ in either order.
\item The class $h$ is the head of a row $e$,
$(p,g)=(p_e,g_e)$, and the sites are its donors, possibly with
their heights exchanged.
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Counting the tests.}
Choose the independent offset parameters of
Section~\ref{sec:geometry} uniformly on $[1,V_N]\cap\Z$ in
their respective blocks. Independently choose both integer
parameters of every core in the intervals of \eqref{ar:coregrid}.
Apply the prescribed rule for the target moments in increasing
order of blocks. We explain why these dependent targets pose
no difficulty in using independence of the parameters.

In (ii), condition on all parameters below the gap. Every lower
fixed label in the test is now determined. In fact its offsets
use parameters only at neighboring indices and its targets
can involve only still earlier fixed labels. The offset forms
above the gap use no such lower parameters. We allow every
possible integer pair of targets at each upper core occurring in
the list, using \eqref{sc:tunersmall} and the bound $U^4$ on
the number of upper occurrences. This enumeration removes the
dependence on parameters we are about to vary. We replace the
total contributions from tuning lists, including arbitrary
portions of those lists, by two more integers in the range
\eqref{sc:tunersmall}.

The choices of $D$ and the optional replacement are polynomial
in number by Section~\ref{sec:geometry}. For signed heights one
can use separate counts for the two signs, leaving the estimate
\eqref{sc:entropy} unchanged. Together with \eqref{ar:r} we
obtain at most
\begin{equation}\label{ar:number}
                \exp\big(O(rn)+O(n/U^{100})+O(n^{1-\eta_0})\big)
\end{equation}
tests at a cut of size \eqref{ar:gap}. For the continuum of
$r$ take the largest permitted error size for each integer part
of the cut. For a given cut satisfying \eqref{ar:gap} the largest
permitted $r$ is at most twice the smallest one, up to rounding. There are only polynomially many such integer parts. For
a cut in $[n/4,n/3]$ take $r=F^{-80}$ in \eqref{ar:number}.
All relevant upper grids have lengths with logarithm at least
$c j_0/F^5$ by \eqref{sc:scales} and the comparison of $F$.
This is much larger than the logarithm in \eqref{ar:number},
since $j_0\ge F^{20}rn$ in the first range and $r\ge U^{-2}$.

A nonzero polynomial of bounded total degree $d$ on independent
grids of minimum length $M$ vanishes with probability at most
$d/M$. To see this, take degree $d'$ in the last variable,
apply induction to the leading coefficient of degree at most
$d-d'$ and use the one-variable bound on the remaining fibers.
Thus, for all the tests counted above, we can require that
each polynomial equality of bounded degree used below hold
only if it is an identity in the free upper variables. The
probability of failure is summable over $n\ge n_0$ and the
sum tends to zero with $n_0$. This also holds before conditioning
since the bounds are uniform in the lower parameters. In (iii)
choose a gap between $n/4$ and $n/3$. Now the smaller error
bound in (iii) gives at most $\exp(n/F^{900})$ tests, with
minimum log length $c n/F^5$. For either gap, at most $U^5$
upper classes need be retained, even after substitutions and
the addition of a specified row. This is within the size of
Lemma~\ref{ge:forest}, since $U(j_0)/U(n)\to1$.

\smallskip
\noindent\emph{Separation.}
Distinct leading first coordinates of classes differ by a fixed
fraction of the larger magnitude, by the finite list up to
dilation by two. The offsets are of lower order. At equal leading
first coordinates the classes have comparable indices, and
Lemma~\ref{ge:rigidity} excludes identity of their offsets.
The polynomial test just given applies to their differences,
or directly to the two relevant grid families. This also
handles the isolated class.

For positions on different cores in one block, vary $z_1$ for
one of them, keeping the other parameters fixed. Both pairs of
target moments are already fixed by earlier blocks. The slope
of the chosen position is a nonzero integer by \eqref{ar:plane}.
The probability of distance less than $N^{-100}P_N$ is therefore
at most $(2 N^{-100}P_N+1)/(P_N/n^2)\le C N^{-98}$.
There are at most $C N^{42}$ pairs, so the error is summable.
Within one list the patch gives the separation. The different
core blocks are separated by size. The choice of patch separates
the cores from classes. We shall verify the further separations
involving tuning positions in Section~\ref{sec:tuning}, using
only one choice per copy at a time.

\paragraph{One output.}
For (ii) subtract the whole upper cores as specified above.
The equation \eqref{ar:one} has bounded degree in the
remaining parameters. The only nonlinear dependence of a
core position on offsets is through the first three terms of
\eqref{ar:coregrid}, of degree at most two. We can therefore
treat the equation, if satisfied, as an identity. For an upper
core whose count $l$ is not whole, the homogeneous quadratic
terms in its two grid variables give
\[
                  \sum l_i z_i^2=(l\cdot z)^2
\]
for every displacement $z$ in its chosen plane. The bound $|l|_1\le U^4$ is within
the choice of $J$ in that block by the comparison for $U$ on
$[n/U^{100},nU^{100}]$ and the core index bound in
Section~\ref{sec:scales}. Thus $l=a s+e_i$ by the
proportionality test. There cannot be two such cores, since
the square of the first moment would contain a nonzero mixed
term by \eqref{ar:plane}. Subtract also $a s$ and include its
row and the two moment corrections. If $f$ is the remaining
extra site, the first moment has the form $f+x'$ and the second
$f^2+G'$ with $x',G'$ independent of the two grid variables.
In \eqref{ar:one} the coefficient of $f$ after cancellation is
$2x'$, so $x'=0$ identically. Hence $x=f$ and removing this
site leaves the same equation with zero horizontal sum.

On the upper classes let $c_i$ be the resulting net counts, adding the counts at both
heights of the same class, and use $x_0$ for the residual lower first
moment, including all the small integer corrections. Comparison
of second and first order terms in the free upper offsets gives
\[
     \Big(\sum c_i d_i\Big)^2=\sum c_i d_i^2,\qquad
     \Big(x_0+\sum c_iX_i\Big)\sum c_i d_i=\sum c_i X_i d_i .
\]
The gap ensures all variables needed for the upper projection
are available. Lemma~\ref{ge:rigidity} gives either all counts
zero or a single count one, with $x_0=0$ in the latter case.
Then $x=\xi_v$ at the surviving class $v$. A surviving class
is impossible if we removed an extra site, since it would make
the residual horizontal sum the nonzero form $X_v+d_v$.

In either case let $Y_v=0$ if there is no surviving class.
We claim that
\begin{equation}\label{ar:smallheight}
                       y^2-Y_v^2-D=O(2^{j_0}n^{-10}) .
\end{equation}
In fact the lower class lengths are at most
$C2^{(j_0-100\log n)/2}$. Even squaring a first moment summed
over at most $n^2$ occurrences costs at most
$C n^4 2^{j_0-100\log n}\le C2^{j_0}n^{-10}$. The lower
cores have logarithmic size $o(j_0)$ uniformly, by their
block scales. The integers from \eqref{sc:tunersmall} and
\eqref{ar:r} also have logarithmic size $o(j_0)$.
The isolated class is included on its side of the gap. After
subtracting all matched terms, including the square of the
extra site if present, these are the only possible errors in
\eqref{ar:smallheight}.

A surviving upper class has index at least $j_0+100\log n$,
so $Y_v^2$ is divisible by $2^{\lfloor j_0\rfloor-2}$.
This also holds for $y^2$ and $D$ by the divisibility at $n$
and $j_0\le n/3$. Thus the left side of \eqref{ar:smallheight}
vanishes. With no surviving class we have $y^2=D$, forcing
$D=y=0$ because every permitted nonzero $|D|$ is a nonsquare.
If there is also no extra core site, the remaining horizontal
coordinate has size at most $\exp(2j_0)$ by the same lower
frequency estimates. This proves (ii).

\paragraph{Two outputs.}
For (iii) substitute $X=X_h,d=d_h$ and put
\[
        t=d-p,\qquad Q=(d-p)^2+2(g-p^2).
\]
Here $Q,t$ denote polynomials when parameters are being varied.
Writing $V$ for the difference of the first coordinates,
$V^2$ is twice their sum of squares minus the square of their
sum. As $Y_h=(r_1)_y+(r_2)_y$, expansion of
\eqref{ar:pair} gives
\begin{equation}\label{ar:V}
       V^2=X^2+2Xt+Q+4(r_1)_y(r_2)_y .
\end{equation}
All actual low inputs have size $2^{o(n)}$. A horizontal
class used as an axial input has index at most $4n/F$ by
the budget. Even for a strong core entry the budget implies
$j\le 5300 n F(j)/F(n)=O(n)$, so the logarithm of its
position is $O(n/F^2)$, using the scale at $j$ for
$j\ge\sqrt n$ and the size bound directly for $j<\sqrt n$.
For tuning entries use \eqref{sc:tunersmall}, and for $k_*$
use its cost. Even including the two integer errors, $|p|+|g|\le 2^{o(n)}$.
The bound $|V|\lesssim R_n$ now follows from \eqref{ar:pair}. Take
\[
       N'=\lfloor n/2\rfloor,\qquad
       T=2^{\min(\vv(X),\lfloor n/2-100n/F\rfloor)} .
\]
Then $T$ divides both heights and $X$, with
$\log_2 T\ge n/2-101n/F-O(1)$. Reduction of \eqref{ar:V} modulo
$T^2$ gives \eqref{ar:cong} with $N=N'$.

\smallskip
\noindent\emph{Restriction to lines.}
Here and in the rest of the proof of (iii) we use
$\alpha=F^{-9}$. The grid lengths in the effective upper
variables have logarithm at least $c n/F^5$. We will sometimes
vary just one or two prescribed free coordinates of a
projection, keeping the remaining offsets in a test fixed
whenever the projection permits it. For the row coordinates
we use ratios from a fixed finite set of rationals. An integral
direction giving this variation up to multiplication by a
nonzero integer of size $\exp(n^{o(1)})$ suffices. Such a
direction exists by solving with minors of independent columns.
The matrix of at most $U^5$ forms has polynomial size entries
with bounded denominators, so the relevant minors after clearing
denominators have absolute values at most
$\exp(O(U^5\log(nU)))=\exp(n^{o(1)})$. This argument also
bounds the components of the direction. For each core plane
we will only need bounded integer directions in its two parameters.

Decompose the product grid into lines in the chosen integral
direction, taking all cosets if it is nonprimitive. On each
line split the consecutive integer parameters into intervals
of length $L=\lfloor2^{\alpha N'}\rfloor$. The fraction lost
in the last incomplete intervals is at most
\[
                     \sum_i \frac{2L |w_i|}{M_i}
\]
for direction $w$ and grid sizes $M_i$. Indeed a point of a
last short piece is within $L|w_i|$ of the boundary in some
varying coordinate $i$. The fraction is exponentially small
in $n/F^5$. Parametrize each full interval from one endpoint.
The coefficients of $t,Q$ on it are integral and bounded by
$2^{o(n)}$ because all the actual low terms, offset forms and
directions have this size. Thus every use of
Lemma~\ref{ar:det} deletes a fraction at most
$2^{-\alpha^9 N'}$ in addition to the boundary loss.
Both bounds are summable after multiplication by
$\exp(n/F^{900})$.

We shall also require low valuations of certain nonzero
polynomials in upper parameters. Suppose such a polynomial
of degree one or two has a nonzero coefficient of size at most
$\exp(n^{o(1)})$ in its highest homogeneous part. Clear fixed
denominators first. We can impose the bound $\alpha^{20}n$ on
the valuation of its value. Indeed restrict the homogeneous part
to the one or two variables of that monomial and choose a
direction in $\{0,1,2\}^2$ where the valuation is at most
that of the given coefficient plus an absolute constant, by
interpolation on this fixed grid. The leading coefficient on
any line in this direction has valuation $n^{o(1)}$. Apply the
interpolation bound in the proof of Lemma~\ref{ar:det} on
the intervals just constructed with
$r=\lfloor\alpha^{20}n/4\rfloor$. This costs a further fraction
$O(2^{-c\alpha^{20}n})$, still summable with the count of
tests. The argument applies to offset or core parameters, with
other variables held fixed if the leading coefficient is
independent of them. We shall continue to use the ordinary
polynomial root bound as well.

\smallskip
\noindent\emph{An upper core with nonwhole count.}
Suppose an upper core has count $l$ which is not whole.
Hold the other parameters fixed and vary its affine plane
in \eqref{ar:coregrid}. The linear part of $p$ is nonzero
and, on the plane of directions, the quadratic part of $Q$ is
\[
                  Q_2(z)=2\sum l_i z_i^2-(l\cdot z)^2.
\]
Here $z$ on the right denotes the displacement in the plane.
As in the one-output test, the count lies within the budget
used in constructing that plane. The coefficients of $Q_2$ in
the two free parameters have polynomial size.

Suppose $Q_2\ne0$ and $Q$ is not proportional to $t^2$ as an
affine polynomial in the two parameters. Write $t_1$ for the
linear part of $t$, and now use $z$ for the two parameters.
Then
\[
              Q_2(w)t(z)^2-t_1(w)^2 Q(z)
\]
is a nonzero polynomial in $(w,z)$, since otherwise fixing
$w$ with $t_1(w)\ne0$ gives proportionality. By the finite
grid root bound we can take $w$ from a bounded integer grid
so that $Q_2(w)t_1(w)\ne0$ and this polynomial is nonzero
as a polynomial in $z$. Discard its zeros in the parameter
grid. A line where the restrictions are proportional consists
entirely of discarded points by comparison of the quadratic
coefficients along it. On any other line, if the restriction
of $Q$ has a double root then $t$ cannot vanish there,
since otherwise $Q$ would be proportional to $t^2$ on that
line. We can use Lemma~\ref{ar:det}(i), with
$\vv(a)=O(\log n)$.

If $Q_2\ne0$ and $Q$ is proportional to $t^2$, comparison
of the leading forms and the plane property give $l=a_0s+r e_i$,
with $r\ne0$ and ratio $2/r-1$. For integers $r\ne0,1,2$
this is negative, hence a rational nonsquare. Varying along
the first parameter of the plane gives $t$ a nonzero slope of
polynomial size by \eqref{ar:plane}. Lemma~\ref{ar:det}(iv)
excludes this possibility. The case $r=1$ gives $g=p^2$.
Here we impose $t\ne0$ by the nonzero linear part. The value
$r=2$ is incompatible with $Q_2\ne0$.
The remaining case is $l=a_0s+2e_i$, when the quadratic part
vanishes. Write $p=p_1+2f,g=g_1+2f^2$ with $f$ this individual
core entry. Then
\[
             Q=2(d^2+g_1)-(d+p_1)^2-4(d+p_1)f .
\]
If $d+p_1\ne0$, the first parameter of this core gives
a nonzero slope in $Q$ and we use Lemma~\ref{ar:det}(ii).
In the presence of a second nonwhole upper core we can impose
$d+p_1\ne0$ by variation of its first parameter. Otherwise
we can require a valuation bound on $2(d^2+g_1)$ as a
polynomial in the upper offsets. Its quadratic part is twice
the sum of $d^2$ and the squares from an integral combination
of rows. By Lemma~\ref{ge:rigidity} it could vanish identically
only if that combination of signed lists were $-[h]$. Every
row has zero signed sum of leading first coordinates, whereas
$-X_h\ne0$. Thus the quadratic part is nonzero. Its coefficients
after substitution of the independent offset forms have size
at most $\exp(n^{o(1)})$ by their polynomial bounds and the
number of marked forms. The preceding valuation argument gives
\[
                        \vv(2(d^2+g_1))\le\alpha^{20}n .
\]
In particular, if $d+p_1=0$, Lemma~\ref{ar:det}(iii) applies
on the line varying $f$, since the slope of $t$ is then
$-2$ times that of $f$. This excludes the case of a zero
quadratic part.

\smallskip
\noindent\emph{Whole upper cores.}
There is at most one whole core occurrence, counted with
multiplicity, at step $j\ge0.8n$. In fact each such occurrence
requires the weak position and costs at least
$(0.97\cdot0.8-o(1))n/F$, by \eqref{sc:cost} and the slow variation of $F$.
Two would exceed $1.06n/F$. The parameter sets for all rows
at smaller indices are disjoint from those of $h$ and of any
row through $h$.

If no upper row in the substitution contains $h$, vary $d$
alone. In case one substituted row is nearby, the last assertion
of Lemma~\ref{ge:rigidity} permits us to keep its two parameters
fixed. In the independent coordinates this uses the same
restriction to a line as above. When the nearby row has distant
support in the independent variables we need not change those
variables at all. In either case the direction can be supported
on the variables of $h$ and that row if needed. The discriminant
in $d$ of $(d-p)^2+2(g-p^2)$ is $-8(g-p^2)$. Thus we can use
Lemma~\ref{ar:det}(i) unless $g=p^2$. The leading coefficient
on the line is a nonzero square of logarithmic size $n^{o(1)}$,
well within the valuation bound. In the surviving case we
require $d\ne p$ by the same variation.

There remains a row containing $h$. Its multiplier
$\epsilon'$ is $1$ or $-1$. Denote the leading first
coordinates of its donors by $A,B$ and put $\rho=A/B$.
The three offsets of the row have two free coordinates
$r,z$, given by
\[
             w_1=r+z,\quad w_2=r-\rho z,\quad w_3=r,
        \qquad d=r+\kappa z,\quad \kappa\in\{1,-\rho,0\}.
\]
Substituting in \eqref{ge:pg} gives
\[
 p=\epsilon'(r+(1-\rho)z)+p_1,\qquad
 g=\epsilon'(r^2+2(1-\rho)rz+(1+\rho^2)z^2)+g_1 ,
\]
with $p_1,g_1$ independent of these two variables.
The last assertion follows since all other rows in the sum
have step below $0.8n$, and the targets have been enumerated.
Here $r$ is the head offset and $z$ the difference between
the first donor offset and the head offset. Thus we can
vary either $r$ or $z$ alone by the integral directions
described above, and we impose $z\ne0$ by a linear test.

For $\epsilon'=1$ and $p_1\ne0$, $Q$ is linear in $r$ with
slope $-4p_1$. This is case (ii) of the interval lemma.
If $p_1=0$, then
\[
       Q=\big((\kappa-1+\rho)^2+4\rho\big)z^2+2g_1 .
\]
The coefficient of $z^2$ is nonzero. For $\kappa=0$ it is
$(1+\rho)^2$, and $1+\rho\ne0$ since $A+B$ is the nonzero
leading first coordinate of the head. For the two assignments
in which $h$ is a donor the coefficients are $\rho(\rho+4)$
and $1+4\rho$. Both are nonsquares for our pairs. Indeed the
ratios up to reciprocals are $1,\pm3/2,\pm5$ by the diagonal
and middle positions. Before division by $B^2$ the two
quantities are as follows.
\[
\begin{array}{c|rrrrr}
 (A,B)&(1,1)&(3,2)&(-3,2)&(5,1)&(-5,1)\\ \hline
 A(A+4B)&5&33&-15&45&5\\
 B(B+4A)&5&28&-20&21&-19
\end{array}
\]
Interchanging the donors interchanges the two numerators,
and a common scaling multiplies them by a square. If $g_1\ne0$
the discriminant is nonzero and we use (i) on the line
varying $z$. If $g_1=0$ and $h$ is a donor,
$t=(\kappa-1+\rho)z$ has nonzero slope, and $Q/t^2$ is a
rational nonsquare, since we have only divided by another
square. Case (iv) applies. The surviving possibility is
$\kappa=0$ with $p_1=g_1=0$, exactly the stated head and
the two moments of its row.

For sign $-1$ we have
\[
 Q=4(\kappa-1+\rho)zr+2(\kappa^2-1-\rho^2)z^2
                       +2g_1-((\kappa-1+\rho)z+p_1)^2 .
\]
If $\kappa-1+\rho\ne0$, varying $r$ gives case (ii), since
$z\ne0$. The only exception is $\kappa=0$, $\rho=1$, for which
\[
                 Q=-4z^2+2g_1-p_1^2,\qquad t=2r-p_1 .
\]
Varying $z$ with the other variables fixed permits the bound
$\vv(Q)\le\alpha^{20}n$ by the valuation argument. We then
use case (iii) on the line varying $r$. All directions used
in the row have logarithmic sizes at most $n^{o(1)}$ and
the ratios come from a fixed finite set, so the required slope
and leading coefficient bounds in these applications hold
uniformly.

\smallskip
\noindent\emph{Recovery of the sites.}
When $g=p^2$, \eqref{ar:V} gives
$V^2\equiv(X+d-p)^2\bmod T^2$. We have $0<|d-p|\le2^{o(n)}$.
In particular $\vv(X+d-p)=\vv(d-p)=o(n)$. Of the two factors
$V\pm(X+d-p)$ one has valuation at most $1+\vv(d-p)$,
by taking their difference. The other is divisible by
$T^2/2^{1+\vv(d-p)}$, which is larger than either possible
absolute value. Thus $V=\pm(X+d-p)$, and the sum of first
coordinates gives the pair $\xi_h,p$. Equation \eqref{ar:V}
gives zero height product, hence heights $Y_h,0$ in either order.

For an exact row let $V_0$ be the first coordinate difference
of its donors. It satisfies the same congruence as $V$ since
the donor heights are divisible by $T$. The leading difference
is divisible by $2^{\lfloor n/2\rfloor-O(1)}$, while
$w_1-w_2=(1+\rho)z\ne0$ is an integer of size $2^{o(n)}$.
Thus $\vv(V_0)=\vv(w_1-w_2)=o(n)$. Factoring again gives
$V=\pm V_0$. The height product from \eqref{ar:V} and the
height sum fix the unordered pair of donor heights, proving (iii).

The sum of all the discarded probabilities is less than one
for $n_0$ large. We may work on finite products for successively
larger finite collections of tests and take a diagonal subsequence.
Each integer grid is finite, every target depends on only finitely
many earlier choices and every test involves finitely many grids.
The limiting choices therefore satisfy all the tests at once.
\end{proof}

\section{Choosing the frequencies and the sizes of the controls}
\label{sec:tuning}
The limiting horizontal actions are among the unknowns of the
problem. Some occupied horizontal sites will have the same order
of magnitude as a tuning list, with much larger actions than we
can give the list. In the packet construction of
\cite[Section~4]{SC} the motion present before a finite transfer
has only finitely many axial actions. Here we first fit the
nonlinear frequencies approximately on integer grids, uniformly
over an infinite set of possible occupied sites. We then have to
make the exact fit depend continuously on all the terminal actions.
This is the reason for using several copies of each harmonic.

\subsection{Axial coordinates and vacant frequencies}
We state the facts about the axial coordinates of
\cite[Section~3]{SC} which enter this choice. We give their
proofs in Appendix~\ref{app:axial}. Write $z$ for the nonlinear
Fourier variables on the line of height zero, $I_j=|z_j|^2$
for their actions and $W=\Psi(z)$ for the axial field.
The sign and normalization of the mass gauge are fixed by
\begin{equation}\label{tu:axial}
 \I W_t=-W_{xx}+(|W|^2-2M)W,\qquad M=\sum I_j,\qquad
 \I\dot z_j=(j^2+\chi_j(I))z_j .
\end{equation}
On a fixed small $\ell^1(\Z)$ ball $\Psi$ is real analytic
and canonical, preserves mass and is tangent to the Fourier
series map. Here canonical refers to preservation of the
exterior derivative of the one-form
$\frac{\I}{2}\int(\bar W\,dW-W\,d\bar W)$, expressed on the
sequence side by the corresponding sum. A monomial of
multiplicities $\beta_i$ and degree $d$ has
$d!/\prod_i\beta_i!$ distinct orderings, counting a coordinate
and its conjugate separately. Its \emph{ordered coefficient}
is the ordinary coefficient divided by this number. Thus it
is the coefficient of the symmetric multilinear form. We
can also order within each sign separately, with a difference
in normalization bounded by $2^d$.

The ordered coefficients of $\Psi,\Psi^{-1}$ and of the
shifts as functions of the actions are bounded by $C^d$ at
degree $d$. Each field monomial preserves momentum and charge.
On a small complex $\ell^1$ ball of actions we have
\begin{equation}\label{tu:tw}
 \chi_j(0)=0,\qquad
 |\partial_{I_k}\chi_j(I)+\one_{j=k}|
   \le C\|I\|_\infty (1+|j-k|)^{-2}.
\end{equation}
For a vacant site $a$, meaning $I_a=0$, there is also the
diagonal estimate
\begin{equation}\label{tu:vac}
 |\partial_{I_a}\chi_a(I)+1|\le C(1+D)^{-2}
 \quad\text{if}\quad \dist(a,\supp I)\ge D .
\end{equation}
For nonnegative actions with $\sum\langle j\rangle^2 I_j$
bounded, \eqref{tu:tw} gives $|\chi_j(I)|\le C/\langle j\rangle^2$.
Indeed, integrate along the segment from zero to $I$. For
$|k|<|j|/2$ use the inverse square in the kernel, and on the
complement use $\sum_{|k|\ge |j|/2}I_k\le C/\langle j\rangle^2$.

Here and throughout the construction, the coordinate at zero has
a fixed small radius $\epsilon_0>0$. The given terminal actions
at the classes $\mathsf H,\mathsf P,\mathsf Q$ are nonnegative,
with radii at most $C\delta_j A_j$ for the private classes
of step $j$ and for $\mathsf H_j$.
All constants in these bounds are fixed. Take the three
positive parameters $\epsilon_0,\epsilon_*,\epsilon$ sufficiently
small and then the starting index sufficiently large. Bounds on
the starting index may depend on the three parameters. Thus the sum of the
absolute first moments of these radii and those in
Section~\ref{sec:scales} is small, uniformly on the terminal
set. In fact $h_j\delta_j/\sqrt{h_j}$ is summable and the core and
tuning bounds absorb every fixed power of their respective
positions. In particular the actions have a uniformly bounded second
moment since $\sum (\langle j\rangle\sqrt{I_j})^2\le
(\sum\langle j\rangle\sqrt{I_j})^2$.

Suppose $Q$ tends to infinity and $\mathfrak I$ is a compact
real interval away from zero. Assume all the occupied ratios
$j/Q$ lie at a fixed positive distance from $\mathfrak I$.
For $v\in\mathfrak I$ with $Qv$ integral the values
$Q^2\chi_{Qv}$ admit a holomorphic interpolation $\Phi(v)$ on
a complex neighborhood of $\mathfrak I$, real on the real axis, with
\begin{equation}\label{tu:interpolation}
 \Phi(v)=\kappa v^{-2}+O(Q^{-1/4}),\qquad
                -C\le\kappa\le-c<0 .
\end{equation}
Constants here can depend on the interval, its separation and
the fixed small amplitudes. The estimate holds in any fixed
$C^p$ norm on a smaller neighborhood and the interpolation
is continuous in the actions.

To prove this, first keep only the occupied labels $|j|\le
Q^{1/4}$. For this list the expansion at a vacant site in
Appendix~\ref{app:axial} gives, uniformly in $v$,
\[
 \chi_{Qv}=\kappa/(Qv)^2+O(Q^{-9/4}),\qquad
 \kappa=-\tfrac12\sum I_j^2+
                   O\left(\|I\|_\infty\sum I_j^2\right).
\]
The sums here are on the truncated list. We use the remainder
$O((Q^{1/4}/Q)^3)$ of the expansion. The magnitude of $\kappa$
is bounded below since $I_0=\epsilon_0^2>0$.

For the omitted terms use the tree expansion of the action
Hamiltonian in the proof of \eqref{tu:tw} in
Appendix~\ref{app:axial}. The queried site occurs once, as a
marked leaf. Each edge joining unequal labels contributes at
least two inverse differences. In particular there is an edge
from the marked leaf to an occupied label. On a smaller complex
neighborhood of $\mathfrak I$ this edge costs at most
$C Q^{-2}$. All other inverse differences have modulus at most
one, by separation for edges incident with the marked leaf
and by integrality on the other edges. The sum of absolute
numerical coefficients grows at most exponentially with the
degree. An omitted term has at least one unmarked leaf of label
larger than $Q^{1/4}$ in absolute value. Summation there gives
\[
                   \sum_{|j|>Q^{1/4}} I_j\le C Q^{-1/2}.
\]
The choices of marked leaves are absorbed on the small ball.
Uniform absolute convergence now proves the claimed extension,
with the omitted terms contributing $O(Q^{-1/2})$ to $\Phi$.
It gives continuity by approximation with finite lists, since
the tails just estimated are uniform. Cauchy's formula gives
the derivative bounds. For real actions the rational expressions at
real arguments have real coefficients.

\subsection{The positions of the tuning sites}
For an even list with equally many signs $+$ and $-$,
denoted by $t_i$, let
\begin{equation}\label{tu:W}
 \mathcal J(v)=
       \sum_{\substack{A\sqcup B=\{1,\ldots,d\}\\ \sum_{i\in A}t_i=1}}
             \mathcal W_+(v_A)\mathcal W_-(v_B).
\end{equation}
Here $\mathcal W_+$ is \eqref{ar:W}, and $\mathcal W_-$ uses the
reversed signs. For a single entry its value is one. This will
be the leading coefficient from $|W|^2$.
For the leading term in \eqref{tu:interpolation} to cancel we
shall place the scaled positions near the hypersurface
\[
                       \sum_i t_i v_i^{-2}=0 .
\]
For every even length there is a compact patch of this
hypersurface with nonempty relative interior where all entries
are distinct and nonzero and both $\mathcal J(v)$ and
$\sum_i t_i v_i$ are nonzero. Start with $(1,-1)$ of signs
$(+,-)$, where these functions have values $1$ and $2$.
Insert a pair $x+u,x$ of opposite signs, adjusting one old
coordinate to keep the inverse square sum zero. This is
possible by the implicit function theorem since its partial
derivative is nonzero. A residue at $u=0$ in \eqref{tu:W}
requires both new entries in the same factor. Removing them
leaves a partition of the old list. In the negative factor
both $u$ and the signs are reversed. The residue calculation
of Section~\ref{sec:arithmetic}, applied in turn to the two
factors, therefore gives their total contribution
\[
                 \mathcal J_{\rm old}\sum_i\frac{t_i}{x-v_i}
\]
after summing over old partitions. Choose $x$ off the poles
and zeros of the rational function and then take $u$ sufficiently
small and nonzero. The signed first moment tends to the old one.
This proves the assertion by induction.

We can place the core and tuning patches in disjoint sets of ratios
even up to powers of two, with fixed relative separation from
all leading horizontal positions. Here is one simultaneous choice
for the tuning patches at increasing lengths. First choose two
small intervals about $c,-c$ disjoint from the indicated orbits
of both the fixed leading positions and the closed core patch,
and a third about another positive number off them. Start by
dilating the two-point example and take all subsequent insertion
points in the third interval, taking the adjustments small enough
to stay in these intervals. Use closed subintervals with positive
margins. Within one patch the strict lower bounds on separations
between entries, on absolute values of the two functions and on
the derivatives below may depend on the length. Across patches
the common bounds on sizes and separation from fixed orbits suffice.

We now specify the length. With $B=B_N$ take
\[
       K=2B+10,\qquad \theta=\frac1{32(K+1)},\qquad
       \gamma=\theta 2^{-K-5}.
\]
Take $d=d(B)=4k$ with $k\ge4$ and $k\gamma>K+3$. Split the entries
into $k$ quadruples with signs $+,-,+,-$. Write their four positions
as $(v_1,v_2,v_3,v_4)$ locally. With $a=v_1-v_2$ and $b=v_3-v_4$
the displacement along $u=(b,b,-a,-a)$ preserves both signed moments.
Indeed the signed sums of the components of $u$ and of their
squares vanish. The signed sum of the products $v_j u_j$ is
$ba-ab=0$. Here $\gamma$ is local to the choice of the grid
and its estimates. For every quadruple we may assume that all
derivatives of orders $1,\ldots,K+2$ of
\[
                    x\longmapsto\sum_{j=1}^4
                                t_j(v_j+xu_j)^{-2}
\]
are nonzero at $x=0$. The four entries can be varied in an open
set by adjusting a coordinate outside the quadruple. Each
derivative of order $m$ is a nonzero rational function, since
its term from the first entry is
$(-1)^m(m+1)! b^m v_1^{-m-2}$ and the other terms are regular
at $v_1=0$ for generic remaining entries with $b\ne0$.
Excluding the finitely many zero sets and shrinking the patch
gives the assertion.

\subsection{The integer targets}
After the fixed labels of indices $<N/4$ have been chosen,
choose one center on the patch for every copy $i$ in block $N$.
We need the following exclusion for the resulting integer lists.
A tuning block is called uncancelled in a signed sum when the
net count at some tuning label of that block is nonzero.
\begin{equation}\label{tu:moment}
\begin{gathered}
 \text{A zero horizontal sum of cost at most } N F(N)^{10}
 \text{ with highest uncancelled tuning block }N\\
 \text{is impossible if all fixed nonzero labels in the sum
 have indices }<N/4 .
\end{gathered}
\end{equation}
We include $k_*$ with its assigned index. In addition we shall
separate the centers of individual entries in different copies.

Choose the centers independently with normalized Lebesgue
measure in a closed coordinate box in the interior of the patch.
For a unit real vector $c$ and any $b_0\in\R$ we have
\[
              \mathbb P\{|c\cdot v-b_0|\le h\}\le C_B\sqrt h
                           \qquad(0<h<1).
\]
Indeed if the differential in local coordinates vanishes,
$c$ is normal to the hypersurface. At such a point its second
differential on the hypersurface is a nonzero multiple of the
restriction of $\diag(t_i v_i^{-4})$ to the tangent space.
This follows by differentiating the defining equation twice.
The restriction has rank at least $d-2$ since the ambient
diagonal matrix is invertible. By compactness in the box and
the unit sphere one obtains a finite cover by smaller boxes
and sets of directions $c$, on each of which a directional
derivative of order one or two is bounded away from zero.
For order one, monotonicity gives length $O_B(h)$ on each
line. For order two the first derivative is monotone. The
part where it has absolute value at most $\sqrt h$ has length
$O_B(\sqrt h)$, and on either remaining part the order one
bound with lower derivative $\sqrt h$ gives the same length
estimate. Integration over the other coordinates proves the
probability bound.

Put $\omega_N=\exp(-N^{1-\eta_0/2})$, with $\eta_0$ as in
\eqref{sc:entropy}. Require all the nontrivial linear combinations
of the centers in block $N$ in \eqref{tu:moment}, after adding
the fixed sum divided by $Q_N$, to be larger in absolute value
than $\omega_N^{1/3}$. One may condition on all but a single copy
with nonzero coefficient vector and use the sublevel bound there.
The count \eqref{sc:entropy} permits these simultaneous choices,
including separation of different copies by $\omega_N^{1/3}$.
Indeed the probability of one failure is at most
$C_B\omega_N^{1/6}$ by dividing by the Euclidean norm of a
nonzero integral vector, which is at least one. The logarithm
of the number of tests is $O(N^{1-\eta_0})$, including the
polynomially many pairs of entries. For \eqref{tu:moment}
we initially leave out all terms from smaller tuning blocks.
Their total contribution in these units is
$O(N^2 Q_{N/2}/Q_N)$, negligible compared with
$\omega_N^{1/3}$ since $\log Q_{N/2}\le0.6\log Q_N$ and
$\log Q_N=N^{1-o(1)}$. Likewise a simultaneous perturbation
of the center entries by $O_B(\omega_N)$ costs at most
$C_B N^2\omega_N$. Thus the exclusion and at least half the
separation persist after these perturbations.

Write $Q=Q_N$. Round every center entry to a multiple of $1/J$,
where $J$ is the smallest power of two at least $\omega_N^{-2}$.
Then $J$ divides $Q$ for large $N$, and the rounded entries
$v_j^0$ change by $o(\omega_N)$. Compute the direction $u$ above
using the rounded entries within each quadruple. For that quadruple
use the grid of positions
\begin{equation}\label{tu:grid}
        Q(v_j^0+\Delta m u_j),\qquad
        \Delta=J/Q,\qquad m\in\Z,\quad |m|\le\omega_N/\Delta .
\end{equation}
They are integers because $J u_j$ is integral. The signed sum
of the direction, of its squares, and of its products with the
rounded entries all vanish. Thus each choice of one $m$ per
quadruple has the same first two moments $p_i',g_i'$. These
are exactly the targets used in \eqref{ar:coregrid}. They have
the prescribed sizes and parity. Since this rule depends only on
the earlier labels specified in \eqref{tu:moment}, the order of
construction in Proposition~\ref{ar:testsprop} is valid.
The open sets used above are a fixed relative distance from the
leading first coordinates and the scaled cores, even allowing
dilations by powers of two. Since the class offsets are of
smaller order, the tuning positions are separated from both
families by a fixed fraction of the larger size. Different
tuning blocks are separated by their scales. Within a block
the separation of different copies is at least
$Q_N\omega_N^{1/3}/2$, and within one copy the lower bound is
$c_B Q_N$. These observations complete the verification of
Proposition~\ref{ar:testsprop}(i).

\subsection{Approximation of a signed shift on the grids}
Use for the moment the background with all the given horizontal
actions, the coordinates at $0,k_*$, and the already chosen core
and tuning actions at blocks $<N$. The ratio intervals of the
tuning patch satisfy the separation assumption for
\eqref{tu:interpolation}. We claim that on each grid there are
choices with
\begin{equation}\label{tu:near}
                \left|\sum_a t_a\chi_{q_{i,a}}\right|
                                      \le Q^{-2B-4}
\end{equation}
at this background. The assertion is uniform in these backgrounds.
We adapt the differencing argument for the packets in
\cite[Section~4]{SC}. All estimates in this argument can first
be made for fixed $B$, in the order of choices of
Section~\ref{sec:scales}. For $\Phi$ as in
\eqref{tu:interpolation} and a quadruple $g$ put
\[
           F_g(x)=\sum_{j\in g}t_j\Phi(v_j^0+xu_j),
                          \qquad |x|\le w=\omega_N .
\]
The nonzero derivatives specified on the patch and
\eqref{tu:interpolation} give upper and strictly positive lower
bounds for the absolute values of $F_g^{(m)}$, $1\le m\le K+2$.
The same $\kappa$ occurs in all these formulas since the
background truncated to $|j|\le Q^{1/4}$ is common to them.
The initial cancellation of the inverse squares and the
rounding error $O(1/J)$ imply
\[
                       \sum_g F_g(0)=O_B(w^2+Q^{-1/4})=o_B(w).
\]
Here $w^{-1},J=Q^{o(1)}$ by the choice of $\omega_N$.

Choose the $m$'s in \eqref{tu:grid} independently with the
uniform distribution, and write $\mathrm e(x)=\exp(2\pi\I x)$.
We first show that
\begin{equation}\label{tu:exp}
 \big|\mathbb E\,\mathrm e(\xi F_g(\Delta m))\big|
        \le Q^{-\gamma}
            \qquad(Q^{1/4}\le|\xi|\le Q^K).
\end{equation}
Let $j=\lfloor\log_Q|\xi|\rfloor$, $H=\lfloor Q^\theta\rfloor$.
For a sequence of modulus one on an interval of $L$ consecutive
integers, extended by zero, sum its $H$ translates. Their sum
is supported on at most $L+H$ integers and has total sum
$H\sum_m b_m$. Applying Cauchy--Schwarz and expanding the square
of the sum of translates gives, for $H\le L$,
\[
   |L^{-1}\sum b_m|^2
      \le 2/H+(4/H)\sum_{h=1}^{H-1}
                  |L^{-1}\sum_m b_{m+h}\bar b_m|.
\]
Lags $h<Q^{\theta/2}$ cost $O(Q^{-\theta/2})$ on the right.
For the others use the maximum absolute normalized correlation
on the intersection intervals. Normalizing by the intersection
length can only increase the bound. Apply this procedure $j$
times to the phase $\xi F_g(\Delta m)$. The remaining intervals
have length $Q^{1+o(1)}$, since the initial length is
$2\lfloor w/\Delta\rfloor+1$ and the loss at most $KH$.

For every choice of surviving lags the second derivative in
$m$ of the resulting phase has fixed sign and modulus comparable,
with constants depending on $B$, to
\[
             \lambda=|\xi|\Delta^{j+2}\prod_{\alpha=1}^j h_\alpha .
\]
Indeed the $j$th difference of a function with increments
$\Delta h_\alpha$ is the integral of its $j$th derivative over
the corresponding product of intervals, evaluated at the sum
of the integration variables and the base point. Differentiating
twice more in $m$ gives the extra factor $\Delta^2$ and uses
$F_g^{(j+2)}$. This also covers $j=0$ with the empty product.
For all large $N$,
\[
                       Q^{-2+\theta/3}\le\lambda\le Q^{-7/8}.
\]
For $j=0$ use $|\xi|\ge Q^{1/4}$ in the lower bound. Otherwise
$|\xi|\ge Q^j$ and the lags are at least $Q^{\theta/2}$.
For the upper bound we have $|\xi|\le Q^{j+1}$,
$\prod h_\alpha\le Q^{K\theta}$, $K\theta<1/32$ and
$J^{K+2}=Q^{o(1)}$ for each fixed $B$.

For completeness, write $\phi$ for the final phase. The
increments $\phi(m+1)-\phi(m)$ are monotone with gaps comparable
to $\lambda$ by integration of the second derivative. They
meet at most $C_B(1+L\lambda)$ unit intervals. In each, at most
$C_B(1+\lambda^{-1/2})$ increments are within $\sqrt\lambda$
of an integer. On the remaining part write
\[
        \mathrm e(\phi(m))=
        \frac{\mathrm e(\phi(m+1))-\mathrm e(\phi(m))}
             {\mathrm e(\phi(m+1)-\phi(m))-1}.
\]
The reciprocal of the denominator has supremum and total
variation $O(\lambda^{-1/2})$, the latter by integration of
$C\dist(x,\Z)^{-2}$ on the trimmed unit interval. Summation
by parts and the bound for the removed increments therefore
give a normalized estimate
\[
                C_B\left(\sqrt\lambda+(L\sqrt\lambda)^{-1}\right)
                                      \le Q^{-\theta/6+o(1)} .
\]
Undoing at most $K$ squarings, with the discarded lags at
each stage, proves \eqref{tu:exp}, since
$\gamma=\theta\,2^{-K-5}$.

We now average $h^{-1}\varphi(x/h)$ at
$x=\sum_g F_g(\Delta m_g)$, with $h=Q^{-2B-5}$ and
$\varphi\in C_c^\infty((-1,1))$ nonnegative of integral one.
By Fourier inversion and independence this average equals
\[
       \int_{\R}\widehat\varphi(h\xi)
               \prod_g\mathbb E\,\mathrm e(\xi F_g(\Delta m_g))
                  \,d\xi ,
\]
where the Fourier transform uses $\mathrm e(-x\xi)$.
For $|\xi|>Q^K$ rapid decay gives $o_B(1)$ since $hQ^K=Q^5$.
For $Q^{1/4}\le|\xi|\le Q^K$ the integral is
$O(Q^{K-k\gamma})=o(1)$. On the remaining interval replace
each discrete average by the uniform integral over $[-w,w]$.
The first derivative bound gives error
$O_B(\Delta/w+|\xi|\Delta)$ per factor, allowing for both
endpoints. The integrated error is
$O_B(Q^{1/4}\Delta/w+Q^{1/2}\Delta)=o_B(1)$.

The omitted frequencies for the continuous average also cost
$o_B(1)$. In fact integration by parts using the first two
derivative bounds gives $C_B/(w|\xi|)$ per factor, and $k\ge4$.
The continuous average is at least $c_B/w$. Restrict all but
one variable to a fixed sufficiently small fraction of $[-w,w]$
around zero. With $\sum_g F_g(0)=o_B(w)$, the last monotone
function covers the whole interval needed for the sum to
traverse $[-h,h]$. Its derivative is bounded above and away
from zero, and change of variables in this last integral gives
the claimed lower bound. Thus the discrete average is positive.
At some grid point $|\sum_g F_g(\Delta m_g)|<h$. Dividing
by $Q^2$ proves \eqref{tu:near} with room to spare.

\subsection{Continuous choice and exact fitting}\label{tu:continuous}
Let $f^p_e$ denote the trigonometric polynomial for row $e$ of Section~\ref{sec:motion}
including the controls, with the convention
$f_e^p(s)=\sum_l \widehat f_{e,l}\exp(2\pi\I l s/8)$. We use
arbitrary controls of modulus at most one. For a copy $i$ of
$(e,l)$ write $c_a=k_{i,a}/P_N$ and $v_a=q_{i,a}/Q_N$,
and define the real coefficient
\begin{equation}\label{tu:constant}
 K_i=2P_N^{-d_0} Q_N^{-(d(B_N)-1)}
       \left(-\mathcal W(c)\sum_a s_a/c_a\right)
                    \frac{\mathcal J(v)}{p'_i/Q_N}.
\end{equation}
The factors in parentheses and the last quotient have nonzero
lower bounds in absolute value for fixed $B_N$. Define
\[
 \mathfrak k_{e,l}=\frac{\sqrt{\nu_a\nu_b\nu_c}}{2T_n A_n}
                                     \widehat f_{e,l},
             \qquad \zeta_{n,l}=\frac{2\pi l}{8T_n}.
\]
In this formula $a,b,c$ are the donors and head of the row. Write
$r_n=\exp(-n/(1000F(n)))$. The terminal complex amplitudes will
be in a rotating frame. Take $r_n$ on every strong core label,
including inactive copies. All tuning amplitudes will be real and
nonnegative. Denote the weak core amplitude by $b_i$. Use real
positive values for the fixed amplitudes at $0,k_*$.
The size of $b_i$ will fix the contribution of this copy to the
Fourier coefficient, and its argument will fix the phase. The
real number $K_i$ will be obtained from the transformed
Hamiltonian in Section~\ref{sec:coefficients}.
\begin{proposition}\label{tu:fit}
For any of the specified terminal class actions and controls there
are numbers $\lambda_i\ge0$ with $\sum_{i\text{ for }(e,l)}
\lambda_i=1$, choices on the grids, and terminal amplitudes
obeying the bounds of Section~\ref{sec:scales}, such that
\begin{align}
       \bar b_i&=\frac{\I\lambda_i\mathfrak k_{e,l}}
               {K_i r_n^{d_0-1} S_N^{d(B_N)}},
                       \label{tu:weak}\\
 \sum_a s_a\chi_{k_{i,a}}+\sum_a t_a\chi_{q_{i,a}}+
              \one_{\nu_c=1}\chi_{\xi_c}
       &=\zeta_{n,l}\qquad(\lambda_i>0) .
                       \label{tu:direct}
\end{align}
The shifts are evaluated at the resulting terminal actions of
the full axial list, all unassigned entries being zero. If
$\lambda_i>0$ each tuning radius is $S_N(1+O(Q_N^{-1/2}))$.
The $\lambda_i$ depend continuously on the class actions and
controls in their product topologies. The terminal amplitudes
on the axial labels other than classes, regarded as a sequence
on $\Z$ extended by zero on unused sites, depend continuously
on the same data in every fixed $\A^p$, $p\ge0$.
\end{proposition}

\begin{proof}
\emph{Continuous choice of amplitudes.}
Process the blocks in increasing order, starting at $N(n_0)$.
When introducing block $N$ use the background of \eqref{tu:near},
with the current action corrections on earlier blocks as described
below. The given horizontal class actions are all included, even
those at arbitrarily large indices. A choice of a grid point
need not itself vary continuously. We make sure that an integer
choice is changed only when all the amplitudes at the changing
sites vanish.

Encode $\Phi$ by its Taylor coefficients on a fixed finite cover
of the ratio intervals by real-centered discs contained with
their doubled radii in the interpolation domain. Truncating
with $O_B(1+\log Q)$ terms per disc gives uniform error
$\le Q^{-2B-8}$ on the smaller discs. Use real coefficients
in the scaled disc variables and a common cube containing their
possible vectors. Their number $m$ is at most $N^2$ for large $N$.
Subdivide the cube into sufficiently small cubes, then use the
barycentric subdivision of the resulting cubical complex. Vertices
correspond to faces of the original cubes of all dimensions,
including the cubes. They are colored by dimension, so that
vertices in one simplex have different colors. Choose the mesh
small enough that the values of $\Phi$ from any two admissible
points in one open vertex star differ by at most $Q^{-2B-6}$
on the intervals. This uses only the estimate on the truncation
and a finite-dimensional linear map. In fact the number of discs
is bounded independently of $N$ since the three ratio intervals
have uniform separation from occupied labels. The Taylor bound
follows by a geometric series on discs of half the radius.
There are $m+1$ colors, so we can assign each one to a separate
copy for each $(e,l)$. In each open vertex star meeting the
admissible set, fix one admissible background and choose
independently for each assigned copy one grid point satisfying
\eqref{tu:near} for this background. Use these integers
throughout that star. Open stars of the same color are disjoint
since all vertices of a simplex have different colors.
Vertices whose stars miss the admissible set need no choices.

For every vertex let $\alpha$ be its barycentric coordinate,
extended by zero off its open star. Put $\vartheta=1/(2(m+1))$.
For an assigned copy set
\[
             \lambda_i=\frac{(\alpha-\vartheta)_+}
                          {\sum_{\text{vertices}}(\alpha-\vartheta)_+},
\]
using the vertex of its color with $\alpha>0$ if one exists.
The denominator is at least $1/2$, since at most $m+1$
barycentric coordinates are nonzero and they sum to one.
Use continuous piecewise linear cutoffs $\kappa_i,\sigma_i$
of this same coordinate, taking values in $[0,1]$, with
\[
 \begin{array}{lll}
 \kappa_i=1&\text{for }\alpha\ge\vartheta,&
 \kappa_i=0\quad\text{for }\alpha\le\vartheta/2,\\
 \sigma_i=1&\text{for }\alpha\ge\vartheta/2,&
 \sigma_i=0\quad\text{for }\alpha\le\vartheta/4 .
 \end{array}
\]
Where there is no such vertex and on any unused copies take all
three quantities zero and choose an arbitrary default grid point.
If $\kappa_i>0$ the bound in \eqref{tu:near} holds on the
current background with right side $Q^{-2B-3}$. Indeed the
change in the sum is at most $d Q^{-2}Q^{-2B-6}$ by the mesh
condition.

Use \eqref{tu:weak} and put action $\sigma_i S_N^2$ on each
tuning label in the copy, allowing an additive correction $y_i$
on one specified positive label. Equation \eqref{mo:units} gives
$(T_n A_n)^{-1}\le C_\epsilon\sqrt{h_n}\,g_n$. The Fourier
coefficients of the chosen profiles are polynomially bounded
in $n$. Substitution into \eqref{tu:constant} and \eqref{tu:weak} yields
\[
  \log |b_i|\le -(1-12/1000)n/F(n)
       +d_0\log P_N+(B_N+1)d(B_N)\log Q_N+O_B(1+\log n).
\]
Here and below a zero amplitude satisfies any upper logarithmic
bound. The positive terms are $o(n/F(n))$ by
\eqref{sc:scales} and the choices of $B_N,C_N$. Hence the bound
is at most $-0.98n/F(n)$ as required.

\smallskip
\noindent\emph{Fitting the shifts.}
When adding a block we solve for all corrections on the blocks
included so far, keeping all the previous choices of grids,
weights and cutoffs as functions of the original data. The
equations are
\begin{equation}\label{tu:correction}
 y_i=\kappa_i(y_i+D_i),\qquad
 D_i=\sum s_a\chi_{k_{i,a}}+\sum t_a\chi_{q_{i,a}}+
                  \one_{\nu_c=1}\chi_{\xi_c}-\zeta_{n,l}.
\end{equation}
The shifts in $D_i$ are evaluated at the current actions,
including the corrections. If $\lambda_i>0$ then $\kappa_i=1$,
so the fixed point condition imposes $D_i=0$.

For fixed data the right hand side is a contraction with
constant at most $1/2$ in the unweighted maximum norm, on
the neighborhoods described below. Indeed the principal
derivative at the positive tuning label is $-1$, canceling
the derivative of the first term in parentheses. The remaining
diagonal error there is small by \eqref{tu:tw}. To bound the
other terms in a row for a copy in block $N'$, sum over the
distinct sites where the actions are varied. For a tuning
site all other tuning sites are at distance at least
$Q_{N'}^{9/10}$, by the separations within and across blocks.
For a core label and for a horizontal head of step $j$ the
distances to tuning sites are at least a constant times
$P_{N'}$ and $R_j$, respectively. For each of these lower
bounds $D$ the sum of $(1+|a-b|)^{-2}$ over distinct integers
$b$ with $|a-b|\ge D$ is $O(1/D)$. Hence, writing $I$ for
the current actions, the absolute row sum of the derivative
is bounded by
\[
       C\|I\|_\infty\left(1+d(B_{N'})Q_{N'}^{-9/10}
                                    +d_0 P_{N'}^{-1}+R_j^{-1}\right).
\]
The factor $d(B_{N'})$ is absorbed by the distance bound.
This is less than $1/2$ by the smallness of the actions.
We can restrict to $y_i=0$ wherever $\kappa_i=0$.

Start the iteration from the preceding solution extended by
zeros on the new block. We claim that its discrepancy in
\eqref{tu:correction} is at most $S_N^2 Q_N^{-1}$. We check
the two sets of equations separately.
\begin{itemize}
\item For old equations, every new tuning action is at distance
at least $c Q_N$ from all sites in the equation by the ratio
and scale separations. Their total mass is $O(N^{21} S_N^2)$.
By \eqref{tu:tw} their contribution to the change in an old
equation is at most
$C(1+d(B_{N'}))N^{21}S_N^2 Q_N^{-2}$, for $N'<N$.
The total new core action is at most
$C N^{21}\exp(-cN/F(N))$, which is $o(S_N^2 Q_N^{-2})$ even
with the polynomial factors, since $C_N\ge B_N^{100}$ and
$B_N\ge U(2N)^{10000}$. These bounds are uniform over the
previous equations.
\item In a new equation with $\kappa_i>0$ use the approximation
on its open star, with bound $Q_N^{-2B_N-3}$. At the new core
sites and at a possible horizontal head we can bound the shifts
themselves by the second moment bound. Together with the target
$\zeta_{n,l}$ this costs
\[
                  O(P_N^{-2}+R_n^{-1}n^{10})
                                      =o(S_N^2 Q_N^{-2}).
\]
At the new tuning sites the principal changes
$-\sigma_i S_N^2$ cancel in the signed sum. For each tuning
site the off-diagonal linear terms from the new tuning actions
cost $O(N^{21} S_N^2 Q_N^{-1.8})$ by \eqref{tu:tw}. The
initial site is vacant at distance at least $cQ_N$ from the
occupied background, so the error in the diagonal derivative
is $O(Q_N^{-2})$ by \eqref{tu:vac}. The terms linear in new
core actions cost at most a constant times their total mass.
The quadratic Taylor remainder is
$O((N^{21} S_N^2)^2)$ by the ordered coefficient bounds, since
the new core actions are even smaller in absolute sum.
Multiplying by the number of letters $d(B_N)=N^{o(1)}$ still
gives the claimed discrepancy.
\end{itemize}

The iteration therefore stays within maximum distance
$2 S_N^2 Q_N^{-1}$ of the starting point. Whenever $\kappa_i>0$
one has $\sigma_i=1$. The sum of all subsequent changes starting
at block $N$ is bounded by
\[
                   \sum_{N'\ge N}2S_{N'}^2Q_{N'}^{-1}
                                 \le 3S_N^2 Q_N^{-1},
\]
where the sum runs over dyadic blocks and we used the increasing
$B_N$ and the separation of the $Q_N$. Thus at every stage all
corrections are made inside positive actions. The radii remain
at most $2S_N$ on the corresponding block, and the absolute
action ball stays small, verifying the neighborhoods for the
contraction. For an active copy the change relative to $S_N^2$
is $O(Q_N^{-1})$, giving in particular the stated radius
estimate.

For a finite number of blocks the construction is continuous
by induction and uniform convergence of the contraction
iterations. The background depends continuously on the input
class actions because of their uniform summable tails. On a
boundary where a grid choice changes, the corresponding weak
amplitude, all its tuning amplitudes and its correction vanish
already before reaching the boundary. Its equation is then
inactive. The strong core positions never change. Thus there
is continuity as sequences on the integer lattice. Finally the
sum above gives uniform convergence for every correction.
For every fixed $p$ the nonclass amplitudes have uniformly
summable absolute moments of order $p$ by their size bounds.
Finite truncation and then passage to the limit give the
claimed continuity and allow us to pass to the limit in
\eqref{tu:correction}, obtaining \eqref{tu:direct}.
\end{proof}

\section{One change of variables for all scales}\label{sec:canonical}
We return to the equation on the lattice
$\Lambda=\Z\times 2^{n_0/2}\Z$. There are two estimates to
obtain from a change of variables. The transverse linearization
needs decay in the horizontal frequency, with twice as much
decay on its ordinary diagonal. Also we need to exclude
large kinetic differences to accuracy increasing with the
divisibility of the heights. We use the spatial transformation
of \cite[Section~5]{SC} for the former. For the latter we
construct a single analytic map which performs arbitrarily
many successive divisions as the minimum grade increases.

\subsection{Coefficient and matrix estimates}
Use $z$ on the horizontal axis and $w$ for all remaining Fourier
coefficients. We recall the series norms of \cite{SC}, with
$\langle k\rangle=1+|k|$ as in Section~\ref{sec:intro}.
For a Hamiltonian $B$ of momentum zero, order coefficients
separately within the four species $z,\bar z,w,\bar w$.
Thus at multidegree $\nu=(\nu_1,\ldots,\nu_4)$ we divide the
ordinary coefficients by the product of the ordering counts
within these species. Denote the supremum of the absolute
values over the indices by $c_\nu(B)$. Set
\[
                          |B|_r=\sum_\nu c_\nu(B)r^{|\nu|_1}.
\]
For a map preserving momentum take the supremum also over the
output. Changing from joint to separate symmetrization costs
at most $4^d$ at degree $d$. A projection which retains or
deletes complete monomials has norm at most one.

Momentum determines the output of a map once all the inputs
are fixed. Thus these series bound the absolute sums of the
outputs on $\A$ balls. If we mark two positions of a Hamiltonian
as the endpoints of a matrix, fixing either endpoint and all
the other inputs determines the second endpoint. This gives
both row and column sum bounds for the evaluated matrix. At
degree $d$ a fixed number $b$ of marks costs at most $d^b$,
which is absorbed by decreasing the radius.

For a matrix acting on $(w,\bar w)$, use frequency $k$ for
$w_k$ and $-k$ for $\bar w_k$. Call an entry \emph{ordinary}
if it preserves the component, and \emph{anomalous} if it
couples opposite components. At endpoints $k,k'$ with axial
inputs $p_1,\ldots,p_d$ we take also the norm with the
coefficient multiplied by
\begin{equation}\label{ca:star}
 \frac{1}{\prod_i\langle p_i\rangle}
 \begin{cases}
 \langle k_x\rangle^2 &\text{on the ordinary diagonal},\\
 \max(\langle k_x\rangle,\langle k'_x\rangle)&\text{otherwise}.
 \end{cases}
\end{equation}
Call the sum of the two norms the starred norm. On a Hamiltonian
use this additional bound just on transverse degree two, counting
the two transverse letters in the radius.
For a matrix alone the radius counts only the axial inputs.
Identification of a transverse quadratic with its matrix thus
costs a factor comparable with $r^{-2}$. For $0\le\theta\le1$
we may raise the multiplier in \eqref{ca:star} to the power
$\theta$, by the geometric mean of the two coefficient bounds
and H\"older's inequality on the sum over degrees. For instance
if $\|z\|_{\A^\theta}$ is within the radius, the ordinary diagonal
at horizontal frequency $x$ is bounded by
$C\langle x\rangle^{-2\theta}$. Each axial derivative marked
at a prescribed $p$ costs the additional factor
$\langle p\rangle^\theta$ in this estimate.

The starred matrix norm is submultiplicative up to an absolute
constant. For a given partition of the axial inputs the
intermediate frequency in a matrix product is determined and
there are two possible intermediate components. Off the
ordinary diagonal use the weighted bound on the factor with
the larger outer horizontal frequency. On this diagonal
each factor can supply one power of the same outer frequency.
The denominators in \eqref{ca:star} multiply and every unused
input weight is at least one.

\subsection{The Hamiltonian and the cutoff}
In the mass gauge we subtract the square of the total mass from
$\en$. Use axial coordinates $W=\Psi(z)$ and ordinary Fourier
coordinates off the axis, and denote the transverse field by
$w$ as well. The Hamiltonian becomes
\begin{align}
 \HH &=h(I)+\sum_{k_y\ne0}|k|^2 |w_k|^2+Q+C_3+C_4,\nonumber\\
 Q&=\int V|w|^2+\Rea\int W^2\bar w^2,\quad V=2(|W|^2-M_z),
                      \quad W=\Psi(z),\nonumber\\
 C_3&=2\Rea\int\bar W |w|^2 w,\qquad
 C_4=\tfrac12\int |w|^4-M_w^2.
 \label{ca:ham}
\end{align}
Here $h_{I_a}=a^2+\chi_a$, $M_z=\sum|z_a|^2$, $M_w=\sum|w_k|^2$.
Indeed in $\tfrac12\int|W+w|^4$ the term of transverse
degree one has zero vertical mean, and $2\int |W|^2|w|^2$
combines with the mass term $-2M_z M_w$ to give the potential
$V$. By mass preservation of $\Psi$, $V$ has zero spatial mean
even if we set an arbitrary subset of the axial inputs equal
to zero. Write
\[
 h_0=\sum_a a^2 I_a,\qquad
          \HH_0=h_0+\sum_{k_y\ne0}|k|^2|w_k|^2 .
\]
The nonlinear part $\HH-\HH_0$ has finite ordinary norm at a
fixed radius by the axial coefficient bounds. For $h-h_0$ one
can integrate $\chi$ along the action segment from zero to $I$.
Writing an action monomial in the two signs of $z$ only
increases its ordering count, and the multiplication estimates
for the other terms follow by convolution.

Hamilton's equations are $\I\dot\zeta=\partial_{\bar\zeta}\HH$
for $\zeta=z_a,w_k$. We use the bracket
\[
       \{B,G\}=\I\sum_{\zeta}
           (\partial_{\bar\zeta}B\,\partial_\zeta G
                       -\partial_\zeta B\,\partial_{\bar\zeta}G),
\]
so that $\{B,G\}$ is the derivative of $B$ along the flow of $G$.
When attached to a monomial, $\Delta$ will denote the signed sum
of the kinetic energies of its letters, with a plus sign on a variable and a minus sign
on its conjugate. Then $\{\HH_0,G\}$ multiplies each coefficient
of $G$ by $\I\Delta$.

We call the least $l=2v_2(k_y)$ of all transverse factors
the minimum grade $m$ of a monomial and take $m=\infty$ for
a purely axial term. On a list of momentum zero a finite
minimum is attained at least twice. Indeed, after dividing
all signed heights by $2^{m/2}$, their sum is zero and there
must be an even number of odd terms. A term in a Poisson bracket
therefore has minimum grade equal to the smaller of the two
minimum grades, since the contraction removes only one letter
from each argument. For a differentiated term we count the
output among the sites. This property permits the following
choice of different thresholds in one transformation.
\begin{proposition}\label{ca:nf}
On a fixed small $\A$ ball there is a real analytic canonical map
$\mathcal T$ fixing the axis pointwise and commuting with phase
rotations, translations and height reflection. On smooth inputs
in this ball we have
\[
      \HH\circ\mathcal T
            =h(I)+\sum_{k_y\ne0}|k|^2 |w_k|^2+\mathcal P+\mathcal R .
\]
The identity after subtraction of $\HH_0$ extends to the ball.
The last two terms start at degree four and have at least two
transverse factors. Their starred norms are bounded at a fixed
radius uniformly in $n_0$. At minimum grade $m$ the part of
$\mathcal P$ has
\begin{equation}\label{ca:delta}
                  |\Delta|\le D_m:=\exp(\sqrt m)
\end{equation}
and the starred norm of the part of $\mathcal R$ is at most
$\exp(-c m^{3/2})$. The map and inverse are the identity plus
terms of degree at least three with bounded ordered norms. On the
axis both transverse derivatives differ from the identity by
matrices with bounded starred norms. The estimates allow any fixed
number of marks with the corresponding degree losses.
\end{proposition}

\begin{proof}
\emph{Bounds for pullbacks.}
Let $T B=\{B,G\}$ for a generator of transverse degree at
least two. In the ordinary norm the bracket at input degrees
$d_1,d_2$ has coefficient bound at most $C d_1d_2$ times the
product of the coefficient bounds, summed over multidegrees.
Indeed fix the two differentiated species and a partition
of the remaining letters between the two factors. Momentum
determines the contracted label. The symmetric coefficient is
the average over the partitions in each species, as one sees by
distinguishing positions even at repeated labels. Only the
choice of differentiated letters costs a degree factor.

This estimate holds also in the starred norm, denoted here
by $\|\cdot\|_r$, when the purely axial part of $B$ is a
nonlinear action Hamiltonian. In transverse degree two a
transverse contraction is a matrix product, for which we proved
the bound above. An axial contraction is possible in this
degree only with the axial action Hamiltonian. It differentiates
a matrix along a rotation. The partner of the differentiated
action variable supplies the contracted input at the same
frequency, and all added action pairs have weights at least
one. Thus the estimate retains precisely the denominator
needed in \eqref{ca:star}.

At $0<r-\delta<r$ use $d(r-\delta)^{d-1}\le r^d/\delta$ on
each differentiated series. To iterate, reserve half the gap
for $G$ and divide the other half into $a$ equal parts for
the successive arguments. Since $a^a/a!\le e^a$, we obtain
\begin{equation}\label{ca:Lie}
   \|T^a B/a!\|_{r-\delta}
       \le (C\delta^{-2}\|G\|_r)^a\|B\|_r .
\end{equation}
The same estimate holds in the ordinary norm on coordinate
functions. There the output is prescribed in using momentum.

For $C\delta^{-2}\|G\|_r$ small this series computes a genuine
pullback. In fact the Hamiltonian vector field has $\A$ norm
at most $C\|G\|_r/\delta$ and Lipschitz constant at most
$C\|G\|_r/\delta^2$ at the middle radius. The integral equation
for the auxiliary flow $\Phi_G^s$ is a contraction on paths
starting in the smaller ball up to time one, even for complex
time in a slightly larger disc. Differentiation at zero gives
the series. For the unbounded $\HH_0$ we only expand after a
first bracket has been bounded, using on smooth inputs
\begin{equation}\label{ca:first}
     \HH_0\circ\Phi_G^1-\HH_0
                  =\int_0^1\{\HH_0,G\}\circ\Phi_G^s\,ds .
\end{equation}
Indeed momentum of a map at degree $d$ gives
\[
            \langle k\rangle^\rho
                   \le d^\rho\sum_{i=1}^d\langle k_i\rangle^\rho
                         \qquad (\rho\ge0),
\]
so on a smaller ball each fixed moment of the vector field
is bounded by a constant times that moment of the input. This
uses convolution with the other inputs in $\A$, in either
$\A^\rho$ or $H^\rho$. The integral inequality for the flow
then preserves these spaces on its interval of existence and
justifies \eqref{ca:first}.

\smallskip
\noindent\emph{The first spatial change.}
Apply the transformation of \cite[Section~5]{SC} proved in
Appendix~\ref{app:spatial} to \eqref{ca:ham}. We recall its
properties here since the generator itself will occur in
Section~\ref{sec:coefficients}.
The generator is a transverse quadratic. On ordinary
entries $(x,y),(x',y)$ it uses the part with
$0<|x-x'|\le\max(|x|,|x'|)/2$, with axial inputs restricted to
the size of this maximum. On anomalous entries it uses the
analogous axial restriction at the larger vector length. The
coefficients are those of $Q$ multiplied on the chosen terms by
$\I/\Delta_w$, where $\Delta_w$ uses just the transverse kinetic
energies. At large horizontal endpoints this generator gains one
power of the larger horizontal frequency even without axial
weights, two powers for the anomalous entries. Its first bracket
with $\HH_0$ has bounded ordinary norm. The result after this
one flow, with $\HH_0$ subtracted, has bounded starred norm.
These assertions apply at all heights here since the estimates
in that lemma are uniform on every lattice $\Z\times N\Z$.
The bound on the first bracket uses the axial mass continuity
equation. The two powers on the ordinary diagonal come from
pairing the two opposite displacements in a matrix commutator.
The bounds of Appendix~\ref{app:spatial} and \eqref{ca:Lie}
in the ordinary norm also give the estimates for this first
flow and its inverse, since the generator is of total degree
at least four.

\smallskip
\noindent\emph{Iteration at the kinetic thresholds.}
Write the result of the first change as $\HH_0+B$. Fix an
initial radius $r_0$ and $C_0\ge1$ such that $\|B\|_{r_0}\le C_0$.
At step $j\ge1$ let $P_>$ be the projection of the current
$B$ to terms of finite minimum grade $m\ge j$ violating
\eqref{ca:delta}. Use the generator $G_j=\I P_>/\Delta$
coefficient by coefficient. Since conjugation reverses
$\Delta$, this is a real Hamiltonian. We have $T\HH_0=-P_>$,
and \eqref{ca:first} gives
\begin{equation}\label{ca:iteration}
 B_{\rm new}=B-P_>+\sum_{a\ge1}T^a B/a!
                         -\sum_{a\ge1} T^a P_>/(a+1)! .
\end{equation}
All symmetries are preserved, and the bracket rule for the
minimum grade ensures that no axial term is produced. Take
$\beta_j=c_0/(1+j)^2$ as the radius loss at step $j$, with
$\sum\beta_j<r_0/4$, and write $r_j=r_{j-1}-\beta_j$.

Let $p_j(m)$ denote the norm at $r_{j-1}$ of $P_>$ further
restricted to minimum grades at least $m$, for
$m\ge\max(j,n_0)$. We claim
\begin{equation}\label{ca:graded}
              p_j(m)\le C_0\exp(-(j-1)\sqrt m/2).
\end{equation}
This holds for $j=1$. On the projection to grades at least
$m$, every argument in the iterated brackets must itself
have minimum grade at least $m$, with purely axial terms
allowed. The projected generator has norm at most
$e^{-\sqrt m}p_j(m)$. Assuming the total bound $2C_0$ on
$B$, the two sums in \eqref{ca:iteration} together have
projected norm at radius $r_j$ at most
\[
           C(1+j)^4 e^{-\sqrt m} p_j(m)
                         \le e^{-\sqrt m/2}p_j(m)
\]
by the geometric series in \eqref{ca:Lie}, for $n_0$ large.
The term $B-P_>$ has no violating part in this range. This
proves the induction step for \eqref{ca:graded}. With
$m_j=\max(j,n_0)$ the same two sums in full norm have bound
$C_0 e^{-j\sqrt{m_j}/2}$, since the entire generator is
bounded by $e^{-\sqrt{m_j}}p_j(m_j)$, even in brackets with
lower grades. As projection does not increase the norm,
summing these bounds closes the induction for $2C_0$.

The projections removed are summable as well by
\eqref{ca:graded} at $m_j$. Thus the nonlinear Hamiltonians
converge at a positive radius. On the single grade $m$, the
violating part just after step $m$ has norm at most
$C_0 e^{-m^{3/2}/2}$. For $j>m$ the projection $P_>$ no longer
touches that grade, and the remaining changes have total norm
at most
\[
              C_0\sum_{j>m}e^{-j^{3/2}/2}
                                  \le C e^{-c m^{3/2}} .
\]
Splitting the limit according to \eqref{ca:delta} proves the
bounds for $\mathcal P,\mathcal R$ after decreasing $c$.

\smallskip
\noindent\emph{The limiting maps.}
All the generators after the first spatial change are bounded
at the common radius $\inf r_j>0$ and
\[
                  \sum_{j\ge1}\beta_j^{-2}\|G_j\|_{r_{j-1}}
                                    <\infty .
\]
For pullbacks on the coordinate functions start at a common
smaller radius and reserve the gaps $\beta_j$ once more,
decreasing their constant if necessary. They may now be used
in either order. By \eqref{ca:Lie} each pullback is the identity
operator plus a term bounded, between the corresponding radii,
by $C\beta_j^{-2}\|G_j\|_{r_{j-1}}$. The same is true for the
inverse by reversing time. Consequently finite products are
bounded by the product of one plus these summable bounds.
The difference on inserting a tail is bounded by the same
product times the sum of the tail bounds, by telescoping.
Composing with the first spatial change or its inverse on a
further smaller fixed ball gives the claimed ordered convergence
of the maps in both directions. Their limits are inverse to
one another there by uniform convergence and the derivative
bounds.

All flows fix the axis, with zero mixed axial and transverse
derivatives there, since each generator has at least two
transverse factors. On the axis the transverse derivatives
are products of exponentials of the matrices of the transverse
quadratics. For the differences of these exponentials from
the identity, the starred matrix product bound applies to
every positive power. The summed matrix norms of the generators
are finite at a smaller fixed radius. Expanding the product
with at least one difference factor gives the required starred
bound for its difference from the identity, also for the
inverse. We do not apply the additional weight to the identity
itself.

The preceding bounds with one spatial moment of arbitrary
fixed order distributed to a single input apply also to the
tails of the series for the maps. The conjugacy therefore holds
on smooth inputs, with a fixed number of derivatives of the
maps controlled by marking the differentiated letters. Each
auxiliary flow preserves the symplectic pairing of two
variations. On differentiation in auxiliary time the two
terms cancel by the symmetry of the Hamiltonian Hessian.
The identity passes to the limiting derivatives, which proves
canonicity.
\end{proof}
\phantomsection\label{ca:interaction}In the sequel write $\mathcal B=\mathcal P+\mathcal R$, and
use again $(z,w)$ for the coordinates after this change. A useful
consequence is the following uniform bound. With a small
$\A^\theta$ axial input, the matrix at the axis for the transverse
equation with its kinetic part removed, and also the transverse
derivative of $\mathcal T$ or its inverse minus the identity, has
column and row sums at horizontal frequency $x$ bounded by
$C\langle x\rangle^{-\theta}$. The ordinary diagonal has the
bound with $2\theta$. A fixed axial derivative at a prescribed
frequency can alternatively be bounded just by the ordinary norm
with no frequency weight. All these statements follow from
\eqref{ca:star} by the ordered convolution estimate.

\section{The coefficient of a row}\label{sec:coefficients}
We compute the coefficient which multiplies the two donor
amplitudes in a row. It is exponentially small in $n/F(n)$.
In particular, a bound on the absolute size of the transformed
Hamiltonian would give no useful approximation to it.

In this section $Z$ is an axial list at the specified core,
tuning, horizontal class and two fixed positions. We use the
radius bounds of Section~\ref{sec:scales}, allowing fixed
constant factors, and the relaxed bound $C A_j$ on the
horizontal classes of index $j$. For each core $i$ of step $n$
assume also the product bound
\[
          \prod_{a=1}^{d_0}|Z_{k_{i,a}}|
                 \le C n^C g_n |K_i|^{-1} S_N^{-d(B_N)} ,
\]
which follows for the chosen amplitudes from \eqref{tu:weak}
and the polynomial bound for the profiles. The phases are
arbitrary. The class of lists includes those obtained by
setting entries equal to zero.

We will use the two bounds
\begin{equation}\label{co:bounds}
  \sum_x e^{\mathrm{cost}(x)}|Z_x|\le c_0,\qquad
             \|Z\|_{\A^{.98}}\le c_0 .
\end{equation}
Both bounds hold with $c_0$ as small as needed. More precisely,
they hold after choosing the three fixed amplitudes small and
then $n_0$ large. For the costs \eqref{sc:cost}, the exponential
margins come from $0.3<(\log2)/2$ for classes,
$1/5000<1/1000$ and $0.97<0.98$ for cores, and the factor
$1/2$ in the cost of tuning sites. At $k_*$ the inequality is
$0.02<(\log 2)/20$. All the counts of labels are polynomial.
For the second bound $R_j^{-.02}$ suffices to sum the horizontal
classes. The site $k_*$ contributes $O(\epsilon_* k_*^{-.02})$,
and the cores and tuning lists absorb every fixed moment. Thus in an absolute coefficient sum on a fixed small
ball, discarding terms of cost $>M$ incurs an error $O(e^{-M})$.
If we have extracted specified letters, we apply the bound to
the remaining letters. Each fixed number of marks is allowed
by reserving a gap between the analytic radii.

For a row $e$ of step $n$ with donors $a,b$ and head $c$
consider the ordinary monomial
\begin{equation}\label{co:term}
                U_a U_b\bar U_c,\qquad
          U_v=w_{(\xi_v,y_v)}\quad\text{or}\quad z_{\xi_v}
                   \ \text{according to the height},
\end{equation}
in $\mathcal P$ of Proposition~\ref{ca:nf}. Differentiate $\mathcal P$
successively in its three indicated letters and set the transverse
variables to zero. Evaluate the remaining axial series at $Z$ and
call the result $C_e(Z)$. This convention includes the multiplicities
from differentiation in $\bar z_{\xi_c}$ at a horizontal head.
We use the same definition for the reflected triple and for the
triple with the donor heights interchanged. When the sites are
different these are separate triples. Let $Z^{\beta_i}$ denote
the product on the two signed lists of copy $i$, with a conjugate
on each negatively signed entry. The following estimate is
the link between the choice of axial data and the dynamics
of Section~\ref{sec:motion}.
\begin{proposition}\label{co:row}
Uniformly on the lists just specified, including the interchanges
and reflections, we have
\begin{equation}\label{co:roweq}
       C_e(Z)=\sum_{i\text{ for }e} K_i\overline{Z^{\beta_i}}
                         +O\big(g_n\exp(-n^{.7})\big),
\end{equation}
where $K_i$ is given by \eqref{tu:constant}. The estimate holds
for the sum of absolute values of the error coefficients evaluated
at the radii, after collecting equal monomials. In the evaluation
we can also omit all terms using further axial letters of total
cost $>1.06 n/F(n)$.
\end{proposition}
To obtain \eqref{co:roweq} we shall extract the core and then
the tuning list. In the first extraction the leading term in
the field expansion is constant in the remaining variables.
It cannot supply the nonzero momentum $p_i'$ of the tuning
list. We therefore need the next term, as well as an estimate
on all the other occupied sites, some of which may be larger
than the frequencies being extracted.

\subsection{Two expansions of the axial field}
Let $\sigma=1,-1$ and write $W_\sigma=W,\bar W$, respectively.
The charge in $W_\sigma$ is $\sigma$. Write $D=-\I\partial_x$
and take $D^{-1}$ to vanish on constants. Consider $d$ distinct
marked labels $Lc_i$ each occurring just once, with signs $s_i$
summing to $\sigma$. Let $0<\eta\le1$ be a lower bound on
$|c_i|$ and $|c_i-c_j|$ for $i\ne j$. All other labels, called
old labels for this expansion, have size at most $K_o-2$, and
$L\eta>4K_o$. Write $W_o$ for the field on just the old
variables and $M_o$ for its mass. Extract the coefficient
of the marked list in $W_\sigma$, as a series in the old
variables, and remove its spatial factor
$\exp(\I L x\sum s_i c_i)$. The resulting series is
\begin{align}
   L^{-(d-1)}\mathcal W_\sigma(c)
       \left(1-L^{-1}\sum_i\frac{s_i}{c_i}
                         D^{-1}(|W_o|^2-M_o)\right)
       +O_d\big((2K_o/(L\eta))^{d+1}\big).
                     \label{co:next}
\end{align}
Here $\mathcal W_\sigma$ uses the actual signs for $\sigma=1$
and their opposites for $\sigma=-1$. The error is in the sum
of absolute coefficients evaluated on a small ball of old
variables. The leading term and the bound for the Taylor
remainder follow from the expansion of \cite{SC} in
Appendix~\ref{app:axial}. We derive the correction, which
is the part needed here.

Put $t=1/L$ temporarily. For a sublist of net new counts
$l$, let $q=\sum_i l_i$ and let $p$ be its old spatial
momentum. In the field equation along the rotations
\eqref{tu:axial}, the signed sum of the input kinetic energies
minus $\sigma$ times the square of the output momentum,
multiplied by $t^2$, is
\[
   d_\sigma(l)-2t\sigma(l\cdot c)p+O(t^2),\qquad
             d_\sigma(l)=\sum l_i c_i^2-\sigma(l\cdot c)^2 .
\]
The nonlinear shifts and mass have a factor $t^2$ and add
only balanced pairs. The cubic term is
$\sigma t^2 W_\sigma^2 W_{-\sigma}$. By the expansion in
Appendix~\ref{app:axial}, a field with net new count $l$
vanishes to order at least
\[
                    b_\sigma(l)=|l|_1+|q-\sigma|-1 .
\]
For the cubic product with field signs $\sigma_r$ and new
counts $l^{(r)}$ the difference
\[
        2+\sum_{r=1}^3 b_{\sigma_r}(l^{(r)})-b_\sigma(l)
\]
is a nonnegative even integer by the triangle inequality
and parity. For the full list under consideration $q=\sigma$
and there are no matched new pairs. Thus, to compute the first
correction, only partitions with difference zero contribute,
and every factor then has new charge equal to its field sign.
The linear term in $p$ on the left acts on the leading
constant, where $p=0$.

For a single marked entry the vacant column formula in
Appendix~\ref{app:axial} gives \eqref{co:next}. For the conjugate
field use $\overline{D^{-1}f}=-D^{-1}f$ on real $f$.
Proceed by induction on $d$. Each of the three lists in an
equality partition is nonempty and strictly shorter than $d$.
In their product the first correction multiplies the product
of the leading coefficients by
\[
               -\sum_{r=1}^3\sum_{i\ {\rm in\ list}\ r}
                   \frac{s_i}{c_i}D^{-1}(|W_o|^2-M_o).
\]
This is independent of the partition. Dividing by the same
leading kinetic multiplier $d_\sigma(l)$ as in the recursion
for the leading coefficient gives \eqref{co:next} for generic
ratios. Each coefficient is rational in the ratios with
poles only at zero and coincidences, so the identity holds
also at exact kinetic resonances.

For a neutral list with $d$ distinct labels $Lv_i$, each
marked once with sign $t_i$ and no further occurrence, the
corresponding series in $|W|^2$ after removal of the exponential
is
\begin{equation}\label{co:neutral}
         L^{-(d-2)}\mathcal J(v)
                      +O_d\big((2K_o/(L\eta))^{d-1}\big).
\end{equation}
Indeed the two field factors have total order at least $d-2$,
with equality possible only if each receives exactly its own
charge. The leading orders of those factors have no old
dependence, giving \eqref{tu:W}. This also explains the use of
ordinary monomial coefficients here. Each partition of the
marked positions between the two factors occurs once in
extracting the coefficient of the product.

\subsection{Estimates with additional large frequencies}
In using these expansions the axial list can extend well
beyond the marked frequencies. We need the gain from the large
separations even for terms with additional large letters.
In the following estimates we first fix $d$ and then take the
scales large, using the convention of Section~\ref{sec:scales}
when $d=d(B_N)$.
\begin{lemma}\label{co:gaps}
Let $L$ be either $P_N$ or $Q_N$, and consider a monomial
of degree $D_0\le (2N)^2$ in $W_\sigma$ or $|W|^2$. Suppose
that $d$ distinguished positions at distance at least
$L^{1-o(1)}$ from zero and from every other distinct position
each have absolute net count one. Additional matched pairs
are permitted. Let $b=d-1$ in a field and $b=d-2$ in its
product with its conjugate, with $b\ge0$. Suppose at most $A$
letters have absolute value greater than $L^\eta$, with
$0<\eta<1/4$. Then the ordered coefficient is bounded by
\begin{equation}\label{co:gaps1}
              C^{D_0} L^{-(1-\eta)b+o(1)} .
\end{equation}
The little-oh is for fixed $\eta,d,A$. If this is a field,
the distinguished positions occur exactly once each, as
a list of charge $\sigma$, and there is at least one other
letter, then this bound gains the additional factor
\begin{equation}\label{co:gaps2}
             L^{o(1)}\min(1,\max(L^\eta,Z_0)/L),
\end{equation}
where $Z_0$ is the largest magnitude of any other letter.
\end{lemma}
\begin{proof}
List the distinct labels in increasing order, including zero
as a reference even if no input is at zero. By
Appendix~\ref{app:axial} the ordered coefficient is a sum of
products of inverse differences with total absolute numerical
coefficient at most $C^{D_0}$. For the product of two fields
we use the average over partitions. We regard each distinct
label as a variable, with coincidences of repeated labels
maintained. Consequently the inverse differences always join
distinct labels.

Call a gap between consecutive labels large when it exceeds
$2L^\eta$. At least one endpoint of every such gap has absolute
value greater than $L^\eta$, so there are at most $2A$ large
gaps. Order their sizes in decreasing order, appending $2L^\eta$
as a last comparison value. Start a new group at each decrease
by a factor at least $H=20(D_0+1)$. Include the group containing
the comparison value with all small gaps. Write $M_j,m_j$ for
the largest and smallest sizes of the resulting large groups
$j=1,\ldots,k$, in this order, and $M_{k+1}$ for the largest
size in the final group including the comparison value. Then
\[
                 2L^\eta\le M_{k+1}\le2H^{2A} L^\eta .
\]

Divide each gap in group $j\le k$ by $\tau_j\cdots\tau_k$
and reconstruct the labels from the reference zero. Use the
polydisc
\[
                    |\tau_j|\le \rho_j=
                       \frac{m_j}{H M_{j+1}}\qquad(1\le j\le k).
\]
All radii are at least one. Each inverse difference is
holomorphic there and of modulus at most one. To check this,
write the difference, up to sign, as a sum of consecutive gaps.
If they are all in the final group, the sum is a positive
integer independent of the parameters. Otherwise let $j$ be
the first group represented and multiply the sum by
$\tau_j\cdots\tau_k$. The terms of group $j$ now add to at
least $m_j$. A gap of group $i>j$ contributes in modulus at
most $M_i\rho_j\cdots\rho_{i-1}\le m_j H^{j-i}$. Thus all
later terms have sum of moduli at most $(D_0+1)m_j/(H-1)$.
The numerator in the expression for the inverse is bounded by
$\rho_j\cdots\rho_k\le m_j/(H M_{k+1})$. This proves the
claim including on the coordinate hyperplanes. The bound
$C^{D_0}$ for the coefficient therefore holds throughout the
polydisc.

Fix one parameter $\tau_j$ and partition the labels into
clusters by cutting at all gaps of groups $1,\ldots,j$.
Write $l_\alpha$ for the net signed count in cluster $\alpha$,
including the one containing zero. We claim that the orders
of vanishing at $\tau_j=0$ for a field and for the product
of a field with its conjugate are at least, respectively,
\begin{equation}\label{co:cluster}
       \sum_\alpha |l_\alpha|-1\quad\text{or}\quad
       \sum_\alpha |l_\alpha|-2 .
\end{equation}
Each position in cluster $\alpha$ has the form
$L_\alpha/\tau_j+a_i$, with $L_0=0$ in the zero cluster.
First take distinct generic integral velocities $L_\alpha$
and integral offsets distinct within each cluster, letting
$\tau_j^{-1}$ run through large integers. In the field equation
used for \eqref{co:next}, multiplication by $\tau_j^2$ gives
the leading kinetic multiplier
\[
            \sum_\alpha l_\alpha L_\alpha^2
                      -\sigma\left(\sum_\alpha l_\alpha L_\alpha\right)^2 .
\]
As a polynomial in the nonzero cluster velocities it vanishes
identically only when all their counts vanish or a single one
equals $\sigma$ and all others vanish. Indeed the mixed
coefficients exclude two nonzero counts, and the diagonal
one is $l_\alpha-\sigma l_\alpha^2$. In both cases the
asserted order is zero since the total count is $\sigma$.

In every other case induct on the Taylor order at $\tau_j=0$.
The remaining kinetic terms have orders one and two with the
same counts. Shifts and mass have a factor $\tau_j^2$, preserve
all cluster counts and have no pole at zero since the shifts
also use only inverse differences. In a cubic product with
three sublists of counts $l^{(r)}_\alpha$ the lower bound
given by the induction is
\[
       2+\sum_{r=1}^3\left(\sum_\alpha |l_\alpha^{(r)}|-1\right)
                             \ge \sum_\alpha |l_\alpha|-1 .
\]
Thus coefficients below the stated order vanish. All identities
extend by rationality in the velocities and offsets, since
clearing denominators gives polynomial identities on the
generic integer choices. This applies to the present rescaling
for generic values of the other $\tau_i$, and holomorphy then
extends the vanishings to the full polydisc. Multiplication
of the two field series and the triangle inequality prove the
second bound of \eqref{co:cluster}.

In the extra case of the lemma, consider a cut at which the
distinguished positions are in separate clusters and every
other letter is in the zero cluster. The leading coefficient
in \eqref{co:next} has no old letters. In the presence of any
such letter we therefore gain at least one further power of
$\tau_j$. The fixed offsets of the marked labels are allowed
here by replacing their ratios by $L_\alpha+\tau_j a_i$
in that expansion.

It remains to multiply the radii on which these orders can
be used. Let $M=L^{1-o(1)}\le L$ be a common lower bound on
the specified separations. Whenever $M_{j+1}<M/(2(D_0+1))$,
every distinguished label is in a cluster of its own and is
separated from zero. Indeed the diameter of a cluster in the
original positions is at most $(D_0+1) M_{j+1}$. At the first
such cut $j_*$ one has $M_{j_*}\ge M/(2(D_0+1))$, since the
largest gap is at least $M/(D_0+1)$ and $M_{k+1}$ is below
the threshold for large $L$. The product is bounded below by
\[
 \prod_{j=j_*}^k \rho_j
       =\frac{M_{j_*}}{M_{k+1}} H^{-(k-j_*+1)}
                             \prod_{j=j_*}^k\frac{m_j}{M_j}
       \ge L^{1-\eta-o(1)} .
\]
Here $\prod_j(m_j/M_j)\ge H^{-2A}$ by construction and
$\log H=O(\log N)=o(\log L)$. On all these cuts
\eqref{co:cluster} gives at least $b$ powers.

For the extra power restrict to the same cuts with $m_j>2Z_0$.
All other letters then belong to the zero cluster, as a cut
separating such a letter from zero would have a gap no larger
than $Z_0$. The product of the radii over this shorter interval
is at least
$L^{1-o(1)}/\max(L^\eta,Z_0)$. In fact, if the next group is
a large group with minimum $\le2Z_0$, its maximum is at most
$2Z_0 H^{2A}$, and if it is the final group use the bound on
$M_{k+1}$. The same bound with a harmless $L^{o(1)}$ loss
holds for the empty product since then $M_{j_*}\le2Z_0 H^{2A}$.

The vanishings are identities in the remaining parameters.
Divide by the corresponding powers in each variable and
apply the maximum principle successively on the polydisc.
At $\tau_1=\cdots=\tau_k=1$ we recover the original coefficient
with the inverse powers of the products of radii just computed.
This proves \eqref{co:gaps1} and \eqref{co:gaps2}.
\end{proof}

\subsection{Extraction of the packets}
\begin{proof}[Proof of Proposition~\ref{co:row}]
\emph{Identifying the core.}
We compare the transformed coefficient with the corresponding
one in \eqref{ca:ham}, projecting both to momentum zero and
$|\Delta|\le D_m$ with $m=n+O(1)$. We can discard terms of
cost greater than $1.06n/F(n)$ in the axial letters left after
differentiating in \eqref{co:term}. By \eqref{co:bounds} their
total error is
\[
                 O(e^{-1.06n/F(n)})=o(g_n e^{-2n^{.7}}).
\]
All remaining axial positions apart from a specified horizontal
head have size at most $R_n^{o(1)}$. Indeed horizontal classes
have indices $O(n/F(n))$, core indices are $O(n)$ and we
use \eqref{sc:scales} for their positions. For the others use
\eqref{sc:tunersmall} and the cost of the isolated class.

Include the three letters of \eqref{co:term} with their signs
in the list for Proposition~\ref{ar:testsprop}(ii), with
$x=y=D=0$, $p_0=0$ and $g_0=-\Delta$. The extra three costs
fit the larger budget $n F(n)^{20}$. The allowed error bound
holds since $D_m=\exp(O(\sqrt n))$. Use a cut in $[n/4,n/3]$
with the required gap, as allowed after \eqref{ar:gap}.
We can use the original heights even
for a triple with interchanged heights, since the height sum
and sum of squares are unchanged. All upper cores must be
whole, since a single extra site would have $x\ne0$. Their
substitutions cancel the class list $[e]$, with no other upper
class inputs available on the retained budget. A representation
by rows in a forest is unique, since a leaf forces the multiplier
of its row in any vanishing combination to be zero. The number
of rows here, including $e$, is within
Lemma~\ref{ge:forest}. Thus the aggregate multiplier is $-1$
on $e$ and zero on the other rows.

One weak position from step $n$ leaves at most $0.09n/F(n)$
in the budget. Any further whole upper core would use a weak
position at index at least $n/4$ and cost at least
$(0.97/4-o(1))n/F(n)$. Therefore the upper count is precisely
the negative of the prescribed core of a single copy $i$ of
$e$, allowing for the moment additional matched pairs.

\smallskip
\noindent\emph{Identifying the tuning list.}
Extract the $d_0$ indicated core letters without their radii.
Put $N=N(n)$, $P=P_N$, $Q=Q_N$, $B=B_N$ and $d=d(B)$. The
remaining letters can be restricted to cost
\begin{equation}\label{co:remaining}
                          \le 100\log P
\end{equation}
with error $O(P^{-100})$ in the extracted coefficient by
\eqref{co:bounds}. The fixed number of marks is allowed in the
ordinary coefficient norm. Every remaining nonzero fixed label
has index below $N/4$ since $\log P=O(n/F(n)^3)$ and the cost
of such a label at index $\ge N/4$ would be at least
$c N/F(N)$. In particular no extra pair at an extracted core
position remains.

Reverse the signs on the residual axial list to agree with
the packet. Its momentum is $p_i'$ by \eqref{ar:coregrid}.
Subtract the designated tuning list of copy $i$. If a net
tuning count remains at a block $N'\ge N$, take the largest
such block. The cost, including the subtracted list, is at
most $100\log P+d B\log Q$, since $d B\log Q=o(\log P)$.
This is within $N' F(N')^{10}$ and all fixed indices in the
sum are below $N'/4$. We contradict \eqref{tu:moment}. Thus
all designated tuning counts occur exactly as prescribed,
with possible additional matched pairs. This reasoning uses
the allowed upper bounds on radii, so it covers zero
amplitudes as well.

Conversely the pure packet is retained. Its signed moments
cancel the two row differences exactly in the conjugate
orientation. Its core cost is
$(0.97+12/5000)n/F(n)$ and its tuning cost is
$d B\log Q/2$, meeting both restrictions for large $n$.

\paragraph{The coefficient before transformation.}
If the head is transverse, the term in \eqref{ca:ham} comes
from $C_3$ and is twice the appropriate spatial coefficient
of $\bar W$, the two orders of the donors giving the factor
two. For a horizontal head differentiate
$\tfrac12\int\bar W^2 w^2$ in $\bar z_{\xi_c}$ and the two
donor letters. This gives the same factor two with the
additional multiplier $\overline{f_{\xi_c}}$ after removing
the carrier, where
\[
              f_a=e^{-\I ax}\partial_{z_a}W\big|_{z_a=\bar z_a=0}
\]
is the vacant column of Appendix~\ref{app:axial}. No further
occurrence of this head is within the cost bound. Every other
axial position, including the core, has size at most
$R_n^{o(1)}$. The vacant column estimate therefore permits
replacement of $f_{\xi_c}$ by one with error
$O(R_n^{-1+o(1)})$ in the absolute sum. We may mark the fixed
core letters in the estimate by decreasing the analytic radius.
The coefficient of $\bar z_{\xi_c}$ here is the conjugate of
the direct column, since the derivative falls on $\bar W$.
It remains to work with $W$, conjugating and multiplying by
two at the end.

First distinguish the core in \eqref{co:next}. We justify
restricting the other variables in that formula to size at most
$P^\alpha$, where $\alpha=1/100$. Terms of total degree
greater than $(2N)^2$ cost $O(e^{-c N^2})$ by a fixed radius
gap. For the other terms with an additional letter larger than
$P^\alpha$ let $Z_0$ be the maximum size of the additional
letters. Their signed sum is $p_i'=O_B(Q)$, where
$Q=P^{o(1)}$. Thus besides a largest one there must be another
of size at least $Z_0/(2(2N)^2)$.

Use Lemma~\ref{co:gaps} with
$0<\eta<\alpha/(10(d_0+1))$. Its separation condition holds
for the core entries. Indeed the other fixed labels have
index below $N/4$ by \eqref{co:remaining}, lower core blocks
have smaller scales and
horizontal and tuning sites are separated from the patch.
If more than $A$ letters have size greater than $P^\eta$,
apply the unweighted coefficient bound to the whole term and
use the $\A^{.98}$ estimate on $A-d_0$ unmarked letters.
Choose $A$ fixed with $.98\eta(A-d_0)>101$. Marking this
fixed number of letters gives error $O(P^{-100})$, since
the product of their inverse weights is at most
$P^{-.98\eta(A-d_0)}$.

For the rest use both \eqref{co:gaps1} and
\eqref{co:gaps2} and the two large additional letters. The
bound after core extraction is
\[
 C P^{-d_0+1+(d_0-1)\eta+o(1)}
      \sup_{Z_0>P^\alpha}
                \min(1,Z_0/P) Z_0^{-1.96}
                   \le P^{-d_0-\alpha/2}.
\]
Indeed if $Z_0\le P$ the last factor inside the supremum,
including the minimum, is at most $P^{-1-.96\alpha}$, and
if $Z_0\ge P$ it is at most $P^{-1.96}$. The factors
$P^{o(1)}$ absorb the choices of the letters and the
polynomial loss in comparing their sizes. The remaining
factors sum absolutely on the small ball by \eqref{co:bounds}
and the exponential coefficient bound of the lemma.

With the old variables restricted to $P^\alpha$, the error
in \eqref{co:next} is $O(P^{-(d_0+1)(1-\alpha)})$ with a
constant for the core patch. The leading term does not
contribute since $p'_i\ne0$. The first correction, after
the core extraction and before the factor two, is
\begin{equation}\label{co:aftercore}
     \frac{P^{-d_0}}{p'_i}\left(-\mathcal W(c)\sum_a s_a/c_a\right)
             \left[|W_o|^2\right]_{p'_i} ,
\end{equation}
with all projections on the additional letters retained.
The subscript denotes spatial momentum and $W_o$ uses only
the restricted variables. In particular the inverse derivative
in \eqref{co:next} has supplied $1/p_i'$, and the mean
$M_o$ has disappeared at this momentum.

Now mark the $d$ prescribed tuning entries in the last
coefficient of \eqref{co:aftercore}. Their net counts were
proved above. If the same site occurs several times we use
the marked sum as an upper bound on the absolute error. The
pure packet has no repetitions. The separation condition in
Lemma~\ref{co:gaps} holds at $Q$, since other copies of this
block are separated by $Q\omega_N^{1/3}/2=Q^{1-o(1)}$,
different blocks are separated by size and the other ratios
by the construction of the patches. Set
\[
                \alpha'=\frac{1}{100(d+1)},\qquad
                \eta'=\frac{\alpha'}{20(d+1)} .
\]
If some unmarked letter is larger than $Q^{\alpha'}$,
the error in the extracted density coefficient is
\begin{equation}\label{co:tunerror}
                         O_B(Q^{-(d-2)-\alpha'/2}).
\end{equation}
In fact, with at most $A'$ letters larger than $Q^{\eta'}$,
apply \eqref{co:gaps1} with $b=d-2$ and pay
$Q^{-.98\alpha'}$ by the absolute moment of one large
unmarked letter. The combined power is
\[
               -(d-2)+(d-2)\eta'-.98\alpha'+o(1)
                                    \le -(d-2)-\alpha'/2 .
\]
Additional pairs at distinguished sites are covered because
the lemma requires only the net counts. With more than $A'$
such letters use the unweighted bound and the same absolute
moment on $A'-d$ unmarked letters, taking
$.98\eta'(A'-d)>d+1$. The selection of these letters is at
fixed $B$ and the constants are allowed by the choice of
thresholds in Section~\ref{sec:scales}.

For the other terms no extra occurrence at the tuning scale
is possible. Apply \eqref{co:neutral} with old positions of
size at most $Q^{\alpha'}$. Its error is
$O_B(Q^{-(d-1)(1-\alpha')})$, within \eqref{co:tunerror}.
The leading term $Q^{-(d-2)}\mathcal J(v)$ has no old
letters, so it belongs to all the projections we have used.
Together with \eqref{co:aftercore} and the factor two, this is
precisely $K_i$ in \eqref{tu:constant}.
\paragraph{Restoring the radii.}
For the chosen amplitudes the core product satisfies
\begin{equation}\label{co:coreproduct}
       |b_i| r_n^{d_0-1}
              \le g_n\, n^{C} P^{d_0} Q^{(B+1)d+o(1)}
\end{equation}
by \eqref{tu:weak}, \eqref{tu:constant} and the strict patch
bounds. The assumed product bound for general $Z$ gives the
same estimate. Since $(B+1)d\log Q=o(\log P)$, the errors
before \eqref{co:aftercore} are bounded after evaluation by
$g_n P^{-\alpha/2+o(1)}$. Here the Taylor remainder in
\eqref{co:next} gains more than $P^{-\alpha/2}$ after the
factor $P^{d_0}$, as $(d_0+1)(1-\alpha)-d_0=0.86$.

For the errors after the tuning extraction keep the sharper
power $Q^{(B+1)d-1}$ in \eqref{co:coreproduct}, at the cost
of a constant depending on $B$. With $d$ tuning radii at most
$2S_N$ and $|p_i'|\gtrsim_B Q$, the total power of $Q$
from \eqref{co:aftercore} and \eqref{co:tunerror} is
\[
              (B+1)d-1-Bd-1-(d-2)-\alpha'/2=-\alpha'/2.
\]
The fixed-$B$ constants and the polynomial factors are absorbed
by this gain. Indeed $\alpha' \log Q=N^{1-o(1)}$ and
$\log P=N^{1-o(1)}$, so both errors are bounded by
$g_n\exp(-2n^{.7})$ for large $n$. There are only polynomially
many copies per row.

\paragraph{Effect of the two transformations.}
It remains to bound the change of the retained coefficient in
the spatial flow and in the kinetic iteration. In this comparison
we do not extract any core or tuning letters. Only the three
positions in \eqref{co:term} are marked. All remaining axial
letters have size $R_n^{o(1)}$ by the cost bound. We can keep
total degree at most $(2N)^2$, paying an exponentially small
tail by the gap of radii. The generators have total degree
at least four, so a further bracket never decreases the degree.

We describe the possible contractions at transverse degrees two
and three. An axial contraction between two terms of transverse
degrees at least two gives degree at least four. Consequently,
apart from a first bracket with the kinetic energy or the axial
Hamiltonian, each contraction used to obtain these degrees is
transverse. Degree two comes from two matrices, degree three
from a matrix and a trilinear term. In an iterated bracket the
result at degree two is thus a product of matrices. At degree
three there is one trilinear factor and products of matrices
along its three transverse arguments.

In the latter case no axial letter has large horizontal
frequency. With the convention of using $-k$ for $\bar w_k$,
each matrix changes the horizontal coordinate by at most
the sum of the absolute axial inputs belonging to it. In
the two-argument case a horizontal head may occur, but it
occurs in only one factor. Starting at each end of the product
and stopping at that factor, we see that every intermediate
horizontal frequency is within $(2N)^2 R_n^{o(1)}=R_n^{o(1)}$
of some outer frequency. This also holds in the three-argument
case on each of the three products. All these horizontal
frequencies are therefore $\gtrsim R_n$ in modulus, including
when the two donor heights are exchanged.

In the first spatial change a single bracket with $\HH_0$
multiplies the generator by the full kinetic difference.
On a retained term this is at most $D_m$, so we gain
$R_n^{-1+o(1)}$ by Lemma~\ref{sp:first}. A single nonlinear
axial rotation leaves the same generator gain, since its
extra letters are action pairs. All remaining changes contain
at least one spatial generator acting on a large horizontal
frequency with the same gain even if it contains the horizontal
head. This includes iterated brackets starting with the free
Hamiltonian, where the first bracket can be bounded as a whole
in ordinary norm by Lemma~\ref{sp:first}.

For a subsequent kinetic step the first bracket of the generator
alone with the free Hamiltonian has no retained coefficient.
The same holds for a first nonlinear axial rotation, which
only adds balanced action pairs, keeping both $\Delta$ and the
minimum grade. Every other contribution in transverse degree
two contains at least two matrix factors, so at least one of
them is free of the horizontal head. In degree three there is
at least one matrix and no horizontal head. This description
includes iterated brackets starting with the free bracket
since $T\HH_0=-P_>$. The matrices and their axial rotations
are bounded in starred norm. On the factor free of the head
we apply \eqref{ca:star} with $\theta=.98$, gaining
$C R_n^{-.98}$, also on an ordinary diagonal. The factor
containing the head can be taken in ordinary norm with that
one mark.

We spell out the summation since these arguments involve
products of increasing length. For each partition of the
remaining inputs, use the $.98$ moment in \eqref{co:bounds}
on the axial letters of the chosen matrix and the absolute
bound elsewhere. We can put this moment on all remaining
letters since their weights are at least one. This gives the
ordered product estimate used for \eqref{ca:Lie}, using the
starred bound on the chosen factor. A term with $a$ brackets
allows at most $(a+1)^2$ choices of this factor and of the
factor containing the head. This polynomial is absorbed by an
increase in the constant of the geometric series in
\eqref{ca:Lie}, with the same radius losses. For the spatial
flow both the ordinary generator bound and its estimate with
a large endpoint have the degree-four smallness at the initial
radius. The three fixed marks produce only polynomial degree
factors absorbed by the final radius gap.

Only kinetic steps up to the \emph{largest} grade among the
transverse arguments of the triple can change this coefficient.
Indeed a matrix preserves absolute height by momentum. In the
three-argument case the trilinear factor therefore has exactly
the three outer absolute heights. Every generating term used
has minimum grade at most the largest of these grades. In
particular a matrix acting on a leg of grade larger than $m$
must be counted up to that leg's grade. Here all grades are
$n+O(1)$. Summing the preceding estimates costs at most a
factor $C n$, giving a total bound $O(R_n^{-.9})$, which is
$o(g_n e^{-n^{.7}})$. All bounds are on absolute sums after
collecting equal monomials. This proves \eqref{co:roweq}.
\end{proof}

\subsection{The coefficient in the moving coordinates}
Let $I^\infty$ be the terminal axial actions and put
$\Omega^\infty_x=x^2+\chi_x(I^\infty)$. Use the rotations
\begin{equation}\label{co:rotate}
     z_x=e^{-\I\Omega_x^\infty t+\I\phi_x(t)} b_x,\qquad
     w_k=e^{-\I|k|^2t} u_k .
\end{equation}
At every nonclass site take $b_x$ equal to its terminal value.
Allow arbitrary horizontal class amplitudes in the stated
bounds. The $\phi_x$ are real. The coefficient in
\eqref{mo:row} furnished by Proposition~\ref{co:row}, in
the normalized variables, equals the prescribed $f_e(t/T_n)$,
including the controls, up to
\begin{equation}\label{co:time}
      O\left(e^{-n^{.65}}+ n^C\sup_x|\phi_x(t)|\right).
\end{equation}
Indeed a Hamiltonian term $C_e U_a U_b\bar U_c$ gives
$-\I C_e U_a U_b$ in the equation for $\dot U_c$. At
$\phi=0$ the factor in its rotating coordinates contributed
by copy $i$ is
\[
 -\I K_i\overline{b^{\beta_i}}\,
 \exp\left(\I t\left[
       \sum_a s_a\chi_{k_{i,a}}+\sum_a t_a\chi_{q_{i,a}}
                             +\one_{\nu_c=1}\chi_{\xi_c}\right]\right).
\]
Here $b^{\beta_i}$ denotes the product of the terminal nonclass
amplitudes with the prescribed conjugations. The kinetic phases
cancel because the packet moments equal $p_e,g_e$. When the
contribution is nonzero the remaining exponential equals
$\exp(\I\zeta_{n,l}t)$ by \eqref{tu:direct}. The product of the
tuning radii is $S_N^d(1+O(d Q_N^{-1/2}))$. Since the weak
position has positive sign, \eqref{tu:weak} consequently gives
$\lambda_i\mathfrak k_{e,l}(1+O(d Q_N^{-1/2}))$ for the
prefactor. For nonzero $\phi$ the change in a packet exponential
is bounded by $(d_0+d+1)\sup_x|\phi_x(t)|$.

Summing first over copies and then over $|l|\le n^{10}$,
using $\sum_i\lambda_i=1$ for each harmonic and the
normalization \eqref{mo:row}, gives the desired trigonometric
polynomial with the error \eqref{co:time}. In particular
$T_n A_n g_n\le C$ and the number of terms and the normalized
coefficients are polynomially bounded, so the errors in
\eqref{co:roweq} fit this estimate. The polynomial approximation
of Section~\ref{sec:motion} changes the result by at most
$C e^{-n^3}$. With a horizontal head the retained cost forbids
any further occurrence of it, so its multiplication in the
donor equations uses just this coefficient. By reality of the
Hamiltonian the donor coefficients are the negative conjugates
of the head coefficient, including the carrier phases.

\section{Trial functions and their weights}\label{sec:weights}
We now set up the boundary problem for the full equation on
$t\ge0$. A class is selected from the time of entry defined
in Section~\ref{mo:weights}. Before that time its coordinate
belongs to the exterior equation. Every axial position outside
the classes also has an exterior coordinate, in addition to a
slowly varying part defined below. All the unknowns will be in
the rotating frame of \eqref{co:rotate}.
\subsection{Spatial weights}
Use the continuous index $b=b(t)$ and the integer $n=\lfloor b\rfloor$.
Write $R=R_n$, $T=T_n$. The time interval of this index will
be called cell $n$. It includes $[0,T_{n_0})$ at the initial
index. All $o(1)$ bounds with this convention are uniform as
the initial index tends to infinity. In particular
$T=R^{1+o(1)}$, and quantities bounded by arbitrary fixed powers
of $n$ are $R^{o(1)}$. We extend $F$ to a positive nondecreasing
smooth function for smaller arguments and use
\[
 J(k)=2\log_2\langle k\rangle,\qquad
 \varphi(u)=u F(u)^{.3},\qquad
 D(t,k)=\exp\big((\varphi(J(k))-\varphi(4C_*b))_+\big).
\]
The two arguments distinguish $D(t,k)$ from a difference of
squared heights and from the differentiation operator. The bound on $uF'(u)$ gives
\begin{equation}\label{we:phi}
 F(u)^{.3}\le\varphi'(u)\le 2 F(u)^{.3}
                   \quad (u\ \text{large}).
\end{equation}
Thus $\partial_t\log D$ lies
between $-o(1)E'(t)$ and zero almost everywhere, since
$4C_* \varphi'(4C_* b)=O(C_* F(b)^{.3})=o(C_E F(b))$.
The weight is one on all selected classes. Indeed only steps
$j\le C_*b$ have entered and the indices of their classes are
at most $j+1$, with $J(k)\le j+O(1)$. The following estimates
will be used both in convolutions and in changing the weights
in a matrix element.
\begin{lemma}\label{we:product}
At a signed sum $k$ of $d\ge1$ frequencies the following estimates
hold.
\begin{align}
 D(t,k)&\le R^{o(1)} C^d\prod_i D(t,k_i), \label{we:Dprod}\\
 \|D(t,\cdot)^{-1}\langle\cdot\rangle^p\|_{\ell^2(\Lambda)}
             &\le R^{C_p C_*}\qquad(p\ge0\text{ fixed}).\label{we:Dtail}
\end{align}
One may replace the weights on the right of \eqref{we:Dprod}
by $D^{1/2}$ on every factor except one of largest magnitude.
The bound \eqref{we:Dtail} also holds for $D^{-1/2}$.
If $d\le n^2$ and all but the first frequency have size
$\le R^{1.5C_*}$, then
\begin{equation}\label{we:shift}
                 |D(t,k)/D(t,k_1)-1|\le R^{-C_*/4}.
\end{equation}
\end{lemma}
\begin{proof}
First consider \eqref{we:Dtail}, even with $D^{-1/2}$.
The shell $l\le J(k)<l+1$ contains at most $C 2^l$ lattice
points and $\langle k\rangle^{2p}\le 2^{p(l+1)}$ there.
Summation up to $4C_* b+1$ gives at most $R^{C_p C_*}$.
Above this threshold \eqref{we:phi} with
$\varphi'\ge 10(p+2)$ gives a convergent geometric tail with
the same bound.

For \eqref{we:shift}, if the two weights differ then
$|k_1|\ge R^{2C_*}/2$, because the other inputs can change
the magnitude by at most $n^2 R^{1.5 C_*}$. Along the intervening
range $F(J)^{.3}\le C(1+\log\langle k_1\rangle)$. Thus the
logarithm of the ratio is bounded in modulus by
\[
          C n^2 R^{1.5 C_*}
                \frac{1+\log\langle k_1\rangle}{\langle k_1\rangle}
                                  \le R^{-C_*/3}
\]
for large $n$. Exponentiation gives the result.

For \eqref{we:Dprod} take $d\ge2$, order magnitudes
decreasingly and set $J_i=J(k_i)$. The case $d=1$ is exact.
Since $J(k)\le J_1+2\log_2 d$, if $J_1\le12C_* b$ the
logarithmic increase above the first weight is at most
\[
        C\log(2d)\, F(12 C_*b+2\log_2 d)^{.3}
                       \le o(n)+C d.
\]
Indeed for $d\le n^2$ the expression is
$O(\log(2n) F(13C_* b)^{.3})=o(n)$, and for $d>n^2$ use
$F(u)=o(\log u)$ to bound it by $C d$.

Suppose next that $J_1>12C_* b$. If $d>2^{J_1/12}$, then
$J(k)\le 14\log_2 d$ and the same crude estimate costs $C d$.
Otherwise, if $J_2\le2J_1/3$ the ratio of the sum of the
smaller magnitudes to $\langle k_1\rangle$ is at most
$d\,2^{-J_1/6}\le2^{-J_1/12}$. As in \eqref{we:shift} this
bounds the logarithmic increase by a constant.

It remains to consider $J_2>2J_1/3$ and $d\le2^{J_1/12}$.
Then $\log D(t,k_2)\ge c J_1 F(J_1)^{.3}$ by integration of
\eqref{we:phi} between $J_1/2$ and $2J_1/3$, both above the
threshold. The log increase beyond the first weight is at most
$C\log(2d)F(J_1)^{.3}$ by the comparison of $F$ on fixed
multiples. This is absorbed by half the logarithm of the second
weight when $\log(2d)\le c'J_1$ with $c'$ small, and otherwise
by $C d$. This proves the product bound with the indicated
half powers.
\end{proof}

\subsection{An additional axial weight}
For the axial corrections outside the classes we need a weight
already at frequencies much lower than the threshold for $D$.
It must change little under small increases of the logarithm of
the frequency. At a core position we also limit the weight by
the amount of decay available from the corresponding amplitude.
For $x\in\Z$ put
\begin{align}
 \Lambda_b(x)&=b\min\left(F(b)^6,\
 10^{-5}\frac{\big[\log(U(b)\log\langle x\rangle/b)\big]_+}{\log F(b)}
                                      \right), \label{we:lambda}\\
 \Lambda_b^*(x)&=\min(\Lambda_b(x),L(x)-\log D(t,x)),\nonumber\\
 L(x)&=\begin{cases}
    \mathrm{cost}(x)+\varphi(J(x))&x\text{ a core site},\\
    \mathrm{cost}(x)&x=k_*,\\
    +\infty&\text{otherwise}.
 \end{cases}\nonumber
\end{align}
The value of $\Lambda_b$ at zero is defined to be zero.
Here $D(t,x)$ denotes $D(t,(x,0))$. The first branch of
\eqref{we:lambda} is attained for
$\log\langle x\rangle\ge b/F(b)^{2000}$, since
$\log U(b)=F(b)^{30}\log F(b)$.
On a core $\log D(t,x)\le\varphi(J(x))$, and $D(t,k_*)=1$.
It follows that $L(x)\ge\mathrm{cost}(x)+\log D(t,x)$ wherever
$L(x)$ is finite, so $\Lambda_b^*\ge0$.

First we compare the weights at two different times. For
$b'=b(t')\ge b=b(t)$,
\begin{equation}\label{we:lambda1}
   \log\frac{D(t,x)e^{\Lambda_b^*(x)}}{D(t',x)e^{\Lambda_{b'}^*(x)}}
               \le .001(b'-b) \quad (b=b(t),\ b'=b(t')).
\end{equation}
To verify this, differentiate with respect to $b$ wherever
the varying branch is active and positive. The term from
$-\log b$ is $-10^{-5}/\log F$, and that from $\log U$ is
nonnegative. The derivative of the prefactor $b$ absorbs
the loss from the denominator since
$b F'(b)/(F(b)\log F(b))=o(1)$. Where $D>1$ the first branch
$\Lambda_b=bF(b)^6$ is active. Its derivative dominates
$4C_*\varphi'(4C_* b)$, the loss from $\log D$. Hence the
derivative of $\log D+\Lambda_b$ is at least $-.001$
almost everywhere. Taking its minimum with the constant $L(x)$
preserves the integrated bound.

At the same time $t$ we compare two positions $x,x'$. The
condition
\[
  \log\langle x\rangle\le F(b)^{30}
              \max(b/U(b),\log\langle x'\rangle)
\]
implies
\begin{equation}\label{we:lambda2}
           \Lambda_b(x)\le\Lambda_b(x')+.001b .
\end{equation}
In fact the positive logarithm in \eqref{we:lambda} increases
by at most $30\log F(b)$ in this comparison. Capping both
values by $bF(b)^6$ cannot increase the difference.

For each fixed $p\ge0$ the weight also supplies the following
pointwise moment bound at every $x\ne k_*$.
\begin{equation}\label{we:moment}
                D(t,x)e^{\Lambda_b^*(x)}
                         \ge R^{-o(1)}\langle x\rangle^p .
\end{equation}
Below $\log\langle x\rangle=b/F(b)^{2000}$ the right hand
power of $\langle x\rangle$ is $R^{o(1)}$. Above it the cap
$bF(b)^6$ covers $p\log\langle x\rangle$ up to $J(x)=4C_* b$,
and the derivative bound \eqref{we:phi} for $\log D$ covers
the increase beyond that threshold. On a core the other
possible limit $L(x)$ also suffices, since already the cost
dominates $p\log\langle x\rangle$ by \eqref{sc:scales} and
\eqref{sc:cost}. At the isolated site we shall instead use
$\langle k_*\rangle^p\le C_p R^{p/10}$.

\subsection{The three groups of variables}\label{we:trial}
Let $\Pi(t)$ project onto the complement of the selected
classes. On the axis $\Pi_a$ denotes the projection that discards
\emph{all} the horizontal classes of the graph, even those yet
to enter. We include $k_*$
among these nonclass sites. We call it the probe. For the
construction in the rotating frame a trial consists of the
following three groups of unknowns.
\begin{enumerate}[label=(\roman*)]
\item On the selected classes use the reference path plus a
response $\eta$, in the norms and units of
Section~\ref{mo:weights}. Include the complex plateau controls
and impose
\begin{equation}\label{we:respond}
          \mathcal O_j\le r_j^{\rm tr}:=\exp(-j^{.2}),\qquad
                      \eta_{\mathsf H_j}(T_j)=0 .
\end{equation}
Use $x^0+\eta$ in the physical amplitude units, multiplying
by $A_j/\sqrt{\nu_v}$ on step $j$ and identifying shared
coordinates as in \eqref{mo:units}. This gives lists $H(t)$
on the horizontal classes and $w^s(t)$ on transverse classes,
extended by zero before entry. The superscript $s$ indicates
the selected part. On the open intervals between entries
require almost everywhere
\begin{align}
   \|\dot H\|_{\A^1}&\le R^{-.8},&
   |\dot H_x|&\le R^{-2.5}
               &&(x\text{ of index }\le .8 n),\label{we:Hdot}\\
   \|\dot w^s\|_{\A}&\le R^{-1.6}. \label{we:wdot}
\end{align}
The derivatives here do not include the carrier rotations.
All selected functions are locally absolutely continuous on
their closed selected intervals.
\item The limits $H^\infty$ exist by \eqref{we:respond}.
These terminal values meet the bounds of
Section~\ref{sec:tuning}. Indeed each private reference is
$O(\delta_j A_j)$ at infinity, and the horizontal reference
on $\mathsf H_j$ is then zero. The responses are bounded by
$C A_j e^{-(j-1)^{.2}}=o(\delta_j A_j)$, including the
bounded change of units. Use their actions and the controls
of (i) in Proposition~\ref{tu:fit}. Write $b^\infty$ for
the terminal amplitudes this gives on $\Pi_a$. The complete
list of terminal axial actions is
$I^\infty=|H^\infty+b^\infty|^2$ componentwise. The unknown
in this group is an axial correction $c=\Pi_a c$, locally
absolutely continuous in each coordinate, satisfying
\begin{align}
        \|D e^{\Lambda_b^*} c\|_{\ell^1}
                  &\le R^{-1.45},&
        \|D e^{\Lambda_b^*} \dot c\|_{\ell^1}
                  &\le R^{-2.5}. \label{we:c}
\end{align}
As usual bounds on derivatives are imposed almost everywhere.
We call
\[
                         N=(b^\infty+H+c,w^s)
\]
the nominal list. The letter $N$ for this list is distinct from
the dyadic block index used with $P_N,Q_N$.
\item Write $l(k)=2v_2(k_y)$ with $l=\infty$ on the axis.
To keep a positive rate on the initial interval put
$E_1(t)=E(t)+\min(t/T_{n_0},1)$, so
$E\le E_1\le E+1$. Define
\begin{equation}\label{we:mu}
  \mu(t,k)= E_1'(t)+\one_{\{t/T_l>B_0\}}/T_l,\qquad
  M(t,k)=e^{E_1(t)}W_l(t) D(t,k)
\end{equation}
with the second term in $\mu$ understood as zero on the axis.
The weight $M(t,k)$ will always have two arguments or act as
a multiplier, distinguishing it from mass. We have
$\mu\gtrsim1/T$ by \eqref{mo:derivativeE} and the choice on
the initial interval. For $l$ finite we also have
$\mu\gtrsim1/T_l$. Indeed if $t/T_l\le B_0$ past the initial
interval then $T\le t\le B_0 T_l$. For $t<T_{n_0}$ use
$T_l\ge T_{n_0}$.

Take $v=\Pi(t)v$ with
\begin{equation}\label{we:v}
   \sup_t\|M v(t)\|_2+
            \|\sqrt\mu M v\|_{L^2(dt;\ell^2)}
                               \le 1 .
\end{equation}
At each positive entry time include the left trace of the
departing exterior coordinates, using $\Pi(t-)$ there. In (i)
allow an independent right trace. All other exterior coordinates
are continuous across the entry. A class selected from time zero
has no exterior interval. We impose
local absolute continuity within their domains and the crude
bound $|\dot v_k|\le 1$ in the interaction frame.
\end{enumerate}
All spatial lists obey height reflection symmetry. The
quantities $b^\infty,I^\infty$ are determined by (i), and
the trial conditions apply only to $\eta$ and the controls,
$c$, and $v$. They define a convex set. It contains the
reference path with zero corrections and zero controls.
Indeed on the nonconstant part of that path all active classes
have index $n+O(1)$, and physical derivatives are bounded by
$n^C A_n/T_n=R^{-2+o(1)}$ from the local profiles. This gives
\eqref{we:Hdot}--\eqref{we:wdot}, since there are $O(n)$ sites
and each first moment costs $O(R)$.

\subsection{Freezing the rotations}
Let $X=N+v$ and choose the axial phases of \eqref{co:rotate}
by
\begin{equation}\label{we:phi0}
   \phi_x(t)=\int_t^\infty\big(\chi_x(I(X(u)))-
                              \chi_x(I^\infty)\big)\,du ,
\end{equation}
where $I(X)$ is the list of squared moduli on the axis.
We use the same rotations on $N$, $v$, $X$ and on the
vector fields. Write $\mathscr U(t)$ for this diagonal unitary
map from the interaction frame and
\begin{equation}\label{we:map}
  \mathscr F(t,X')=-\I\mathscr U(t)^{-1}
          \partial_{\bar\zeta}\mathcal B(\mathscr U(t)X'),
                       \qquad \zeta=(z,w).
\end{equation}
In differentiating $\mathscr F$ in its second argument we
keep the rotations fixed, using the entire given trial $X$
in \eqref{we:phi0}. At a fixed point of the construction
the equation will be $\dot X=\mathscr F(t,X)$. Indeed,
differentiation of \eqref{we:phi0} gives
\[
      \Omega^\infty_x-\dot\phi_x(t)
                             =x^2+\chi_x(I(X(t))),
\]
so that the axial term $h(I)$ is removed exactly, including
its dependence on the changing moduli. This avoids having to
invert its derivative on the exterior axial coordinates.
We first verify convergence of the phase integral.
\begin{lemma}\label{we:basic}
Uniformly on trials, \eqref{we:phi0} is absolutely convergent,
$\|\phi(t)\|_\infty\le R^{-.3}$, and
\[
   \|I(X(t))-I^\infty\|_\infty\le R^{-1.4}.
\]
The nominal axial input has small $\A^{.98}$ norm, and its
$\A^1$ norm is at most polynomial in $n$. Also
\begin{equation}\label{we:ws}
      \|W_{l(\cdot)}w^s\|_{\A}\le R^{-1+o(1)},\qquad
      \|W_{l(\cdot)}w^s\|_{\A^1}\le n^C .
\end{equation}
Nominal class inputs, terminal amplitudes and $c$ have small
absolute sums also with the following weights.
\begin{itemize}
\item $D$ and the exponential of the cost on the classes
and terminal nonclass positions, with an additional $W_l$
on the transverse part,
\item $D e^{\Lambda_b^*}$ on $c$.
\end{itemize}
Finally the $D$-weighted absolute sums at $|k|>R^{1.5 C_*}$
of the nominal inputs, with $W_l$ on transverse inputs,
are at most $\exp(-n F(n)^{1.5})$.
\end{lemma}

\begin{proof}
Only steps $j\le C_*b$ have entered. The transverse list
in step $j$ has at most $Cj$ entries of size at most $C A_j$
after multiplication by $W_l$. For $j<n$ the reference
in these coordinates is zero, and the bound has the further
factor $e^{-E}$ by \eqref{mo:tail}. Indeed
$t_j^+=6T_j/5<T_{j+1}$. For $j\ge n$ the factor $W_l$ is
one before and during the operations. Hence
\[
       \|W_l w^s\|_\A
           \lesssim e^{-E}\sum_{j<n}j A_j+\sum_{j\ge n} j A_j
                   \le R^{-1+o(1)} .
\]
For the first moments we sum $CjA_j R_j$ up to $C_*b$,
giving a polynomial bound, also for the horizontal classes.
The $\A^{.98}$ bound and all class cost assertions follow from the
margins of \eqref{co:bounds}, since $D=1$ on these sites.

On a core of step $j$, $\varphi(J)=O(j/F(j)^{2.7})$, and on
a tuning label $\varphi(J)=O(F(j)^{.3}\log Q_{N(j)})$.
Both are absorbed by the cost margins of the terminal
amplitudes by Section~\ref{sec:scales}. At $0,k_*$ the
weight $D$ is one. The bounds for $c$ follow from
\eqref{we:c}, \eqref{we:moment} and the separate estimate
at $k_*$.

Only core, tuning and correction positions occur in the
indicated far tail. A core there must have
$j/F(j)^3\gtrsim C_*n$, so its smallest cost is
$\gtrsim C_* n F(n)^2$. At a tuning site of this size the
cost is larger still, since $\log Q_{N(j)}\gtrsim C_* n$
and $B_{N(j)}\ge U(j)^{10000}$. We can therefore remove
the cost from the weighted terminal bounds gaining
$\exp(-2n F(n)^{1.5})$. For corrections use
$\Lambda_b=bF(b)^6$ there. The alternative bound in
$\Lambda_b^*$ on a core is at least its cost, so both
bounds give the required estimate.

For the phase, a class of index $j\le .8 n$ is already
selected. Integrate \eqref{we:Hdot} over all later cells,
where the index condition persists, to obtain
\[
      |H_x(t)-H^\infty_x|
             \le C\sum_{m\ge n}T_m R_m^{-2.5}
             \le R^{-1.5+o(1)} .
\]
On classes of index $j>.8 n$ both nominal and terminal
squared moduli have size at most $C R^{-1.6}$. The
contributions from $c$ and $v$ to the action difference are
bounded by $C(R^{-1.45}+e^{-E})$, using the small uniform
bounds on amplitudes and \eqref{we:c}, \eqref{we:v}. This
proves the estimate on the actions. Integrating it and using
the uniform row sums in \eqref{tu:tw} yields
\[
      \|\phi(t)\|_\infty
          \le C\sum_{m\ge n} T_m R_m^{-1.4}
                      \le R^{-.4+o(1)}\le R^{-.3},
\]
also proving absolute convergence.
\end{proof}

\section{Projection onto the prescribed coordinates}\label{sec:nominal}
We estimate the equations on the selected classes and on the
remaining horizontal sites. This will give the first two
components of the fixed point map. The same estimates determine
the source term for the exterior equation in the next section.

\subsection{Application of the integer tests}\label{no:retained}
In a time cell $n$ consider the field $\mathscr F(t,N)$ or
a column of its differential in the second variable, with
one additional input site specified. By Hamiltonian symmetry
the estimates also apply to a row of the differential, on
exchanging the two distinguished sites and conjugating as
needed. Rotations have modulus one. All absolute coefficient
sums below use Proposition~\ref{ca:nf} with a gap in radius
to allow a fixed number of differentiations.

We count a correction $c_x$ at a core or at the probe as that
fixed label with its cost if
$\Lambda_b^*(x)+\log D(t,x)=L(x)$. Call it a fixed correction.
All other corrections have their full multiplier
$D(t,x)e^{\Lambda_b(x)}$. Among these, call the ones satisfying
$\Lambda_b(x)<bF(b)^6$ small-position inputs. We retain terms
with the following properties.
\begin{enumerate}[label=(\alph*)]
\item Only terms of $\mathcal P$ of degree at most $n^2$ are
used. All transverse classes in the input have indices at
least $n/8$. One marked site, when present, can also be
a class of that range up to $C_* b+2$, or a block site as
in \eqref{ge:block} with corresponding class and height grade
in the same range. We allow bounded changes of these endpoints.
\item Axial inputs are from the terminal nonclass list, horizontal
classes, fixed corrections or small-position inputs. The sum
of the costs on the lists of classes, cores, tuning sites, fixed
corrections and fixed amplitudes is at most $n F(n)^{10}$,
including any designated class. In using the test on a
Hamiltonian term of zero momentum, count the marked classes
as well.
\end{enumerate}
In particular the output height is determined by the input
heights. All transverse grades in the test are at least
$\max(n_0,n/8-O(1))$, up to an absolute change, by divisibility
of a sum. The least grade is at most $C_*b+O(1)$ when there
is a transverse input or mark. Such an input or mark is
always present since every term in $\mathcal B$ has at least
two transverse letters before differentiation. Thus on retained
terms $|\Delta|\le\exp(\sqrt{C_*b+O(1)})$.

For the moment exclude all terms with a transverse input of
index below $n/8$. Among the others, the contribution of the
discarded terms to a vector field on $N$ or to a column with
one class or block mark is at most
\begin{equation}\label{no:discard}
              \exp(-n F(n)^5)
\end{equation}
in absolute sum. We can put $D W_l$ on the output if we
include the weight $D W_l$ of the marked input on the right.
In fact the $W$ weight of a sum is bounded by the maximum
among the input weights since the grade cannot decrease.
Use \eqref{we:Dprod} and the weighted bounds of
Lemma~\ref{we:basic}, choosing the amplitudes small enough
to absorb also the fixed $C^d$ in that estimate. The resulting
loss $R^{o(1)}$ is harmless in each of the following bounds.
The tail in degree costs $O(e^{-c n^2})$. The remainder
$\mathcal R$ costs $O(e^{-c n^{3/2}})$ by summation over its
minimum grade. If the cost limit is exceeded, the exponent
available from unmarked inputs is at least
$n F(n)^{10}-O(C_* n)$, allowing for a bounded number of
marked classes. An omitted correction with the full cap
has exponent $bF(b)^6$. All four estimates give
\eqref{no:discard}.

When the output is taken without its $W$ factor, an unmarked
transverse input below $n/8$ can itself be discarded at cost
$O(\exp(-R^{1/2}))$. Indeed its grade is at most $n/8+O(1)$,
so $W_l\ge\exp(R^{.8})$ by the time ratio. Such an input
cannot occur in the initial cell. We shall treat lower indices
separately when a height weight is required on the output.

Apply Proposition~\ref{ar:testsprop}(ii) at parameter
$m=\max(n_0,\lfloor n/20\rfloor)$. If $u$ is the largest
$\log\langle x\rangle$ at a small-position input, taking zero
if there is none, use
\[
       r m=10\max\{m/U(m),u\}.
\]
Since $u\le b/F(b)^{2000}$ and $m\asymp n$, we have
$U(m)^{-2}\le r\le F(m)^{-80}$ for large $n_0$. The sum of
the small-position inputs and their squares with arbitrary signs
costs at most $2n^2 e^{2u}$ in absolute value, and the kinetic
error is at most $\exp(\sqrt{C_* b+O(1)})$. Together these
fit the two integers allowed by \eqref{ar:r}, since
$m/U(m)=m^{1-o(1)}$. Moreover
$nF(n)^{10}\le m F(m)^{20}$. The input height divisibility
implies the corresponding one at $m$. Choose a gap as in
\eqref{ar:gap}. Then $j_0=o(n)$, and
\begin{equation}\label{no:cut}
              2j_0+1\le F(b)^{30}\max\{b/U(b),u\}
\end{equation}
by the comparison of $U,F$ at $m$ and $b$ and the upper bound
$2F(m)^{20} r m$ in \eqref{ar:gap}. The number of upper
occurrences, including substitutions, is at most $C U(m)^5$
by the costs. Thus the forest bounds apply to all the marked
classes and rows. We use the following three rules, adding
counts at the two signs of each height.
\begin{enumerate}[label=\arabic*.]
\item For a Hamiltonian term on nominal inputs or a term with
class marks, apply the one-output test to output zero with
$D=0$, absorbing the kinetic difference in $g_0$. The counts of
all upper classes after the
substitutions of whole cores are zero. There is no extra core
site because such a site never equals zero.
\item For a vector field, a transverse output must be a class
with its correct absolute height. A horizontal output is
either an upper horizontal class (allowing the probe), a
position of size at most $e^{2j_0}$, or an additional core
letter as in Proposition~\ref{ar:testsprop}. For a surviving
class the zero-count rule includes its subtraction. For an
extra core letter subtract the whole part of that core and
use the zero-count rule on the classes. The same assertions
hold with one input a marked class. For a conjugate output
reverse all signs as necessary.
\item For a marked site of first coordinate $\xi_v$ with
squared height $Y_v^2+\delta$ in $\mathcal B_{D_0}$,
$|\delta|=D_0$, use $v$ in the second moment computation
and the actual height in the signed height sum. With the
convention of a positive output in the test, the value of
$D$ in \eqref{ar:one} is $\delta$ times the input sign of
the mark. Thus $|D|=D_0$. Provided $D_0$ has the divisibility
in Proposition~\ref{ar:testsprop}(ii) at $m$ and the mark
obeys (a), the output belongs to the same block
$\mathcal B_{D_0}$. Indeed $D\ne0$ excludes an extra site,
and neither the output height nor the height of its class
can be zero since $D_0$ is a nonsquare. We shall use this
rule only for blocks with generating step at least $n/3$
and at least $n_0$. The latter condition gives the required
divisibility at the early steps since all donor heights are
multiples of $2^{n_0/2}$.
\end{enumerate}

Here are the consequences we need for short lists of
transverse occurrences. They include the output when it is
transverse. In a given upper step the number is either zero
or at least two. This follows from the leaf argument of
Section~\ref{ge:leaves} when some row multiplier there is
nonzero. When all are zero, every count cancels within its
own class. In either case a lone occurrence of either family
$\mathsf A,\mathsf B$ is impossible by parity.

If there are just two occurrences in a step, either they cancel
on the same class, with no row needed there, or the nonzero
rows in this step form a path after removal of their horizontal
vertices. Indeed merge equal rows first, then delete the
horizontal vertices. Each remaining component with a row has
at least two leaves among transverse classes, and each leaf
requires one occurrence. Thus there is just one such component
and it is a path. All its rows have horizontal heads since a
row of degree three would force another leaf. The heads are
distinct within this step, the two endpoint counts have
absolute value one, and successive cancellation along the
path makes every row multiplier of absolute value one.

Suppose instead that a step has three transverse occurrences,
there are no other transverse occurrences and there are no
horizontal class counts available. There can be no horizontal
row, since its head would have to cancel against a row in
another step, requiring further transverse occurrences. Two
nontrivial components or two rows of degree three in the same
tree would give at least four leaves. With no rows, cancellation
of all three counts in pairs is impossible. Thus there is one
row with three transverse vertices, with exactly the three
signs of the row or their opposites. The height sum fixes the
height signs up to reflection, since one of the three nonzero
magnitudes must equal the sum of the other two. For a single
horizontal row and no other transverse occurrences, the two
donor heights must be opposite.

\subsection{The slowly varying axial variables}
\begin{proposition}\label{no:cforce}
On every trial we have
\begin{align}
  \|D e^{\Lambda_b^*}\Pi_a\mathscr F(t,N)\|_{\ell^1}
                                           &\le R^{-2.6},\label{no:cforce1}\\
  |\mathscr F_x(t,X)|&\le R^{-2.6}
      \qquad (x\text{ a horizontal class of index }\le .8 n).
                                                    \label{no:cforce2}
\end{align}
Consequently the prescription
\begin{equation}\label{no:cout}
       c_{\rm new}(t)=-\int_t^\infty\Pi_a\mathscr F(s,N(s))\,ds
\end{equation}
satisfies \eqref{we:c}.
\end{proposition}
\begin{proof}
In \eqref{no:cforce2} we can first replace $X$ by $N$.
Indeed $\|v\|_\A\le C R^{C C_*}e^{-E}$ by
\eqref{we:v} and \eqref{we:Dtail}, and we may mark one
occurrence of $v$ in the absolutely convergent series.
This error is smaller than any fixed inverse power of $R$.

We check the reductions of Section~\ref{no:retained} with the
extra output weight $e^{\Lambda_b^*}\le\exp(bF(b)^6)$ of
\eqref{no:cforce1}. When a correction input is at the full
cap, its own exponential weight suffices for the output.
An axial output still leaves at least two transverse factors.
Thus these terms cost
$R^{-1.45-2+o(1)}$ by \eqref{we:c}, \eqref{we:Dprod} and
\eqref{we:ws}. For all other omissions use the bounds before
weakening them to \eqref{no:discard}. The degree, cost and
remainder gains have exponents $c n^2$,
$nF(n)^{10}-O(C_*n)$ and $c n^{3/2}$ respectively, each
much larger than the cap. Here the output is horizontal and
we may discard all transverse inputs below $.9 n$, since
their height weights are at least $\exp(R^{.08})$.
On the transverse inputs $D=1$.

\paragraph{The extra weight at the output.}
For a retained term in \eqref{no:cforce1} with output $x$
we consider the alternatives of rule 2.
\begin{itemize}
\item If $|x|\le e^{2j_0}$, then by \eqref{no:cut} and
\eqref{we:lambda2} the extra exponent costs at most $.001b$
in addition to the exponent on a largest small-position
correction, if present. With no such correction use $x'=0$
in \eqref{we:lambda2}.
\item At the probe the additional factor is at most
$e^{.02n_0}\le R^{.06}$.
\item Suppose $x$ is an extra core letter of a step $j$
above the cut. Here pay the entire output weight by
$e^{L(x)}$, including $D$. For $j\le C_* b+2$ the cost and
$\varphi(J(x))$ are both $o(n)$ uniformly, by
\eqref{sc:scales} and \eqref{sc:cost}. For $j>C_* b+2$
no transverse variable of this step is selected. Thus every
aggregate row multiplier at that step vanishes by the leaf
property. If $x$ itself occurs in the fixed inputs we use its
cost directly. If it does not, in the count $l s+e_i$ of this
core, with $i$ the position of $x$, we must have $l=-s_i$.
A different copy of the same row must supply a nonzero whole
multiplier to cancel $l$. It contains a weak letter of cost
at least the cost at $x$.

In this last case the paying input is a terminal core site
or a fixed correction of the same step. For a fixed correction
its own weight is $e^{L}$, and for a terminal site we have
the cost and also $\varphi(J)$ from its remaining exponential
margin as in Lemma~\ref{we:basic}. This covers the corresponding
$\varphi(J(x))$ up to a difference $O(F(j)^{.3})=o(n)$, by
\eqref{we:phi}, since core sizes in one block differ by fixed
factors and $j\le n^2$.
\end{itemize}

Consequently at most one additional input weight and a factor
$R^{.06+o(1)}$ suffice. We use only axial inputs for this
purpose. The choice of input costs at most a degree factor.
Except for the extra core case, the spatial weight is paid by
\eqref{we:Dprod}. The old horizontal class in \eqref{no:cforce2}
requires no such weights.

\paragraph{The transverse factors.}
By \eqref{we:ws}, three or more transverse inputs now give
$R^{-3+.06+o(1)}$ in the required absolute sums. A term with
a correction $c$ gives $R^{-3.45+.06+o(1)}$ by keeping
two transverse inputs and the correction. Consider therefore
exactly two transverse inputs and no corrections. If an extra
core output has size $>R^{.1}$ then
$j\gtrsim nF(n)^3$ by its scale, so the input used to pay
for it is a terminal core site at that step. Even after cost
and $\varphi(J)$, it has an exponential margin
$\exp(-c j/F(j))\le R^{-10}$ for large $n_0$. Thus we may
assume all extra core outputs have size at most $R^{.1}$.
In the small-output and probe cases the bound is
$R^{.1+o(1)}$ by \eqref{no:cut} and the choice of $k_*$.
An old class output in \eqref{no:cforce2} has size $O(R^{.8})$.
When testing this last output we may include the old class
as a mark in the Hamiltonian term, making the choice of gap
with its index included. We then use rule 1, so even if its
position is small, the class enters the count whenever its
index is above the cut.

When the two transverse counts cancel on a class, the zero
height sum forces an ordinary diagonal. Both transverse
horizontal frequencies have size at least $cR^{.9}$.
In the transverse quadratic matrix we are differentiating
one axial input at the output frequency of size at most
$C R^{.8}$. Thus \eqref{ca:star} at exponent $.98$ gains
the factor
\[
        C R^{-2(.9)(.98)+.8(.98)}
\]
beyond the two transverse amplitudes. In \eqref{no:cforce1}
sum the pointwise estimate over at most $R^{.1+o(1)}$
outputs. The weight at the probe or a small output costs
at most $R^{.06+o(1)}$. If a core cost has to be used we
can include that cost in the $.98$ moment on the paying
input, since the remaining core margin absorbs this moment.
In these cases $D$ at the output is one. The old class
bound is pointwise. Combining the losses gives at worst
\[
         R^{-2-2(.9)(.98)+.8(.98)+.1+.06+o(1)}
                         =R^{-2.82+o(1)} .
\]

Otherwise the two occurrences give a path of horizontal
rows of a single step $j\ge .9n$. Their distinct horizontal
heads cannot cancel each other and there are no nonzero
multipliers in other steps. At least one horizontal class
of step $j$ or its output interface must occur as input
because the possible old output has index at most $.8 n$.
Keeping this amplitude gives an extra $R^{-.9+o(1)}$
in the absolute sum. Together with the two transverse
factors this gives $R^{-2-.9+.06+o(1)}$. All estimates
have a strict margin over $R^{-2.6}$, proving
\eqref{no:cforce1} and \eqref{no:cforce2}.

Finally in \eqref{no:cout}, apply \eqref{we:lambda1} for
the ratio of the present weight to the one at a later time.
The sum of $T_{n'} R_{n'}^{-2.6}\exp(.001(n'-n+1))$ for
$n'\ge n$ is $O(R^{-1.6+o(1)})$. This gives \eqref{we:c}
including the derivative bound.
\end{proof}

\subsection{Two transverse occurrences at a fixed step}
A degree or cost estimate in terms of the current cell does not
by itself describe the evolution of a pair left behind by the
transfer. For later use we give an estimate which depends only
on the step to which one member of the pair belongs.

Let $Z$ consist of the axial inputs $b^\infty+H(t)$ with their
rotations, omitting $c$ and $v$. This is a list of the kind
considered in Section~\ref{sec:coefficients}. In the equation
for a transverse variable and its conjugate, denote the matrix
of the linearization of the field of $\mathcal B$ at $(Z,0)$
by $\mathcal Q(Z)$. By momentum its ordinary entries preserve
the signed height, while entries multiplying a conjugate
variable, called anomalous entries, pair opposite heights. We
estimate these entries before applying the time-dependent
weights, so the estimate also covers a step far in the past.
\begin{lemma}\label{no:latepair}
In a column or row at a transverse class from step $j$,
the part of $\mathcal Q(Z)$ outside the transverse classes
of the same step has absolute sum $\le\exp(-jF(j)^5)$.
The part within that step is the sum of the ordinary diagonal,
the linear terms of the prescribed triples with horizontal
heads, and an error. The triples are evaluated with the actual
horizontal amplitudes and the prescribed profiles and controls.
In the frame \eqref{co:rotate} the diagonal is $O(R_j^{-1.96})$
and the error has absolute row and column sums bounded by
\begin{equation}\label{no:pairerr}
              \frac{1}{T_j}\left(e^{-j^{.6}}+
                                     j^C\|\phi\|_\infty\right).
\end{equation}
\end{lemma}
\begin{proof}
Apply Proposition~\ref{ar:testsprop}(ii) with parameter $j$
and the class as the marked input. The output has the same
absolute height, of grade $j+O(1)$. Retain degree at most
$j^2$ and cost at most $jF(j)^{10}$ in $\mathcal P$.
The errors in these restrictions and in discarding $\mathcal R$
are bounded by $\exp(-jF(j)^5)$. This follows from
\eqref{co:bounds} as in \eqref{no:discard}, since there is
no correction $c$ and the kinetic cutoff is at grade $j+O(1)$.
Choose the gap between $j/4$ and $j/3$. The output must be
a class and the two-occurrence rule places it in step $j$.

Opposite counts on one class yield an ordinary diagonal
entry. The sign of the height is fixed by the ordinary
matrix convention. In \eqref{ca:star} both transverse sites have first coordinates of size $\gtrsim R_j$, so the $.98$ moment
of \eqref{co:bounds} gives $O(R_j^{-1.96})$. For a path
of length at least two, each of its distinct heads needs
a class input of this step or its output interface. Keeping
two such inputs in the estimate gives $O(j^C R_j^{-2})$,
by the $O(A_j)$ size of each and the polynomial number of
choices.

For a single edge, the two transverse sites are donors
and there is one occurrence of the head to distinguish.
The signs and heights are those of the prescribed triple
or their reversal. Apply Proposition~\ref{co:row} and
\eqref{co:time}. We detail the effect of the differentiations
in that proposition. First use only terms with exactly one
occurrence of the head and no other horizontal head of this
step. The derivative in that position recovers the coefficient
of the head amplitude. If we restore the excluded terms to the
coefficient, the error after multiplication by the amplitude
is bounded by $C j^C R_j^{-2}$ by marking two occurrences.
Beyond the distinguished head the part of cost greater than
$1.06j/F(j)$ costs at most $C j^C A_j e^{-1.06j/F(j)}$
in physical units. This is $o(T_j^{-1}e^{-j^{.6}})$.
The same holds for the degree tail. The
$O(e^{-j^{.65}})$ part of \eqref{co:time} absorbs any
additional fixed polynomial in $j$ within \eqref{no:pairerr},
since the normalized head amplitudes are bounded and the
change to physical time gives $T_j^{-1}$. This proves the
claim for columns. Symmetry of the real Hamiltonian gives
the estimates for rows.
\end{proof}

\subsection{Comparison on all selected intervals}
Let $\mathscr G$ be the vector field of the prescribed rows
of Section~\ref{sec:motion}, evaluated at the selected trial
amplitudes and controls, adding the contributions of both
incident steps at a shared variable. Use zero amplitudes before
entry. There is no contribution to an entered class from an
unentered step because each such term needs a transverse input
from that step. In a norm $\mathcal I_j$ a physical field
is converted to the units \eqref{mo:units} of the corresponding
class. Denote by $P_s=\Id-\Pi(t)$ the selected projection.
We compare the full vector field with this sum of row contributions
in the input norms of Proposition~\ref{mo:inverse}.
\begin{proposition}\label{no:compare}
On trial functions we have
\begin{equation}\label{no:compareeq}
       \mathcal I_j\big(P_s\mathscr F(t,X)-\mathscr G\big)
                                                 \le e^{-j^{.4}} .
\end{equation}
The bounds include all cells from entry to infinity.
\end{proposition}

\begin{proof}
We first give two elementary bounds involving the response
weights. At each class $i$ of step $j$ use $w_i$ for the
weight in Section~\ref{mo:weights}, and let $u_i^s$ be the
selected physical amplitude per site, equal to $w_i^s$ in
the transverse case. Then
\begin{equation}\label{no:match}
   w_i |u_i^s|/A_j\le C,\qquad
   \left\|w_i w_i^s/A_j\right\|_{L^2([t_j^+,\infty),dt/T_j)}
                          \le C \quad (i\text{ transverse}).
\end{equation}
Indeed the response satisfies both bounds by \eqref{we:respond}.
For a reference diagonal in a departure, use
$w_i\le e^{\sigma/10}$, while its amplitude in local units
is at most $C e^{-\sigma}$. On the last operation use
$\sigma=\Sigma_j+j^8 J$ and $4 E(t)\ll j^8$. Its exponential
decay covers the increase of the weight in \eqref{mo:tail},
and all transverse reference amplitudes of that step vanish
from $t_j^+$ onward. Before a waiting class first becomes
active its reference amplitude is zero. All remaining
nonzero reference values have weight one.
\paragraph{Cells with $j\ge n/8$.}
A class entering in step $j$ is considered only on cells
with $j\le C_* b(t)$. Throughout these cells any fixed polynomial
in the indices involved is $n^{O(1)}$, and $j,n$ are comparable
with fixed constants. In particular $e^{C n}=o(e^{c E(t)})$
for fixed $C,c>0$. Start with $\mathscr F(t,N)$. For
convenience set
\[
             \widetilde w_i=w_i/W_{l(i)},\qquad l(i)
                =2v_2(y_i)
\]
on transverse sites of height $y_i$ and use $\widetilde w_i=w_i$
on the axis. Then $\widetilde w_i\le e^{1.4 E}$ in both
cases. As $W_{l(i)}$ is already included on the output
in \eqref{no:discard}, all the errors there are negligible
after multiplication by $w_i$ and conversion to the units
of step $j$. This includes the factor $A_j^{-1}\le e^{C n}$
and the time factors $T_j,T_n\le e^{C n}$. To handle
the exception of a transverse input below $n/8$, lower the cutoff
to $n/16$ in this paragraph and include the intervening range
in the retained terms. An output of step $j\ge n/8$
has $W_l\le\exp(R^{.89})$ while a remaining lower input has
$W\ge\exp(R^{.92})$. Thus such terms are negligible with
any of the weights. The change to $n/16$ makes no change
in the preceding integer tests, since their parameter was
$\max(n_0,\lfloor n/20\rfloor)$ and all other thresholds stay the
same.

For a transverse output at step $j$, the retained terms
must each have a further transverse occurrence in that step.
At least one such input, say $i'$, satisfies
$\widetilde w_{i'}\ge\widetilde w_i$. Indeed before $T_j$
the weights agree across the step. During a wait or a
departure on one of the two diagonal families, parity forces
a second member of that same family if the output belongs to
it. During the terminal rise all transverse weights relative
to $W$ are identical. At every remaining time the relative
weight of the output is either one or common to all.
Independently, $W_{l(i)}$ is at most the product of all
transverse input $W$'s. We may therefore estimate
\[
  \frac{w_i}{A_j}\prod_{a\ {\rm transverse\ input}} |w_a^s|
     \ \le\ \frac{w_{i'}|w_{i'}^s|}{A_j}
                      \prod_{a\ne i'} W_{l(a)}|w_a^s| .
\]
We call the occurrence $i'$ a matching input. Use
\eqref{no:match} on its factor, keeping the time norm when
$t\ge t_j^+$. The choices of this occurrence among the
retained inputs and among the sites of the step have only
polynomial cost.

We count transverse occurrences including the output. We
first discuss the two-occurrence terms. Without $c$ their
full sum at a fixed output is a row of $\mathcal Q(Z)$
applied to the selected transverse list, with the rotations
understood. In Lemma~\ref{no:latepair}, an entry which fails
the matching rule is bounded by the discarded sum
$\exp(-j F(j)^5)$, even within the step. In fact every
retained path starting with a diagonal donor involves only
the same diagonal family. Thus during a diagonal wait or
departure the weight cannot increase along such a path.
The height weight is common to the two sites. The discarded
sum absorbs $e^{1.4 E}$, the conversion of units and all
the time factors because $j\ge n/8$ and $n\asymp j$.
For the other entries use the diagonal bound and
\eqref{no:pairerr}, with $\|\phi\|_\infty\le R^{-.3}$.
Any term involving at least one $c$ gains $R^{-1.45}$
on top of the matching input by the absolute coefficient
bound. Here we use the matching rule on retained terms with
$c$, estimating all omissions as above. For early times when
$j>n$ we shall sum this gain over the actual cells of index $n$.

With three transverse occurrences all three belong to step
$j$. If there is a horizontal class input from that step or its output interface, it and the remaining transverse
input give $O(n^C A_j^2)$ after matching. In the absence of
such a horizontal input the three transverse occurrences form
a single row by the forest rule. The coefficient on that row
is given by \eqref{co:time}. A term with $c$ contributes
at most $C n^C A_j R^{-1.45}$ in the normalized equation.
Indeed the remaining transverse input supplies the factor
$A_j$, and all axial inputs from $Z$ are included in
Proposition~\ref{co:row}. The degree and cost restrictions
may be removed there by the same tail bounds. Omitting
extra horizontal letters of the step from the coefficient
costs at most $C n^C A_j^2$ in the normalized field.
The triple identifies the row, and the reflections give
exactly the multiplicities in \eqref{mo:row}. Thus there
is no double counting.

With four or more transverse occurrences, at least two
transverse inputs remain after matching. By \eqref{we:ws}
their product in absolute sums contributes $R^{-2+o(1)}$.
In all these estimates every factor beyond the specified
ones is summed by absolute convergence on the small ball.

We conclude that the weighted discrepancy on a transverse
output, in amplitude units of the step and in physical time,
is bounded, apart from the discarded errors, by a polynomial
in $n$ times
\begin{equation}\label{no:tbound}
   R_j^{-1.96}+R^{-1.4}
                    +T_j^{-1}(e^{-j^{.6}}+ R^{-.3}).
\end{equation}
Here we used $A_j^2\lesssim R_j^{-2}$ and $A_j\lesssim1$.
For $t\ge t_j^+$ in each term we have in addition the matching
factor of \eqref{no:match}.

On $[a(j),t_j^+]$ integrate the first and last terms using
total length at most $6T_j/5$ and $n\ge j/C_*-1$. For example
$T_j R_j^{-1.96}=R_j^{-.96+o(1)}$. For the middle term use
\[
   \sum_{n\ge \max(n_0,\lfloor j/C_*\rfloor)}
              n^C T_n R_n^{-1.4}
                  \le C\exp(-c j/C_*)
\]
for some fixed $c>0$. On $[t_j^+,\infty)$ we have $n\ge j$,
so the norm in \eqref{mo:norms} costs at most $C T_j$
times the supremum of \eqref{no:tbound}, up to polynomial
factors, by \eqref{no:match}. There are at most $8j+1$
cells under consideration. All polynomial losses fit the
margin in \eqref{no:compareeq}.

\paragraph{Horizontal outputs on the same cells.}
A horizontal class produced in step $j$ is incident to step
$j$ and possibly step $j+1$. The original input is incident
only to $n_0$. If the output class also occurs as an input,
use the first bound of \eqref{no:match} on it. This pays for
the weight and the physical unit, leaving at least two
transverse factors with bound $R^{-2+o(1)}$. Otherwise the
count at the output must come from a row in an incident step.
This requires two transverse inputs there. They cover the
output weight. Indeed it can exceed one only for $t<T_j$,
when the waiting weight of step $j+1$ is at least that of
step $j$ provided both have entered. With the bounded change
of units between neighboring steps the two factors leave
$O(n^C A_j)$ after division by the physical unit.

A further transverse factor gives $R^{-1+o(1)}$, a correction
$c$ gives $R^{-1.45}$ and another head of the incident step
gives $O(n^C A_j)$. In the remaining case the path with
two transverse occurrences can have only one horizontal
head, since every head on the path is distinct and must be
accounted for. We therefore have the two donors of the row
with the indicated output. Here differentiation in the
output variable gives precisely the axial derivative in
Proposition~\ref{co:row}. The coefficient is given by
\eqref{co:time}. Restoring terms with a further head when
applying this formula costs the error already estimated.

Integrate terms requiring the two incident inputs up to
$t_{j+1}^+$ as for \eqref{no:tbound}. The total length is
$O(T_j)$. In the terms with one further transverse input
we can also use $T_j A_j=O(e^{j/F(j)})$ together with
$R^{-1+o(1)}\le\exp(-c j/C_*)$. This tends to zero
exponentially in $j$ since $C_*$ is fixed. After
$t_{j+1}^+$, both required transverse factors contain
$e^{-E}$, including in the model field, and the sum over
cells is negligible. Terms containing the output class
as an input use the integrable bound
$\sum_{n\ge j/C_*-1} T_n R_n^{-2+o(1)}$ throughout, with
the convention $n\ge n_0$.

\paragraph{Terms involving exterior variables.}
By \eqref{we:Dtail} and Cauchy--Schwarz we have
\[
               \|W_l v\|_\A\le R^{C C_*} e^{-E} .
\]
With two or more exterior inputs we spend at most $1.4 E$
of their combined exponential decay on $\widetilde w_i$.
The product of the input height weights pays for $W_{l(i)}$.
Thus even after the other factors $e^{O(n)}$ the result is
negligible.

With exactly one $v$ input use Hamiltonian symmetry to
interchange the distinguished endpoints in the derivative,
so the exterior site becomes the output and the selected
site is a mark. This interchange is for the momentum and
kinetic tests. For the error bounds we can keep the original
orientation, using
\[
         W_{l(i)}/W_{l(v)}\le
             \prod_{a\ {\rm nominal\ transverse}} W_{l(a)} ,
\]
where $l(v)$ denotes the grade of the exterior input. Indeed
the degree, cost and remainder estimates in \eqref{no:discard}
hold in absolute coefficient sums. All costs beyond the mark
are on nominal inputs, and the grade at any transverse
exterior endpoint is bounded below by divisibility from the
other heights. The losses on the selected output are as
above. The exception of a nominal transverse input below
$n/16$ is negligible since its decay dominates the largest
possible selected weight here. We may therefore use the
retained rules with one class mark.

A transverse exterior output in the reversed orientation
would belong to a class with a second transverse occurrence
in its step. That occurrence is selected. All transverse
classes of that step have therefore entered, a contradiction.
For an exterior horizontal class that has yet to enter,
the alternatives of a small position or an extra core
site are excluded by its size and by distinctness. Its
count would require that same class as input or a row in
an incident step with two transverse occurrences there.
Either would imply that the class has entered.

There remains a nonclass axial exterior site. The upper class
counts must still cancel, apart from the possible isolated
probe count. With a transverse selected mark we therefore
still have a matching input in its step by the leaf and
parity arguments. With a horizontal selected mark we have
either its class as input or two transverse inputs from an
incident step. Consequently the nominal inputs cover the
large weights and the physical unit of the selected mark.
The remaining factor $e^{-E} R^{O(C_*)}$ from the exterior
input suffices in either time norm. This proves the comparison
for $j\ge n/8$.

\paragraph{Steps with $n>8j$.}
Every horizontal output considered here satisfies
\eqref{no:cforce2}, while its weight is one. The model
field contains two transverse factors from steps which
have already ended, each with $e^{-E}$. Thus the normalized
integral is bounded by a constant times
$A_j^{-1}\sum_{n>8j}T_n R_n^{-2.6}$ plus a smaller term.

For a transverse output $i$ of step $j$ the weight is now
$e^E W_l$, $l=j+O(1)$. In a term with at least two transverse
inputs there is one of grade at most $l$. Indeed otherwise
their height sum has larger grade. That input has the factor
$e^{-E} W_l^{-1}$, both for a selected transverse site from
a step of index at most $j+O(1)$ and for $v$. For $v$ use
its weighted $\ell^2$ bound and convolve the other factors
in $\A$ before taking the fixed output. For the selected
input sum directly using $\sum_i i A_i<\infty$. The other
transverse input contributes $O(R^{-1+o(1)})$ in $\A$ by
\eqref{we:ws} and \eqref{we:Dtail}. Thus the weighted
bound in normalized units is $A_j^{-1} R^{-1+o(1)}$.
The square of its time norm is at most
\[
  C T_j A_j^{-2}\sum_{n>8j} T_n R_n^{-2+o(1)}
                  \le R_j^{-5+o(1)} .
\]
This also bounds the corresponding model terms.

With just one transverse input its absolute height is
that of the output. A correction $c$ or an axial exterior
factor suffices for the preceding estimate since their
absolute sums are smaller than $R^{-1}$. What remains is
the row of $\mathcal Q(Z)$ of Lemma~\ref{no:latepair}.
Its same-step error and diagonal are bounded in the
desired norm by \eqref{no:match} and \eqref{no:pairerr},
as above. For the rest of the row the absolute sum is
bounded by $\exp(-j F(j)^5)$. The height forces any
selected input to come from a step $j+O(1)$, so it has
the same $W_l$ and the corresponding $L^2$ bound. For an
exterior input use
\[
   \left(\int_{t> T_{8j+1}}
       \| e^E W_l\, v|_{\{|k_y|=|y_i|\}}\|_2^2\,dt\right)^{1/2}
                   \le C T_j^{1/2},
\]
by \eqref{we:v} and $\mu\gtrsim 1/T_j$ at this height.
Thus even allowing the full cost of time and amplitude
units, the latter contribution is at most
$C T_j A_j^{-1}\exp(-j F(j)^5)$ per output. This error
and the polynomial costs on the selected inputs fit
\eqref{no:compareeq}, finishing the proof.
\end{proof}

\subsection{The new selected amplitudes and controls}
Write $Y^0$ for the reference list on the selected sites in
physical units and $Y$ for the trial values and controls on
these sites. Regard the reference control as zero. Write
$\mathcal L^0$ for the derivative of the model field $\mathscr G$
at this reference, including its control derivative. The
physical response and controls together are denoted by
$\eta^{\rm ph}$, so $Y=Y^0+\eta^{\rm ph}$ with the zero
controls appended to $Y^0$. Define the new response by applying
Proposition~\ref{mo:inverse} to
\begin{equation}\label{no:input}
   P_s\mathscr F(t,X)-\dot Y^0-\mathcal L^0\eta^{\rm ph}
\end{equation}
with the indicated conversion to step units. Derivatives in
this formula are within the selected intervals.

\begin{proposition}\label{no:response}
This prescription obeys \eqref{we:respond}--\eqref{we:wdot}.
\end{proposition}
\begin{proof}
Decompose \eqref{no:input} as the sum of three differences
\begin{align*}
     &P_s\mathscr F(t,X)-\mathscr G(Y),\\
     &\mathscr G(Y^0)-\dot Y^0,\\
     &\mathscr G(Y)-\mathscr G(Y^0)-\mathcal L^0\eta^{\rm ph}.
\end{align*}
The first satisfies Proposition~\ref{no:compare}. For
the second, the cutoff errors at the two departures are
bounded after integration by $C(1+L_j)e^{-189L_j}$,
since the largest weight there is $e^{L_j}$. The final
cutoff costs at most $C\exp(-j^8/3+O(E(T_j)))$. We
used the estimates of Section~\ref{sec:motion} in local
time. The passage to neighboring units on the shared
coordinates is bounded.

Every term of the third difference contains at least two
responses or controls. We claim that its $\mathcal I_j$
norm is at most
\[
        C j^C \max_{|i-j|\le 1,\ i\ge n_0}(r_i^{\rm tr})^2 .
\]
On each row apply the matching rule to the two inputs.
When a transverse output has reached $t_j^+$ at least
one input is a transverse response in the same step, since
its transverse reference list then vanishes. Take this
response in weighted $L^2(dt/T_j)$ and all remaining factors
in supremum. Different grades cause no loss since
$W_{\rm out}\le\prod W_{\rm in}$. A horizontal output
after both incident steps uses two such $L^2$ factors and
Cauchy--Schwarz. Before those times use the polynomial
bounds on the profiles over intervals of bounded local
length. This proves the claim. Since
$r_{j+O(1)}^{\rm tr}/r_j^{\rm tr}$ is bounded and
$j^C r_j^{\rm tr}=o(1)$ for every fixed $C$, applying
\eqref{mo:inversebound} gives \eqref{we:respond}.

For pointwise derivative bounds, the new selected list
satisfies
\begin{equation}\label{no:deriv}
          \dot Y_{\rm new}= P_s\mathscr F(t,X)
                 +\mathcal L^0(\eta^{\rm ph}_{\rm new}
                                      -\eta^{\rm ph})
\end{equation}
on its amplitude components. In the linear terms current
and later steps cost at most $j^C A_j/T_j$ per site and
all past steps have a factor $e^{-E}$ when nonzero,
since their only nonzero differential is on the private
donors. The horizontal estimate for old classes follows
from \eqref{no:cforce2} because the linear differential
there is zero. The axial part of $\mathscr F(t,X)$ has
absolute first moment $R^{-1+o(1)}$. In fact momentum
allows one to place the first moment on one input. Use
the polynomial moment bounds of Lemma~\ref{we:basic}
and \eqref{we:Dtail} with \eqref{we:v} for that input.
There is at least one transverse factor left with
$\A$ norm at most $R^{-1+o(1)}$. Summing the first
moments of the linear terms over $O(n^2)$ sites costs
at most $R^{-1+o(1)}$ as well. This proves \eqref{we:Hdot}.

At transverse outputs the terms with two or more transverse
inputs give $O(R^{-2+o(1)})$ in $\A$. For a single
transverse input its height is fixed in absolute value.
Below index $.8 n$ the corresponding $W_l$ gives a
negligible bound. At all other selected outputs the first
coordinate has magnitude at least $c R^{.8}$. Thus
\eqref{ca:star} at exponent $.98$ and the small axial
$\A^{.98}$ norm give a gain $O(R^{-.8(.98)})$ per output.
Together with $R^{-1+o(1)}$ from the transverse input,
this suffices for \eqref{we:wdot} after summing the
polynomial number of sites and including the linear terms.
\end{proof}

\subsection{The forcing of exterior coordinates}
In the exterior space we will solve the linearized equation
at $N$, with the rotations frozen. Write $\mathscr F'(t,N)$ for its real derivative in
the interaction frame. Put
\begin{equation}\label{no:extforce}
  f_v=(\Pi-\Pi_a)\mathscr F(t,N)+
      \Pi\big(\mathscr F(t,N+v)-\mathscr F(t,N)
                                    -\mathscr F'(t,N)v\big).
\end{equation}
Since $\Pi_a\mathscr F(t,N)$ has already been used in
\eqref{no:cout}, the first term omits these components.
In the next section we shall use an additional multiplier.
For the moment let $Z$ be any weight between $1$ and $e^{E/10}$
equal to one except on the blocks \eqref{ge:block} generated
at steps $j$ with $n/3\le j\le 2n$, allowing fixed bounded
changes to these endpoints. Here and in what follows $Z$ as
a multiplier is distinct from the axial list of
Lemma~\ref{no:latepair}.
\begin{proposition}\label{no:source}
Uniformly on trials and on such $Z$,
\[
           \|\mu^{-1/2} Z M f_v\|_{L^2(dt;\ell^2)}=o(1).
\]
Moreover the values at the entry times $a(j)>0$ of the
newly entering part of $Y$ have summable $ZM$-weighted
$\ell^2$ norms with sum $o(1)$.
\end{proposition}
\begin{proof}
Write $f_v=f^{(0)}+f^{(2)}$ for the two terms displayed in
\eqref{no:extforce}. For the term at least quadratic in $v$
we have the pointwise estimate
\[
                  \|ZM f^{(2)}\|_2\le e^{-.8 E}.
\]
To see this, use \eqref{we:Dprod} in its version with
half powers. Put $W_l$ on all transverse inputs and $D$
on the nominal inputs. Put a full $D$ on one exterior
input taken in $\ell^2$, choosing an exterior input of
largest magnitude of frequency if it attains the overall
maximum. All other exterior inputs take $D^{1/2}$, so
each costs at most $R^{C C_*}e^{-E}$ in $\ell^1$ by
\eqref{we:Dtail}. With the first exterior input the
output factor $e^{E_1}$ cancels. The choices of distinguished
input cost at most a degree factor, absorbed by the gap in
radius. The remaining exponential decay absorbs $Z\le e^{E/10}$
and $R^{O(C_*)}$. Since $\mu^{-1}\lesssim T$ and the cell
length is $O(T)$, the sum of the squared bounds after
integration is at most $C\sum_{n\ge n_0}T_n^2 e^{-1.6 E(T_n)}$.

Consider $f^{(0)}$ first with all transverse inputs in steps
of index at least $n/8$. Every retained transverse output
belongs to a selected class by Section~\ref{no:retained},
since its step must contain another transverse occurrence.
A horizontal output outside $\Pi_a$ must also be selected.
Indeed a class that has not entered lies above the cut and
can come only from itself or from a row with transverse
occurrences in an incident step. The projection $\Pi-\Pi_a$
therefore leaves only the errors in \eqref{no:discard}.
They remain negligible after multiplication by $e^{E_1}Z$
and the time factors.

Allow now a transverse input from a step $i<n/8$. In the
absolute sum with weight $e^E W_l$ the sum over these inputs
is at most $C\sum_{i\ge n_0} i A_i$ by \eqref{we:respond}.
If a second transverse input has index $\le n/4$ it gives
another $e^{-E}$ after its $W$ weight. This gives the same
negligible bound as for $f^{(2)}$. If there are further
transverse inputs and they all come from steps of index
$>n/4$, the least grade $l=i+O(1)$ is attained just once.
The output has grade exactly $l$ and lies off the blocks where $Z$ can be larger than one,
since their grades are at least $n/3-O(1)$ by
Section~\ref{sec:geometry}. At this grade
$\mu^{-1}\lesssim T_l\le R^{1/8+o(1)}$. The other
transverse inputs give at least $R^{-1+o(1)}$ of decay
by \eqref{we:ws}. The contribution to the square of
the required norm on this cell is bounded by
\[
                   C T R^{1/8-2+o(1)}\le R^{-7/8+o(1)} .
\]

If there is only one transverse input and it has index
$i<n/8$, the absolute height of the output equals that
of the input. The bounds on $Z$ and $\mu$ still apply,
and any correction $c$ gains $R^{-1.45}$ by \eqref{we:c}.
Without $c$, Lemma~\ref{no:latepair} gives the column
bound $\exp(-i F(i)^5)$ off the selected set, which
we must now use over the whole time tail.

We check first that we may include $D$ on the output.
At degree $\le n^2$ with all other inputs of magnitude
$\le R^{1.5 C_*}$, the output has $D=1$. All remaining
terms have absolute sum in $D$ bounded by the low input
times $\exp(-n F(n)^{1.4})$, by \eqref{we:Dprod},
the degree estimate and the far tail of
Lemma~\ref{we:basic}. This additional bound is summable
over cells even with the time factors. On the common
height $\mu^{-1}\lesssim T_i$, and \eqref{no:match} for
step $i$ supplies
$\|e^E W_l w_a^s\|_{L^2(dt)}\le C A_i T_i^{1/2}$
for a fixed site $a$ on the interval where $n>8i$.
Thus the contribution of one low input to the asserted norm
is at most $C T_i A_i \exp(-iF(i)^5)$, apart from the
cell errors. The sum over $O(i)$ sites and $i\ge n_0$
is $o(1)$.

Finally the reference is zero at every entry $a(j)>0$
on the entering classes. At that time $D=W_l=1$ there
and $L_j\ge1.4 E(a(j))$ since $C_*>100 C_E$ and $F$
is nondecreasing. By \eqref{mo:wait}, $E_1\le E+1$ and
$Z\le e^{E/10}$ the weighted norm on these classes is at
most $C j^C A_j\exp(-.3 E(a(j)))$. This proves the
last assertion by summation.
\end{proof}

\section{The linear equation on the remaining coordinates}
\label{sec:exterior}
On the complement of the selected sites we have to solve
a linear boundary problem. At every positive entry time
the interval of an exterior coordinate ends and its terminal
value is prescribed by the corresponding trial value of $Y$.
On coordinates remaining exterior forever we use decay at
infinity. More precisely we solve
\begin{equation}\label{ex:linear}
       \dot v_{\rm new}=\Pi\mathscr F'(t,N)\Pi v_{\rm new}+f_v ,
\end{equation}
between entries. Across an entry we impose continuity on
the coordinates which stay exterior and take the left trace
of $v_{\rm new}$ in the departing coordinates to be the value
of $Y$ at entry. The forcing $f_v$ of \eqref{no:extforce}
and the rotations in the derivative are fixed in this
problem.

Write the homogeneous equation in complex form
\begin{equation}\label{ex:matrix}
              \I\dot v=A v+B\bar v,\qquad A^*=A,\quad B^t=B ,
\end{equation}
including both projections. The Hermitian and symmetric
identities follow by differentiation of the real Hamiltonian
with the trial rotations fixed. We use the same conventions
before projection when discussing a full column. For a matrix
or its conjugate define the following relative norm for a
diagonal weight $\mathscr M=ZM$, where $M,\mu$ are from
\eqref{we:mu} and $Z$ will be specified below.
\[
    [C]_{\mathscr M}
      =\|\mu^{-1/2}\mathscr M C\mathscr M^{-1}\mu^{-1/2}
                                                 \|_{\ell^2\to\ell^2}.
\]
All the absolute row and column estimates apply to the
operator norm via the Schur bound. We duplicate the weights
when working on $(v,\bar v)$.

The evolution generated by $-\I A$ preserves the unweighted norm. We
will estimate its commutator with $\mathscr M$. For $B$
we need a different argument. Two types of terms in $B$
can be large compared with $\mu$. One couples two exterior
transverse sites by an exchange of donor heights. We can
control it by increasing the weight on a finite block
during the transfer. The other couples an exterior axial
site to transverse sites. To treat it we shall use an
identity from the one-dimensional equation.

\subsection{The exceptional pairs}
Call step $n$ active at $T_n\le t\le t_n^+=6T_n/5$.
There is no active step in the remainder of cell $n$,
including the time before $T_{n_0}$ in the first cell.
The part of $w^s$ outside the active step satisfies
\[
                \sum_{\rm inactive} W_l |w_i^s|
                       \le C e^{-nF(n)/2}.
\]
In fact past steps have the factor $e^{-E}$. Later steps
and the first step before $T_{n_0}$ have zero reference
transverse values and the factor
$\exp(-\min(L_j,1.4 E))\le \exp(-n F(n))$ on their responses.

For an active step let $h=(x,y)=(\xi_h,\pm Y_h)$ run
through the transverse sites of that step. Its first
coordinate $x$ differs from those of all horizontal
classes, cores, tuning sites and the probe. Call the two
coordinates
\[
                     (x,0),\quad (p,y),\qquad |p|\le R^{1/2}
\]
a glancing pair for $h$. Both are exterior. Indeed $x$ is
not a horizontal class and a class at height $y$ would have
first coordinate of magnitude comparable to $R$. Neither
endpoint belongs to a block \eqref{ge:block}. The blocks
avoid the axis, and by Section~\ref{sec:geometry} at each
block site the absolute first coordinate is comparable to
the absolute height. Both endpoints have $D=W_l=1$ and
$\mu=E_1'$ during the active interval.

Define $B_g$ symmetrically on these pairs by taking the
part of $B$ with a single nominal transverse input,
unconjugated at $h$, and summing over $h$. Include every
axial input without any cost restriction. Its column from
$(x,0)$ is the derivative in $\bar z_x$ of the ordinary
transverse matrix acting on this one nominal transverse
input, with the rotations and the restriction
$|p|\le R^{1/2}$ applied. We set $B_g=0$ if there is no
active step.

The second type of exception comes from interchanging
unequal donor heights in a row with a transverse head.
For a positive block parameter $D_0$ let $\mathcal J_{D_0}$
be the set of steps at which that difference of squares
occurs. These steps are within a bounded distance of one
another. Define, for a sufficiently large fixed $C_1$,
\begin{equation}\label{ex:danger}
 d_{D_0}(t)=
 C_1\sum_{j\in\mathcal J_{D_0}}
 \frac{\one_{[T_j,t_j^+]}(t)}{T_j}
       \max_{e\text{ of step }j,\ \nu_c=2}
             |f^0_e(t/T_j)x_c^0(t)|.
\end{equation}
Here $f^0$ denotes the reference coefficient without the
added controls. The integral of this function is at most
$C_2 jF(j)$ for any $j\in\mathcal J_{D_0}$, by
\eqref{mo:gain}, with $C_2$ depending only on $C_1$ and the
geometry.

In each block we use the integral of $d_{D_0}$ to increase
the logarithm of the weight during the exceptional coupling.
We then bring the weight back to one, reserving part of
the derivative of $E_1$ for this decrease. Let $t^+$ be
the end of the last indicated interval and set
\[
 \theta_{D_0}(t)=
 \begin{cases}
     8\displaystyle\int_0^t d_{D_0}(s)\,ds,&t\le t^+,\\
     \big(\theta_{D_0}(t^+)-
                 (E_1(t)-E_1(t^+))/8\big)_+,&t>t^+ .
 \end{cases}
\]
Take $Z=e^{\theta_{D_0}}$ on $\mathcal B_{D_0}$, and $Z=1$
off the blocks. The blocks are disjoint since a first
coordinate identifies a unique class. We increase $C_E$
in Section~\ref{mo:weights} in terms of $C_2$ and take
$C_*$ sufficiently large afterwards. With these choices
\begin{equation}\label{ex:Zprop}
 \begin{gathered}
 1\le Z\le e^{E/10},\qquad
 Z>1\ \Longrightarrow\ n/3\le j\le2n
                \quad(j\in\mathcal J_{D_0}),\\
 \partial_t\log (ZM)\ge \tfrac12\mu+8d ,
 \qquad d(t,k)=d_{D_0}(t)\text{ on }\mathcal B_{D_0},
                 \quad d=0\text{ elsewhere}.
 \end{gathered}
\end{equation}
To check these claims take, for example,
$C_E>1000(C_2+1)$, increasing $C_*$ after making this choice.
For $Z>1$ we have $b(t)\ge j-O(1)$, so
$8 C_2 jF(j)< E(t)/10$. By $T_{2j}$ the increase of
$E_1$ since $t^+$ is at least $C_E j F(j)/2$, enough for
the descending part to have reached zero. This proves
the support assertion. Finally
$\partial_t\log D\ge-o(1)E_1'$ and the descending part
uses at most $E_1'/8$, proving the derivative bound
almost everywhere. In particular $Z$ meets the hypotheses
of Proposition~\ref{no:source}. The constant $C_1$ in
\eqref{ex:danger} is fixed independently of these choices
by the incidence bound below. We can now separate the
exceptional terms from those controlled directly by $\mu$.

\begin{lemma}\label{ex:split}
For $\mathscr M=ZM$ as above there is a splitting
\[
                B=B_g+B_d+B_s
\]
with $B_d$ supported within individual blocks and
$\|B_d|_{\mathcal B_{D_0}}\|_{2\to2}\le d_{D_0}$.
The matrix $B_d$ commutes with $\mathscr M$. Uniformly as $n_0$ increases,
\begin{align}
    [B_s]_{\mathscr M}&=o(1),&
    \|\mu^{-1/2}(\mathscr M A\mathscr M^{-1}-A)
                             \mu^{-1/2}\|_{2\to2}&=o(1).
                                                        \label{ex:small}
\end{align}
If $A_0$ is the projected ordinary transverse matrix of
$\mathcal B$ on the nominal axial list, zero on axial
variables and in the interaction frame, then
\begin{equation}\label{ex:A0}
  \|\mathscr M(A-A_0)\mathscr M^{-1}\|_{2\to2}
                  +\|B_g\|_{2\to2}\le R^{-1+o(1)} .
\end{equation}
The commutator bound in \eqref{ex:small} applies also to
$A_0$ alone.
\end{lemma}

\begin{proof}
We estimate the effects of the three weights separately.
\paragraph{Commutators.}
The scalar factor $e^{E_1}$ cancels. Consider first an entry
before restricting to a submatrix, and fix the nominal
inputs in it. By the signed height sum the ratio of $W$
at the two endpoints, in either direction, is at most the
product of the nominal transverse weights. Moreover if no
nominal transverse input of index $<n$ is present, either
the endpoint grades agree, or both grades are at least
$n-O(1)$. Indeed if the smaller grade were below all
nominal transverse grades it would have to occur twice.
In the latter case with both grades at least $n-O(1)$,
take $B_0$ sufficiently large to have $W=1$ at both
endpoints throughout the cell, using $t\le T_{n+1}$.
If an input of index $<n$ is present, its $W$-weighted
size contains $e^{-E}$. Consequently conjugation by $W$
has commutator error at most $C e^{-.9E}$ in the operator
norm by absolute sums. This argument applies to each
prescribed transverse degree as well.

Next conjugate these matrices by $D$. The additional
error is at most $R^{-C_*/5}$. For degree $\le n^2$
with all nominal letters of magnitude at most $R^{1.5 C_*}$
use \eqref{we:shift} with the input endpoint as the first
frequency. Otherwise \eqref{we:Dprod} bounds the ratio
of the endpoint weights by $R^{o(1)} C^d$ times the product
of the nominal weights. Apply the degree estimate or
the far tail estimate of Lemma~\ref{we:basic}. In either
direction the absolute sums are obtained by fixing one
endpoint and summing the nominal inputs, since momentum
determines the other endpoint. This proves both Schur
bounds.

Finally a nonzero commutator with $Z$ requires one endpoint
in a block of \eqref{ex:Zprop} and the other endpoint outside
that block. Mark the former. Its index and grade are $j+O(1)$
and $D_0$ has the required divisibility at
$m=\max(n_0,\lfloor n/20\rfloor)$. The third rule of
Section~\ref{no:retained} excludes every retained entry,
for either sign of the marked input. This includes separate
ordinary and anomalous matrices of any given transverse
degree, in particular $A_0$. For the other terms apply
\eqref{no:discard} with weights on the inputs, using
$e^{-E}$ for the exception of a low transverse input after
its $W$ weight. When the mark is the input, $D(t,k)=1$
there. In the reverse direction we use $D^{-1}\le1$ on
the unmarked endpoint with the same bound on the $W$ ratio.
There are only polynomially many possible marked sites by
\eqref{ex:Zprop} and the bound of two roots per sign at
each class. Thus even including the ratio of $Z$'s, at most
$e^{E/10}$, the entire new error is bounded by $e^{-.7E}$.

All three errors are $o(1/T)$. Since $\mu^{-1}\lesssim T$,
we obtain the two commutator bounds for $A,A_0$ and we can
estimate $B$ before conjugation by $\mathscr M$. Every
term in $A-A_0$ has at least one nominal transverse letter,
which gives the bound $R^{-1+o(1)}$ by \eqref{we:ws}.
The same estimate holds for $B_g$, since we restrict
entries of a matrix with one such letter and bounded
absolute sums of the axial inputs. This proves \eqref{ex:A0}.

\paragraph{The purely axial coefficients in $B$.}
Both endpoints are transverse, with opposite heights and
a common grade $l$. Thus $\mu$ is the same at these endpoints
and is bounded below by $c/T_l$. A correction $c_x$ among
the axial letters costs $O(R^{-1.45})=o(1/T)$, which
suffices at every grade. Use the remaining axial list of
\eqref{co:bounds}. Omit degrees above $l^2$ and the remainder
$\mathcal R$, with absolute matrix bound $O(e^{-c l^{3/2}})$
on this height. Both endpoints are conjugate positions
in the Hamiltonian. Their kinetic energies enter with
the same sign.
Their sum in absolute value is at least $2\cdot 2^l$,
while the allowed kinetic discrepancy is at most $e^{\sqrt l}$
by \eqref{ca:delta}.
As there are at most $l^2$ axial positions counting repetitions,
one positive axial input has size at least $c R_l/l$.
The fixed probe is smaller. The absolute sum on core and
tuning letters of such size is at most $\exp(-l F(l)^{1.5})$.
Indeed a core this large costs $\gtrsim lF(l)^2$ and a
tuning site costs still more, as in Lemma~\ref{we:basic}.
We can therefore mark a positive horizontal class of
index $j\ge l-O(\log l)$. The cost of choosing one
such occurrence is absorbed at the smaller analytic radius.
There are $O(j)$ classes at index $j$, with amplitudes
bounded by $C A_j$.

If $l<j-199j/F(j)$ their total contribution is $o(1/T_l)$.
In fact
\[
            \log(R_j/R_l) >
                 \tfrac{199}{2}(\log2)\, j/F(j)
                      >60l/F(l)
\]
for these indices. Summing $j^C R_j^{-1}$ from the smallest
such $j$ gives the bound by geometric decay. In the remaining
cases discard terms of cost $>1.06 j/F(j)$ beyond the mark.
By \eqref{co:bounds} this costs at most
\[
             C\sum_{j\ge l-O(\log l)}
                 j^C A_j e^{-1.06 j/F(j)}=o(1/T_l),
\]
since $(j/F(j))'$ is positive and bounded, and $R_j^{-1}$
decreases geometrically. The $O(\log l)$ displacement in the
lower limit costs only a polynomial in $l$.

The remaining terms obey Proposition~\ref{ar:testsprop}(iii)
with parameter $j$ and error of size at most $e^{\sqrt l}$.
Indeed $l\ge j-199j/F(j)$ implies divisibility of both
heights by $2^{\lfloor j/2-100j/F(j)\rfloor}$. For a horizontal
mark the alternative $g=p^2$ forces both heights to be
zero, which is impossible here. In the row alternative the
endpoints must be actual donors, since exchanging their equal
absolute heights gives just the original signs or their
reflection. These donors are selected as soon as that step
has entered.

There is one possible timing exception. A shared head
$\mathsf H_j$ may enter at $a(j-1)$ before step $j$ enters.
If $a(j-1)\le t<a(j)$ then $j-1\le C_*b(t)<j$ and
$L_{j-1}\ge1.4E(t)$ for large $n_0$. Such an input is
zero on the reference path at these times and its amplitude
has the extra factor $e^{-1.4 E(t)}$ by \eqref{mo:wait}.
Summing these inputs in absolute value gives $o(1/T)$.
The preceding estimates relative to $1/T_l$ may be taken
in supremum over $l$ since the spaces of fixed absolute
height are orthogonal. Thus all the purely axial coefficients
in $B$ satisfy the required relative bound.

\paragraph{Coefficients containing a transverse letter.}
Two such letters give $O(R^{-2+o(1)})$. A single one not
in the active step has already been seen to give an
additional exponentially small factor. There remains a single
letter at a transverse site $h$ of the active step $n$.
The two endpoints have grades $l_1,l_2$ allowing infinity,
with their signed height sum equal up to sign to $y_h$.
Suppose $\min(l_1,l_2)<n-199n/F(n)$. Since the active
grade is $n+O(1)$, the minimum has to occur twice and both
grades agree. The absolute matrix bound here is
$n^C R^{-1}$ from the active amplitudes. It is
$o(1/T_{l_1})$ by the same scale comparison as for the
purely axial coefficients. Again one takes the supremum
since the two grades agree.

In the remaining case the minimum of $l_1,l_2$ and the
active grade lies between $n-199n/F(n)$ and $n+O(1)$.
Consequently the remainder $\mathcal R$ and the tail
above degree $n^2$ have norm $o(1/T)$. By
\eqref{co:bounds} discard costs above $1.06 n/F(n)$
on the other letters. Indeed
\[
       n^C R^{-1}e^{-1.06 n/F(n)}=o(1/T).
\]
A correction $c$ gives an even smaller bound. In the
remaining list all the axial positions are $R^{o(1)}$.
This follows from the cost bound for classes and the
scale bounds for the cores and tuning lists. If the active
letter were conjugated, its kinetic energy, comparable
to $R^2$, would enter with the same sign as both endpoint
energies, which is incompatible with the kinetic cutoff.

For an unconjugated active letter the unknown endpoints
satisfy \eqref{ar:pair}. In the second moment allow the
kinetic error of size at most $\exp(\sqrt{n+O(1)})$.
In the case $g=p^2$, one endpoint is the selected site
$h$ or else the two form a glancing pair, since
$|p|\le R^{1/2}$. The former entries are projected away
and the latter are in $B_g$. We have used the full
axial sum in defining $B_g$. Any portion of that sum
discarded in the present estimates satisfies the same
absolute error bounds on the restricted entries.

In the row alternative the only exterior possibility is
an exchange of unequal absolute donor heights. Both
endpoints belong to the block whose parameter is the
absolute difference of their squared heights. The entry
with all the retained axial factors is bounded by
\begin{equation}\label{ex:entry}
       \frac{C}{T_n}|f_e^0(t/T_n)x_h^0(t)|
                         +o(1/T_n).
\end{equation}
Indeed Proposition~\ref{co:row} applies also to the
exchanged heights. The sum of kinetic energies is unchanged,
so \eqref{co:time} gives the same carrier phase.
The active head contributes an amplitude at most
$C A_n(|x_h^0|+r_n^{\rm tr})$, and the normalized row
coefficient in \eqref{mo:row} costs the factor
$O((T_n A_n)^{-1})$ in physical units. The errors of
\eqref{co:time}, the controls and the response give
$o(1/T_n)$ even after multiplication by any fixed
polynomial in $n$. In particular the latter two have
the factor $e^{-n^{.2}}$ in the scaled expression.

Take $B_d$ to be the symmetric reference terms on
these pairs, including their phases. Each endpoint
belongs to at most a bounded number of pairs since its
first coordinate identifies the original donor and the
incidence degree is bounded. Thus the row and column
sums give the bound \eqref{ex:danger} with a fixed $C_1$.
On both endpoints $W_l=D=1$ and $Z$ is the same, so the
weight commutes with $B_d$. Equality of weights also holds
on $B_g$. All restrictions in the pair argument permit
exchange of the endpoints, so the absolute bounds hold
with either endpoint fixed. The commutator estimates
therefore give \eqref{ex:small} after subtraction of
the two exceptions.
\end{proof}

\subsection{A one-dimensional inhomogeneous equation}\label{ex:qmode}
The glancing pairs have a common feature. In physical
variables the relevant column will have a term proportional
to the axial solution $W$. We will produce an approximate
solution of the inhomogeneous transverse equation for this
particular right hand side. In this way we avoid any
uniform separation assumption on the frequencies of the
limiting axial solution.

Let $z$ be the axial part of $\mathscr U N$, so its nonlinear
Fourier coordinates include the rotations. Between entries,
\eqref{we:Hdot} and \eqref{we:c} give
\begin{equation}\label{ex:defect}
 \|\I\dot z-(x^2+\chi_x(I(z)))z\|_{\A^1}\le R^{-.7}.
\end{equation}
Here $x^2$ acts as a multiplier in the horizontal frequency.
Indeed in the derivative of the rotation the actions are those
of $X=N+v$. Their difference from the nominal actions is
$O(e^{-E})$ in supremum norm. Apply \eqref{tu:tw} and
$\|z\|_{\A^1}\le n^C$ to this difference. The cost of the
first moment of $\dot c$ in \eqref{we:c} is $R^{o(1)}$ by
\eqref{we:moment}, except at the probe where $C R^{.1}$
suffices. The remaining derivative of $H$ is bounded by
$R^{-.8}$ in $\A^1$.

Use a spatial variable $\xi$ on the circle and
$D_\xi=-\I\partial_\xi$. The physical field $W=\Psi(z)$
and $V=2(|W|^2-M_z)$ satisfy
\begin{equation}\label{ex:phdefect}
 \I W_t=D_\xi^2 W+(|W|^2-2M_z)W+r,\qquad
              \|r\|_{\A^1}\le R^{-.65},\quad
              \|W\|_{\A^1}\le n^C .
\end{equation}
To obtain \eqref{ex:phdefect} apply the axial conjugacy to
\eqref{ex:defect}. Its derivative in $\A^1$ costs at most
$C(1+\|z\|_{\A^1})$ on the small absolute ball, since a
single first moment is assigned to one input in the
ordered series. All identities with time derivatives
in this section apply almost everywhere on open intervals
between entries. At fixed $n$ the spatial inputs have all
finite moments by their supports, terminal bounds and
\eqref{we:c}. The time derivatives have all these moments
locally, with the carrier powers included. Hence we can
compute the identities first in higher moment spaces
and use only the displayed bounds in the estimates.

\begin{lemma}\label{ex:primitive}
On each such interval in the active part of a cell there is
a scalar field $G$ satisfying
\begin{align}
 \|G\|_{\A}&\le R^{.12},&
 \|G\|_{\A^1}&\le R^{.24},\nonumber\\
 \|(\I\partial_t-D_\xi^2-V)G-W\|_{\A}&\le R^{-.002}.
                                                     \label{ex:G}
\end{align}
\end{lemma}
\begin{proof}
We choose an occupied nonlinear Fourier coordinate whose
frequency is large but substantially smaller than $R$.
For $n<11 n_0$ take $k=k_*$. Otherwise take the first
coordinate of a fixed private class $\mathsf P_j$,
$j=\lfloor n/10\rfloor$. Make one such choice for the
whole active part of the cell. Write $K=|k|$. We have
\begin{equation}\label{ex:k}
       R^{.008}\le K\le R^{.11},\qquad
            |z_k|\ge n^{-C}/K .
\end{equation}
For the probe this follows from
$k_*=2^{\lfloor n_0/20\rfloor}+d_*\asymp R_{n_0}^{1/10}$,
the fixed positive $\epsilon_*$ and \eqref{we:c}.
Indeed $1/110>.008$. For the private class, $K\asymp R_j$
and the reference has already attained its terminal
amplitude, a fixed positive multiple of $\delta_j A_j$.
The perturbation in \eqref{we:respond} is $o(\delta_j A_j)$.

Put $a=e^{\I k^2t}z_k$. We need an estimate both for
the derivative of this coordinate and for the effect of
the change of variables on its value.
\begin{equation}\label{ex:ak}
     |\dot a|\le n^C K^{-3}+R^{-.7}/K,\qquad
                  |W_k-z_k|\le n^C K^{-3/2}.
\end{equation}
The first bound follows from \eqref{ex:defect},
$|z_k|\le n^C/K$ and
$|\chi_k(I(z))|\le n^C/K^2$. For the latter use
\eqref{tu:tw} and the first moment as after \eqref{tu:vac}.
For the second bound of \eqref{ex:ak} omit the tail of degree
$d>n^2$ in $\Psi-\Id$ at cost $C e^{-c n^2}$. Momentum
gives one input of magnitude at least $K/d$. If a second
input exceeds $K^{1/2}$, the first moments on these two
inputs give a factor $d K^{-3/2}$ at polynomial cost.
Otherwise use the expansion of a vacant column in
Appendix~\ref{app:axial} on the single large input.
Its magnitude is then comparable to $K$, since all the
others together can change the frequency by at most
$n^2 K^{1/2}$. The other inputs have size at most
$K^{1/2}+2$. The leading column is the identity on the
positive component and zero on the opposite component.
After subtraction of the identity, the column costs at
most $C d K^{-1/2}$ in addition to the geometric
coefficient bounds. The large input itself gains $d/K$
using its first moment. This proves the second estimate,
including the polynomial cost of summing choices of
letters. The first estimate will be used to differentiate
a reciprocal. That is why we take the slowly rotating
coordinate $a$ from the nonlinear Fourier variables.

Let $\Phi=e^{\I k\xi-\I k^2t}$ and define
\begin{align}
 F_k&=\Phi(1+f+g),\nonumber\\
 f&=-\sum_{q\ne p,\ p\ne k}
       \frac{W_q\bar W_p e^{\I(q-p)\xi}}{(k-p)(q-p)},&
 g&=\frac{1}{4k^2}D_\xi^{-1}(V D_\xi^{-1}V).
                                                   \label{ex:fg}
\end{align}
The inverse derivative has zero constant mode.
We claim that, writing $L=\I\partial_t-D_\xi^2-V$,
\begin{equation}\label{ex:F}
      L F_k=-2 e^{-\I k^2 t}\bar W_k W
                    +O_{\A}\big(n^C(K^{-2}+R^{-.65}/K)\big).
\end{equation}
We first compare the bilinear expression in $f$ with
$-D_\xi^{-1}(W\bar W)/k$. For two arbitrary inputs
$U_1,U_2$ the difference in $\A$ is bounded by
\[
        C K^{-2}\|U_1\|_{\A^1}\|U_2\|_{\A^1}.
\]
In fact for $|p|\le K/2$ use
$|(k-p)^{-1}-k^{-1}|\le 2|p|/K^2$ and $|q-p|\ge1$.
When $|p|> K/2$ and $|q|\le K/4$, we gain $4/K$ from
$1/|q-p|$ and a further $2/K$ from the moment at $p$.
If $|q|>K/4$, use the two moments instead. These bounds
include the missing $p=k$ in the comparison. It follows
that
\[
    f=-D_\xi^{-1} V/(2k)+O_{\A}(n^C/K^2),\qquad
      \|f\|_\A\le n^C/K,\qquad \|D_\xi f\|_\A\le n^C .
\]
The last bound follows directly by canceling $q-p$.

Apply $\I\partial_t-D_\xi^2$ to $\Phi f$ first using
only the free derivatives on the two fields. The multiplier
on a summand is
\[
       k^2+q^2-p^2-(k+q-p)^2=-2(k-p)(q-p).
\]
This cancels $-V\Phi$ from $L\Phi$, apart from
\[
   -2\Phi\sum_{q\ne k} W_q\bar W_k e^{\I(q-k)\xi}
       =-2e^{-\I k^2t}\bar W_k W+2|W_k|^2\Phi .
\]
The last term is $O_\A(n^C/K^2)$. For the nonlinear
derivatives let $N_W=(|W|^2-2M_z)W$. The leading bilinear
expression involves $N_W\bar W-W\bar N_W=0$. The remainder
therefore costs $n^C/K^2$, and the contributions of $r$
in \eqref{ex:phdefect} cost $n^C R^{-.65}/K$.

It remains to cancel the term of order $1/k$ in $-V f$.
Put $U=D_\xi^{-1}V$. The identity $D_\xi U=V$ gives
$V U=D_\xi(U^2)/2$, whose integral is zero. Thus
$g=(U^2-\int U^2)/(8k^2)$ and
$-2kD_\xi g=-V U/(2k)$. This is the desired cancellation
in
\[
     L(\Phi g)=\Phi(\I g_t-2kD_\xi g-D_\xi^2 g-Vg).
\]
We have $\|D_\xi^{-1}\partial_t V\|_\A\le n^C$. Indeed
in the free part of the equation for $W\bar W$ the
multiplier after the inverse derivative is, up to sign and
a constant, $(q^2-p^2)/(q-p)=q+p$. The nonlinear terms
cancel as above and the errors follow from
\eqref{ex:phdefect}. The mass derivative is constant
in space. Since $D_\xi U=V$ and $\|V\|_{\A^1}\le n^C$,
this proves that $g_t,D_\xi^2g,Vg$ all have norm at most
$n^C/K^2$ in $\A$. This proves \eqref{ex:F}.

Finally put $G=-F_k/(2\bar a)$. By \eqref{ex:k} and
\eqref{ex:ak}, the coefficient of $W$ in $LG$ differs
from one by at most
\[
 \left|\frac{e^{-\I k^2 t}\bar W_k}{\bar a}-1\right|
               \le n^C K^{-1/2} .
\]
Differentiating the reciprocal costs at most
$n^C(K^{-1}+K R^{-.7})$. The remaining errors from
\eqref{ex:F} are at most $n^C(K^{-1}+R^{-.65})$ after
division. Also $\|F_k\|_{\A}\le n^C$ and
$\|F_k\|_{\A^1}\le n^C K$ from the estimates on $f,g$,
so the bounds for $G$ are $n^C K$ and $n^C K^2$,
respectively. The range \eqref{ex:k} turns these three
estimates into \eqref{ex:G}.
\end{proof}

\subsection{The glancing columns after the change of variables}
We use the usual transpose $K^t$ without complex conjugation.
All the following matrix entries are in the interaction frame
unless specified otherwise.
The preceding equation will now be used to build an
infinitesimal change of variables in \eqref{ex:matrix}.
We seek to write $v=u+K\bar u$. For this we need
the following matrix equation up to an error smaller than
the rate in \eqref{we:mu}. Here $K$ is a matrix, distinct
from the magnitude of the occupied frequency used in
Lemma~\ref{ex:primitive}.
\begin{proposition}\label{ex:glance}
There is a symmetric matrix $K=K^t$ supported on the glancing
pairs, zero off the active intervals, such that between entries
and the endpoints of active intervals
\begin{align}
   \|K\|_{2\to2}&\le R^{-.85},\label{ex:Ksize}\\
   \|\mathscr M(\I\dot K-AK-K\bar A-B_g)
                         \mathscr M^{-1}\|_{2\to2}
                                      &\le R^{-1-.0005}.
                                                    \label{ex:Kres}
\end{align}
It commutes with $\mathscr M$ and $\mu$, and the sum of its
jump norms on the half-line tends to zero with the initial
index.
\end{proposition}
\begin{proof}
Take one active site $h$ with first coordinate $x$ and
signed height $y$. We construct a column from the conjugate
axial coordinate at $x$ into the transverse space at height
$y$. We work first before removing rotations and include the
kinetic energies. Identify the components
$(v_{p,y},\bar v_{-p,-y})_{p\in\Z}$ with a pair of functions
of $\xi$, using horizontal exponentials $e^{\I p\xi}$ in
both. The linearized operator at $W=\Psi(z)$ in the original
physical variables of the mass gauge has the form
\begin{equation}\label{ex:Hphys}
 H^{\rm p}=
 \begin{pmatrix}
 D_\xi^2+y^2+V & W^2\\
 -\bar W^2 & -D_\xi^2-y^2-V
 \end{pmatrix}
\end{equation}
in the equation with $\I\partial_t$ on the left.
Write $H^{\rm c}$ for the corresponding operator in the
canonical chart of Proposition~\ref{ca:nf}. Its nonlinear
part is given by the transverse matrix of $\mathcal B$,
with the doubled signs. Write $S=S_y(z)$ for the transverse
derivative of $\mathcal T$ at the axis acting from the latter
chart to the former. Both $S,S^{-1}$ and their first two
derivatives on unit absolute inputs are bounded in the
absolute operator norm. At a horizontal endpoint $p$ the
column or row sums of $S-\Id$, of $S^{-1}-\Id$, and of the
nonlinear part of $H^{\rm c}$ are $O(\langle p\rangle^{-.98})$
by Proposition~\ref{ca:nf} and Lemma~\ref{we:basic}.

The change of variables intertwines the two linearized
equations along an exact axial orbit. More explicitly let
$Z_0$ be the right hand side for $\dot z$ in
\eqref{tu:axial} with its conjugate component. At any
smooth axial input,
\begin{equation}\label{ex:conjugate}
        \I\,dS[Z_0]+S H^{\rm c}=H^{\rm p} S .
\end{equation}
Indeed differentiate the conjugacy along this axial flow
on a transverse variation. At the axis the first derivative
is block diagonal, since a single transverse height cannot
give an axial output or conversely. Thus the derivative of
the transformed variation in physical time produces
$\I\,dS[Z_0]$ in addition to $S H^{\rm c}$. We first apply
this identity to smooth variations, differentiating in
higher moment spaces. Along the trial $\dot z-Z_0$ satisfies
\eqref{ex:defect}, so the only extra term is
$\I\,dS[\dot z-Z_0]$, bounded on $\A$ by $C R^{-.7}$.
Thus
\begin{equation}\label{ex:intertwine}
  (\I\partial_t-H^{\rm p})S
              =S(\I\partial_t-H^{\rm c})+O_{\A\to\A}(R^{-.7})
\end{equation}
on the trial, with the left derivative acting on the entire
product.

Use complexified variations, writing $e_x(\xi)=e^{\I x\xi}$.
Set
\[
  \sigma_x=e^{\I\Omega_x^\infty t-\I\phi_x(t)},\qquad
  u=(0,\sigma_x\,\mathbf e_x),\qquad
  g=w_h^s e^{-\I(x^2+y^2)t}(e_x,0).
\]
Here $\mathbf e_x$ on the axial variable list is a unit
coordinate vector in the conjugate list, so the conjugate
physical field at linear order has exponential $e^{- \I x\xi}$.
In particular $dH^{\rm c}[u]g$ gives on its upper component
the desired column before restricting its output or removing
the transverse rotations. The amplitude $w_h^s$ already
contains the physical normalization. We have
\begin{align}
   \|\dot u-dZ_0[u]\|_{\A}&\le R^{-.9},&
   \|(\I\partial_t-H^{\rm c})g\|_{\A}
                                     &\le C R^{-1.6} .
                                                  \label{ex:resug}
\end{align}
For the first bound, differentiation of $\sigma_x$ gives the
conjugate carrier with the shift at $I(X)$. The difference
of this shift from the nominal one is $O(e^{-E})$. The
derivative of the actions in the direction $u$ has just
one nonzero entry, of magnitude $|z_x|\le n^C/R$ by the
first moment. Applying \eqref{tu:tw} and multiplying by the
bounded absolute sum of $z$ gives the first bound. For
the second, the time derivative of the exponential gives
the kinetic part of the column. The remaining derivative
is bounded by \eqref{we:wdot}, and the nonlinear part of
$H^{\rm c}$ costs at most $C R^{-.98}|w_h^s|$.

We now differentiate \eqref{ex:conjugate} in direction
$u$. In the resulting operator identity the terms involving
the derivative of $S$ are
\[
 \I d^2S[u,Z_0]+\I dS[dZ_0[u]]+
             dS[u]H^{\rm c}-H^{\rm p}dS[u] .
\]
By \eqref{ex:defect} and \eqref{ex:resug}, the first two
can be replaced with $\I\partial_t(dS[u])$ at cost
$O(R^{-.7})$ before multiplication by $g$. In the third
term acting on $g$ replace $H^{\rm c}g$ by $\I\dot g$
at cost $O_\A(R^{-1.6})$. Thus, using
$\|g\|_\A\le C A_n$, we obtain
\begin{equation}\label{ex:column}
 S\,dH^{\rm c}[u]g
       =dH^{\rm p}[u]Sg
            -(\I\partial_t-H^{\rm p})(dS[u]g)
                         +O_\A(R^{-1.5}).
\end{equation}
This calculation avoids estimating a kinetic derivative
of $S$ in isolation.

We evaluate the first term on the right of \eqref{ex:column}.
In the axial derivative one has
\begin{equation}\label{ex:lift}
       dW[u]=O_\A(R^{-.18}),\qquad
       d\bar W[u]=\sigma_x e^{-\I x\xi}+O_\A(R^{-.18}).
\end{equation}
To see this, restrict the old axial inputs to magnitudes
at most $R^{.2}$. By the first moment and the ordinary
derivative bounds, the error in the column is
$O_\A(n^C R^{-.2})$. In particular the coordinate $x$
has become vacant. Since $|x|\gtrsim R$, the vacant column
expansion of Appendix~\ref{app:axial} gives the stated
leading terms, the tail above degree $n^2$ being negligible.
The direction $u$ is a conjugate variation, so the leading
variation of $V$ is $2 W \sigma_x e^{-\I x\xi}$, up to
the mass derivative of size $O(n^C/R)$ and the errors in
\eqref{ex:lift}. Similarly the lower left entry of
$dH^{\rm p}[u]$ has leading term
$-2\bar W\sigma_x e^{-\I x\xi}$. Replacing $Sg$ by $g$
costs $O_\A(R^{-.98}|w_h^s|)$ by the column estimate.
On multiplication by $g$ the two spatial exponentials
cancel, giving
\begin{align}
  dH^{\rm p}[u]Sg &=
   \alpha(t)e^{-\I y^2t}
             \binom{2W}{-2\bar W}+O_\A(R^{-1.15}),
              \label{ex:physsource}\\
   \alpha(t)&=w_h^s(t)e^{-\I x^2t}\sigma_x(t),\qquad
       |\alpha|\le R^{-1+o(1)},\qquad |\dot\alpha|\le C R^{-1.6}.
                   \nonumber
\end{align}
For the derivative of $\alpha$ use \eqref{we:wdot}. The
remaining carrier derivative after cancellation of $x^2$
is multiplication by $\I \chi_x(I(X))$, with
$|\chi_x(I(X))|\le n^C/R^2$ by the first moment and
\eqref{tu:tw}.

We solve for this source to sufficient accuracy in the physical
variables. Write $P_0$ here for the projection to $|p|\le R^{.35}$,
and take
\[
   \psi=2G,\qquad
   \omega=-\frac{2P_0\bar W+(P_0\bar W)^2 P_0\psi}{2y^2},
      \qquad J_h=\alpha e^{-\I y^2t}(\psi,\omega)^t .
\]
The two scalar operators after removing the common height
carrier are $\I\partial_t-D_\xi^2-V$ and
$\I\partial_t+D_\xi^2+2y^2+V$. Lemma~\ref{ex:primitive}
gives $(\I\partial_t-D_\xi^2-V)\psi=2W+O_\A(R^{-.002})$.
The lower equation has the additional term
$+\bar W^2\psi$ on the left. We have chosen $2y^2\omega$
to cancel this term and to supply $-2\bar W$. The error is
controlled by the estimates
\[
 \|(1-P_0)\psi\|_\A\le C R^{-.11},\qquad
 \|(1-P_0)W\|_\A\le n^C R^{-.35}
\]
from \eqref{ex:G} and the first moment of $W$. They give
$\|2y^2\omega+2\bar W+\bar W^2\psi\|_\A\le R^{-.09}$.
Using the equations for $\psi,W$ after applying $P_0$ gives
\[
       \|\partial_t P_0\psi\|_\A\le C R^{.82},\qquad
       \|\partial_t P_0 W\|_\A\le C R^{.7}.
\]
Here the factors for two derivatives are bounded by
$R^{.7}$ and $\|\psi\|_\A\le 2R^{.12}$.
Since $|y|\asymp R$, the formula for $\omega$ gives
\[
    \|\omega\|_\A\le C R^{-1.88},\qquad
    \|\partial_t\omega\|_\A+\|D_\xi^2\omega\|_\A
                                      \le C R^{-1.1}.
\]
For the last term we used the support $|p|\le 3R^{.35}$.
These estimates also cover $W^2\omega$ in the upper equation.
On multiplying both equations by $\alpha$ and accounting for
its derivative we obtain
\[
   \|J_h\|_\A\le R^{-.87},\qquad
   (\I\partial_t-H^{\rm p})J_h
             =dH^{\rm p}[u]Sg+O_\A(R^{-1-.0015}) .
\]
To return to the canonical variables put
$K'_h=S^{-1}(J_h-dS[u]g)$. Its norm is $O(R^{-.87})$.
By \eqref{ex:column} the physical operator applied to
$S K'_h$ gives $S\,dH^{\rm c}[u]g$ up to
$O_\A(R^{-1-.0015})$. In \eqref{ex:intertwine} the error
on $K'_h$ is $O_\A(R^{-.7-.87})$. We conclude that
\begin{equation}\label{ex:Kprime}
  (\I\partial_t-H^{\rm c})K'_h
                   =dH^{\rm c}[u]g+O_\A(R^{-1-.0014}),
             \qquad \|K'_h\|_{\A}\le C R^{-.87}.
\end{equation}

Keep the upper component of $K'_h$ and restrict it to
$|p|\le R^{1/2}$. We check the errors both in and outside
this projection. First, at height $y$ the anomalous matrix of
$H^{\rm c}$ has absolute row and column sums $O(R^{-.9})$.
Indeed for a retained term of degree at most $n^2$ the
kinetic energies of the two transverse endpoints have the
same sign and sum in magnitude to at least $2y^2$. One
axial input must therefore have magnitude $\gtrsim R/n$.
Use the $.98$ moment on this input, and the degree and
remainder bounds at grade $n+O(1)$ on the omitted terms.
Thus the lower component gives a negligible contribution
to the upper equation.

For the ordinary nonlinear matrix, the restriction to
entries with at least one endpoint of horizontal magnitude
above $R^{1/2}$ has absolute row and column sums
$O(R^{-.49})$ by \eqref{ca:star}. The kinetic term is
diagonal and commutes with this projection. Consequently
the truncation error in the equation for the upper component
is $O_\A(R^{-1.3})$ by \eqref{ex:Kprime}, including the
ordinary output beyond the projection. Here the right hand
side $dH^{\rm c}[u]g$ has been projected as well.

Multiply the retained upper coefficients by
$e^{\I(p^2+y^2)t}$ and insert them in a matrix $K_1$ as a
column at $x$. Add over the active sites $h$. Its rows are
transverse and its columns axial. Since this support is
exterior, we can apply $\Pi$ to the equation and use the
projected matrix $A_0$. The rotation removes the kinetic
term. By the definition of $B_g$,
\[
    \I\dot K_1-A_0K_1= B_{g,1}+O_{2\to2}(R^{-1-.0012}),
\]
where $B_{g,1}$ is the transverse-from-axial part of $B_g$.
Only polynomially many columns were added and the absolute
column norm dominates the Euclidean norm. We have
$K_1\bar A_0=0$ because $A_0$ vanishes on the axial space.
Transposing and using $A_0^t=\bar A_0$ gives the required
identity for $K=K_1+K_1^t$ with $A_0$ instead of $A$,
in ordinary operator norm. The weight $\mathscr M$ is
identical on all endpoints of $K,\dot K,B_g$. By the
proof of Lemma~\ref{ex:split} we have the absolute bound
$\|\mathscr M A_0\mathscr M^{-1}-A_0\|_{2\to2}=o(1/T)$.
As $\|K\|_{2\to2}\le R^{-.85}$ by the column construction,
the error after conjugating the two terms with $A_0$ by
$\mathscr M$ is $o(R^{-.85}/T)$. Replacing $A_0$ with $A$
adds $O(R^{-.85-1+o(1)})$ by \eqref{ex:A0}. This proves
\eqref{ex:Ksize} and \eqref{ex:Kres}. On the same support
$\mu=E_1'$, so $K$ commutes with both weights.

All the expressions defining $K$ are locally absolutely
continuous between entries and the endpoints of active
intervals. There are $O(C_*+1)$ possible jumps per cell
since the entering steps have $j/C_*\in[n,n+1]$. Each
jump costs at most $C R_n^{-.85}$ in operator norm, so
the sum is $o(1)$ as $n_0$ tends to infinity.
\end{proof}

\subsection{Backward estimate and existence}
The estimate for $K$ lets us remove the glancing term. The
cost of the remaining exceptional blocks will be paid by the
positive logarithmic derivative in \eqref{ex:Zprop}.
\begin{proposition}\label{ex:inverse}
For the forcing \eqref{no:extforce} and prescribed left
values at entries, \eqref{ex:linear} has a unique solution
in the class
\begin{equation}\label{ex:norm}
      \sup_t\|\mathscr M v_{\rm new}(t)\|_2
        +\|\sqrt\mu\,\mathscr M v_{\rm new}\|_{L^2(dt;\ell^2)}
                         <\infty .
\end{equation}
Its norm here tends to zero uniformly on trials as the
starting index increases. It satisfies all conditions in
part (iii) of Section~\ref{we:trial}.
\end{proposition}
\begin{proof}
Write $\mathfrak A=\diag(A,-\bar A)$ and for any symmetric
matrix $B_*$ write
\[
  \mathfrak B_*=
   \begin{pmatrix}0&B_*\\-\bar B_*&0\end{pmatrix},\qquad
  \mathfrak K=\begin{pmatrix}0&K\\\bar K&0\end{pmatrix}.
\]
Use doubled variables and make the substitution
$ (v_{\rm new},\bar v_{\rm new})^t=(\Id+\mathfrak K)u$.
Both this map and its inverse are bounded by
$1+O(R^{-.85})$ in each weighted norm, by the size and
support of $K$. Define
\[
 \mathfrak R=\I\dot{\mathfrak K}
              -[\mathfrak A,\mathfrak K]-\mathfrak B_g .
\]
Its upper right entry is the expression under conjugation
in \eqref{ex:Kres}, and the lower left is the negative
conjugate of that expression. By $\mu^{-1}\lesssim T$ this
gives $[\mathfrak R]_{\mathscr M}=o(1)$. Between jumps,
\[
   \I\dot u=\mathfrak A u+\mathfrak B_d u+
                  \mathfrak E u+ f',
   \qquad
       [\mathfrak E]_{\mathscr M}=o(1),\qquad
       \|\mu^{-1/2}\mathscr M f'\|_2
                   \le C\|\mu^{-1/2}\mathscr M f_v\|_2 .
\]
In detail, subtracting
$(\Id+\mathfrak K)(\mathfrak A+\mathfrak B_d)$ from
$(\mathfrak A+\mathfrak B)(\Id+\mathfrak K)
   -\I\dot{\mathfrak K}$ gives
\[
  (\Id+\mathfrak K)\mathfrak E
        =\mathfrak B_s-\mathfrak R+
           (\mathfrak B_s+\mathfrak B_g)\mathfrak K+
           [\mathfrak B_d,\mathfrak K] .
\]
The last two matrices in the commutator have disjoint
support, so both products vanish. The product
$\mathfrak B_s\mathfrak K$ is small in the relative
norm since $\mathfrak K$ commutes with the weights.
The product $\mathfrak B_g\mathfrak K$ has ordinary norm
$O(R^{-1-.85+o(1)})=o(1/T)$ on its common weight space
by \eqref{ex:A0}. Multiplication by
$(\Id+\mathfrak K)^{-1}$ preserves the relative estimates,
and $f'$ is obtained by applying the same inverse to
$\I(f_v,\bar f_v)^t$. In fact \eqref{ex:linear} is written
for $\dot v_{\rm new}$, so multiplication by $\I$ applies to
both components after adjoining the conjugate equation. These
identities prove the stated bounds.

The direction of the energy estimate is important since we
prescribe terminal data. Set $U=\mathscr M u$. In the real
scalar product of $\dot U$ with $U$ the contribution of
$-\I\mathfrak A$ vanishes by Hermitian symmetry, while
the commutator with $\mathscr M$ and the term from
$\mathfrak E$ together cost $o(1)\|\sqrt\mu U\|_2^2$.
The absolute contribution of $\mathfrak B_d$ is at most
$\sum_k d(t,k)|U_k|^2$ in the doubled space by the block
bound of Lemma~\ref{ex:split}. With \eqref{ex:Zprop} and
Cauchy--Schwarz for the forcing, we obtain
\begin{equation}\label{ex:energy}
   \frac{d}{dt}\|U\|_2^2\ge
        c\|\sqrt\mu U\|_2^2
                  -C\|\mu^{-1/2}\mathscr M f_v\|_2^2 .
\end{equation}
We can, for example, spend a quarter of the positive
$\mu$ contribution on the forcing. At a jump of
$\mathfrak K$ or an entry time the backward transition
satisfies
\[
   \|U(t-)\|_2\le(1+C\|\mathfrak K(t+)-\mathfrak K(t-)\|)
                     \|U(t+)\|_2+C\|\mathscr M y_{\rm ent}(t)\|_2 ,
\]
where $y_{\rm ent}$ is zero or the data on the newly entered
coordinates. This follows by embedding the right list by zero
on those coordinates and using the continuity of the weights.
No entering coordinate lies in the support of $\mathfrak K$
on either side, since that support contains no class.

On a bounded time interval the equation for $U$ is a linear
integral equation with bounded strongly measurable operators
on $\ell^2$ between jumps and with integrable forcing.
Indeed the logarithmic derivatives of the weights are
bounded there. The matrix bounds are those just proved,
and $K$ has only finitely many nonzero entries locally.
For measurability one can first take finitely many input
and output sites, then fix the input support and increase
the output projection to the identity, and finally pass to
the limit in the inputs by the norm bounds. This argument
also justifies the energy estimate for any solution in
\eqref{ex:norm} given initially in coordinates. Multiplying
each coordinate by its weight gives the same integral
equation since the resulting right hand side is locally
integrable in $\ell^2$. The projections are fixed between
entries. Successive integration on short intervals solves
the equation in either direction. All changes preserve
the subspace of conjugate pairs.

Impose zero final data at a finite time away from the jumps.
Use the given left traces on newly entering coordinates as
we cross the entries backwards. Integrating
\eqref{ex:energy} and using the jump estimates gives
\begin{equation}\label{ex:finalbound}
    \sup_t\|U\|_2+\|\sqrt\mu U\|_{L^2(dt;\ell^2)}
          \le C\left(\|\mu^{-1/2}\mathscr M f_v\|_{L^2(dt;\ell^2)}
                          +\sum_t\|\mathscr M y_{\rm ent}(t)\|_2\right)
\end{equation}
on that interval, with $C$ independent of the final time.
Indeed multiply $U$ by a scalar step function whose ratio
of right to left limits at each jump equals the factor
$1+C\|\mathfrak K(t+)-\mathfrak K(t-)\|$. It is bounded
above and away from zero uniformly by the summable jump
estimate. This removes the multiplicative losses. The
remaining jump of size at most $a$ in the norm adds at
most $C a\sup\|U\|_2+C a^2$ to the squared bound. Sum
these contributions, take the supremum in the lower
endpoint of integration and absorb the linear term with
the scalar quadratic inequality. Integrating over the
whole interval then gives the asserted integral bound.
For nonzero final data the final norm is simply added
inside the parentheses.

Extend the finite interval solutions by zero beyond their
final times. There is no additional jump. The difference
of two such solutions has only the forcing and the entry
data between their terminal times. By
Proposition~\ref{no:source} and \eqref{ex:finalbound}
the solutions are Cauchy in \eqref{ex:norm}. Passing to
the limit in the integral equation on compact intervals
proves existence, and the norm tends uniformly to zero
as $n_0$ increases. For uniqueness, a difference of two
solutions satisfies the homogeneous estimate. Since
$\mu\ge E_1'$ and $\int_0^\infty E_1'(s)\,ds=\infty$,
the integral bound yields times tending to infinity,
away from all jumps, with $\|U\|_2\to0$. The estimate with
nonzero final norm gives the zero solution.

Since $Z\ge1$ we have \eqref{we:v}. The matrix in
\eqref{ex:linear} has bounded unweighted row sums, and
the full nominal force is $o(1)$ in absolute norm as
it contains a transverse input. The terms at least
quadratic in $v$ in \eqref{no:extforce} also have this
bound. Hence \eqref{ex:linear} gives
$|\dot v_{{\rm new},k}|\le1$ for large $n_0$. Reflection
of the equation and the entry data now gives evenness in
height by uniqueness.
\end{proof}

\section{The solution and its kinetic tail}\label{sec:solution}
\subsection{A continuous map of a compact convex set}
Fix the choices of parameters and of the integer sites as
above. We first construct a solution for each sufficiently
small choice of the three positive amplitudes and all
sufficiently large even $n_0$ in terms of that choice. In
Section~\ref{sec:defect} we shall specify how small they
must be for the last quantitative conclusions.

Use the product topology on the controls. Take uniform
convergence on compact intervals for each of the coordinate
functions on its closed domain from Section~\ref{we:trial}.
In particular, an entering variable with $a(j)>0$ is
represented on two closed domains, ending and starting
at $a(j)$ respectively, with independent traces.
All products are countable, and this topology is described
by a countable family of seminorms in a metrizable locally
convex real space.

The trial set is compact in this topology. To see this,
each coordinate is bounded and locally equi-Lipschitz,
including the selected coordinates after converting units
and subtracting the reference. On any compact interval a
subsequence converging on a countable dense subset therefore
converges uniformly, by a finite mesh argument. Diagonal
extraction gives simultaneous local convergence in all
coordinates and convergence of every control. We check
closedness. Supremum and integral bounds without derivatives
pass to the limit by lower semicontinuity. On a finite
interval local Lipschitz bounds pass as well. Derivatives
converge weakly against smooth tests by integration by
parts and then against integrable tests by the uniform
bounds. In particular each weighted integral of an absolute
derivative is lower semicontinuous, by testing against
functions bounded by the weight. For the square integrals
one uses the analogous dual formula in $L^2$. All weights
are fixed and locally bounded on each coordinate.
For the almost everywhere bounds on sums of absolute
derivatives use first a finite number of coordinates
and nonnegative time tests, with the same dual description
of absolute values. Increase the finite sets to obtain the
full bounds. Exhaustion by compact intervals now gives
the trial norms as stated, including sums of several
lower semicontinuous quantities. Convexity was observed
in Section~\ref{we:trial}. In particular there are no
nonlinear constraints on the independent variables coming
from the calculation of terminal actions.

Use the map which takes the new response and controls of
\eqref{no:input}, the new correction of \eqref{no:cout}
and the exterior solution of Proposition~\ref{ex:inverse}.
In the exterior problem the entry data are the selected values
of the input trial. By Propositions~\ref{no:cforce}, \ref{no:response} and
\ref{ex:inverse} this is a self-map. We verify continuity.

Let a sequence of trials converge. On a fixed horizontal
class the total variation on a tail from cell $n$ is bounded
by $C\sum_{m\ge n} T_m R_m^{-2.5}$ once $n$ is sufficiently
large for that class, by \eqref{we:Hdot}. Thus its terminal
value converges along the sequence. The terminal horizontal
lists converge in $\A^1$ by their summable radius bounds.
By Proposition~\ref{tu:fit}, $b^\infty$ converges in every
fixed absolute moment. Here $n_0$ is fixed, so the bounds
on high moments need only be finite.

On a compact time interval only finitely many classes
have entered. The tails of $c$ and $v$ in every fixed
absolute moment tend to zero uniformly with increasing
frequency cutoff by \eqref{we:c}, \eqref{we:v} and the
weight $D$. Indeed beyond a fixed threshold on this
interval $\log D$ increases faster than every constant
multiple of the logarithm of the frequency. For $v$ one also
applies Cauchy--Schwarz as in \eqref{we:Dtail}. We obtain
convergence in every fixed moment locally, on both sides
of the finitely many entries. The terminal shifts converge
uniformly in frequency by \eqref{tu:tw}, and the tail of
\eqref{we:phi0} is uniformly small by Lemma~\ref{we:basic}.
Thus the convergence persists after rotation. Absolute
convergence of the ordered series now gives convergence of
the fields used in the prescriptions, also for derivatives
of those fields applied to converging inputs. The uniform
time tail in Proposition~\ref{no:cforce} proves continuity
in \eqref{no:cout}.

We verify the uniqueness needed to identify the limit of
the selected part. For Proposition~\ref{mo:inverse} use
the inverse constructed there with a fixed large $\sigma_0$.
In addition to the norm bounds it has the following
normalizations.
\begin{itemize}
\item At $T_j$ the input response and the new nondiagonal
responses are zero, including the outgoing shared class.
\item On each departure the negative projection for the
involution $\mathcal J$ is zero at the start and the positive
one at $\sigma=\sigma_0$.
\item The stable projection for each final private matrix
is zero at the end of the plateau.
\end{itemize}
The transverse responses tend to zero by their weight.
To prove uniqueness with these conditions, take zero forcing.
On the two departures the contractions with the stated
projections give zero, followed by zero continuation until
the plateau. The $\mathsf M,\mathsf R$ traces at the right
end of the plateau are determined by backward integration
from infinity, and the outgoing shared class is determined
by its zero value at the next input time. Thus the control
columns for these lists must give zero net displacement.
The private terminal graph and the remaining invertible map
in the matching argument then force zero plateau data
and zero controls. The terminal continuations on the private
cycles and the continuations on the waiting intervals vanish
as well. The prescribed zeros at the shared input times
are the only conditions between these inversions. No
boundary condition at an infinite step index is used.

Take a convergent subsequence of the images of our sequence
of trials. The selected equations pass to the limit on every
compact time interval. Their finite normalizations pass by
uniform convergence and the terminal conditions hold by
the trial norms. The uniqueness just proved identifies this
part of the limit. For the exterior part we pass similarly
to \eqref{ex:linear} and to the one-sided terminal data
at each entry. The bound \eqref{ex:norm} passes by lower
semicontinuity since $Z$ in $\mathscr M$ depends only
on the reference. Uniqueness in Proposition~\ref{ex:inverse}
identifies the remaining part. Every subsequential limit
is therefore the same, proving continuity by compactness.

\subsection{Passage to the equation}
By the compact convex fixed point theorem the map just
constructed has a fixed point. We recall a proof in the
present setting. Write $\mathcal D$ for the trial set,
$F_0$ for the map and $p_m$ for the maximum of the first
$m$ defining seminorms. Choose finitely many
$x_1,\ldots,x_q\in\mathcal D$ whose open $p_m$ balls
of radius $1/m$ cover $\mathcal D$. Normalize the functions
$(1/m-p_m(x-x_i))_+$ by their sum to obtain continuous
weights $\lambda_i(x)$ summing to one. On the standard
simplex of $q$ weights consider the map
\[
           a\longmapsto \lambda\left(
                   F_0\left(\sum_i a_i x_i\right)\right).
\]
It has a fixed point. Indeed for a continuous self-map $f$
of this simplex, take iterated barycentric subdivisions.
Unless a vertex $a$ is already fixed, give it a label $i$
with $a_i>f_i(a)$. The label belongs to the face containing
$a$. The number of top simplices with all $q$ labels is
odd. For completeness the assertion holds for a point,
and in each higher dimension count incidences with facets
carrying all of $1,\ldots,q-1$. Interior facets count
twice, and the boundary count is odd by induction on
the face $a_q=0$, the only possible boundary face for such
a facet. Each top simplex contributes one for a full set of
labels and zero or two otherwise. This proves the assertion.
The mesh tends to zero since the distance of the barycenters
of two nested faces is at most $(q-1)/q$ times the diameter
of the original simplex. Passing along fully labeled simplices
to a common limit of their vertices gives $a_i\ge f_i(a)$
for all $i$, hence equality by summation.

At a fixed point of the simplex map above set
$x^{(m)}=\sum_i a_i x_i$. Convexity gives $x^{(m)}\in\mathcal D$
and $p_m(x^{(m)}-F_0(x^{(m)}))\le 1/m$ by the support of the
weights. Compactness and continuity give a fixed point in
the limit along a subsequence.

At this trial \eqref{no:deriv} gives the selected equations.
On $\Pi_a$ add the derivative of \eqref{no:cout} to
\eqref{ex:linear}. The linear terms cancel those subtracted
in \eqref{no:extforce} and the result is
$\Pi_a\mathscr F(t,X)$. On the other exterior coordinates
\eqref{ex:linear} already includes their nominal field.
Thus $\dot X=\mathscr F(t,X)$ between entries. At each
entry the exterior left values equal the selected right
values, since these were the prescribed data from the trial.
The total $X$ is therefore continuous across the entry and
solves the integral equation on every finite interval.

\phantomsection\label{so:change}It follows from \eqref{we:phi0} and \eqref{co:rotate}
that $\mathscr U X$ solves the transformed Hamiltonian
equations. The integral identities hold in every fixed
absolute moment on compact intervals by the local bounds
on higher moments. In particular, the phase derivative has
the correct sign to restore the full axial shift. Write
\[
             \mathcal V=(\Psi\oplus\Id)\circ\mathcal T .
\]
By the canonical conjugacy
$\widetilde u=\mathcal V(\mathscr U X)$ solves
\[
       \I\partial_t\widetilde u+\Delta\widetilde u
                  =(|\widetilde u|^2-2 M(\widetilde u))\widetilde u
\]
on $[0,\infty)$. The height sublattice is closed under
the signed sums in this equation, so this is a solution on
the full torus. It is smooth since each time derivative in
the physical equation costs at most two additional spatial
moments. Mass is conserved by integration against
$\overline{\widetilde u}$ and taking the imaginary part.
Let $M_0$ be this mass. Then
\[
                 u(t)=e^{-2\I M_0t}\widetilde u(t)
\]
solves \eqref{in:nls}.

We recall why the smooth data at zero give a global smooth
solution also in the other time direction. On a short interval
the integral equation in $C_t H^2$ is a contraction on a ball
of twice the initial norm, since $\A$ is controlled by $H^2$
by Cauchy--Schwarz and
\[
          \||u|^2 u\|_{H^s}\le C_s\|u\|_\A^2\|u\|_{H^s}
                                             \quad(s\ge0).
\]
The latter follows by assigning the weight of the output
to one of the three inputs and using convolution. The same
argument for a difference gives the Lipschitz estimate.
Conservation of mass and energy gives an $H^1$ bound. In addition to the
mass identity we have
\[
    \frac{d}{dt}\en(u)=2\Rea\int_{\T^2}
          (-\Delta u+|u|^2u)\overline{u_t}=0
\]
for smooth solutions, then for $H^2$ data by approximation
on the local existence interval. Alternatively one may
differentiate the finite Fourier sums of the quadratic
part and pass to the limit using $\Delta u,u_t\in C_t L^2$.
Splitting the absolute Fourier sum at $K\ge2$ gives
\[
   \|u\|_\A\le C\sqrt{\log(2K)}\|u\|_{H^1}
                         +C K^{-1}\|u\|_{H^2}
\]
by Cauchy--Schwarz and summing on dyadic shells. Choose
$K=2+\|u\|_{H^2}$. For $X_2(t)=\|u(t)\|_{H^2}$ the
integral equation now gives, on the interval between $0$
and $t$,
\[
    X_2(t)\le X_2(0)+C
       \int_{\min(t,0)}^{\max(t,0)}
              (1+X_2(s))\log(2+X_2(s))\,ds .
\]
The integral of $1/((1+x)\log(2+x))$ diverges at infinity.
Comparison with the scalar equation shows that $H^2$ stays
bounded on compact time intervals. The same convolution
inequality gives a linear integral bound on every higher
Sobolev norm there, hence continuation in all orders by
local uniqueness. This proves global smoothness.

\subsection{Persistence of a positive amount at high frequency}
We first prove a lower bound, using only a smallness
estimate for the effect of the nonlinear coordinates.
This will also give uniform bounds needed to identify
the escaping amount. Choose fixed $0<c_1<C_1$ so that
the annulus $S_n$ of Theorem~\ref{th:target} contains
all sites of step $n$, including both horizontal interfaces.
Such a choice is possible by the finite list of leading
vectors after rescaling and the offset bounds. We claim
that for some $\delta>0$
\begin{equation}\label{so:strong}
       \sum_{c_1 R_n\le |k|\le C_1 R_n}
                    |k|^2|\widehat u(t,k)|^2\ge \delta
       \qquad(T_n\le t<T_{n+1},\ n\text{ sufficiently large}).
\end{equation}
In the rotating frame the reference kinetic sum of these
classes, computed with their leading vectors, is
\[
                 104\epsilon^2\prod_{i=n_0}^{n-1}\tau_i^2
                                      +o(\epsilon^2)
\]
uniformly on the cell $T_n\le t<T_{n+1}$. At $T_n$ this
follows from \eqref{mo:units}. Each exact operation preserves
the sum by perpendicularity and \eqref{mo:row}. At the
short cutoffs use the defect estimates of
Section~\ref{sec:motion}. More explicitly the derivative
of the sum from those errors, in local time, is bounded
by $C h_n R_n^2 A_n^2$ times the maximum error, since all
normalized reference amplitudes are bounded. The total
is $o(\epsilon^2)$. From $t_n^+$ up to $T_{n+1}$ the
reference on the indicated classes is constant. Replacing
leading lengths by actual ones gives uniform relative
error $o(1)$ by the offset bounds. The responses on these
classes have $\dot H^1$ norm $o(\epsilon)$ by
\eqref{we:respond} and $A_n R_n\sqrt{h_n}\le\epsilon$,
using the bounded change of units for the incoming shared
class. The coordinates are disjoint from $c,v,b^\infty$.
Hence the square root of the kinetic sum on these sites
for $\mathscr U X$ is at least $4\epsilon$ for large
$n_0$, since $\prod_{j\ge n_0}\tau_j\ge 1/2$.

Let $B_{\rm ax}(t)=\mathscr U(t)(b^\infty,0)$ for the moment.
It has bounded absolute moments of every fixed order,
uniformly in time for fixed $n_0$. Set
$Q_1=\mathscr U X-B_{\rm ax}(t)$. Then
\begin{equation}\label{so:tame}
              \sup_t\|Q_1\|_{H^1}\le C\epsilon,\qquad
                  \sup_t\|Q_1\|_{\A}=o_{n_0\to\infty}(1).
\end{equation}
Here the parameters $\epsilon_0,\epsilon_*,\epsilon$ are
fixed before taking $n_0$ large. For the first bound, past
private horizontal residues at step $i$ have norm at most
$C\epsilon\delta_i$ and all past errors cost at most
$C\epsilon e^{-i^{.2}}$ per step. Shared horizontal
classes are counted only once, with the current input
included at the current step. Waiting errors satisfy the
same summable estimates. The active part costs $C\epsilon$
by the preceding calculation. The remaining terms use
\eqref{we:c} and \eqref{we:Dtail} with \eqref{we:v},
including the extra factor $O(R^{.1})$ at the probe.
For the second bound even the sum of the unweighted class
amplitudes is bounded by $C\sum_{j\ge n_0} j A_j$, which
tends to zero.

On a fixed small absolute ball of radius $\rho$ the nonlinear
part $\mathcal V-\Id$ starts at degree three with ordered
coefficient bounds. For two lists $P,Q$ in the ball, momentum
and one $\ell^2$ convolution factor give
\begin{multline*}
 \|(\mathcal V-\Id)(P)-(\mathcal V-\Id)(Q)\|_{H^1}
   \\
   \le C\rho^2\|P-Q\|_{H^1}
       +C\rho(\|P\|_{H^1}+\|Q\|_{H^1})\|P-Q\|_{\A}.
\end{multline*}
Indeed telescope a monomial in one input and put the
first moment either on that input or on any other one.
The number of choices costs at most two powers of the
degree, absorbed by the gap in radius. Apply the estimate
to $P=\mathscr U X$ and $Q=B_{\rm ax}(t)$. Take $\rho$
small enough, independently of $\epsilon$, that the first
term is below $\epsilon$ by \eqref{so:tame}. The data are
chosen within this ball by first choosing the three amplitudes
small, then $n_0$ large. The $H^1$ norms of the two lists
are bounded independently of $n_0$ by \eqref{so:tame} and
the first moment bound on $b^\infty$. We can therefore take
$n_0$ large enough that the second term is also below
$\epsilon$.

Now $\mathcal V(B_{\rm ax}(t))$ is bounded uniformly in
$H^2$ for this fixed choice of $n_0$. Its $H^1$ norm on
$S_n$ tends to zero. The term $Q_1$ retains the lower
bound $4\epsilon$ on the selected sites of that annulus.
Writing
\[
  \mathcal V(P)=\mathcal V(Q)+Q_1+
         (\mathcal V-\Id)(P)-(\mathcal V-\Id)(Q)
\]
proves \eqref{so:strong} with $\delta=\epsilon^2$ by
the triangle inequality for large $n$. The scalar mass
rotation leaves the kinetic sum unchanged.

\subsection{The size of the defect}\label{sec:defect}

Recall the energy normalization and put
\[
 \mathcal E_{\rm NLS}(u)=\sum_k |k|^2|\widehat u(k)|^2+
                  \tfrac12\int |u|^4 ,\qquad
 \mathcal K=104\epsilon^2\prod_{j=n_0}^\infty(1-5j^{-20}).
\]
Thus our conserved energy has coefficient one on the kinetic
term. Define an axial list $Z(t)$ by
\[
       Z_p(t)=(b_p^\infty+H_p^\infty)e^{-\I\Omega_p^\infty t}.
\]
Here $Z$ denotes the list, no longer the block weight.
For $T_n\le t<T_{n+1}$ let $C(t)$ be the reference list $Y^0$
restricted to the classes of step $n$ including both horizontal
interfaces, in physical amplitude units and multiplied by
$\mathscr U(t)$ from the fixed point. Identify a Fourier list
with the corresponding Fourier series. We claim that
\begin{equation}\label{de:formula}
        e^{2\I M_0t}u(t)=\Psi(Z(t))+C(t)+o_{H^1}(1).
\end{equation}
Moreover
\[
  \|C(t)\|_\A\le C'\sqrt n/R_n,\qquad
             \|C(t)\|_{\dot H^1}^2\longrightarrow\mathcal K.
\]
These two assertions about $C$ follow from the number and
size of the amplitudes and the leading kinetic sum above.
We first prove in the rotating chart that
\begin{equation}\label{de:chart}
     \mathscr U X=(Z,0)+C+o_{H^1\cap\A}(1).
\end{equation}
At each fixed step the transverse response tends to zero.
Its $H^1$ contribution at step $j$ is bounded at all
times by $C'\epsilon e^{-j^{.2}}$. For horizontal classes
subtract the current reference values included in $C$.
Outside the two current interfaces every shared horizontal
reference value is then zero. The private reference values
at earlier steps have reached their terminal values and
those at later steps vanish. Private reference values
remaining after subtraction at step $j$, and all terminal
horizontal values there, are bounded in $H^1$ by
$C'\epsilon\delta_j$. For the responses use the preceding
summable bound, with $j-1$ in place of $j$ at a shared
input if necessary. These estimates hold also before entry
with zero extension on selected sites.

After subtraction, coordinate convergence in the interaction
frame and dominated summation therefore give $H^\infty$
in $H^1$ on the horizontal classes. This also holds in
$\A$, since on one step the conversion factor from $H^1$
is $O(\sqrt j/R_j)$ by Cauchy--Schwarz. The additional
phases $\phi$ tend uniformly to zero by Lemma~\ref{we:basic}.
Both corrections $c,v$ tend to zero in $H^1\cap\A$ by
\eqref{we:moment}, \eqref{we:c}, \eqref{we:Dtail} and
\eqref{we:v}, with $k_*$ now fixed. This proves \eqref{de:chart}.

To identify the amount in the physical field, we need
the effect of the coordinate change on $C$ to tend to zero
in $H^1$. The derivative of $\mathcal V$ at $(Z,0)$ is block
diagonal with entries $d\Psi(Z)$ and the transverse derivative
of $\mathcal T$. A variation in a single nonzero height
cannot have horizontal output, and the axis itself is fixed
by $\mathcal T$. At either sign of a frequency in the support
of $C$, the absolute column sum of $d\mathcal V(Z,0)-\Id$
is $O(R_n^{-1/2})$. Indeed the first coordinate has magnitude
comparable to $R_n$ throughout that support. For transverse
columns \eqref{ca:star} with exponent $.98$ applies. For
axial columns restrict $Z$ to labels of magnitude
$\le R_n^{1/2}$. Its uniform first absolute moment and the
bound on the second derivative of $\Psi$ show that this
costs at most $C'R_n^{-1/2}$ in the column sum. On the
restricted list the column is vacant. Apply the expansion
of Appendix~\ref{app:axial} with $K_o=2+R_n^{1/2}$,
using the geometric bound in degrees above $n^2$.
Thus, writing $P_{\le r}$ for Fourier restriction to $|k|\le r$,
\[
 \big\|P_{\le 2 C_1 R_n}
       (d\mathcal V(Z,0)-\Id)C\big\|_{H^1}
       \le C'R_n^{1/2}\|C\|_\A=o(1).
\]
For the complementary output frequencies, momentum and the
support bound $|k|\le C_1 R_n$ on the distinguished input
in $C$ give
\[
        |k_{\rm out}|\le 2\sum_{a\ {\rm in\ the\ background}}
                                    |k_a|.
\]
Thus assigning a first absolute moment to one background
letter bounds the contribution in $H^1$ by
$C'\|Z\|_{\A^1}\|C\|_\A$. Terms with at least two factors
of $C$ are bounded by
\[
          C'\|C\|_\A(\|C\|_{H^1}+\|C\|_\A\|Z\|_{H^1})
\]
by using one convolution factor in $\ell^2$. All these
errors tend to zero. In passing the error of \eqref{de:chart}
through $\mathcal V$ use the difference bound of
Section~\ref{sec:solution} and boundedness of the $H^1$
norms. Since $\mathcal V(Z,0)=\Psi(Z)$, this proves
\eqref{de:formula}.

There are two different finite approximations of the
axial field that we shall use. First truncate $Z$ to a
finite list, keeping the velocities $\Omega^\infty$ from
the full list, and then truncate the convergent Taylor
series of $\Psi$. The errors tend to zero uniformly on
$\R$ in $\A^1$ by the uniform first absolute moment tail
and the ordered coefficient estimates. Each truncation
is a finite sum of exponentials in time with values in
$\A^1$. Hence $\Psi(Z(t))$ is almost periodic in this
space, and in particular its range has compact closure
in $H^1$.

Now truncate the initial amplitudes and use the velocities
of their truncated actions in \eqref{tu:axial}. These give exact smooth
solutions of the axial equation in the mass gauge. They
converge in $\A^1$ on every compact time interval to
$\Psi(Z(t))$ by \eqref{tu:tw} and the same tail bound.
The integral equation passes to the limit in $\A^1$ by
convolution, as do mass and energy conservation. Since
$\|C(t)\|_2\to0$, \eqref{de:formula} gives
$M(\Psi(Z))=M_0$. Consequently
\[
               u_{\rm ax}(t)=e^{-2\I M_0t}\Psi(Z(t))
\]
solves \eqref{in:nls} and is almost periodic in $\A^1$.
The kinetic cross term of $\Psi(Z)$ with $C$ tends to
zero by the uniform $H^1$ tail of the compact axial orbit
closure. The quartic energies of $u$ and $u_{\rm ax}$
have difference tending to zero, by $\|C\|_\A\to0$
and \eqref{de:formula}. Here one may use
$\|f\|_{L^4}^2=\|f^2\|_2\le\|\widehat f\|_{\ell^{4/3}}^2$
by convolution and
$\|\widehat f\|_{\ell^{4/3}}\le C\|f\|_{H^1}$ by
H\"older since $\sum_{k\in\Z^2}(1+|k|^2)^{-2}<\infty$.
Conservation therefore gives
\begin{equation}\label{de:energy}
         \mathcal E_{\rm NLS}(u)=\mathcal E_{\rm NLS}(u_{\rm ax})
                                  +\mathcal K .
\end{equation}
Also $u-u_{\rm ax}\to0$ in $H^s$ for $0\le s<1$ by interpolation.
The entire support of $C$ lies in $S_n$. Its limiting
kinetic energy and \eqref{de:formula} prove \eqref{in:ann},
since the other two terms have uniformly vanishing $H^1$
norm there. We now deduce the precise version of \eqref{so:strong} on
unbounded frequency tails.
\begin{equation}\label{de:escape}
 \lim_{L\to\infty}\liminf_{t\to\infty}
       \sum_{|k|\ge L}|k|^2|\widehat u(t,k)|^2
 =\lim_{L\to\infty}\sup_{t\ge0}
       \sum_{|k|\ge L}|k|^2|\widehat u(t,k)|^2
 =\mathcal K.
\end{equation}
For the lower bound, $S_n$ eventually lies above every
fixed $L$. For the upper bound, given any $\alpha>0$
choose $t_0$ so that for $t\ge t_0$ the error in
\eqref{de:formula} has $H^1$ norm at most $\alpha$
and $\|C(t)\|_{\dot H^1}\le\sqrt{\kin}+\alpha$.
Choose $L$ large enough that the $H^1$ tails of both the
entire axial orbit and $u$ on $[0,t_0]$ are bounded by
$\alpha$, using compactness in $H^1$. Then the supremum
of the kinetic tail is at most $(\sqrt{\kin}+3\alpha)^2$.
This gives \eqref{de:escape} by letting $\alpha$ tend
to zero.

For every fixed $s>1$, on the same cells we have
\begin{equation}\label{de:growth}
   \|u(t)\|_{H^s}\asymp_s R_n^{s-1},\qquad
   \lim_{t\to\infty}\frac{\log\|u(t)\|_{H^s}}{\log t}=s-1,
   \qquad \|u(t)\|_{H^s}=o(t^{s-1}).
\end{equation}
The constants can depend on the solution. The lower
bound follows from \eqref{in:ann}. For the upper bound
in the chart, the number $O(j)$ and sizes $O(A_j)$ of
the amplitudes at each step $j\le n$ give a contribution
$\le C_s R_j^{s-1}$. These bounds sum to at most
$C'_s R_n^{s-1}$. Count $\mathsf H_{n+1}$ with step $n$.
For $n<j\le C_* b(t)$ the new classes of step $j$ have
the additional factor $\exp(-\min(jF(j),1.4E(t)))$.
This beats the entire moment cost since the latter is at
most $\exp(O_s(C_* n))$ and $F(n)\to\infty$. The nonclass
terminal list has bounded $H^s$ norm. For $c$ use
\eqref{we:moment} and \eqref{we:c}, treating the single
fixed probe directly. For $v$ use \eqref{we:Dtail} and
\eqref{we:v}. Finally a monomial of degree $d$ with signed
output sum satisfies
\[
       \langle k_{\rm out}\rangle^s
                  \le d^{s-1}\sum_{i=1}^d \langle k_i\rangle^s .
\]
Thus momentum and the ordered bounds, with one convolution
factor in $\ell^2$, transfer the estimate to the physical
variables. The last two assertions follow from
$t\asymp R_n e^{n/F(n)}$ and $F(n),n/F(n)\to\infty$.

\paragraph{The fraction of the total energy.}
The fraction $\mathcal K/\mathcal E_{\rm NLS}(u)$ can be
arbitrarily close to one even for data small in $H^1$.
Take $\epsilon_0=\epsilon$ and $\epsilon_*=\epsilon^2$
with $\epsilon>0$ sufficiently small, before taking $n_0$
large. Only fixed positivity of these parameters and small
upper bounds in the absolute balls are needed. In particular
the lower bounds for $|\kappa|$, for $|z_k|K$ up to powers
of $n$, and for $A_j R_j\sqrt{h_j}$ may all depend on this
choice. With $\epsilon$ fixed, the total $\A^1$ contribution
to $Z$ from all labels except zero and the probe is
$o_{n_0\to\infty}(1)$ by the terminal bounds. Hence
$\|Z\|_\A\le\epsilon+o(1)$ and
$\|Z\|_{\dot H^1}\le\epsilon^2+o(1)$. The homogeneous bound
$\|\Psi(Z)\|_{\dot H^1}\le C\|Z\|_{\dot H^1}$ follows by
momentum, placing a derivative on one input. Therefore
$\mathcal E_{\rm NLS}(u_{\rm ax})\le C\epsilon^4+o(1)$ and
$M_0=\epsilon^2+o(1)$. Since $\mathcal K\ge26\epsilon^2$,
\eqref{de:energy} gives
\[
      \frac{\kin}{\en(u)}
        \ge \frac{1}{1+C'\epsilon^2+o_{n_0\to\infty}(1)},\qquad
      \|u(0)\|_{H^1}^2\le M_0+\en(u)
                         \le C''\epsilon^2+o_{n_0\to\infty}(1).
\]
The constants are absolute for sufficiently small $\epsilon$.
We may first choose $\epsilon$ and then $n_0$ for the
prescribed $\gamma,\eta$. This completes the proof of
Theorem~\ref{th:target}.

\appendix
\section{The axial coordinates and their coefficients}
\label{app:axial}
We give the construction of the circle coordinates used in
the proof, following \cite[Section~3]{SC}. The estimates
on individual coefficients, including the differences of
labels occurring in their denominators, will be important.
We include their derivation with the conventions of
Sections~\ref{sec:tuning} and \ref{sec:canonical}. The last
part of the appendix treats the expansions in which some
of the labels tend to infinity.

Use $D=-\I\partial_x$ on the circle and $W_+=W$,
$W_-=\bar W$ on the real locus. In complexified expressions
the two variables are independent. We use $+,-$ also for
the numbers $1,-1$ and write $\sigma$ for either sign.
A positive letter $z_a$ corresponds to $e^{\I ax}$ and a
negative letter $\bar z_a$ to $e^{-\I ax}$. For a signed
multiplicity vector $\beta$ of total degree $d$ put
$N(\beta)=d!/\prod_i\beta_i!$, counting occurrences of each
sign separately so that $\beta_i\ge0$. We divide the ordinary
coefficient by $N(\beta)$ to obtain the ordered coefficient
as in Section~\ref{sec:tuning}. For an action monomial we
use the ordering of the actions themselves.

\begin{proposition}\label{ax:chart}
On a fixed small $\ell^1(\Z)$ ball there is a real analytic
canonical map $z\mapsto W=\Psi(z)$ tangent to the Fourier
series map, with real coefficients in Fourier variables.
Each term preserves charge and momentum. The map preserves
mass and, on $H^{1/2}$ in this ball, the momentum
$\sum_a a|z_a|^2$. It gives the conjugacy \eqref{tu:axial}
with $\chi_a=-I_a+O(\|I\|_1^2)$ and satisfies
\eqref{tu:tw} and \eqref{tu:vac}. The estimate
\eqref{tu:tw} holds also with the derivative matrix
replaced by the inverse of any principal restriction
and the indices restricted accordingly. More precisely, on
any subset of labels the corresponding submatrix of
$(\partial_{I_b}\chi_a)_{a,b}$ is invertible on both $\ell^1$
and $\ell^\infty$, with the same entrywise bound on its
inverse after addition of the identity.

At degree $d$ the ordered coefficients of $\Psi$, its
inverse and the shifts in the actions are bounded by
$C_0^d$ uniformly in the labels. For $\Psi$ at degree
$2h+1$ each such coefficient is a sum of products of
$2h$ inverse differences $(a-b)^{-1}$ between distinct
input labels. For $\chi$ at action degree $h\ge1$ the
corresponding number is $2h-2$, allowing also the queried
label. Repetition of a difference is allowed. The sum
of absolute numerical coefficients in each representation
is bounded by $C_0^d$. On a smaller fixed ball and for
each $p\ge0$ we have
\begin{equation}\label{ax:moment}
   \|\Psi(z)\|_{\A^p}\le C_p\|z\|_{\A^p},\qquad
   \|\Psi(z)\|_{H^p}\le C_p\|z\|_{H^p},
\end{equation}
and the corresponding bounds for the inverse.
\end{proposition}

We prove the proposition in several steps. First the
commuting Hamiltonians give a formal canonical map.
To prove convergence we recover each of its coefficients
from rational functions of a spectral parameter. All
estimates on the denominators will come from taking
principal parts at integer poles.

\subsection{Formal conjugacy}
In this appendix $C(\zeta)$ denotes a generating Hamiltonian.
We work first with formal Laurent series at infinity in
$\zeta$. Introduce
\begin{equation}\label{ax:riccati}
  (\zeta-\sigma D)R_\sigma=W_\sigma+
                    \tfrac12 W_{-\sigma} R_\sigma^2,\qquad
   R_\sigma=\zeta^{-1}W_\sigma+O(\zeta^{-2}).
\end{equation}
This determines the coefficients successively. Put
\[
      C(\zeta)=\int W R_-,\qquad
      G=1-\tfrac12 R_+R_-,\qquad p_\sigma=R_\sigma/G .
\]
We use the Poisson bracket of Section~\ref{sec:canonical},
so in field variables
\[
  \{F,H\}=\I\int
       \left(\frac{\delta F}{\delta\bar W}\frac{\delta H}{\delta W}
             -\frac{\delta F}{\delta W}\frac{\delta H}{\delta\bar W}\right).
\]
Here and below the integrals are normalized unless otherwise
specified. For the bilinear pairing $D^t=-D$.

Put $R=R_-$, $S=WR$ and $A=\zeta+D-S$. The negative
equation of \eqref{ax:riccati} gives
$A\delta R=\delta\bar W+\tfrac12 R^2\delta W$. Using both
equations, we find
\[
 DG=\tfrac12(WR_- -\bar W R_+)G,\qquad
 D(R_+/G)=\zeta R_+/G-W-S R_+/G .
\]
In particular $A^t p_+=W$, and so
\begin{align*}
     \delta C
       &=\int R\,\delta W+\int p_+
                        (\delta\bar W+\tfrac12 R^2\delta W)\\
       &=\int(p_-\,\delta W+p_+\,\delta\bar W)
\end{align*}
since $R+p_+R^2/2=p_-$. The same calculation with
interchanged signs gives this variation for
$\int\bar W R_+$. Both functionals vanish at zero, hence
they agree. For real $\zeta$ the two Laurent series are
conjugates on the real locus. Thus
$H_r=[\zeta^{-r-1}]C$, $r\ge0$, are real Hamiltonians.
Brackets $[x^j]$ here mean coefficient extraction.

\paragraph{Commutation.}
Take the branch $B=\sqrt{1+2p_+p_-}=1+p_+R$ with constant
term one. The equations just obtained yield
\[
           Dp_\sigma=\sigma(\zeta p_\sigma-BW_\sigma),
              \qquad DB=p_+\bar W-p_-W .
\]
For two parameters $\zeta,\xi$ use superscripts to indicate
evaluation. Substitution cancels all potential terms in
\[
    D(p_+^\zeta p_-^\xi+p_-^\zeta p_+^\xi-B^\zeta B^\xi)
       =(\zeta-\xi)(p_+^\zeta p_-^\xi-p_-^\zeta p_+^\xi).
\]
After integration the left hand side vanishes, and the
right hand side is $(\zeta-\xi)\{C(\zeta),C(\xi)\}/\I$.
Multiplication by $\zeta-\xi$ is injective on formal
series with powers bounded above in the two parameters,
as seen after passage to the two reciprocal variables.
It follows that $\{H_r,H_s\}=0$ for all $r,s$. The linear
part of $R_-$ is $(\zeta+D)^{-1}\bar W$, so the quadratic
part of $H_r$ in ordinary Fourier coordinates is
$Q_r=\sum_a a^r I_a$ with $a^0=1$. In particular,
\[
   H_0=M=\int|W|^2,\qquad H_1=\int\bar W DW,\qquad
   H_2=\int(\bar W D^2W+\tfrac12|W|^4).
\]

\paragraph{Simultaneous normalization.}
Identify the variables first by the ordinary Fourier
series. Suppose we have made every term of degree below
$2h$ in all $H_r$ a function of the actions, where $h\ge2$.
Consider $z^\alpha\bar z^\beta$ of degree $2h$, and put
\[
       l_a=\alpha_a-\beta_a,\qquad d_r=\sum_a a^r l_a .
\]
Let $A_r$ be its coefficient in the current $H_r$.
The bracket with $Q_r$ in the first position multiplies
a monomial by $\I d_r$. Since the lower degree terms commute
in pairs, the commutation relation in this degree is
$d_r A_s=d_s A_r$. If $l\ne0$, the Vandermonde matrix
on its finite support gives an $r$ with $d_r\ne0$.
Use $\I A_r/d_r$ for the coefficient of the generating
Hamiltonian at this degree. Its bracket with $Q_s$ in
the same order has coefficient $-A_s$ for every $s$.
For $l=0$ use zero. Pullback by the formal time-one flow
therefore normalizes all Hamiltonians through degree $2h$.

The generators have charge and momentum zero, like the
original Hamiltonians. In particular $Q_0,Q_1$ remain
unchanged. The Fourier coefficients before normalization
are real by the integer multipliers of $D$ in
\eqref{ax:riccati}. The generators have purely imaginary
coefficients opposite on conjugate monomials, hence are
real Hamiltonians and have vector fields with real
coefficients. This proves the reality assertion by induction.
All calculations on the infinite lattice are well defined
coefficientwise. In each bracket, a partition of the free
letters determines the contracted label by momentum.
There are finitely many partitions and a fixed degree
in a time-one pullback uses only finitely many brackets.
The limiting formal field $W=\Psi(z)$ is canonical with
these conventions.

\paragraph{An angular identity.}
Continue to write $C(\zeta)$ for the transformed series,
which depends only on the actions. Put
$\Theta_a=\partial_{I_a}C$,
$z_a=\sqrt{I_a}\,e^{-\I\phi_a}$ and
$E_a=\I\partial_{\phi_a}$. Thus $E_a$ multiplies a monomial
by its net count $l_a$, defining it also at zero radius.
Write $W_{+,l}$ for the coefficient of
$e^{-\I l\cdot\phi}$ in $W$, including the radial factors
and spatial exponential. Then
\begin{equation}\label{ax:primitive}
   p_\sigma=\sigma\sum_a\Theta_a E_a W_\sigma,\qquad
                \sum_l l_a\int |W_{+,l}|^2=I_a .
\end{equation}
The first identity follows by applying the Hamiltonian
vector field of $C$ before and after the conjugacy. To
prove the second, restrict to a finite list of input labels.
The one-form $\alpha$ of Section~\ref{sec:tuning}, namely
$\tfrac\I2\int(\bar W\,dW-W\,d\bar W)$, pulls back to
$\sum_a I_a\,d\phi_a$ up to an exact differential. Indeed
their difference is closed by canonicity and integration
along radial line segments gives a primitive at each
homogeneous degree. Evaluate on $\partial_{\phi_a}$ and
average over the input angles. The derivative of the
primitive has zero average and orthogonality gives the
second identity.

We next establish rationality in $\zeta$. Put
$q_a=(\zeta-a)^{-1}$. For a monomial of degree $2h+1$
in $W_\sigma$ with net count $l$ and frequency
$k=\sum_a a l_a$, let $U$ be its ordinary scalar coefficient,
after removing $e^{\I kx}$. Since $\Theta_a(0)=q_a$,
the coefficient of $p_\sigma$ takes the form
\[
                 \sigma U\sum_a l_a q_a+F_{\rm rem},
\]
where $F_{\rm rem}$ uses positive action degrees of $\Theta$.
Taking this monomial in $(\zeta-\sigma D)p_\sigma=BW_\sigma$
and canceling the constant term by $\sum l_a=\sigma$
gives
\begin{equation}\label{ax:res}
   \sigma U\sum_a l_a(a-\sigma k)q_a
     =[(B-1)W_\sigma]_{\rm mon}-(\zeta-\sigma k)F_{\rm rem}.
\end{equation}

For $l=\sigma e_a$ the left hand side vanishes and
$\sigma k=a$. The only occurrence of action degree $h$
of $\Theta$ is the coefficient of $\Theta_a$ in $F_{\rm rem}$
times the linear field coefficient one. All other terms
use lower degrees of $\Theta$, since $B-1$ is at least
quadratic. Division by $\zeta-a$ consequently determines
the degree $h$ coefficient of $\Theta_a$ as a proper rational
function, with poles only at the queried and input labels.
This proves the assertion inductively for $\Theta$ and
then by \eqref{ax:primitive} for $p_\sigma$. It follows
for $C$ by integration in the actions and for $R$ by
$R=2p_-/(1+B)$. Thus these formal Laurent series at
any fixed degree in the inputs can be treated as rational
functions. The fields used in this argument were obtained
formally. We will use \eqref{ax:res} again to bound them.

\subsection{Residues and the local square}
We shall use two identities at $a\in\Z$, understood
coefficientwise,
\begin{equation}\label{ax:local}
  \operatorname{Res}_{\zeta=a}C=I_a,\qquad
                (\zeta-a-C)^2\ \text{is regular at }\zeta=a .
\end{equation}
The second determines all pole orders above one in terms
of lower degrees. Indeed the term linear in $C$ has the
factor $\zeta-a$. We need the first identity separately
to determine the simple pole. For a single physical mode
$W=w_0 e^{\I ax}$ the product $W R$ is constant in $x$,
and multiplication of the negative Riccati equation by
$W$ gives
\[
      (\zeta-a)C=|w_0|^2+\tfrac12 C^2,\qquad
      (\zeta-a-C)^2=(\zeta-a)^2-2|w_0|^2 .
\]
The branch decaying at infinity starts with
$|w_0|^2/(\zeta-a)+|w_0|^4/(2(\zeta-a)^3)$ and only its
first term has a residue. For several modes multiplication
by $W$ also produces a term with a spatial derivative.

\paragraph{The residue.}
For this calculation $\av{\cdot}$ denotes the normalized
average in space and all angles of a finite input list.
Write $\mathcal E=\sum_a I_a\partial_{I_a}$ and let
$T=\sum_a\Omega_a\partial_{\phi_a}$ denote formal
differentiation along the axial flow generated by
$H_2-M^2$, with $\Omega_a=\partial_{I_a}(H_2-M^2)$.
Set $u=W\bar W$. Differentiating \eqref{ax:riccati}
and $A^t p_+=W$ gives
\begin{equation}\label{ax:derivatives}
       A R_\zeta=-R,\qquad A^t Dp_+=DW+(DS)p_+ .
\end{equation}
Pairing the first equation with $p_+$ gives the first
identity in
\[
    C_\zeta=\av{W R_\zeta}=-\av{p_+ R},\qquad
          \mathcal E C=\av{W p_-} .
\]
For the second formula insert $p_-=-\sum_a\Theta_a E_a\bar W$
and use $-\av{W E_a\bar W}=I_a$ by \eqref{ax:primitive}.

The required time derivatives are
\begin{equation}\label{ax:TR}
 \begin{aligned}
  \I TR&=-D^2R+(DS-u+2M)R,\\
  \I Tp_+&=D^2p_++(2u-2M)p_+-W^2p_- .
 \end{aligned}
\end{equation}
For the second equation, apply $\sum_a\Theta_a E_a$
to $\I TW=D^2W+(u-2M)W$. The coefficients of this
angular derivative and of $T$ depend only on the actions
and the variation of $\bar W$ is $-p_-$. For the first
equation we use
\[
 A(\I TR)=\I T\bar W+\tfrac12(\I TW)R^2,\quad
 A DR=D\bar W+\tfrac12(DW)R^2,\quad
 A D^2R=D(A DR)+(DS)DR .
\]
Apply $A$ to the proposed expression for $\I TR$
and subtract the value of $A(\I TR)$ above. Use
$\I T\bar W=-D^2\bar W-(u-2M)\bar W$ and
$AR=\bar W-WR^2/2$. The second derivatives of the
fields and the terms containing $M$ cancel. Expanding
$D^2(WR)$ in the difference gives
\[
 -W(DR)^2+WR D^2R-(Du)R+(DS)(\bar W-WR^2/2).
\]
Replacing $D^2R$ by $D\bar W+(DW)R^2/2+(S-\zeta)DR$
reduces this difference to
\[
             W(DR)(-DR+\bar W+WR^2/2-\zeta R)=0
\]
by \eqref{ax:riccati}. The leading term $\zeta$ of $A$
makes it invertible in the expansion at infinity.
This proves \eqref{ax:TR}.

To eliminate the spatial derivative from the residue
calculation, differentiate the equation for $TR$ also
in $\zeta$. In the average of $T(p_+R_\zeta)$ the two
second derivatives cancel by integration by parts. Since
$T$ is an angular derivative,
\[
 \begin{aligned}
 0=\langle \I T(p_+R_\zeta)\rangle
  &=\langle (DS)p_+ R_\zeta\rangle
     +\langle(up_+-W^2p_-)R_\zeta\rangle\\
  &\hspace{12mm}+\langle p_+R\,D(W R_\zeta)\rangle .
 \end{aligned}
\]
As $D(p_+R)=DB=\bar Wp_+-Wp_-$, integrating the last
term by parts cancels the second term. We have proved
$\av{(DS)p_+R_\zeta}=0$. Hence \eqref{ax:derivatives} yields
\[
 \begin{aligned}
 \langle R_\zeta DW\rangle
 &=\langle AR_\zeta\,Dp_+\rangle=-\langle R Dp_+\rangle\\
 &=-\zeta\langle R p_+\rangle+\langle S(1+p_+R)\rangle
   =\zeta C_\zeta+2\mathcal E C-C .
 \end{aligned}
\]
In the last equality we used $p_+R^2=2(p_--R)$. Multiply
the equation for $R$ by $W$ and average to obtain
\[
             \av{S^2/2}=\zeta C-\av{R DW}-M.
\]
Taking the $\zeta$ derivative and substituting gives
\[
             -\partial_\zeta\av{S^2/2}=2(\mathcal E-1)C .
\]
The left hand side is a derivative of a rational function
at each action degree and has zero residue. In degree
$h\ge2$ the multiplier on the right is $2(h-1)\ne0$.
Only the linear term $\sum_a I_a q_a$ contributes to the
residue of $C$, proving the first part of \eqref{ax:local}.

\paragraph{Regularity of the square.}
Consider the spatial system
\[
          DY=\begin{pmatrix}\zeta/2&-W/2\\
                        \bar W&-\zeta/2\end{pmatrix}Y .
\]
Its period matrix has determinant one by the trace zero
condition. At each degree in the inputs the entries of
that matrix are entire in $\zeta$. Indeed the propagator
for the diagonal part is entire, and the integral equation
at fixed degree uses just finitely many iterations since
the off-diagonal part vanishes at zero. Away from the
poles of the rational functions the vector
\[
       \binom{1}{R(x)}\exp\!\left(\frac{\I}2
              \int_0^x(\zeta-S(x'))\,dx'\right)
\]
solves the system by \eqref{ax:riccati}. The integral
in this exponential is the ordinary unnormalized integral
along the interval. The periodicity of $R$ gives a multiplier
$e^{\I\pi(\zeta-C)}$. Take a basis at zero containing
the value of this solution there, possible at any formal
truncation since its first component is one. The matrix
in this basis is triangular with second diagonal entry
the reciprocal multiplier. Thus the half-trace equals
$\cos(\pi(\zeta-C))$.

Near $a\in\Z$ multiply this half-trace by $(-1)^a$.
It is the function $v\mapsto\cos(\pi\sqrt v)$ evaluated
at $v=(\zeta-a-C)^2$. This function is analytic with
derivative $-\pi^2/2$ at zero. Inverting near zero, with
constant input degree $(\zeta-a)^2$ for $v$, proves
regularity of each coefficient of the square. This gives
the second part of \eqref{ax:local}.

\paragraph{Two principal part recursions.}
Let $\operatorname{PP}_a$ denote projection onto the
strictly negative powers of $\zeta-a$ and write
$C_a=\operatorname{PP}_a C$. By \eqref{ax:local} we
have $\operatorname{PP}_a((\zeta-a)C)
=\operatorname{PP}_a(C^2/2)$ and the missing simple pole
has coefficient $I_a$. Since each coefficient is proper,
\begin{equation}\label{ax:C}
       C=\sum_a C_a,\qquad
       C_a=q_a\big(I_a+\operatorname{PP}_a(C^2/2)\big).
\end{equation}

For the estimates on the derivatives of the frequencies
we also use the inverse of $\xi=\zeta-C(\zeta)$, in
increasing action degree. Write $\zeta=\xi+F(\xi)$,
where $F$ here is a spectral series. By substitution in
$F=C(\xi+F)$ each coefficient is proper with possible
poles only at the input labels. Its residues satisfy
\[
 \operatorname{Res}_{\xi=a} F(\xi)\,d\xi
   =\operatorname{Res}_{\zeta=a}C(\zeta)(1-C_\zeta)\,d\zeta=I_a .
\]
Here $C C_\zeta$ is a derivative. The formal substitution
rule follows by checking each Laurent power. Except for
power $-1$ these are exact differentials, and the logarithmic
differential changes by the differential of
$\log(1-C/(\zeta-a))$, expanded in the actions.

For a polynomial $\varphi$ and $m\ge1$ we have
\[
 \operatorname{Res}_{\xi=a}(\xi-a)^{2m-1}\varphi(\zeta(\xi))\,d\xi
 =\frac{1}{2m}\operatorname{Res}_{\zeta=a}
              \varphi(\zeta)\,d(\zeta-a-C)^{2m}=0
\]
by the regularity of the square. Taking
$\varphi(\zeta)=\zeta,\zeta^2$ gives the vanishing of all
negative even Laurent powers of $\zeta(\xi)$ and of its
square. Write $P_a$ for the projection onto the negative
even powers of $\xi-a$, put $q_a=(\xi-a)^{-1}$ when
working with $F$ and let $F_a$ be its principal part at
$a$. Since $P_a F=0$ and $P_a(2\xi F+F^2)=0$, we get
$P_a((\xi-a)F)=-P_a(F^2/2)$. It follows that
\begin{equation}\label{ax:F}
  F=\sum_a F_a,\qquad F_a=q_a\big(I_a-P_a(F^2/2)\big),
       \qquad \chi_b=\partial_{I_b}\sum_a[q_a^3]F_a .
\end{equation}
The last formula is seen by expanding at infinity. In fact
\[
        F(\xi)=\frac M\xi+\frac{H_1}{\xi^2}
                    +\frac{H_2-M^2}{\xi^3}+O(\xi^{-4}),
\]
where $-M^2$ comes from $M/(\xi+F)$. The simple poles
contribute precisely $\sum_a a^2 I_a$ at order $\xi^{-3}$.
Since there are no double poles, the remaining contribution
is the sum of the third order pole coefficients. It is
therefore the nonlinear part of the gauged axial Hamiltonian.
In action degree two the contribution is $-\sum_a I_a^2/2$.
Indeed $-I_a^2 q_a^3/2$ occurs in $F_a$ while $q_a q_b$
at distinct labels has no even principal part. This gives
the leading shift $-I_b$.

\subsection{Convergence and localization}
In estimating the rational functions we keep each inverse
difference $(a-b)^{-1}$ as a symbol of weight one. For a
term with pole $q_a^p$ include also the factor $4^p$.
Sum the absolute numerical coefficients with these weights.
This bounds the coefficients of the principal parts for
integer labels while retaining the individual differences
for the estimates at separated labels.

\paragraph{Products of principal parts.}
For $a\ne b$ the principal part of $q_a^u q_b^v$ at $a$ is
\[
   \sum_{j=0}^{u-1}(-1)^j\binom{v+j-1}{j}
                     (a-b)^{-v-j}q_a^{u-j} .
\]
Its weighted sum is at most
$4^u\sum_{j\ge0}\binom{v+j-1}{j}4^{-j}=4^u(4/3)^v$.
The pole at $b$ has the symmetric bound. For equal labels
the powers simply add. Thus multiplication costs at most
twice the product of the weighted sums, and the combined
number of inverse differences and pole powers in each
term is additive.

In each recursion \eqref{ax:C}, \eqref{ax:F} one projects
after a multiplication and adds one pole power. Expanding
in degree $h$ gives ordered binary trees with $h$ leaves,
each with a single pole, and $h-1$ internal vertices each
adding one power. There are $2h-1$ factors in the combined
count. There are at most $4^h$ shapes, by reading off
leaves and internal vertices in depth first order. At
each multiplication the total cost, including the choice
of surviving pole, is bounded by an absolute constant.
Averaging over input orders therefore bounds the ordered
coefficient by $C_1^h$. At action degree $h$ the shift
in \eqref{ax:F} uses degree $h+1$ and removes three pole
powers. Thus it has $2(h+1)-1-3=2h-2$ inverse differences,
and the derivative costs at most a factor $h+1$ for
ordered coefficients. We also note that every pole in
positive action degree of $\Theta_a$ has order at least
two. Indeed in \eqref{ax:C} the projection already retains
at least one power before the final multiplication by
$q_a$.

\paragraph{Derivatives of the shifts.}
Write $w(a)=(1+|a|)^{-2}$ and $\epsilon_I=\sup_a|I_a|$.
Only odd pole powers occur at any vertex of \eqref{ax:F}.
Suppose $q_a^u,q_b^v$ with $u,v$ odd are multiplied and
$a\ne b$. For a term retained by $P_a$ we must have
$u-j$ positive and even in the partial fraction formula.
Thus $j$ is odd, $v+j\ge2$ and
\[
        |a-b|^{-v-j}\le |a-b|^{-2}\le 4w(a-b).
\]
At every multiplication use an edge to join the two leaves
which carry the surviving poles in the two subtrees.
Distinguish the one with the surviving pole in the product.
For equal labels distinguish the first and put the equality
constraint on the edge, which is again bounded by $4w(a-b)$.
By induction the resulting graph on the occurrences of
actions is a tree, because the new edge joins disjoint
trees.

The number of descriptions and absolute numerical factors
are bounded exponentially in $h$ before summing over labels.
Besides the tree shape record, at each vertex, one of the
two surviving sides or equality, and the exponent of the
inverse difference, taken as zero for equality. The total
exponent is at most $2h-1$. The number of possible exponent
lists of length $h-1$ is thus at most $2^{3h}$ by counting
weak compositions. Starting at the leaves we recover all
pole orders and all $j$ from these data. The product of the
binomial coefficients is at most $2^{2h}$ by
$\binom{v+j-1}{j}\le 2^{v+j}$. In this description the
action variables are summed on the ordered leaves.

Let $h^{[r]}$ be the action degree $r$ of the gauged axial
Hamiltonian $h=H_2-M^2$. To calculate the Hessian in
$I_a,I_b$ mark two distinct occurrences of leaves, allowing
their labels to agree. Bound every remaining action by
$\epsilon_I$. First sum the branches off the path between
the two marks, at cost $\|w\|_1$ per edge apart from
numerical constants. On the path iterate
\[
                    (w*w)(a-b)\le 8\|w\|_1 w(a-b),
\]
since at least one distance in each summand is at least
$|a-b|/2$. We obtain
\begin{equation}\label{ax:hessian}
   |\partial_{I_a}\partial_{I_b}h^{[r]}|
        \le r^2 C_2^r\epsilon_I^{r-2} w(a-b),\qquad r\ge2 .
\end{equation}
The term of degree two was computed above. Summing from
$r=3$ proves \eqref{tu:tw}. If the derivative is $-\Id+E$,
the same convolution bound gives
$|(E^j)_{ab}|\le C_3^j\epsilon_I^j w(a-b)$.
Restricting to a principal submatrix only reduces the sums
of the majorants. This proves the inverse estimate by the
Neumann series, in both $\ell^1$ and $\ell^\infty$ operator
norms as well as entrywise.

For example, for a finite group of actions $I'$ one may
solve for given corresponding shifts $s'$ with all other
actions as parameters. Write the restricted shifts as
$-I'+R(I)$. The derivative of $R$ has norm at most
$1/2$ in either sequence norm on a sufficiently small
absolute ball. For small changes about a given solution
the iteration $I'\mapsto R(I)-s'$ is a contraction in a
small closed $\ell^1$ ball there, uniformly in the group.
The iterates converge uniformly on smaller complex
neighborhoods, proving analytic dependence.

Finally if $I_a=0$ and all occupied labels are at distance
at least $D_0$ from $a$, a nonzero term of higher degree
with both marked leaves at $a$ must contain an edge from
$a$ to an occupied label. Keep its bound $4(1+D_0)^{-2}$
and sum over the unmarked leaves using $\sum_b|I_b|$.
This proves \eqref{tu:vac}.

\paragraph{Field coefficients with more than one net label.}
We return to \eqref{ax:res}. For a monomial of net count
$l$ put $L=\sum_a|l_a|$. At degree $2h+1$ use $X_h$
to bound $L$ times the sum of absolute numerical coefficients
of the ordered field coefficient. Set $X_0=1$ and use
$X(s)=\sum_{h\ge0}X_h s^h$ as a formal majorant. The
normalization of a product in given degrees is a convex
average over partitions of the ordered input. For action
coefficients the same bounds apply after expansion into
$z,\bar z$, because $h!/\prod_i m_i!$ for a monomial in
actions of multiplicities $m_i$ is at most the number
of orders of the corresponding $2h$ signed variables.
Consequently \eqref{ax:primitive} gives, for the weighted
pole sums of $p_\sigma$ with the same degree convention,
the majorant
\[
                       P(s)=\frac{C_4 X(s)}{1-C_4s}.
\]
Here the sum of the factors $|l_a|$ from the angular
derivatives is included in $X$.

Suppose $l\ne\sigma e_a$ for all $a$. Then $l$ has entries
of both signs since $\sum l_a=\sigma$. Denote the residue
at $a$ of the right hand side of \eqref{ax:res} by $r_a$.
The residues on the left are $\sigma U l_a(a-\sigma k)$.
For every pair $l_a>0$, $l_b<0$ this gives
\begin{equation}\label{ax:recover}
                 U=\frac{r_a/l_a-r_b/l_b}{\sigma(a-b)} .
\end{equation}
Write $L_+,L_-$ for the sums of the absolute counts
of the two signs. They differ by one and neither vanishes,
so each is at least $L/3$. Average \eqref{ax:recover} over
such pairs with probabilities $|l_a l_b|/(L_+L_-)$. If
$|\cdot|_{\rm num}$ means the numerical sum with inverse
differences of weight one, the resulting representation
satisfies
\[
       L|U|_{\rm num}\le\frac{L}{L_+}\sum_{l_a>0}|r_a|_{\rm num}
      +\frac{L}{L_-}\sum_{l_b<0}|r_b|_{\rm num}
               \le 3\sum_a |r_a|_{\rm num},
\]
and the same holds with the common ordering normalization.
Thus the angular derivatives cause no loss.

There is also no factor of the spatial frequency $k$ in
the bound. In $(\zeta-\sigma k)F_{\rm rem}$ the residue
at $a$ comes just from the $q_a^2$ coefficient in
$F_{\rm rem}$, since no simple poles are present there.
The lower degree field multiplied by a coefficient of
$\Theta$ has unchanged net count because the additional
letters occur in action pairs. Its factor $L$ accounts
for the angular derivative. By expanding
$B=(1+2p_+p_-)^{1/2}$ we obtain the following majorant
for the present case, increasing $C_4$ as needed,
\begin{equation}\label{ax:maj}
       C_4\frac{C_4s}{1-C_4s} X
        +C_4 X\sum_{v\ge1}(C_4s)^v P^{2v}.
\end{equation}
The first term accounts for positive degrees of $\Theta$
in $F_{\rm rem}$. In the second the power $s^v$ comes
from the additional $2v$ fields in $(p_+p_-)^v$.
The partial fraction bounds absorb every multiplication
in the pole sums.

Inductively let a field of degree $2j+1$ have $2j$
inverse differences. A term of $\Theta$ of action degree
$k'$ has $2k'+1$ factors including its pole powers.
Therefore $F_{\rm rem}$ of degree $2h+1$ has $2h+1$
factors. Taking the double-pole coefficient removes two
and \eqref{ax:recover} adds one. In $(B-1)W_\sigma$
there are $2h$ factors including the poles, since each
of the $2v$ factors $p_\sigma$ supplies one more than
a field of its degree. Taking a residue removes one
and \eqref{ax:recover} restores it. Both give exactly
$2h$ inverse differences.

\paragraph{A single net label.}
For $l=e_a$ we use the second formula of \eqref{ax:primitive}.
The unknown coefficient is that of $z_a I^m$ with
$|m|_1=h\ge1$. Extract $I_a I^m$ in the formula.
Its right hand side vanishes. The products with a
linear field give twice the unknown coefficient since
it is real. All other products involve degrees $2j+1$
and $2k+1$ with $j,k\ge1$ and $j+k=h$.

To control the weight $|l_a|$ in the sum in
\eqref{ax:primitive}, take the shorter factor, of degree
$d'=2\min(j,k)+1$, resolving a tie by its position. The
nets of the two factors are opposite and the net at $a$
must be nonzero to contribute. By simultaneous sign reversal
we can suppose that the net of the shorter factor at $a$
is negative. This preserves the combined signed multiplicity,
and separating the two possibilities costs at most a factor
two. Let $\beta$ be the multiplicity of the shorter factor
and $\alpha$ the combined one. The absolute net is bounded
by $\beta_{a,-}$. Deleting a negative occurrence at $a$
from this factor, we get
\[
           N(\beta)=\frac{d'}{\beta_{a,-}}N(\beta-e_{a,-}).
\]
Thus $|l_a|N(\beta)\le d'N(\beta-e_{a,-})$. With
$\alpha'=\alpha-e_{a,-}$, the sum over shortened lists
satisfies the identity
\[
 \sum_{\substack{\nu\le\alpha'\\|\nu|_1=d'-1}}
            N(\nu)N(\alpha'-\nu)=N(\alpha').
\]
Indeed an ordering of $\alpha'$ can be split after
$d'-1$ letters. Since $N(\alpha')$ is the normalization
for the unknown coefficient, the contribution at $j,k$
is at most
\[
                C_4(1+\min(j,k)) X_j X_k .
\]
The occurrence deleted in the counting argument has its
label still present in the unknown monomial, because
$\alpha$ also has a positive occurrence at $a$.
All inverse differences therefore involve input labels,
and the two counts add to $2h$. Reversing signs gives
the argument for $l=-e_a$.

\paragraph{Summation.}
Use the norm $\sup_{h\ge1}(1+h)^3 t^h|a_h|$ on series
with zero constant term for a small fixed $t>0$. The
bilinear convolution with the factor $1+\min(j,k)$
is bounded in this norm. Indeed for $j\le h/2$,
\[
    (1+h)^3\frac{1+j}{(1+j)^3(1+h-j)^3}
                          \le\frac{8}{(1+j)^2},
\]
and the other half is symmetric. Rescale the norm by an
absolute constant and add the absolute value of the
constant term to obtain a Banach algebra norm for ordinary
multiplication. On $\|X-1\|\le\delta$ with $\delta$ small,
$P$ is bounded and \eqref{ax:maj} is $O(t)$ by convergence
of the two geometric series in that norm. The contribution
of the single net labels is $O(\delta^2)$. Choose $\delta$
and then $t$ so that the sum of the two bounds is at most
$\delta$. For every positive degree the coefficient on
the right of the majorization uses only lower degrees of
$X$. Induction on truncations of $X$ gives the desired
exponential bound in the degree.

It follows that the formal field converges on a fixed
small absolute ball. The ordered tensors with the momentum
constraint act by absolutely majorized convolutions. Assign
a weight of order $p$ to a largest input, at cost at most
$C_p d^{p+1}$ in degree $d$, allowing for its position.
That input can be summed in $\ell^1$ or $\ell^2$ by the
convolution inequalities. This proves \eqref{ax:moment}
on a smaller ball independent of $p$. After removing the
linear Fourier series map, the inverse is majorized by
the scalar series
\[
               Y=s+\sum_{d\ge3}C_5^d Y^d
\]
at zero, which converges by the scalar implicit function
theorem. Indeed substitution for each input is controlled
by averaging over its ordered partitions, with a change
in $C_5$ for the two signs. The same distribution of
weights proves the moment bounds for the inverse.

The formal identities for the gauged equation and the
symplectic form now hold by absolute convergence on smooth
inputs, using two extra moments for kinetic terms. The
Laurent parameter in the construction was only formal.
Canonicity extends to the derivatives on the
absolute ball by density. The momentum identity extends
by \eqref{ax:moment} and continuity of the quadratic
form on $H^{1/2}\cap\A$. For arbitrary absolutely summable
input approximate by finite lists. Their exact rotations
converge in the absolute norm uniformly on compact time
intervals, since the shifts depend continuously on the
actions into bounded sequences and the kinetic rotations
are isometries. We can pass through the chart and through
the integral equation in that norm. This proves the
conjugacy also for mild solutions and completes the proof
of Proposition~\ref{ax:chart}.

\subsection{Several separated labels}\label{ax:labels}
We derive the coefficient formulas of \cite[Section~3]{SC}
used in Sections~\ref{sec:arithmetic}, \ref{sec:tuning}
and \ref{sec:coefficients}. Comparing kinetic frequencies
will first determine the coefficients away from a finite
number of hypersurfaces for each degree. The rational
expressions of Proposition~\ref{ax:chart} will then allow
us to evaluate them also on these hypersurfaces, including
the positions of the cores.

Call the original labels old and assume their magnitudes
are at most $K_o-2$, $K_o\ge2$. Write $U_o$ for the field
on just this list and $M$ for its mass. Add a finite list
of distinct new labels
$n_i=P c_i$ with
\[
 \eta=\min\{1,\min_i|c_i|,\min_{i\ne j}|c_i-c_j|\}>0.
\]
An empty minimum is ignored. In this subsection $t=1/P$ is
an expansion parameter. For a monomial in $W_\sigma$ let
$l_i$ count the occurrences of $z_{n_i}$ minus those of
$\bar z_{n_i}$. The monomial has no matched new pair if for
each $i$ at most one of these two variables occurs. Set
\[
 q=\sum_i l_i,\qquad b_\sigma(l)=|l|_1+|q-\sigma|-1 .
\]
By momentum the spatial exponential contains
$e^{\I(l\cdot n)x}$. Remove this factor and call the
remaining coefficient the envelope. We take absolute
series norms by summing absolute monomial coefficients
at the prescribed radii, including absolute sums in space
and angle frequencies. The label sets here are finite,
with bounds uniform in their lengths unless indicated.
After extracting specified variables,
omit their radii in this norm.

\begin{proposition}\label{ax:separation}
The envelopes and nonlinear shifts extend holomorphically
to $|t|\le\eta/(2K_o)$. In Taylor order $j$ the dependence
on the $c_i$ is in the linear span of products of $j$
factors $c_i^{-1}$ or $(c_i-c_k)^{-1}$, $i\ne k$.
On the disc of half this radius the remainder after orders
$0,\ldots,j-1$ is bounded by $C_j(K_o |t|/\eta)^j$ in
the absolute series norm. These estimates hold on a fixed
small absolute ball and also after extracting a fixed
number of new variables. They hold at each fixed order
if we vary the old actions to keep their gauged velocities
fixed near a positive old list, with constants allowed
to depend on that list.

For net count $l$ the vanishing order in $W_\sigma$ is at
least $b_\sigma(l)$, including when there are matched new
pairs. In the absence of matched new pairs the coefficient
at order $b_\sigma(l)$ is
\begin{equation}\label{ax:string}
 \begin{aligned}
    &\mathcal W_\sigma(l;c)\,
       U_o^{(\sigma-q)_+}\bar U_o^{(q-\sigma)_+},\\
    &\mathcal W_\sigma(l;c)=(-1/2)^h
        \sum_{\rm orders}\prod_{a=1}^h
           \frac1{(p_a-v_a)(p_{a+1}-v_a)},\qquad 2h=b_\sigma(l).
 \end{aligned}
\end{equation}
Use $|l_i|$ entries $c_i$ of sign $\sgn(l_i)$ and append
$|\sigma-q|$ zeros of sign $\sgn(\sigma-q)$. In the sum
take all distinct multiset orders $p_1,\ldots,p_{h+1}$
of the entries of sign $\sigma$ and $v_1,\ldots,v_h$
of the entries of sign $-\sigma$. The coefficient here is
the ordinary monomial coefficient. This is \eqref{ar:W}
in the special case used there.

For one vacant label $n$ with $|n|\ge4K_o$ set
\[
    (f_n,h_n)=e^{-\I nx}
       \left.\partial_{z_n}(W,\bar W)\right|_{z_n=\bar z_n=0}.
\]
Here $f_n,h_n$ are local to this column calculation,
$V=2(|U_o|^2-M)$ and $D^{-1}$ vanishes on constants.
With the average over space and the old angles,
\begin{equation}\label{ax:vac}
\begin{aligned}
 f_n&=1-\tfrac{1}{2n}D^{-1}V+O((K_o/|n|)^2),\\
 h_n&=-\bar U_o^2/(2n^2)+O((K_o/|n|)^3),\\
 \chi_n&=(A-B)/n^2+O((K_o/|n|)^3),\\
 A&=\langle(|U_o|^2-M)^2\rangle,\qquad
 B=\langle |U_o|^4\rangle/2 .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
An inverse difference involving a new label is up to sign
$t/(c_i-tk)$ for an old label $k$, or $t/(c_i-c_j)$.
Both are bounded by one on the stated disc. Thus
Proposition~\ref{ax:chart} gives holomorphy by absolute
summation. For the ratio dependence use
\[
           \frac{t}{c_i-tk}
                 =\sum_{j\ge1} k^{j-1} c_i^{-j} t^j .
\]
Cauchy's estimate on the disc gives the remainder on the
half-disc, applied to each ordered tensor before summing.
Extraction of a fixed number $b$ of variables at degree
$d$ costs at most $C_b(1+d)^b$, absorbed on a smaller
absolute ball. An exponential weight on angular counts
is also allowed when the corresponding weighted list of
radii is small, by the triangle inequality on counts. For
a shift, include the queried label among the labels in
the argument and use the same index if it already occurs.

For fixed old velocities write $I^o$ for the original list
and impose $\chi_a(I)=\chi_a(I^o)$ on its support. At
zero new actions the derivative in the old variables is
invertible by \eqref{tu:tw}. All action derivatives of fixed
order are bounded on the disc on a smaller absolute ball
by the estimates just proved. The contraction for the
old list therefore gives analytic dependence throughout
the disc for sufficiently small new radii. Keep the old
actions near their positive values and choose the square
root branches there. At $t=0$ all mixed terms of
\eqref{ax:F} vanish, since each tree with both types
of leaves has an edge between new and old labels. Thus
at each Taylor order the new unknown is obtained by
inverting the same old derivative, independent of the
ratios. Products in the remaining terms have total order
$j$ at order $j$, preserving the assertion about the
span. The dependence of this correction on new variables
is through their actions, so a coefficient with no matched
new pair is unchanged.

\paragraph{Vanishing order.}
First take generic rational ratios and let $P$ go to
infinity through multiples of their common denominator.
Let $l_o$ be the signed counts of the old labels and put
$k_o=\sum_a a(l_o)_a$. The equation for the harmonics of
$W_\sigma$, including their radial series, is
\begin{multline*}
   \left(\sum_i l_i\Omega_{n_i}+\sum_a(l_o)_a\Omega_a
                        -\sigma(l\cdot n+k_o)^2\right)
                                      W_{\sigma;l,l_o}\\
           =\sigma[W_\sigma^2 W_{-\sigma}
                               -2M_{\rm tot} W_\sigma]_{l,l_o},
\end{multline*}
where $M_{\rm tot}$ includes the new actions. Multiply
by $t^2$ and remove the spatial exponential. The kinetic
multiplier becomes
\[
 d_\sigma(l)-2t\sigma(l\cdot c)k_o+
 t^2\Big(\sum_a a^2(l_o)_a-\sigma k_o^2\Big),\qquad
 d_\sigma(l)=\sum_i l_i c_i^2-\sigma(l\cdot c)^2 .
\]
For a fixed monomial this is an identity of Taylor series,
since both sides of the equation agree for a sequence
tending to $t=0$. The polynomial $d_\sigma(l)$ is
identically zero only for $l=0$ or $l=\sigma e_i$.
Indeed its mixed coefficients exclude two nonzero counts
and then the diagonal coefficient is $l_i-\sigma l_i^2$.
These exceptions have $b_\sigma(l)=0$.

All other linear terms have a positive power of $t$ and
preserve the net count, including the shifts and the
mass with their factor $t^2$. For a cubic term with signs
$(\sigma_1,\sigma_2,\sigma_3)=(\sigma,-\sigma,\sigma)$
and counts $l^{(1)}+l^{(2)}+l^{(3)}=l$ we have
\[
 \begin{aligned}
 2+\sum_{a=1}^3 b_{\sigma_a}(l^{(a)})
  &=\sum_a |l^{(a)}|_1+\sum_a|q_a-\sigma_a|-1\\
  &\ge |l|_1+|q-\sigma|-1=b_\sigma(l),
 \end{aligned}
\]
where $q_a=\sum_i l_i^{(a)}$ in this comparison. This
proves the vanishing by induction on Taylor order since
the cubic term uses fields of strictly lower order.
Adjustment of old actions as above preserves the bound
since it does not change the net count. At any fixed degree
only finitely many nonzero polynomials $d_\sigma$ must
be avoided. All the coefficients are rational in the
ratios with poles only at $c_i=0$ or $c_i=c_j$, so the
bound on the order of vanishing extends also to the zeros
of the nontrivial $d_\sigma$. Applying the maximum principle
to each ordered tensor after division by $t^{b_\sigma(l)}$
gives the factor $(2K_o |t|/\eta)^{b_\sigma(l)}$ in its
bound.

\paragraph{The column at a vacant label.}
For $l=\sigma e_i$ we need the initial coefficient for
the recursion. Denote old angular transport by $T$ and
differentiate the axial equation in $z_n$ at zero new
radius. The derivatives of all actions in this direction
vanish there. The derivative of the new linear factor in
the field evolves at frequency $n^2+\chi_n$. Removing
the spatial carrier gives
\begin{equation}\label{ax:vaccol}
 \begin{aligned}
 (\I T-2nD-D^2+\chi_n) f_n&= V f_n+U_o^2 h_n,\\
 (\I T+2n^2+2nD+D^2+\chi_n) h_n&=-V h_n-\bar U_o^2 f_n .
 \end{aligned}
\end{equation}
The lower equation has the additional $2n^2$ from the
opposite sign of the kinetic term. Expand
$f_n=\sum_{j\ge0}n^{-j} f^{(j)}$ and use the same
notation for $h_n,\chi_n$.

The lower component starts in order two by the vanishing
just proved. The coefficient of $n$ in the first line
gives $Df^{(0)}=0$. Since $V$ has zero spatial average at
each angle, the constant order then gives
$(\I T+\chi^{(0)})f^{(0)}=0$ after spatial averaging.
The angle average of $f^{(0)}$ is close to one, so averaging
again yields $\chi^{(0)}=0$. Thus $Tf^{(0)}=0$. We take
this identity on an open set of positive old actions before
any adjustment of velocities. For nonzero angular index
$l_o$ the function $l_o\cdot\Omega$ cannot vanish identically
by invertibility in \eqref{tu:tw}. Its product with the
corresponding coefficient of $f^{(0)}$ is identically
zero. Analyticity proves that this coefficient vanishes,
even at a resonant value of the old actions.

The coefficient of $I_n$ in the angular identity
\eqref{ax:primitive} gives
\[
                 \av{|f_n|^2-|h_n|^2}=1.
\]
Indeed the two harmonics linear in the vacant variables
carry opposite counts at $n$, while phase-independent
terms carry zero count. The constant coefficient is real
by the Fourier coefficient normalization, hence
$f^{(0)}=1$ by its nearness to one. The nonconstant spatial
part of $f^{(1)}$ is $-D^{-1}V/2$. Since
$\int V D^{-1}V=0$ by integration by parts, averaging
the coefficient of $n^{-1}$ over space gives
$\I T\int f^{(1)}+\chi^{(1)}=0$. Averaging in angles and
then using the same analytic argument gives $\chi^{(1)}=0$
and independence of $\int f^{(1)}$ from the angles.
This constant is real and its real part vanishes by the
angular identity. The other equation yields
$h^{(2)}=-\bar U_o^2/2$.

Divide the upper equation by $f_n$, which is close to
one, and average. The derivatives of $\log f_n$ in space
and angle have zero mean. Using
$D^2 f_n/f_n=D^2\log f_n+(D\log f_n)^2$ gives
\[
             \chi_n=\av{(D\log f_n)^2+U_o^2 h_n/f_n}.
\]
At order $n^{-2}$ the two contributions are
$\av{V^2}/4$ and $-\av{|U_o|^4}/2$. These give
\eqref{ax:vac} with the errors from the holomorphic
bounds. Conjugation gives the other unit coefficient.

\paragraph{The leading coefficient.}
For an unpaired list a contribution at order
$b_\sigma(l)>0$ must give equality in both triangle
inequalities of the cubic estimate. Hence there is no
cancellation at any new index, and the old charge
$\sigma-q$ splits into three charges of the same weak
sign. Equivalently the signed list including the added
zeros is partitioned into three smaller lists of charges
$\sigma,-\sigma,\sigma$. A single appended zero supplies
$U_o$ or $\bar U_o$ and a single new variable contributes
one by the vacant column calculation. Multiplying the resulting
old fields gives exactly the powers in \eqref{ax:string}.

For the numerical factor fix an order
$p_1,v_1,p_2,v_2,\ldots,v_h,p_{h+1}$ and write
$K'=\sum p_a-\sum v_a$. The identity that cancels two
denominators at a time is
\begin{equation}\label{ax:edges}
 \sigma d_\sigma(l)=\sum p_a^2-\sum v_a^2-(K')^2
   =-2\sum_{1\le i\le j\le h}(p_i-v_i)(p_{j+1}-v_j).
\end{equation}
Indeed appending $-v_h+p_{h+1}$ to the alternating sum
of length $2h-1$ changes the quadratic expression by
$-2(p_{h+1}-v_h)\sum_{i\le h}(p_i-v_i)$, just the sum
with $j=h$.

Multiply the field equation by $\sigma$, so the leading
multiplier is $\sigma d_\sigma(l)$ and the cubic term
has positive sign. Multiplying a summand of
\eqref{ax:string} by \eqref{ax:edges} cancels the factors
on the edges between $p_i,v_i$ and $v_j,p_{j+1}$. This
splits the alternating order into three sublists which
start and end with signs $\sigma,-\sigma,\sigma$,
respectively. Reading the middle one in the convention
of its opposite sign reverses an even number of differences.
The numerical factor becomes $(-1/2)^{h-1}$, the product
of those of the three sublists. Conversely, concatenate
any ordered triple of terms in the cubic convolution to
recover an alternating list and these two positions of
the cuts. This remains bijective for repeated entries of
one sign, since the orders in each sublist are distinct
multiset orders. For instance, with two distinct positive
entries $p_1,p_2$ and a negative $v_1$ the coefficient
for $\sigma=1$ is $-1/((p_1-v_1)(p_2-v_1))$. With equal
positive entries its numerator becomes $-1/2$ because
there is just one order.

This verifies the leading recursion inductively for generic
ratios. The only denominators of \eqref{ax:string} are
differences of opposite-sign entries, all nonzero under
the unpaired condition and the separation of ratios. By
rationality the formula holds also at the permitted ratios
where $d_\sigma(l)=0$.
\end{proof}

\paragraph{Sign of the shift.}
The coefficient $\kappa=A-B$ in \eqref{ax:vac} is strictly
negative on every nonzero sufficiently small input on
the real locus. More precisely,
\begin{equation}\label{ax:kappa}
     \kappa=B-M^2=-\tfrac12\sum_a I_a^2+
               O\left(\|I\|_\infty\sum_a I_a^2\right).
\end{equation}
Indeed $\int |U_o|^2=M$ for each choice of angles, hence
$A=2B-M^2$. Evaluate the canonical one-form on the
gauged flow and average, or multiply the second identity
of \eqref{ax:primitive} by the velocities and sum to get
\[
     \sum_a I_a\Omega_a
          =\av{|\partial_x U_o|^2+|U_o|^4}-2M^2 .
\]
Subtracting the averaged Hamiltonian $h$ gives
$\kappa=(\mathcal E-1)h$. The degree two term is
$h^{[2]}=-\sum_a I_a^2/2$. For $j\ge3$ Euler's identity
twice and \eqref{ax:hessian} yield
\begin{align*}
     (j-1)|h^{[j]}|
       &\le j C_2^j\|I\|_\infty^{j-2}
                       \sum_{a,b} I_a I_b\,w(a-b)\\
       &\le j C_2^j\|I\|_\infty^{j-2}
                               \|w\|_1\sum_a I_a^2 .
\end{align*}
This proves \eqref{ax:kappa} for finite lists. The action
bound on $(\mathcal E-1)h$ extends by continuity to the
small $\ell^1$ ball of actions. The identity with the
field average extends by truncation on the original
absolute ball of the radii. In particular the negative
upper bound given by a fixed nonzero coordinate persists
under sufficiently small changes of the list, independently
of the number of new radii.

\section{The first spatial transformation}\label{app:spatial}

We give the proof of the first spatial transformation from
\cite[Section~5]{SC} in the notation of
Section~\ref{sec:canonical}. The ordered norms, the rule for
a matrix product, and the estimates for analytic flows were
proved there. The question left here is how to obtain the
additional weight in \eqref{ca:star} on a fixed ball with
only one axial moment. In particular we must estimate the
diagonal with two powers of the horizontal frequency.

\begin{lemma}\label{sp:first}
For the Hamiltonian \eqref{ca:ham} on $\Z\times N\Z$, $N\ge1$,
there is a real generator $G$ quadratic in the transverse
variables and of total degree at least four, whose time-one
flow fixes the axis pointwise, commutes with phase rotations,
translations and height reflection, and satisfies
\[
     |\{\HH_0,G\}|_r<\infty,\qquad
               \|\HH\circ\Phi_G^1-\HH_0\|_r<\infty
\]
on a sufficiently small fixed ball. The second bound is in
the starred norm. Both estimates are uniform in $N$. On
large horizontal endpoints the coefficients of $G$ gain one
inverse power of the larger horizontal frequency, two for
anomalous entries, with no input weights.
\end{lemma}

\begin{proof}
Write $H_w=\HH_0-h_0$. We remove part of $Q$ by using only
the two transverse kinetic energies in the divisor.
For an ordinary entry between $(m,y)$ and $(n,y)$ put
$L=\max(|n|,|m|)$ and keep in $Q_c$ the entries with
\begin{equation}\label{sp:window}
                         0<|n-m|\le L/2 .
\end{equation}
Use in this entry the potential $V$ of \eqref{ca:ham} computed
with the axial input restricted to $|p|\le L$. In an anomalous
entry joining physical sites $k,k'$ of opposite heights take
$L=\max(|k|,|k'|)$ and use the same restriction in $W^2$ or
its conjugate. The choice of pairs and the axial cutoffs are
invariant under all the indicated symmetries.

For each retained monomial form $\Delta_w$ by taking
the signed sum of the two transverse kinetic energies. Use
$G=\I Q_c/\Delta_w$ coefficient by coefficient. The sign change
of $\Delta_w$ under conjugation makes $G$ real, and the bracket
formula gives $\{H_w,G\}=-Q_c$. The divisors have the bounds
\[
 \begin{cases}
 |n-m|\,|n+m|\ge L|n-m|&\text{in \eqref{sp:window}},\\
 |k|^2+|k'|^2\ge L^2&\text{for the anomalous entries}.
 \end{cases}
\]
Thus $G$ has the asserted decay even with unweighted axial
inputs. Its ordinary diagonal is zero. For $Q-Q_c$ there are
three possibilities. If the axial cutoff has removed a factor
of frequency $p$, then $\langle p\rangle$ already dominates
$1+L$. Outside the displacement window, when $|n-m|>L/2$,
momentum gives
\[
         L<2|n-m|\le2\sum_{a=1}^d|p_a|
                         \le 2d\prod_{a=1}^d\langle p_a\rangle .
\]
The terms with $n=m$ vanish by the zero mean of $V$.
These observations give \eqref{ca:star} for $Q-Q_c$, decreasing
the radius to absorb the factor $d$. The remaining
work concerns the derivative of the truncated potential under
the axial flow and the first commutators with $G$.

\paragraph{Differentiation of the potential.}
To bound $\{h,G\}$, first let the retained axial coordinates
rotate with the shifts computed by setting all actions at
$|p|>L$ to zero. The corresponding field $W$ then solves
\eqref{tu:axial}. Consequently
\[
              \partial_t |W|^2
                    =-2\partial_x\Ima(\bar W\,\partial_x W).
\]
In fact the real potential drops out of
$2\Rea(\bar W\,\partial_t W)$, and
$\Ima(\bar W\,\partial_{xx}W)=
\partial_x\Ima(\bar W\,\partial_x W)$.
This is a coefficient identity, since the finite axial input
can be varied in a neighborhood of zero and the Taylor series
converges with every fixed spatial derivative. The time
derivative of $V_{n-m}$ has a factor $|n-m|$ in its absolute
bound and one spatial derivative left on a field. By momentum
in that field, the latter costs at most $\sum_{a=1}^d |p_a|$
at axial degree $d$. Dividing by the ordinary divisor leaves
\[
           \frac{\sum_a|p_a|}{L}
        \le \frac{d\prod_a\langle p_a\rangle}{L},
        \qquad \frac{\sum_a|p_a|}{L}\le d .
\]
For the anomalous entry the derivative of $W^2$ contains at
most two spatial derivatives, in addition to a bounded nonlinear
series. For inputs of size at most $L$ we have
\[
       \left(\sum_a |p_a|\right)^2
              \le d L\sum_a |p_a|
              \le d^2 L\prod_a\langle p_a\rangle ,
       \qquad
       \left(\sum_a |p_a|\right)^2\le d^2 L^2 .
\]
The divisor $L^2$ again gives both bounds. The degree
factors are absorbed by a fixed decrease of radius.
To use the full axial Hamiltonian in $\{h,G\}$, add the
rotations of the retained letters by the difference between
their full and truncated nonlinear shifts. This has bounded
series norm by the shift bounds in Section~\ref{sec:tuning}.
Each derivative retains the letter which is differentiated
and adds action pairs, so the input weights for the generator
are still available. This proves the starred estimate for
$\{h,G\}$.

\paragraph{The diagonal cancellation.}
The transverse quadratic parts of $\{Q,G\}$ and $\{Q_c,G\}$
are matrix commutators up to constant factors. Consider an entry
off the ordinary diagonal. If the endpoint of larger horizontal
frequency belongs to $G$, the divisor gives the required decay.
Otherwise, if the intermediate horizontal frequency is at least
half as large in absolute value, use the divisor there. In the
remaining case the other factor makes a horizontal displacement
at least half as large as the larger outer frequency. Momentum
in that factor supplies the required input weight as in the
estimate of $Q-Q_c$.

On the ordinary diagonal a product of two anomalous entries
has the two required powers from the anomalous divisor of $G$.
For a product of two ordinary entries write $n$ for the outer
horizontal frequency and $n+l$ for the intermediate one. It
suffices to treat $|n|$ large. If $|l|>|n|/4$ or any axial
input has absolute value greater than $|n|/2$, one power comes
from the displacement or the input weight, and the other from
$G$. In the other terms $l\ne0$ since $G$ has no ordinary
diagonal. Both $l$ and $-l$ satisfy the two window conditions
and all the axial inputs are retained for both signs.

For an ordinary commutator the diagonal in question is thus a
fixed multiple, on these terms, of the sum of
$V_l V_{-l}/((n+l)^2-n^2)$. Indeed the two products in the
commutator interchange the generator entry and the potential
entry, reversing the sign of the divisor. Now pair $l$ and $-l$
\emph{before} taking absolute values. We obtain
\begin{equation}\label{sp:paired}
       \frac{1}{(n+l)^2-n^2}+\frac{1}{(n-l)^2-n^2}
                       =\frac{2}{l^2-4n^2}=O(|n|^{-2}).
\end{equation}
The pairing works separately for each coefficient. A partition
of the axial letters with displacements $l,-l$ occurs with
the same multiplicity and weight as the reversed partition
in the symmetrized product. This proves the two-power bound
for both commutators.
\paragraph{Completion of the proof.}
The first bracket with the free Hamiltonian is bounded in the
ordinary norm by the identity
\[
           \{\HH_0,G\}=-Q_c+\{h,G\}-\{h-h_0,G\}.
\]
The last bracket here uses the bounded nonlinear axial rotations.
Thus the pullback expansion follows from \eqref{ca:first} and
\eqref{ca:Lie} for small fixed radii since $|G|_r=O(r^4)$.
To check the starred norm in transverse degree two, collect the
bracket $\{H_w,G\}=-Q_c$ with $Q$. The remaining first terms
are $\{h,G\}$ and the two commutators estimated above.
In further brackets only transverse contractions can contribute
to this degree, since an axial contraction of two transverse
quadratics has transverse degree four. The starred matrix
multiplication bound therefore applies to every further
quadratic contribution. Finally the vector field of $G$
vanishes at $w=0$. This proves all the assertions.
\end{proof}

\section*{Acknowledgments}
The author acknowledges the use of Codex (6.3 Astra)
for exploring proof strategies, carrying out symbolic checks,
and drafting and revising the manuscript.


\clearpage
\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}

\bibitem{BG06}
D.~Bambusi and B.~Gr\'ebert,
\href{https://doi.org/10.1215/s0012-7094-06-13534-2}{\emph{Birkhoff normal form for partial differential equations with tame modulus}},
Duke Math. J. \textbf{135} (2006), 507--567.

\bibitem{B93}
J.~Bourgain,
\href{https://doi.org/10.1007/bf01896020}{\emph{Fourier transform restriction phenomena for certain lattice subsets and applications to nonlinear evolution equations. I. Schr\"odinger equations}},
Geom. Funct. Anal. \textbf{3} (1993), 107--156.

\bibitem{B00}
J.~Bourgain,
\href{https://doi.org/10.1007/978-3-0346-0422-2_2}{\emph{Problems in Hamiltonian PDE's}},
Geom. Funct. Anal., Special Volume, Part I (2000), 32--56. Reprinted in \emph{Visions in Mathematics}, Birkh\"auser, Basel, 2010.

\bibitem{BGHS21}
T.~Buckmaster, P.~Germain, Z.~Hani and J.~Shatah,
\href{https://doi.org/10.1007/s00222-021-01039-z}{\emph{Onset of the wave turbulence description of the longtime behavior of the nonlinear Schr\"odinger equation}},
Invent. Math. \textbf{225} (2021), 787--855.

\bibitem{CF12}
R.~Carles and E.~Faou,
\href{https://doi.org/10.3934/dcds.2012.32.2063}{\emph{Energy cascades for NLS on the torus}},
Discrete Contin. Dyn. Syst. \textbf{32} (2012), 2063--2077.

\bibitem{CW10}
F.~Catoire and W.-M.~Wang,
\href{https://doi.org/10.3934/cpaa.2010.9.483}{\emph{Bounds on Sobolev norms for the defocusing nonlinear Schr\"odinger equation on general flat tori}},
Commun. Pure Appl. Anal. \textbf{9} (2010), 483--491.

\bibitem{Chabert25}
A.~Chabert,
\href{https://doi.org/10.2140/apde.2025.18.2061}{\emph{Weakly turbulent solution to the Schr\"odinger equation on the two-dimensional torus with real potential decaying to zero at infinity}},
Anal. PDE \textbf{18} (2025), 2061--2080.

\bibitem{ChenHW}
X.~Chen,
\href{https://arxiv.org/abs/2609.24930v2}{\emph{Infinite cascades for the defocusing cubic half-wave equation on the torus}},
arXiv:\allowbreak 2609.24930v2 (2026).

\bibitem{Chen26}
X.~Chen,
\href{https://arxiv.org/abs/2611.24906v3}{\emph{Infinite cascades for the defocusing cubic nonlinear Schr\"odinger equation on the square torus}},
arXiv:\allowbreak 2611.24906v3 (2026).

\bibitem{SC}
X.~Chen,
\href{https://hexagonmath.org/2612.00529v2}{\emph{Smooth solutions with unbounded Sobolev norms for the defocusing cubic
nonlinear Schr\"odinger equation on the square torus}},
\href{https://hexagonmath.org/2612.00529v2}{hexagon:2612.00529v2} (2026).

\bibitem{CKSTT10}
J.~Colliander, M.~Keel, G.~Staffilani, H.~Takaoka and T.~Tao,
\href{https://doi.org/10.1007/s00222-010-0242-2}{\emph{Transfer of energy to high frequencies in the cubic defocusing nonlinear Schr\"odinger equation}},
Invent. Math. \textbf{181} (2010), 39--113.

\bibitem{DH23}
Y.~Deng and Z.~Hani,
\href{https://doi.org/10.1007/s00222-023-01189-2}{\emph{Full derivation of the wave kinetic equation}},
Invent. Math. \textbf{233} (2023), 543--724.

\bibitem{FGL13}
E.~Faou, L.~Gauckler and C.~Lubich,
\href{https://doi.org/10.1080/03605302.2013.785562}{\emph{Sobolev stability of plane wave solutions to the cubic nonlinear Schr\"odinger equation on a torus}},
Comm. Partial Differential Equations \textbf{38} (2013), 1123--1140.

\bibitem{FGH16}
E.~Faou, P.~Germain and Z.~Hani,
\href{https://doi.org/10.1090/jams/845}{\emph{The weakly nonlinear large-box limit of the 2D cubic nonlinear Schr\"odinger equation}},
J. Amer. Math. Soc. \textbf{29} (2016), 915--982.

\bibitem{GG10}
P.~G\'erard and S.~Grellier,
\href{https://doi.org/10.24033/asens.2133}{\emph{The cubic Szeg\H{o} equation}},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{43} (2010), 761--810.

\bibitem{GG12}
P.~G\'erard and S.~Grellier,
\href{https://doi.org/10.2140/apde.2012.5.1139}{\emph{Effective integrable dynamics for a certain nonlinear wave equation}},
Anal. PDE \textbf{5} (2012), 1139--1155.

\bibitem{GG15}
P.~G\'erard and S.~Grellier,
\href{https://doi.org/10.1090/s0002-9947-2014-06310-1}{\emph{An explicit formula for the cubic Szeg\H{o} equation}},
Trans. Amer. Math. Soc. \textbf{367} (2015), 2979--2995.

\bibitem{GG17}
P.~G\'erard and S.~Grellier,
\href{https://doi.org/10.24033/ast.1014}{\emph{The cubic Szeg\H{o} equation and Hankel operators}},
Ast\'erisque \textbf{389} (2017).

\bibitem{GHT16}
P.~Germain, Z.~Hani and L.~Thomann,
\href{https://doi.org/10.1016/j.matpur.2015.10.002}{\emph{On the continuous resonant equation for NLS. I. Deterministic analysis}},
J. Math. Pures Appl. (9) \textbf{105} (2016), 131--163.

\bibitem{Giuliani25}
F.~Giuliani,
\href{https://doi.org/10.1016/j.jde.2024.09.044}{\emph{Sobolev instability in the cubic NLS equation with convolution potentials on irrational tori}},
J. Differential Equations \textbf{416} (2025), 1--27.

\bibitem{GG22}
F.~Giuliani and M.~Guardia,
\href{https://doi.org/10.1016/j.na.2022.112865}{\emph{Sobolev norms explosion for the cubic NLS on irrational tori}},
Nonlinear Anal. \textbf{220} (2022), 112865.

\bibitem{GGMP21}
F.~Giuliani, M.~Guardia, P.~Mart\'in and S.~Pasquali,
\href{https://doi.org/10.1007/s00220-021-03956-9}{\emph{Chaotic-like transfers of energy in Hamiltonian PDEs}},
Comm. Math. Phys. \textbf{384} (2021), 1227--1290.

\bibitem{GK14}
B.~Gr\'ebert and T.~Kappeler,
\href{https://doi.org/10.4171/131}{\emph{The Defocusing NLS Equation and Its Normal Form}},
EMS Ser. Lect. Math., European Mathematical Society, Z\"urich, 2014.

\bibitem{GT12}
B.~Gr\'ebert and L.~Thomann,
\href{https://doi.org/10.1016/j.anihpc.2012.01.005}{\emph{Resonant dynamics for the quintic nonlinear Schr\"odinger equation}},
Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire \textbf{29} (2012), 455--477.

\bibitem{GV11}
B.~Gr\'ebert and C.~Villegas-Blas,
\href{https://doi.org/10.1016/j.anihpc.2010.11.004}{\emph{On the energy exchange between resonant modes in nonlinear Schr\"odinger equations}},
Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire \textbf{28} (2011), 127--134.

\bibitem{G14}
M.~Guardia,
\href{https://doi.org/10.1007/s00220-014-1977-1}{\emph{Growth of Sobolev norms in the cubic nonlinear Schr\"odinger equation with a convolution potential}},
Comm. Math. Phys. \textbf{329} (2014), 405--434.

\bibitem{GHHMP23}
M.~Guardia, Z.~Hani, E.~Haus, A.~Maspero and M.~Procesi,
\href{https://doi.org/10.4171/jems/1200}{\emph{Strong nonlinear instability and growth of Sobolev norms near quasiperiodic finite gap tori for the 2D cubic NLS equation}},
J. Eur. Math. Soc. \textbf{25} (2023), 1497--1551.

\bibitem{GHP16}
M.~Guardia, E.~Haus and M.~Procesi,
\href{https://doi.org/10.1016/j.aim.2016.06.018}{\emph{Growth of Sobolev norms for the analytic NLS on $\T^2$}},
Adv. Math. \textbf{301} (2016), 615--692.

\bibitem{GK15}
M.~Guardia and V.~Kaloshin,
\href{https://doi.org/10.4171/jems/499}{\emph{Growth of Sobolev norms in the cubic defocusing nonlinear Schr\"odinger equation}},
J. Eur. Math. Soc. \textbf{17} (2015), 71--149.

\bibitem{GK17}
M.~Guardia and V.~Kaloshin,
\href{https://doi.org/10.4171/jems/676}{\emph{Erratum to \textquotedblleft Growth of Sobolev norms in the cubic defocusing nonlinear Schr\"odinger equation\textquotedblright}},
J. Eur. Math. Soc. \textbf{19} (2017), 601--602.

\bibitem{H14}
Z.~Hani,
\href{https://doi.org/10.1007/s00205-013-0689-6}{\emph{Long-time instability and unbounded Sobolev orbits for some periodic nonlinear Schr\"odinger equations}},
Arch. Ration. Mech. Anal. \textbf{211} (2014), 929--964.

\bibitem{HPTV15}
Z.~Hani, B.~Pausader, N.~Tzvetkov and N.~Visciglia,
\href{https://doi.org/10.1017/fmp.2015.5}{\emph{Modified scattering for the cubic Schr\"odinger equation on product spaces and applications}},
Forum Math. Pi \textbf{3} (2015), e4.

\bibitem{HT16}
Z.~Hani and L.~Thomann,
\href{https://doi.org/10.1002/cpa.21594}{\emph{Asymptotic behavior of the nonlinear Schr\"odinger equation with harmonic trapping}},
Comm. Pure Appl. Math. \textbf{69} (2016), 1727--1776.

\bibitem{HP15}
E.~Haus and M.~Procesi,
\href{https://doi.org/10.2140/apde.2015.8.883}{\emph{Growth of Sobolev norms for the quintic NLS on $\T^2$}},
Anal. PDE \textbf{8} (2015), 883--922.

\bibitem{HK24}
S.~Herr and B.~Kwak,
\href{https://doi.org/10.1017/fmp.2024.11}{\emph{Strichartz estimates and global well-posedness of the cubic NLS on $\T^2$}},
Forum Math. Pi \textbf{12} (2024), e14.

\bibitem{HK26}
S.~Herr and B.~Kwak,
\href{https://doi.org/10.1007/s00222-026-01418-4}{\emph{Global well-posedness of the cubic nonlinear Schr\"odinger equation on $\T^2$}},
Invent. Math. \textbf{245} (2026), 513--629.

\bibitem{KST16}
T.~Kappeler, B.~Schaad and P.~Topalov,
\href{https://doi.org/10.1093/imrn/rnv397}{\emph{Semi-linearity of the non-linear Fourier transform of the defocusing NLS equation}},
Int. Math. Res. Not. IMRN 2016, no.~23, 7212--7229.

\bibitem{Ma18}
A.~Maspero,
\href{https://doi.org/10.1088/1361-6544/aaa7ba}{\emph{Tame majorant analyticity for the Birkhoff map of the defocusing nonlinear Schr\"odinger equation on the circle}},
Nonlinearity \textbf{31} (2018), 1981--2030.

\bibitem{MP18}
A.~Maspero and M.~Procesi,
\href{https://doi.org/10.1016/j.jde.2018.05.005}{\emph{Long time stability of small finite gap solutions of the cubic nonlinear Schr\"odinger equation on $\T^2$}},
J. Differential Equations \textbf{265} (2018), 3212--3309.

\bibitem{Mol15}
J.-C.~Molnar,
\href{https://doi.org/10.1093/imrn/rnu208}{\emph{New estimates of the nonlinear Fourier transform for the defocusing NLS equation}},
Int. Math. Res. Not. IMRN 2015, no.~17, 8309--8352.

\bibitem{PTV17}
F.~Planchon, N.~Tzvetkov and N.~Visciglia,
\href{https://doi.org/10.2140/apde.2017.10.1123}{\emph{On the growth of Sobolev norms for NLS on 2- and 3-dimensional manifolds}},
Anal. PDE \textbf{10} (2017), 1123--1147.
\end{thebibliography}
\endgroup
\end{document}